\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,longtable,enumitem}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\sym}{\operatorname{sym}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\tr}{{\mathsf T}}               
\newcommand{\Cb}{C_b^\infty}                
\newcommand{\Db}{D_\beta}                   
\newcommand{\gam}{\gamma}                   
\newcommand{\sM}{\mathsf M}                 
\newcommand{\sZ}{\mathsf Z}                 
\newcommand{\sG}{\mathsf G}                 
\newcommand{\cL}{\mathcal L}                
\newcommand{\cD}{\mathcal D}                
\newcommand{\cN}{\mathcal N}                
\newcommand{\cS}{\mathcal S}                
\newcommand{\cR}{\mathcal R}                
\newcommand{\cE}{\mathcal E}                
\newcommand{\cB}{\mathcal B}                
\newcommand{\cA}{\mathcal A}
\newcommand{\Mol}{\mathcal M}               
\newcommand{\fp}{\mathfrak p}               
\newcommand{\vs}{\varsigma}                 
\newcommand{\bz}{\mathbf z}
\newcommand{\Ups}{\Upsilon}                 
\newcommand{\ecp}{\varepsilon_{\mathrm{cp}}}
\newcommand{\rhi}{r_{\ast}}                 
\newcommand{\kpl}{k_{\mathrm{pl}}}
\newcommand{\Ngrp}{N_{\mathrm{grp}}}
\newcommand{\Jker}{J_{\ker}}
\newcommand{\sqn}{\mathsf s}                
\newcommand{\av}[1]{\langle #1\rangle_0}    

\hypersetup{pdfauthor={Wenchang Yang and Yi Wang},
 pdftitle={Global smooth isometric embeddings of Riemannian manifolds in the critical Euclidean dimension}}

\begin{document}

\begin{center}
{\LARGE\bfseries Global smooth isometric embeddings\\[3pt] of Riemannian manifolds\\[3pt]
in the critical Euclidean dimension\par}
\vspace{1em}
{\large Wenchang Yang and Yi Wang\par}
\vspace{.5em}
{\small December 2026\par}
\end{center}

\begin{abstract}
For every integer $n\ge 2^{256}$ we prove that every smooth Riemannian $n$-manifold without boundary admits a smooth isometric embedding into $\RR^{n(n+1)/2}$.  At this
dimension the linearized isometric embedding equation has a cokernel of rank $n$ which cannot be removed by a
linear argument.  We remove it with the quadratic term: Gaussian wave packets travelling along real
characteristic covectors of the linearized equation produce a metric change whose mean is a nonnegative
combination of tensors $\xi\otimes\xi$.
\end{abstract}

\begingroup
\renewcommand\thefootnote{}%
\endgroup

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The result}
Let $M$ be a smooth manifold of dimension $n$, Hausdorff, second countable and without boundary, and let
$g$ be a smooth Riemannian metric on $M$.  An \emph{isometric embedding} of $(M,g)$ into $\RR^m$ is a
smooth embedding $F\colon M\to\RR^m$ with $F^*\delta=g$, where $\delta$ is the Euclidean metric; in
coordinates,
\[
   \langle dF_x v,dF_x w\rangle=g_x(v,w)\qquad(x\in M,\ v,w\in T_xM).
\]
This is a system of $s_n:=n(n+1)/2$ equations for the $m$ components of $F$.

\begin{theorem}[Global isometric embedding in the critical dimension]\label{thm:main}
Let $n\ge 2^{256}$ be an integer.  Every smooth Riemannian $n$-manifold $(M,g)$ without boundary admits a
$C^\infty$ embedding $F\colon M\to\RR^{s_n}$, $s_n=n(n+1)/2$, with $F^*\delta=g$.
\end{theorem}

\begin{remark}
The embedding we construct has bounded image, avoids the origin, and is proper as a map into
$\RR^{s_n}\setminus\{0\}$.  When $M$ is compact it is of course proper into $\RR^{s_n}$; when $M$ is
noncompact a bounded map cannot be.
\end{remark}

\begin{remark}[The dimension $s_n$ is optimal]\label{rem:optimal}
No dimension $m<s_n$ works for all metrics, even locally and even for immersions.  Let
$b_k=\binom{n+k}{n}$ be the dimension of the space of polynomials of degree at most $k$ in $n$ variables.
The $k$-jet of $(dF)^\tr dF$ at a point is a polynomial function of the $(k+1)$-jet of $F$, so it defines
a polynomial map from a space of dimension $m\,b_{k+1}$ to the space of $k$-jets of symmetric
$2$-tensors, of dimension $s_n b_k$.  Since $b_{k+1}/b_k=1+n/(k+1)$, we have $m\,b_{k+1}<s_n b_k$ for
$k$ large, and by Sard's theorem the image has measure zero.  Choose a $k$-jet outside the image whose
constant term is positive definite; its Taylor polynomial is a Riemannian metric on a small ball, which
has no smooth isometric immersion into $\RR^m$ on any neighbourhood of the centre.  A cutoff and a convex
combination with a background metric transplant this example into any $n$-manifold.  This is the
obstruction used in \cite[\S1.1]{yw-local}.
\end{remark}

\subsection{Context}
For real analytic metrics, Janet and Cartan \cite{janet,cartan} proved that local isometric embeddings
exist in dimension $s_n$.  In the smooth category Nash \cite{nash} proved that every compact
Riemannian $n$-manifold embeds isometrically in $\RR^{n(3n+11)/2}$; Greene \cite{greene} treated
noncompact manifolds in a larger dimension.  For compact manifolds G\"unther \cite{gunther} lowered the
dimension to $\max\{s_n+2n,\,s_n+n+5\}$ by perturbing a short \emph{free} embedding, that is, an embedding
whose first and second derivatives are pointwise linearly independent.  Free maps exist only in dimension
at least $s_n+n$, so every method based on freeness stops $n$ dimensions above $s_n$.  At the level of
local theory, the authors showed in \cite{yw-local} that for $n\ge5$ every point of a smooth Riemannian
$n$-manifold has a neighbourhood which embeds isometrically in $\RR^{s_n}$.  We refer to
\cite{han-hong} for background.

Theorem~\ref{thm:main} is a global statement in the dimension where the equation is determined: there
are exactly as many unknowns as equations.  In this dimension an immersion has only $s_n-n$ normal
directions, the linearized equation is not solvable pointwise, and after the normal directions are
eliminated one is left with a determined first order system of $n$ equations for a tangential covector.
The characteristic variety of this system was studied by Bryant, Griffiths and Yang \cite{bgy}.  The
system is in general neither elliptic nor of any type for which global solvability with estimates is
available, and our proof does not solve it.  Instead we use its \emph{real characteristics} constructively.

\subsection{What is new}
The proof has two parts which can be read independently once the interface between them
(Definition~\ref{def:hyp}) is accepted.

\emph{Part~I} is analytic.  It starts from a reference immersion whose second fundamental form is onto the
normal bundle and whose reduced symbol has, near every point, real characteristic covectors of corank two
with certain nondegeneracy properties, enough of them that the tensors $\xi\otimes\xi$ positively span the
cokernel of the linearized equation.  Under these hypotheses a defect of size $\varepsilon$ in the metric
can be reduced to size $\varepsilon^{12/5}$ by a displacement of size $\varepsilon^{2/5}$
(Theorem~\ref{thm:onestep}), and a Nash--Moser iteration then converges to a smooth isometric immersion
(Proposition~\ref{prop:iteration}).  The displacement is a superposition of Gaussian wave packets at two
wavelengths.  It is the quadratic term of the equation, not the linear one, that corrects the $n$
components which the normal directions cannot reach.

\emph{Part~II} is geometric and algebraic.  It constructs, for an arbitrary $(M,g)$ of dimension
$n\ge2^{256}$, a reference immersion satisfying the hypotheses of Part~I, by adding to a short embedding
several generations of corrugations whose phases are chosen so that the resulting second fundamental form
has a prescribed algebraic structure.  The existence of real characteristic covectors of high corank
inside a prescribed linear subspace is the one step that uses the companion paper
\cite{yang-wang-matrix} on real matrix spaces whose nonzero elements have bounded corank; this is also
where the logarithmic dependence on $n$, and with it the large threshold on $n$, enters
(Lemma~\ref{lem:highcorank}).

\subsection{Dependencies and scope}
The global construction is independent of the local theorem of \cite{yw-local}.  The only input from
\cite{yang-wang-matrix} is Theorem~3.1 and Corollary~3.2 there;
they are used once, in Lemma~\ref{lem:highcorank}.  The threshold $n\ge2^{256}$ is a convenient sufficient
value for the finitely many numerical inequalities collected in Section~\ref{sec:numerics}; we have not
tried to optimize it, and no claim is made for smaller $n$.  A short script accompanying the paper
verifies these inequalities in exact rational arithmetic.

\subsection{Organization}
Section~\ref{sec:overview} describes the proof without technicalities and fixes the order in which the
constants are chosen.  Section~\ref{sec:conventions} collects conventions.  Part~I consists of
Sections~\ref{sec:linearization}--\ref{sec:iteration}: the linearized equation and the statement of the
one-step correction (Section~\ref{sec:linearization}), the transport equations at a characteristic of
corank two (Section~\ref{sec:transport}), wave packets and their means (Section~\ref{sec:packets}), the
two-wavelength expansion (Section~\ref{sec:twoscale}), and the iteration and the embedding criterion
(Section~\ref{sec:iteration}).  Part~II consists of Sections~\ref{sec:base}--\ref{sec:numerics}: the short
embedding and the atlas (Section~\ref{sec:base}), the design of the second fundamental form
(Sections~\ref{sec:rows} and~\ref{sec:pencil}), its realization by corrugations and the proof of
Theorem~\ref{thm:main} (Section~\ref{sec:realization}), and the numerical inequalities
(Section~\ref{sec:numerics}).  Four appendices contain the proofs of the algebraic statements used in
Part~II, and a notation index is given at the end.

\section{Overview of the proof}\label{sec:overview}

Throughout, $N=s_n$ is the target dimension.  This section is informal; precise statements follow in the
later sections.

\subsection{The linearized equation in the critical dimension}\label{ss:ov-linear}
Let $F\colon M\to\RR^N$ be an immersion and $V$ a displacement.  Then
\begin{equation}\label{eq:ov-expansion}
 d(F+V)^\tr d(F+V)-dF^\tr dF \;=\; \bigl(dF^\tr dV+dV^\tr dF\bigr)\;+\;dV^\tr dV .
\end{equation}
Split $V$ into a tangential part, represented by a covector field $c$, and a normal part $\nu$.
Differentiating the relations that define these parts shows that the linear term in
\eqref{eq:ov-expansion} equals
\[
   2\,\sym\nabla c\;-\;2\,\langle \mathrm{II},\nu\rangle ,
\]
where $\mathrm{II}$ is the second fundamental form.  At each point $\mathrm{II}_x$ is a linear map from
$\Sym^2T_xM$, of dimension $N$, to the normal space, of dimension $N-n$.  Suppose it is onto.  Then its
kernel
\[
   K_x=\ker \mathrm{II}_x\subset\Sym^2T_xM
\]
has dimension $n$.  We call elements of $K_x$ \emph{stresses}, by analogy with rigidity theory.  A
symmetric covariant tensor is of the form $\langle\mathrm{II},\nu\rangle$ if and only if it pairs to zero
with every stress.  Hence a prescribed tensor $S$ can be matched by the linear term if and only if the
covector $c$ satisfies the $n$ scalar equations
\begin{equation}\label{eq:ov-reduced}
    \langle Q,\ \sym\nabla c\rangle=\tfrac12\langle Q,S\rangle\qquad\text{for all stresses }Q .
\end{equation}
This is a determined first order system, the \emph{reduced equation}.  Its principal symbol at a covector
$\xi$ is the linear map
\[
   \sM(\xi)\colon T_x^*M\to K_x^*,\qquad \bigl(\sM(\xi)\upsilon\bigr)(Q)=Q(\xi,\upsilon),
\]
an $n\times n$ matrix depending linearly on $\xi$.  Once \eqref{eq:ov-reduced} holds, the remaining
discrepancy is removed pointwise by a normal displacement; we call this \emph{normal completion}
(Lemma~\ref{lem:normal}).

We do not solve \eqref{eq:ov-reduced} for a general right-hand side.  The strategy is to let the
quadratic term $dV^\tr dV$ supply the stress components of $S$.

\subsection{Wave packets and the sign condition}\label{ss:ov-packets}
A covector $\xi\ne0$ is \emph{characteristic} if $\sM(\xi)$ is singular.  Let $\upsilon$ be in its kernel
and consider the oscillating covector $c=w^2 e^{i\phi/w}\upsilon$ with $d\phi=\xi$ and a short wavelength
$w$.  To leading order $\sym\nabla c$ is $(i w)\,e^{i\phi/w}\,\xi\odot\upsilon$, which pairs to zero with every
stress, so that after normal completion the displacement $V$ has small linear term.  Its normal part has
size $w$ and its derivative has size one: to leading order
\[
    dV\approx -\,e^{i\phi/w}\,\nu_\upsilon\otimes\xi ,
\]
where $\nu_\upsilon$ is the normal vector with $\langle\mathrm{II},\nu_\upsilon\rangle=\xi\odot\upsilon$.
The quadratic term of the real part of such a field has mean
\[
    \tfrac12\,|\nu_\upsilon|^2\;\xi\otimes\xi ,
\]
a \emph{positive} multiple of $\xi\otimes\xi$.  Its pairing with a stress $Q$ has the sign of $Q(\xi,\xi)$.

Suppose that for every unit stress $Q$ there is an admissible characteristic covector with
$Q(\xi,\xi)>0$.  Applying this to $-Q$ as well, no nonzero linear functional on $K^*$ has a constant sign on all the
projected tensors, so their convex hull contains a neighbourhood of the origin of $K^*$.  A small stress
component of either sign can then be written as a combination of these tensors with \emph{positive}
coefficients, the intensities of the packets, and the complementary component is matched by normal
completion.  Since the correction is quadratic, a defect of size $\varepsilon$ calls for packets of
amplitude $t=\sqrt\varepsilon$.

\subsection{Why corank two, and why an irrational ratio}\label{ss:ov-corank}
Squaring a packet with phase $\phi$ produces, besides its mean, terms oscillating with the phases
$\pm2\phi$; later steps of the expansion produce the harmonics $\pm\phi,\dots,\pm4\phi$.  These harmonics are
again characteristic, so the corresponding error terms are \emph{resonant}: to absorb them one has to
solve the reduced equation with a right-hand side oscillating at a characteristic frequency.  At a
characteristic covector of corank $k$, solvability amounts to $k$ \emph{transport equations} for the
envelope of the solution, which are first order in the variable $Y$ scaled by the width
$d=\sqrt w$ of the packet.

At a simple characteristic with a real polarization the transport operator is a real vector field plus
multiplication by an imaginary function.  The modulus of a solution is then constant along the integral
curves of the field, so no solution is localized in all directions, as a construction by superposition of
small packets requires.  We therefore work at characteristic covectors
of \emph{corank two} with a nonreal polarization $\upsilon\in\ker\sM(\xi)\otimes\CC$.  The two transport
operators then have complex coefficients and can be put in the form
$D_i=(\sZ\text{-dependent vector})\cdot(\partial_y+m\,y)$, that is, they are combinations of the
annihilation operators of a harmonic oscillator, provided there is a complex symmetric matrix $\sZ$ with
positive definite imaginary part satisfying two linear conditions (Definition~\ref{def:chardata}).  Their
common null solution is the Gaussian $e^{i\sZ[Y,Y]/2}$, the envelope of our packets.

The forced transport equations are solved in the Hermite basis.  After a normalization the two operators
are multiples $s_+b_+$ and $s_-b_-$ of two commuting annihilation operators, and inverting them on states
with occupation numbers $(p,q)$ involves the divisor
\[
     q\rho-p,\qquad \rho=s_-^2/s_+^2 .
\]
The number $\rho$ is an invariant of the characteristic data, which we call the \emph{ladder ratio}.  If
$\rho$ is a quadratic irrational, then $|q\rho-p|\ge c/q$ and the inverse loses only three derivatives
(Lemma~\ref{lem:hermite}).  This is why the packets are placed on level sets $\{\rho=\text{const}\}$ of the
ladder ratio at quadratic irrational values.

Products of packets with \emph{different} phases oscillate at combination frequencies.  The parameters of
the packets are chosen, by a probabilistic argument, so that all the combination frequencies that occur
are quantitatively non-characteristic (Lemma~\ref{lem:selection}); the corresponding errors are then
absorbed by algebraic inversion of the symbol (Lemma~\ref{lem:nonres}).

\subsection{The second wavelength}\label{ss:ov-two}
Let $\varepsilon D$ be the defect to be corrected and $t=\sqrt\varepsilon$.  A coarse family of packets
$tX^{\mathrm c}$ at wavelength $w_1$ matches the stress component of $\varepsilon D$ at order $t^2$.
Absorbing the non-stress component and the oscillating terms introduces corrections
$t^2Y^{\mathrm c}$ and $t^3Z^{\mathrm c}$.  At order $t^4$ the products of these fields have a
non-oscillating part
\[
   E_{40}=\av{\gam(Y^{\mathrm c},Y^{\mathrm c})+2\gam(X^{\mathrm c},Z^{\mathrm c})},
\]
where $\gam(\cdot,\cdot)$ denotes the symmetrized product of first derivatives.  This term has a stress
component which no oscillatory correction can remove; left in place, it would limit the new defect to
size $\varepsilon^2$ times a negative power of $w_1$.  We remove it by a second family of packets $t^2X^{\mathrm f}$ at a shorter wavelength
$w_2<w_1$, whose intensities are chosen after the coarse fields are known and whose squares enter exactly
at order $t^4$.  Mixed terms containing one fine factor oscillate and are absorbed as before.  After
this the remainder starts at order $t^5$.  All fields are bounded by a small negative power of
$\varepsilon$, at most $\varepsilon^{-1/10}$, so that the new defect is $O(\varepsilon^{5/2-1/10})=
O(\varepsilon^{12/5})$ and the displacement is $O(\varepsilon^{1/2-1/10})=O(\varepsilon^{2/5})$.  This is
Theorem~\ref{thm:onestep}.

\subsection{Iteration}\label{ss:ov-iteration}
The one-step correction loses a fixed number of derivatives and requires its coefficients to be smooth on
a scale $b$ much larger than the wavelengths.  We therefore smooth the current displacement at scale $b$
before each step, as in the Nash--Moser method.  With defect sizes $x_{j+1}=x_j^{7/3}$ the margin
$12/5-7/3=1/15$ absorbs all constants.  The number of derivatives controlled is increased by one along a
subsequence of steps, and the displacements are summable in every $C^k$ norm.  The limit is a smooth
immersion with the prescribed metric (Proposition~\ref{prop:iteration}).

\subsection{The reference immersion}\label{ss:ov-reference}
Part~II constructs the starting point of the iteration.  Write
$\RR^N=\RR^{2n-1}\times\RR^{q+1}$ with $q=s_{n-2}-1$; the normal bundle of an immersion then has rank
$q+n$.
\begin{itemize}[leftmargin=2em]
\item A short embedding $\iota$ of $M$ into the \emph{vertical} factor $\RR^{q+1}$ is fixed once and for all,
together with a neighbourhood of $\iota$ in the $C^1$ topology consisting of embeddings.  All later
modifications keep the vertical component in this neighbourhood, which is how injectivity of the final
map is obtained (Lemma~\ref{lem:short}).
\item A conformal change $h=a^{-2}g$ makes the geometry bounded, so that all constructions can be made
with uniform constants on a possibly incomplete manifold (Proposition~\ref{prop:atlas}).
\item The second fundamental form is \emph{designed} rather than found.  Each corrugation with phase
$\phi_i$ contributes, in a normal direction of its own, the rank one form $(d\phi_i)^2$.  We prescribe $q$
such \emph{rank-one rows}, whose common kernel $W\subset\Sym^2TM$ has rank $2n$, and $n$ further rows with
values in a rank $n$ bundle $E$, built from a final oscillation along a torus $\TT^p$.  Together they
form a surjection $\cB\colon\Sym^2TM\to\RR^q\oplus E$ with kernel $K$ of rank $n$
(Propositions~\ref{prop:rows} and~\ref{prop:Erows}).  Two difficulties arise.  Some of the potentials
are forced to be special, and the squares $(d\phi_i)^2$ then become linearly dependent on a nonempty
subset of $M$; the relations between them are classified in Proposition~\ref{prop:relations}, and the
rows are corrected there by the Hessians of an additional oscillation.  And the rows with values in $E$
have coefficients depending on $x$ only, but must be onto for all angles; the admissible coefficients at
a point form a set which is not highly connected, and a global choice is obtained by comparison with a
larger family (Lemma~\ref{lem:section} and Appendix~\ref{app:topology}).
\item For this design the pencil $\xi\mapsto\sM(\xi)$ is shown to have, for every unit stress $Q$,
real characteristic covectors with $Q(\xi,\xi)>0$ at which all the nondegeneracy conditions of Part~I hold
(Proposition~\ref{prop:signed}).  One first restricts the pencil to a subspace of dimension
$\lfloor n/100\rfloor$ on which $Q$ is positive definite and finds there a real covector of corank at least
$96$, using \cite{yang-wang-matrix}; the large corank leaves enough room to perturb to covectors of corank
two satisfying finitely many open conditions.
\item Finally the design is realized: starting from a map whose metric falls short of $h$ by exactly the
mean contribution of the oscillations, about $\log_2 q$ generations of corrugations and one final
oscillation produce an immersion whose normalized second fundamental form is close to $\cB$ and whose
metric defect is below the threshold required by the iteration
(Propositions~\ref{prop:threshold} and~\ref{prop:delivery}).
\end{itemize}

\subsection{Order of the choices}\label{ss:ov-order}
The argument involves several thresholds which must be fixed in a definite order.  We record it here;
each line may depend on all the previous ones, and on nothing else.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}rlX@{}}\toprule
 & Quantity & Role\\\midrule
1 & $n\ge2^{256}$; $(M,g)$ & given.\\
2 & $\iota$, $a$, atlas & short embedding, conformal weight, bounded geometry (Section~\ref{sec:base}).\\
3 & phases, characters, $\cA$ & the design $\cB$ and its characteristic patches
    (Sections~\ref{sec:rows}--\ref{sec:pencil}); all margins are now fixed positive numbers.\\
4 & $\ecp$ & coupling constant of the stencil rows (Section~\ref{ss:coupling}).\\
5 & $\mathsf j_0$ & number of derivatives of the reference entering the first step of the iteration.\\
6 & $\rho_0$ & $C^3$ tolerance within which the hypotheses of Part~I persist.\\
7 & $h_0$ & threshold for the normalized initial defect (Proposition~\ref{prop:iteration}).\\
8 & $\Ups$ & amplification factor of the cancellation rows.\\
9 & $\varpi$ & common parameter of the corrugation ratios; fixes the slope $\mu$.\\
10 & $u$ & horizontal base map, accurate to $c\,\mu^2h_0$ (Proposition~\ref{prop:basefill}).\\
11 & $r_0$ & first corrugation radius; fixes the final scale $s$.\\
\bottomrule\end{tabularx}
\end{center}
Within the iteration, the constants of the step at derivative level $r\ge1$ may depend on the reference
itself, but the threshold $h_0$ does not.

\section{Conventions}\label{sec:conventions}

\subsection{Weighted calculus}
Let $a$ be a positive function on $M$, $h=a^{-2}g$ and $\beta=d\log a$.  A map $F\colon M\to\RR^N$ is
written $F=aP$ and $P$ is called its \emph{weighted position}.  For an $\RR^N$-valued function $P$ we put
\[
    \Db P=dP+\beta\otimes P ,\qquad\text{so that}\qquad d(aP)=a\,\Db P .
\]
For $\RR^N$-valued one-forms $A,B$ we write
\[
    A\odot B=\tfrac12\bigl(A^\tr B+B^\tr A\bigr),
\]
a symmetric covariant $2$-tensor; for covectors this is the usual symmetric product
$\xi\odot c=\tfrac12(\xi\otimes c+c\otimes\xi)$, and we write $\xi^2=\xi\odot\xi$.  For weighted positions
$U,V$ we set
\[
    \gam(U,V)=\Db U\odot\Db V,\qquad \gam(P)=\gam(P,P)=a^{-2}(aP)^*\delta .
\]
Thus $F=aP$ is isometric for $g$ exactly when $\gam(P)=h$.  The \emph{weighted Hessian} of $P$ is
\[
    \Hess_\beta P=(\nabla^h+\beta)\,\Db P=a^{-1}\Hess^h(aP),
\]
a symmetric $2$-tensor with values in $\RR^N$; a change of connection on $M$ changes it by a term with
values in $\im\Db P$, so that its normal component is independent of the connection.

\subsection{Tensors and pairings}
$\Sym^2TM$ denotes symmetric contravariant $2$-tensors and $\Sym^2T^*M$ symmetric covariant ones; they
are paired by full contraction $\langle Q,S\rangle$, and for $Q\in\Sym^2T_xM$ and covectors $\xi,\upsilon$
we write $Q(\xi,\upsilon)=\langle Q,\xi\odot\upsilon\rangle$ and $Q\xi\in T_xM$ for the partial contraction.
Norms, adjoints, orthogonal projections and Moore--Penrose inverses, written $(\cdot)^\dagger$, are taken
with respect to $h$ on tensors and to the Euclidean metric on $\RR^N$ and on the coefficient bundles.

\subsection{Atlases of bounded geometry and norms}\label{ss:norms}
\begin{definition}\label{def:atlas}
An \emph{atlas of bounded geometry} for $(M,h)$ consists of coordinate charts
$\varphi_i\colon V_i\to B(0,4)\subset\RR^n$ such that, with $U_i=\varphi_i^{-1}(B(0,1))$ and
$U_i'=\varphi_i^{-1}(B(0,2))$:
the sets $U_i$ cover $M$; the components of $h$ and of its inverse are bounded with all their derivatives,
uniformly in $i$; the transition maps have bounded derivatives of every order, uniformly; and the index
set is the union of finitely many \emph{classes} such that the closures of the $V_i$ with $i$ in one class
are pairwise disjoint.  The sets $U_i$ are called \emph{cores}.
\end{definition}
Such an atlas carries partitions of unity $\sum_i\chi_i=1$ and $\sum_i\chi_i^2=1$ subordinate to
$\{U_i'\}$ with uniformly bounded derivatives.  A tensor field or bundle section $f$ belongs to $\Cb$ if
each coordinate derivative of each order of its components, starting with order zero, is bounded uniformly
over the atlas; the bound may depend on the order.  We write $\|f\|_{C_b^k}$ for the corresponding norms.
For a scale $0<\sigma\le1$ and an integer $k\ge0$,
\[
     |f|_{\sigma,k}=\max_{0\le j\le k}\ \sigma^{j}\,\sup_i\|\partial^jf_i\|_{L^\infty(V_i)} ,
\]
where $f_i$ denotes the components in the chart $\varphi_i$.  Changes of chart change these norms by
bounded factors.

\subsection{Constants}
Unless stated otherwise, $C$ and $c$ denote positive constants which may change from line to line and
which depend only on $n$ and on the quantities explicitly listed; subscripts indicate additional
dependence, for instance on a derivative order.  A statement is \emph{uniform} over a family if its
constants do not depend on the member of the family.

\part{From a reference immersion to an isometric embedding}\label{part:I}

\section{The linearized equation and the one-step correction}\label{sec:linearization}

In this part $(M,h)$ carries an atlas of bounded geometry (Definition~\ref{def:atlas}), $\beta\in\Cb$ is a
one-form, and $0<\mu\le1$ is a constant, the \emph{slope}.  We study the equation $\gam(P)=h$ for a
weighted position $P\colon M\to\RR^N$, $N=s_n$, near a given $P$.  The role of $\mu$ is a normalization:
in the application the second fundamental form of the reference is of size $\mu$ in the charts, and all
quantities below are scaled so as to be of size one.

\subsection{Tangential and normal components}
Let $P$ be a weighted position whose weighted differential
\[
    T=\Db P\colon TM\to\RR^N
\]
is injective.  We fix the following \emph{frames} along $P$:
\begin{itemize}[leftmargin=2em]
\item a bundle map $J\colon T^*M\to\RR^N$ with $T^\tr J=\Id$, which lifts covectors to tangential vectors;
\item a Euclidean vector bundle $\cE$ of rank $N-n$ and a bundle isomorphism
$L\colon\cE\to\ker T^\tr$ onto the normal bundle of $P$.
\end{itemize}
A displacement is written
\begin{equation}\label{eq:Vce}
     V=\mu\,Jc+Le,\qquad c\in\Gamma(T^*M),\quad e\in\Gamma(\cE).
\end{equation}
Since $\gam(P+\mu V)=\gam(P)+\mu^2\bigl(\cL V+\gam(V)\bigr)$ with
\begin{equation}\label{eq:strain}
     \cL V:=\frac{2}{\mu}\;T\odot\Db V ,
\end{equation}
the equation for a displacement that changes the metric by $\mu^2S$ is $\cL V+\gam(V)=S$.  We call
$\cL V$ the \emph{linear strain} of $V$.  The \emph{normalized second fundamental form} of $P$ in the
frame $L$ is
\begin{equation}\label{eq:B}
     B=\frac1\mu\,L^\tr\,\Hess_\beta P\ \colon\ \Sym^2TM\to\cE ,
\end{equation}
and for a covector field $c$ we define the first order operator
\begin{equation}\label{eq:cD}
     \cD c:=T\odot\Db(Jc).
\end{equation}

\begin{lemma}[Normal completion]\label{lem:normal}
With the notation above,
\begin{equation}\label{eq:cDformula}
   \cD c=\sym\nabla^hc+2\,\beta\odot c-\langle\Hess_\beta P,\,Jc\rangle ,
   \qquad
   \cL(\mu Jc+Le)=2\,\cD c-2\,B^\tr e .
\end{equation}
Suppose $B$ is onto and let $\Pi$ be the orthogonal projection of\/ $\Sym^2T^*M$ onto
$(\im B^\tr)^\perp$.  For a symmetric tensor $S$ and a covector $c$, the choice
$e=(B^\tr)^\dagger(\cD c-S/2)$ gives
\begin{equation}\label{eq:completion}
    \cL(\mu Jc+Le)-S=2\,\Pi\bigl(\cD c-\tfrac12S\bigr).
\end{equation}
In particular, if\/ $\Pi\Theta=0$ then
\begin{equation}\label{eq:cN}
    \cN(\Theta):=\tfrac12\,L\,(B^\tr)^\dagger\,\Theta\qquad\text{satisfies}\qquad \cL\,\cN(\Theta)=-\Theta .
\end{equation}
\end{lemma}
\begin{proof}
Differentiating $T^\tr Jc=c$ and using $\nabla^hT=\Hess_\beta P-\beta\otimes T$ gives
$\sym\bigl(T^\tr\nabla^h(Jc)\bigr)=\sym\nabla^hc-\langle\Hess_\beta P,Jc\rangle+\beta\odot c$; the term
$\beta\otimes Jc$ in $\Db(Jc)$ contributes another $\beta\odot c$.  Differentiating $T^\tr Le=0$ in the same
way gives $T\odot\Db(Le)=-\langle\Hess_\beta P,Le\rangle=-\mu B^\tr e$.  This proves
\eqref{eq:cDformula}.  Since $B$ is onto, $B^\tr$ is injective and $B^\tr(B^\tr)^\dagger=\Id-\Pi$, which
gives \eqref{eq:completion} and \eqref{eq:cN}.
\end{proof}

The map $\cN$ is algebraic: $\cN(\Theta)$ vanishes outside the support of $\Theta$ and is as smooth as
$\Theta$ and the frames allow.  Equation \eqref{eq:completion} reduces the linearized problem
$\cL V=S$ to the \emph{reduced equation} $\Pi\,\cD c=\tfrac12\Pi S$ for the covector $c$ alone.

\subsection{Stresses and the reduced symbol}
Assume $B$ is onto.  The kernel
\[
    K=\ker B\subset\Sym^2TM
\]
is a vector bundle of rank $N-(N-n)=n$, the \emph{stress bundle}.  The pairing of
$\Sym^2T^*M$ with $K$ identifies $(\im B^\tr)^\perp$ with $K^*$, and we shall regard $\Pi$ as a map
$\Sym^2T^*M\to K^*$, $(\Pi S)(Q)=\langle Q,S\rangle$.  In local coordinates $\cD$ is
$\sym\partial$ plus a term of order zero, so the principal symbol of\/ $\Pi\cD$ is $i$ times
\begin{equation}\label{eq:symbol}
   \sM_x(\xi)\colon T_x^*M\to K_x^*,\qquad \bigl(\sM_x(\xi)\upsilon\bigr)(Q)=Q(\xi,\upsilon).
\end{equation}
We call $\sM$ the \emph{reduced symbol}; in frames it is an $n\times n$ matrix depending linearly on $\xi$,
and we write $p_x(\xi)=\det\sM_x(\xi)$ in orthonormal frames.  Its right kernel at $\xi$ consists of the
covectors $\upsilon$ with $Q(\xi,\upsilon)=0$ for all $Q\in K_x$, and its left kernel is
\[
    K_{x,\xi}=\{Q\in K_x:\ Q\xi=0\}.
\]

\subsection{Characteristic data of corank two}
Let $\xi\in T^*_xM$ be a real covector at which $\sM_x(\xi)$ has corank exactly two.  Choose a basis
$Q_1,Q_2$ of $K_{x,\xi}$ and a vector $\upsilon$ in the complexified right kernel, and define
\begin{equation}\label{eq:Xf}
   X_i=Q_i\upsilon\in T_xM\otimes\CC,\qquad
   B^\tr e_\upsilon=\xi\odot\upsilon,\qquad
   f_i(v)=\bigl\langle e_\upsilon,\ (\nabla_vB)\,Q_i\bigr\rangle\quad(v\in T_xM).
\end{equation}
Here $e_\upsilon\in\cE_x\otimes\CC$ exists and is unique because $\Pi(\xi\odot\upsilon)=0$ and $B^\tr$ is
injective.  The covectors $f_1,f_2\in T_x^*M\otimes\CC$ are the \emph{transport covectors}; they do not
depend on how $Q_i$ is extended to a local section of $K$, nor on the connection used to differentiate
$B$, because the corresponding correction terms are multiples of $BQ_i=0$.  Equivalently
(Section~\ref{ss:transportcov})
\begin{equation}\label{eq:f-symbol}
    f_i(v)=-\,\bigl((\nabla_v\sM)(\xi)\,\upsilon\bigr)(Q_i) ,
\end{equation}
so the $f_i$ measure the variation of the symbol in the directions of its two kernels.

\begin{definition}[Characteristic datum]\label{def:chardata}
A \emph{characteristic datum} at $x$ is a tuple $(\xi;Q_1,Q_2;\upsilon;\sZ)$ in which $\xi$, $Q_i$,
$\upsilon$ are as above and
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the four vectors $X_1,X_2,\overline{X_1},\overline{X_2}$ are linearly independent over $\CC$;
\item $\sZ$ is a complex symmetric bilinear form on $T_xM$ with
\begin{equation}\label{eq:Zcond}
     \sZ X_i=f_i\quad(i=1,2),\qquad \Imag\sZ>0 .
\end{equation}
\end{enumerate}
Its \emph{Gram matrix} is the positive definite Hermitian $2\times2$ matrix
\begin{equation}\label{eq:gram}
    \sG_{ij}=\overline{X_i}^{\,\tr}(\Imag\sZ)\,X_j
            =\frac{1}{2i}\Bigl(f_j(\overline{X_i})-\overline{f_i(\overline{X_j})}\Bigr),
\end{equation}
and its \emph{ladder ratio} is
\begin{equation}\label{eq:ratio}
    \rho=\frac{1+\kappa}{1-\kappa},\qquad \kappa=\frac{\Imag\sG_{12}}{\sqrt{\det\Real\sG}}\in(-1,1).
\end{equation}
\end{definition}

Condition (i) says that the polarization is not real and that the corank two locus is cut out
transversally at $\xi$: the differential at $\xi$ of the $2\times2$ Schur complement of\/ $\sM$ is
$\dot\xi\mapsto\bigl(Q_i(\dot\xi,\upsilon_j)\bigr)_{i,j}$ with $\upsilon=\upsilon_1+i\upsilon_2$, and it
is onto $\RR^{2\times2}$ exactly when the four real vectors $Q_i\upsilon_j$ are independent.  The second
expression in \eqref{eq:gram} shows that $\sG$, and hence $\rho$, is determined by
$(\xi;Q_1,Q_2;\upsilon)$; it is unchanged when $\xi$ and $\sZ$ are multiplied by a positive number or
$\upsilon$ by a nonzero complex number, and it is replaced by $1/\rho$ when the orientation of the basis
$(Q_1,Q_2)$ is reversed.  A matrix $\sZ$ as in \eqref{eq:Zcond} exists if and only if
$f_1(X_2)=f_2(X_1)$ and $\sG>0$ (Lemma~\ref{lem:patch}); in Part~I it is part of the data.

The meaning of \eqref{eq:Zcond} is the following.  For a covector field of the form
$e^{i\xi\cdot(x-z)/w}\,\upsilon\,A(Y)$ with $Y=(x-z)/\sqrt w$, the reduced equation holds at the first two
orders in $\sqrt w$ if and only if the envelope $A$ satisfies the two transport equations
$\bigl(X_i\cdot\partial_Y-i\,f_i(Y)\bigr)A=0$.  The Gaussian $A=e^{i\sZ[Y,Y]/2}$ solves both precisely
when $\sZ X_i=f_i$, and it decays in every direction precisely when $\Imag\sZ>0$.

\subsection{Standing hypotheses}
The one-step correction will be proved for data satisfying the following conditions, which involve a
scale $0<b\le1$ on which the coefficients are smooth and a sequence of constants
$\Lambda=(\Lambda_j)_{j\ge0}$, $\Lambda_j\ge1$.  We also fix a finite set $\mathfrak R$ of positive
quadratic irrational numbers.

\begin{definition}[Admissible data]\label{def:hyp}
The data $(P,J,L)$, together with a finite family of \emph{characteristic patches} on each chart, are
\emph{admissible at scale $b$ with constants $\Lambda$ through order $J_\ast$} if the following hold.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3em]
\item \emph{Atlas.}  The atlas has bounded geometry: the number of classes is at most $\Lambda_0$; the
components of $h$, $h^{-1}$ are bounded by $\Lambda_0$; the derivatives of order $j\le J_\ast$ of $h$,
$\beta$, the transition maps and the functions of a partition of unity $\sum\chi_i^2=1$ are bounded by
$\Lambda_j$.  Each chart carries at most $\Lambda_0$ patches.
\item \emph{Frames.}  $\Lambda_0^{-1}h\le T^\tr T\le\Lambda_0h$, $|J|+|L|\le\Lambda_0$, and $B$ is onto
with $BB^\tr\ge\Lambda_0^{-1}$.
\item \emph{Patches.}  A patch $\mathfrak p$ on the chart $V_i$ consists of a number
$\rho_{\mathfrak p}\in\mathfrak R$, a closed box $\Theta_{\mathfrak p}\subset\RR^{n-6}$ of side one, and
smooth maps $u,Q_1,Q_2,\upsilon,\sZ$ on $V_i\times\Theta_{\mathfrak p}$ such that for all
$(x,\theta)$ and all $r\in[1,2]$ the tuple $(r\,u;Q_1,Q_2;\upsilon;r\,\sZ)$ is a characteristic datum at
$x$ with $|u|_h=1$ and ladder ratio $\rho_{\mathfrak p}$.  Moreover:
 \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
 \item \emph{Margins.}  The $n-2$ nonzero singular values of $\sM_x(u)$, the Gram determinant of
 $(X_1,X_2,\overline{X_1},\overline{X_2})$, the smallest eigenvalue of $\Imag\sZ$ and the normal speed
 $|L\,e_\upsilon|$ are at least $\Lambda_0^{-1}$; and $|\upsilon|+|Q_i|+|\sZ|\le\Lambda_0$.
 \item \emph{Regular level.}  Near $u(x,\theta)$ the unit covectors of corank two at $x$ form, by (a), a
 submanifold of dimension $n-5$ of the unit sphere, on which the ladder ratio $R$ of the continued data is
 a smooth function.  We require $|dR|\ge\Lambda_0^{-1}$ there, and that $\theta\mapsto u(x,\theta)$ be an
 embedding of\/ $\Theta_{\mathfrak p}$ into the level set $\{R=\rho_{\mathfrak p}\}$ whose differential
 has singular values in $[\Lambda_0^{-1},\Lambda_0]$.
 \item \emph{Detection of quadratic forms.}  For every quadratic form $\mathsf q$ on $T_x^*M$ of unit
 norm and every $(x,\theta)$,
 \[
     \max_{|\gamma|\le4}\bigl|\partial_\theta^\gamma\,\mathsf q\bigl(u(x,\theta)\bigr)\bigr|\ge\Lambda_0^{-1}.
 \]
 \end{enumerate}
\item \emph{Positive spanning.}  For every $x\in U_i'$ and every unit stress $Q\in K_x$ there is a patch
$\mathfrak p$ on $V_i$ with $Q(u,u)\ge\Lambda_0^{-1}$ at $(x,\theta)$ for all
$\theta\in\Theta_{\mathfrak p}$.
\item \emph{Regularity at scale $b$.}  In the charts, for $1\le j\le J_\ast$,
 \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
 \item $\|\partial^jA\|_\infty\le\Lambda_j\,b^{1-j}$ for $A\in\{B,\Pi,\sM\}$, and
 $\|A\|_\infty\le\Lambda_0$;
 \item $b^{j}\|\partial^jA\|_\infty\le\Lambda_j$, also for $j=0$, for $A$ any of: $\nabla B$, $J$, $L$,
 the zeroth order coefficient of\/ $\cD$, and the patch maps $u,Q_i,\upsilon,\sZ$ together with their
 derivatives of order at most $J_\ast$ in $\theta$;
 \item $|T|+|\nabla^hT|+|(\nabla^h)^2T|\le\Lambda_0$.
 \end{enumerate}
\end{enumerate}
\end{definition}

Thus the principal coefficients $B,\Pi,\sM$ have bounded first derivatives, while everything else is only
required to be smooth on the scale $b$.  Applying (H4) to $Q$ and to $-Q$ shows that both signs of
$Q(u,u)$ occur.  The weighted position $P$ itself is not assumed bounded; only $T$ enters.

\subsection{The one-step correction}
\begin{theorem}[One-step correction]\label{thm:onestep}
Let $0<\alpha\le2^{-15}$ and let $k\ge0$ be an integer.  Put
\begin{equation}\label{eq:exponents}
   \eta=\frac\alpha4,\qquad \vs=\frac{\eta}{100\,n^3},\qquad \gamma_0=\frac{\alpha}{32},
\end{equation}
and for $0<\varepsilon<1$
\begin{equation}\label{eq:wavelengths}
   w_1=\varepsilon^{\alpha},\qquad w_2=\varepsilon^{\alpha+2\vs},\qquad d_i=\sqrt{w_i}\quad(i=1,2).
\end{equation}
There is an integer $J_\ast=J_\ast(n,\alpha,k)$ and, for every sequence $\Lambda$ and every finite set
$\mathfrak R$ of positive quadratic irrationals, there are constants $C$ and $\varepsilon_\ast>0$ depending
only on $n,\alpha,k,\mathfrak R$ and $\Lambda_0,\dots,\Lambda_{J_\ast}$, with the following property.

Suppose the data are admissible at scale $b$ with constants $\Lambda$ through order $J_\ast$, that
\[
    0<\varepsilon\le\varepsilon_\ast,\qquad d_1/b\le\varepsilon^{\gamma_0},
\]
and that $D\in\Cb$ is a symmetric $2$-tensor with $|D|_{b,J_\ast}\le\Lambda_{J_\ast}$.  Then there are
$c\in\Cb(T^*M)$ and $e\in\Cb(\cE)$ such that $V=\mu Jc+Le$ satisfies
\begin{align}
   \|V\|_\infty+|\Db V|_{w_2,k+2}&\le C\,\varepsilon^{2/5},\label{eq:onestep-size}\\
   \bigl|\varepsilon D-\cL V-\gam(V)\bigr|_{w_2,k}&\le C\,\varepsilon^{12/5},\label{eq:onestep-defect}\\
   |c|_{w_2,k}+|e|_{w_2,k}&\le C\,\varepsilon^{2/5}.\label{eq:onestep-coeff}
\end{align}
The constants do not depend on $\mu$, on $b$, on the number of charts, or on any lower bound for the
conformal weight.
\end{theorem}

The proof occupies Sections~\ref{sec:transport}--\ref{sec:twoscale}.  Section~\ref{sec:transport} solves
the transport equations at a characteristic datum.  Section~\ref{sec:packets} constructs the packets,
chooses their parameters and fits prescribed means.  Section~\ref{sec:twoscale} assembles the
displacement and proves the estimates.  Throughout these sections the hypotheses and notation of
Theorem~\ref{thm:onestep} are in force, and ``bounded'' means bounded in terms of the constants allowed in
the theorem.

\section{Transport equations at a characteristic of corank two}\label{sec:transport}

This section solves the reduced equation $\Pi\cD c=\tfrac12\Pi\Theta$ when the right-hand side is a wave
packet oscillating at a harmonic of a characteristic covector.  We fix a chart, a patch $\mathfrak p$ on
it, a point $z$ of the chart (the \emph{centre}), parameters $\theta\in\Theta_{\mathfrak p}$ and
$r\in[1,2]$, and write
\[
   \xi=r\,u(z,\theta),\qquad (\xi;Q_1,Q_2;\upsilon;\sZ)\quad\text{for the characteristic datum at }z,
\]
with $\sZ$ already multiplied by $r$.  We also fix a width $d\in\{d_1,d_2\}$ with wavelength $w=d^2$, an
integer \emph{harmonic} $m$ with $1\le|m|\le4$, and put
\[
     \mathsf a(x)=\exp\bigl(i\,m\,\xi\cdot(x-z)/w\bigr),\qquad Y=\frac{x-z}{d},\qquad \delta=\frac db\le\varepsilon^{\gamma_0}.
\]
All computations are in the coordinates of the chart, and $K$ is trivialized near $z$ by the orthonormal
frame obtained from a fixed frame at $z$ by orthogonal projection and polar decomposition; in this frame
$\Pi\cD=\sM_x(\partial)+A_0(x)$ with a matrix $A_0$ of order zero.

\subsection{The reduced operator on a packet}
For a covector of the form $c=d\,\mathsf a\,C(Y)$ one finds, using $w=d^2$,
\begin{equation}\label{eq:Pd}
   \Pi\cD\bigl(d\,\mathsf a\,C\bigr)=\mathsf a\,\mathcal P_dC,\qquad
   \mathcal P_d=\frac{i\,m}{d}\,\sM_0+\mathcal T+E_d ,
\end{equation}
where $\sM_0=\sM_z(\xi)$,
\begin{equation}\label{eq:transportop}
   \mathcal T=i\,m\,(\partial_x\sM)_z(\xi)[Y]+\sM_z(\partial_Y)
\end{equation}
is the \emph{transport operator}, with polynomial coefficients of degree one, and $E_d$ collects the
remaining terms:
\[
   E_d=\frac{i\,m}{d}\Bigl(\sM_{z+dY}(\xi)-\sM_z(\xi)-d\,(\partial_x\sM)_z(\xi)[Y]\Bigr)
        +\bigl(\sM_{z+dY}-\sM_z\bigr)(\partial_Y)+d\,A_0(z+dY).
\]
To work with Schwartz functions on all of $\RR^n$ we replace the coefficients outside the region of
interest: let $\chi$ be a fixed cutoff in the chart equal to one on a neighbourhood of all centres and of
all the packet supports used later, and put $\overline{\sM}=\sM(z)+\chi\,(\sM-\sM(z))$,
$\overline{A_0}=\chi A_0$.  The modified operator agrees with $\mathcal P_d$ wherever it will be used.
By (H5), Taylor's formula gives for the modified coefficients
\begin{equation}\label{eq:Edtable}
\begin{array}{l|ccc}
 &\text{value}&\partial_Y&\partial_Y^s,\ s\ge2\\ \hline
 \text{multiplication part of }E_d\rule{0pt}{2.6ex} & C\delta|Y|^2+Cd & C\delta|Y|+Cd\delta & C_s\,\delta^{s-1}\\
 \text{coefficients of }\partial_Y\text{ in }E_d & Cd|Y| & Cd & C_s\,d\,\delta^{s-1}
\end{array}
\end{equation}
We measure Schwartz functions of $Y$ by the seminorms
\[
    \fp_j(f)=\sum_{|\alpha|+|\gamma|\le j}\bigl\|Y^\gamma\partial_Y^\alpha f\bigr\|_{L^2(\RR^n)} .
\]
Since $d\le\delta$, \eqref{eq:Edtable} and the product rule give
\begin{equation}\label{eq:EdT}
    \fp_j(E_dC)\le C_j\,\delta\,\fp_{j+2}(C),\qquad \fp_j(\mathcal TC)\le C_j\,\fp_{j+1}(C).
\end{equation}

\subsection{The model equations}
Write a field with values in the complexified kernel of $\sM_0$ as
$C=\upsilon A_++\overline\upsilon A_-$ with scalar functions $A_\pm$, and let $\Lambda_i$ denote
evaluation on the stress $Q_i$, so that $\Lambda_1,\Lambda_2$ span the left kernel of $\sM_0$.  By
\eqref{eq:f-symbol} and the reality of $Q_i$,
\begin{equation}\label{eq:model}
  \Lambda_i\,\mathcal T\bigl(\upsilon A_++\overline\upsilon A_-\bigr)
   =\bigl(X_i\cdot\partial_Y-i\,m\,f_i(Y)\bigr)A_+
    +\bigl(\overline{X_i}\cdot\partial_Y-i\,m\,\overline{f_i}(Y)\bigr)A_- .
\end{equation}

\begin{lemma}[Model transport equations]\label{lem:hermite}
For Schwartz functions $\varphi_1,\varphi_2$ there are Schwartz functions $A_\pm$, depending linearly on
$(\varphi_1,\varphi_2)$, such that $C=\upsilon A_++\overline\upsilon A_-$ satisfies
\[
    \Lambda_i\,\mathcal T\,C=\varphi_i\quad(i=1,2),\qquad \fp_k(C)\le C_k\,\fp_{k+3}(\varphi)\quad(k\ge0).
\]
The constants depend only on $k$, on the bounds in \textup{(H3a)} and on the ladder ratio
$\rho\in\mathfrak R$.
\end{lemma}

\begin{proof}
\emph{Step 1: oscillator form.}  Let $m>0$; the case $m<0$ follows by complex conjugation, which
exchanges the roles of $A_+$ and $A_-$.  Put $\mathsf V=(m\,\Imag\sZ)^{1/2}$, $y=\mathsf VY$, and write
\[
  A_\pm(Y)=e^{i m\Real\sZ[Y,Y]/2}\,\psi_\pm(y),\qquad \varphi_i(Y)=e^{i m\Real\sZ[Y,Y]/2}\,g_i(y).
\]
Since $\sZ X_i=f_i$, we have $(\Real\sZ)X_i-f_i=-i(\Imag\sZ)X_i$, and a direct computation turns the
equations $\Lambda_i\mathcal TC=\varphi_i$ into
\begin{equation}\label{eq:ladder-system}
    D_i\psi_+-D_i^*\psi_-=g_i\quad(i=1,2),\qquad D_i:=(\mathsf VX_i)\cdot(\partial_y+y),
\end{equation}
where $D_i^*=\overline{(\mathsf VX_i)}\cdot(-\partial_y+y)$ is the adjoint in $L^2(dy)$.  The operators
$\mathfrak a_j=(\partial_{y_j}+y_j)/\sqrt2$ satisfy $[\mathfrak a_j,\mathfrak a_k^*]=\delta_{jk}$ and
annihilate $\Omega_0=\pi^{-n/4}e^{-|y|^2/2}$; each $D_i$ is a linear combination of them, and
\[
    [D_i,D_j^*]=2\,(\mathsf VX_i)\cdot\overline{(\mathsf VX_j)}=2m\,\sG_{ji}.
\]

\emph{Step 2: normalization.}  Replacing $(D_1,D_2)$ and $(g_1,g_2)$ by their images under the real
symmetric matrix $(2m\Real\sG)^{-1/2}$ does not change the solutions of \eqref{eq:ladder-system}, and
its norm and that of its inverse are bounded by (H3a).  After this change the commutator matrix is
$\bigl(\begin{smallmatrix}1&-i\kappa\\ i\kappa&1\end{smallmatrix}\bigr)$ with $\kappa$ as in
\eqref{eq:ratio}.  Hence
\[
   b_\pm=\frac{D_1\pm iD_2}{\sqrt2\,s_\pm},\qquad s_+=\sqrt{1-\kappa},\quad s_-=\sqrt{1+\kappa},
\]
satisfy $[b_\pm,b_\pm^*]=1$ and $[b_+,b_-^*]=0$: they are two orthonormal annihilation operators, and
$s_-^2/s_+^2=\rho$.  With $g_\pm=(g_1\pm ig_2)/\sqrt2$ the system becomes
\begin{equation}\label{eq:ladder-pm}
    s_+b_+\psi_+-s_-b_-^*\psi_-=g_+,\qquad s_-b_-\psi_+-s_+b_+^*\psi_-=g_- .
\end{equation}

\emph{Step 3: solution in the Hermite basis.}  Complete $b_+,b_-$ to a unitary frame
$b_+,b_-,b_3,\dots,b_n$ of annihilation operators.  The states
$|p,q,\mathbf r\rangle=(p!\,q!\,\mathbf r!)^{-1/2}(b_+^*)^p(b_-^*)^q(b^*)^{\mathbf r}\Omega_0$, with
$\mathbf r\in\ZZ_{\ge0}^{n-2}$, form an orthonormal basis of $L^2(\RR^n)$ consisting of Hermite functions,
and $b_+|p,q,\mathbf r\rangle=\sqrt p\,|p-1,q,\mathbf r\rangle$,
$b_+^*|p,q,\mathbf r\rangle=\sqrt{p+1}\,|p+1,q,\mathbf r\rangle$, and similarly for $b_-$.  Denote the
coefficients of $\psi_\pm$ and $g_\pm$ in this basis by $\psi_\pm(p,q)$, $g_\pm(p,q)$, suppressing
$\mathbf r$, which plays no role.  Comparing coefficients in \eqref{eq:ladder-pm} gives, for $p,q\ge1$,
\[
   \begin{pmatrix}s_+\sqrt p&-s_-\sqrt q\\ s_-\sqrt q&-s_+\sqrt p\end{pmatrix}
   \begin{pmatrix}\psi_+(p,q)\\ \psi_-(p-1,q-1)\end{pmatrix}
   =\begin{pmatrix}g_+(p-1,q)\\ g_-(p,q-1)\end{pmatrix},
\]
together with $s_+\sqrt p\,\psi_+(p,0)=g_+(p-1,0)$ for $p\ge1$ and
$s_-\sqrt q\,\psi_+(0,q)=g_-(0,q-1)$ for $q\ge1$.  Every coefficient of $g_\pm$ occurs in exactly one of
these equations, and so does every unknown except $\psi_+(0,0)$, which we set equal to zero.  The
determinant of the $2\times2$ block is
\[
     s_-^2q-s_+^2p=s_+^2\,(q\rho-p).
\]
Since $\rho$ is a root of an irreducible integer quadratic polynomial $\mathsf P$, we have
$|\mathsf P(p/q)|\ge q^{-2}$, and the mean value theorem gives $|q\rho-p|\ge c_\rho/q$ for all integers
$p,q\ge1$.  Hence the blocks are invertible, with inverses of norm at most $C(1+p+q)^{3/2}$.

Let $\mathcal H_j$ be the span of the Hermite functions of total degree $j$.  We have shown that the map
\[
    \mathcal F_j\colon\mathcal H_{j+1}\oplus\mathcal H_{j-1}\to\mathcal H_j\oplus\mathcal H_j,\qquad
    (\psi_+,\psi_-)\mapsto\bigl(D_i\psi_+-D_i^*\psi_-\bigr)_{i=1,2}
\]
has a right inverse of norm at most $C(1+j)^{3/2}$.  Its right inverse of least norm,
$\mathcal F_j^*(\mathcal F_j\mathcal F_j^*)^{-1}$, obeys the same bound and depends only on
$(X_1,X_2,\sZ,m)$, not on the completion of the frame.  We define $(\psi_+,\psi_-)$ by applying it in
each degree.  With $\|f\|_{[l]}^2=\sum_j(1+j)^{2l}\|f_j\|^2$, where $f_j$ is the component in
$\mathcal H_j$, this gives $\|(\psi_+,\psi_-)\|_{[l]}\le C_l\|g\|_{[l+3/2]}$.

\emph{Step 4: Schwartz seminorms.}  In the variable $y$ one has
$\fp_k(f)\asymp_k\|f\|_{[k/2]}$: multiplication by $y_j$ and $\partial_{y_j}$ are combinations of
$\mathfrak a_j,\mathfrak a_j^*$, each of which changes the degree by one and is bounded by
$(1+j)^{1/2}$ on $\mathcal H_j$; conversely the sum of the squared norms of all ordered products of $k$
creation operators applied to $f_j$ equals $(j+n)(j+n+1)\cdots(j+n+k-1)\|f_j\|^2$, and commuting these
products into the form $y^\gamma\partial^\alpha$ produces only lower order terms.  The linear change of
variables $Y\mapsto y$ and multiplication by $e^{\pm im\Real\sZ[Y,Y]/2}$, each derivative of which costs
one factor $1+|Y|$, preserve the seminorms $\fp_k$ up to constants.  Taking $l=k/2$ gives the asserted loss
of three orders.  Finite Hermite sums converge in every $\fp_k$, so the solution is Schwartz.
\end{proof}

\subsection{Variable coefficients and localization}
We write $A\ge1$ for a fixed constant, chosen in Lemma~\ref{lem:counts}, which controls the sizes of
the packet supports, and $s_n'=\lfloor n/2\rfloor+1$ for the Sobolev index.

\begin{lemma}[Resonant inversion]\label{lem:resonant}
Let\/ $\Theta$ be a Schwartz function of\/ $Y$ with values in symmetric tensors, supported in
$|Y|\le A\varepsilon^{-\vs}$, and let\/ $\Theta_{\rm phys}(x)=\mathsf a(x)\,\Theta\bigl((x-z)/d\bigr)$.
For integers $L\ge1$, $P\ge0$ and $k\ge0$ there is a displacement $V'=\mu Jc+Le$, supported in
$|x-z|\le2A\,d\,\varepsilon^{-\vs}$ and depending linearly on $\Theta$, with
\begin{align}
   \|V'\|_\infty+d^2\,|\Db V'|_{w_2,k}&\le C\,d^{-1}\,\fp_{j_{\rm in}}(\Theta),\label{eq:res-size}\\
   \bigl|\cL V'-\Theta_{\rm phys}\bigr|_{w_2,k}&\le C\bigl(\delta^L+\varepsilon^{P\vs}\bigr)\,
       \fp_{j_{\rm in}}(\Theta),\label{eq:res-err}
\end{align}
where $j_{\rm in}=k+s_n'+P+6L+2$.  The envelope of $V'$, that is $\overline{\mathsf a}V'$ as a function of
$Y$, satisfies the same bounds in the seminorms obtained from $\fp_j$ by replacing $L^2$ with $L^\infty$,
for $j\le k$.
\end{lemma}

\begin{proof}
\emph{An approximate inverse of\/ $\mathcal P_d$.}  By \eqref{eq:Pd} we must solve
$\mathcal P_dC=f$ with $f=\tfrac12\Pi_{z+dY}\Theta$.  Apply Lemma~\ref{lem:hermite} to
$\varphi=\Lambda f$ to get $C_0$ with values in $\ker\sM_0$ and $\Lambda(f-\mathcal TC_0)=0$.  Then
$f-\mathcal TC_0$ takes values in $\im\sM_0$, and we may put
\[
   C_1=(i\,m\,\sM_0)^\dagger(f-\mathcal TC_0),\qquad \mathcal Jf=C_0+d\,C_1 .
\]
By (H3a) the pseudo-inverse is bounded.  Substituting in \eqref{eq:Pd},
\[
   \mathcal P_d\mathcal Jf-f=E_dC_0+d\,(\mathcal T+E_d)C_1 ,
\]
and Lemma~\ref{lem:hermite} with \eqref{eq:EdT} gives
\[
   \fp_j(\mathcal Jf)\le C_j\fp_{j+4}(f),\qquad
   \fp_j\bigl((\Id-\mathcal P_d\mathcal J)f\bigr)\le C_j\,\delta\,\fp_{j+6}(f).
\]
With $\mathcal K=\Id-\mathcal P_d\mathcal J$ put $C=\sum_{i=0}^{L-1}\mathcal J\mathcal K^if$.  Then
$\mathcal P_dC-f=-\mathcal K^Lf$, so
\begin{equation}\label{eq:neumann}
   \fp_j(C)+\delta^{-L}\fp_j(\mathcal P_dC-f)\le C_j\,\fp_{j+6L}(f).
\end{equation}

\emph{Localization.}  Let $\chi_\varepsilon(Y)=\chi_1(\varepsilon^{\vs}Y/A)$ with $\chi_1=1$ on the unit
ball and $\chi_1=0$ outside the ball of radius two.  Then $\chi_\varepsilon f=f$ and
$\mathcal P_d(\chi_\varepsilon C)-f=\chi_\varepsilon(\mathcal P_dC-f)+\sM_{z+dY}(\partial_Y\chi_\varepsilon)C$.
The commutator term is supported in $|Y|\ge A\varepsilon^{-\vs}$, where $P$ additional polynomial weights
gain $\varepsilon^{P\vs}$; hence
\[
   \fp_j\bigl(\mathcal P_d(\chi_\varepsilon C)-f\bigr)\le C_j\bigl(\delta^L+\varepsilon^{P\vs}\bigr)\fp_{j+P+6L}(f).
\]

\emph{Normal completion.}  Put $c=d\,\mathsf a\,\chi_\varepsilon C$ and
$e=(B^\tr)^\dagger(\cD c-\tfrac12\Theta_{\rm phys})$.  By \eqref{eq:completion},
$\cL V'-\Theta_{\rm phys}=2\,\mathsf a\,\bigl(\mathcal P_d(\chi_\varepsilon C)-f\bigr)$, which is
\eqref{eq:res-err} once the norms are compared.  The covector $c$ has size $d$; one derivative of the
carrier costs $d/w=d^{-1}$, so $e$ has size $d^{-1}$, and one further derivative costs $d^{-3}$; this
gives \eqref{eq:res-size}.  Each additional derivative weighted by $w_2\le w$ costs at most a constant,
whether it falls on the carrier, on the envelope or on a coefficient.

\emph{Comparison of norms.}  Let $\fp_j^\infty$ be defined like $\fp_j$ with $L^\infty$ in place of
$L^2$.  Sobolev's inequality applied to each weighted derivative, and conversely integration against
$(1+|Y|)^{-2s_n'}$, give $\fp^\infty_j\le C_j\fp_{j+s_n'}$ and $\fp_j\le C_j\fp^\infty_{j+s_n'}$.  If the
packet is evaluated in another chart, the affine phase is replaced by a phase whose first derivative,
after removal of its value at the centre, is $O(1+|Y|)$ and whose higher derivatives are bounded;
multiplication by its exponential and composition with the transition map, which is uniformly bi-Lipschitz
with bounded derivatives, preserve the seminorms $\fp_j$ up to constants.  Together with the two
derivatives used in the completion, this accounts for the order $j_{\rm in}$.
\end{proof}

\subsection{Dependence on parameters}\label{ss:parameters}
The constructions above depend on the centre $z$ and on the parameters $(\theta,r)$ of the patch.  We
record how derivatives in these variables are estimated; they are used in
Lemma~\ref{lem:mean}.

The change of variables and the quadratic phase in Step~1 of Lemma~\ref{lem:hermite} depend smoothly on
the datum, and a parameter derivative of them costs at most two orders of $\fp$, coming from operators of
the form $y_a\partial_{y_b}$ or from multiplication by a quadratic form.  On a patch the ladder ratio is
constant, so $s_\pm$ are constant; the frame $b_+,b_-$ can be completed smoothly to a unitary frame on
small parameter patches, in which the least-norm inverses of the blocks $\mathcal F_j$ are constant.
Conjugating back to a fixed Cartesian basis uses the action of a unitary matrix on symmetric tensors of
degree $j$, whose parameter derivatives of order $r$ are bounded by $C_r(1+j)^r$.  Since the least-norm
inverse does not depend on the completion, we conclude that $r$ parameter derivatives of the solution
operator of Lemma~\ref{lem:hermite} cost at most $3+2r$ orders in total, and by (H5b) each derivative in
$z$ costs in addition a factor $b^{-1}$.  The rapid decay of Hermite coefficients justifies
differentiating under the sum.

At fixed $Y$ the Taylor remainder $E_d$ keeps its factor $\delta$ under these differentiations, again
with one factor $b^{-1}$ for each derivative in $z$.  Hence the operators $\mathcal J$,
$\mathcal K=\Id-\mathcal P_d\mathcal J$ and their finite compositions satisfy the same bounds as in
\eqref{eq:neumann} after any fixed number of parameter derivatives, with correspondingly more orders on
the right-hand side.

\section{Wave packets: construction, selection and means}\label{sec:packets}

\subsection{Packets and their phases}\label{ss:packets}
A \emph{packet} of width $d\in\{d_1,d_2\}$ is specified by a chart, a patch $\mathfrak p$ on it, a centre
$z$ and parameters $(\theta,r)\in\Theta_{\mathfrak p}\times[1,2]$.  With $\xi=r\,u(z,\theta)$, $w=d^2$ and
$Y=(x-z)/d$ as in Section~\ref{sec:transport}, its \emph{scalar phase} is the unimodular function
\begin{equation}\label{eq:phase}
    \mathsf e(x)=\exp\Bigl(\frac iw\,\xi\cdot(x-z)+\frac i2\,\Real\sZ[Y,Y]\Bigr).
\end{equation}
Packets of width $d_1$ are called \emph{coarse} and those of width $d_2$ \emph{fine}.  We write
$R_i=d_i\,\varepsilon^{-\vs}$ for the radius scale of a packet of width $d_i$.

\begin{lemma}[Unit packets]\label{lem:unitpacket}
Let $L\ge1$, $P\ge0$, $k\ge0$ be integers.  For every packet there is a complex displacement
$\mathcal W=\mu Jc+Le$, supported in $|x-z|\le2AR_i$ and depending smoothly on $(z,\theta,r)$, such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\|\mathcal W\|_\infty\le Cw$, and $\Db\mathcal W=\mathsf e\cdot\mathsf U(Y)$ with
\begin{equation}\label{eq:leadingU}
   \mathsf U(Y)=-\,L\,e_\upsilon\otimes\xi\;e^{-\Imag\sZ[Y,Y]/2}+O(\delta),
\end{equation}
where the coefficients of the leading term are evaluated at $z$ and the remainder is $O(\delta)$ in every
seminorm $\fp_j^\infty$;
\item $|\cL\mathcal W|_{w_2,k}\le C\bigl(w\,\varepsilon^{L\gamma_0}+\varepsilon^{P\vs}\bigr)$;
\item at fixed $Y$, the derivatives of the remainder in \eqref{eq:leadingU} of order $r'$ in $z$ and of
any fixed order in $(\theta,r)$ are $O(b^{-r'}\delta)$ in every $\fp_j^\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the operator $\mathcal P_d$ of \eqref{eq:Pd} with harmonic $m=1$.  The Gaussian
$\mathsf g=e^{i\sZ[Y,Y]/2}\upsilon$ satisfies $\sM_0\mathsf g=0$, and by \eqref{eq:model} and
$\sZ X_i=f_i$ also $\Lambda_i\mathcal T\mathsf g=0$.  Hence
$\mathsf g_1=-(i\sM_0)^\dagger\mathcal T\mathsf g$ is well defined and
\[
   C_0=d^3(\mathsf g+d\,\mathsf g_1)\qquad\text{satisfies}\qquad
   \mathcal P_dC_0=d^3\bigl(E_d\mathsf g+d\,(\mathcal T+E_d)\mathsf g_1\bigr)=:f,
   \qquad \fp_j(f)\le C_j\,d^3\,\delta .
\]
Correct $C_0$ by the Neumann series of Lemma~\ref{lem:resonant}:
$C=C_0-\sum_{i=0}^{L-1}\mathcal J\mathcal K^if$, so that $\mathcal P_dC=\mathcal K^Lf$ has size
$O(d^3\delta\,\varepsilon^{L\gamma_0})$ in every $\fp_j$, while $d^{-3}C=\mathsf g+O(\delta)$.  Cut off as
in Lemma~\ref{lem:resonant}, put $c=d\,\mathsf a\,\chi_\varepsilon C$, $e=(B^\tr)^\dagger\cD c$ and
$\mathcal W=\mu Jc+Le$.  By \eqref{eq:completion} the linear strain of\/ $\mathcal W$ is twice the
projected residual; the Neumann remainder contributes $O(d^3\delta\,\varepsilon^{L\gamma_0})$, which is
$O(w\,\varepsilon^{L\gamma_0})$ because $d^3\le w$, and the cutoff commutator contributes
$O(\varepsilon^{P\vs})$.  This is~(ii).

The leading covector is $w^2\,\mathsf a\,\mathsf g$.  One derivative of the carrier, in $\cD c$, gives the
normal coefficient $i\,w\,\mathsf a\,e^{i\sZ[Y,Y]/2}e_\upsilon$, and a second one, in $\Db$, gives the
leading term of \eqref{eq:leadingU} after the scalar phase \eqref{eq:phase} is factored out.  Replacing a
derivative of the carrier by a derivative of the envelope costs $w/d=d$; a derivative of a coefficient
costs $w/b$; replacing coefficients at $z+dY$ by their values at $z$ costs $O(\delta|Y|)$; the term
$\beta\otimes\mathcal W$ and the tangential part $\mu Jc$ are $O(w)$; and outside $|Y|\le A\varepsilon^{-\vs}$
the Gaussian itself is smaller than any power of $\varepsilon$, hence $O(\delta)$ since
$\delta\ge d\ge\varepsilon^{\alpha/2+\vs}$.  All of these are $O(\delta)$, which proves (i).  Assertion
(iii) follows from the parameter estimates of Section~\ref{ss:parameters}.
\end{proof}

\subsection{Products of distinct phases}
The displacement constructed in Section~\ref{sec:twoscale} is a polynomial in packets, their complex
conjugates and solutions of linear equations forced by such products.  To keep track of the oscillations
we attach to every packet $\nu$ an independent angle $\vartheta_\nu$, multiplying the packet by
$e^{i\vartheta_\nu}$ and its conjugate by $e^{-i\vartheta_\nu}$.  Every term is then a trigonometric
monomial in the $\vartheta_\nu$; its exponent vector $(m_\nu)_\nu$ is the \emph{character} of the term,
and the packets with $m_\nu\ne0$ are its \emph{active packets}.  The scalar phase of a term is
$\prod_\nu\mathsf e_\nu^{m_\nu}$; when a packet meets its own conjugate the two phases
\eqref{eq:phase} cancel exactly.  For an expression $\Theta$ we write
\begin{equation}\label{eq:mean}
   \av\Theta=\text{the sum of the terms of\/ }\Theta\text{ with zero character},\qquad
   \Theta'=\Theta-\av\Theta .
\end{equation}
Linear operations and differentiation preserve characters.  A coarse packet has \emph{weight} one and a
fine packet weight two; the weight of a term is the sum of the weights of its factors, counted before
cancellation.

A term with exactly one active packet $\nu$ has scalar phase $\mathsf e_\nu^{m}$, $1\le|m|\le4$, and is
treated by Lemma~\ref{lem:resonant} in the chart of $\nu$.  For terms with at least two active packets we
use the following.

\begin{lemma}[Non-resonant inversion]\label{lem:nonres}
Let\/ $\mathsf e=\prod_\nu\mathsf e_\nu^{m_\nu}$ be the scalar phase of a term with at least two active
packets and at most four factors, let $w=d^2$ be the shortest wavelength among its active packets, and let
\[
    \kappa=\frac wi\,\mathsf e^{-1}d\mathsf e
\]
be its normalized frequency.  Suppose that
\begin{equation}\label{eq:nonres-hyp}
     |p_x(\kappa(x))|\ge c\,\varepsilon^{\eta}
\end{equation}
on a neighbourhood $\mathcal O$ of the support of a symmetric tensor\/ $\Theta_{\rm phys}=\mathsf e\,\Theta$
whose envelope\/ $\Theta$ has $d$-scaled derivatives bounded by one.  Then for every $L\ge1$ there is a
displacement $V'=\mu Jc+Le$, supported in the support of\/ $\Theta$ and depending linearly on $\Theta$,
whose envelope has $d$-scaled derivatives bounded by
\[
    |V'|\le C\varepsilon^{-\eta},\qquad |\Db V'|\le C\,w^{-1}\varepsilon^{-\eta},\qquad
    |\cL V'-\Theta_{\rm phys}|\le C\,\varepsilon^{L\gamma_0}.
\]
\end{lemma}
\begin{proof}
In the orthonormal frame of $K$ used in Section~\ref{sec:transport} put
$\mathsf S(x)=(i\,\sM_x(\kappa))^{-1}$.  By \eqref{eq:nonres-hyp} and the formula for the inverse by
cofactors, $\|\mathsf S\|\le C\varepsilon^{-\eta}$ on $\mathcal O$.  By (H5a) and the boundedness of the
second derivatives of the phases, derivatives of order $r\ge1$ of $\sM_x(\kappa(x))$ are bounded by
$C_rb^{1-r}$, so that
\[
    d^r|\partial^r\mathsf S|\le C_r\,\varepsilon^{-\eta}\max_{1\le l\le r}\delta^{\,r-l}\,(d\,\varepsilon^{-\eta})^l
      \le C_r\,\varepsilon^{-\eta}.
\]
For a covector $c=w\,\mathsf e\,C$ the reduced equation reads $\mathcal P C=f$ with $f=\tfrac12\Pi\Theta$
and $\mathcal P=i\,\sM_x(\kappa)+w\,\Pi\cD$.  Hence
$(\Id-\mathcal P\mathsf S)f=-w\,\Pi\cD(\mathsf Sf)$, and in $d$-scaled norms
\[
    \|(\Id-\mathcal P\mathsf S)f\|_{d,j}\le C_j\,d\,\varepsilon^{-\eta}\|f\|_{d,j+1}\le C_j\,\varepsilon^{\gamma_0}\|f\|_{d,j+1},
\]
because $d\le\varepsilon^{\alpha/2}$ and $\alpha/2-\eta>\gamma_0$.  Take
$C=\mathsf S\sum_{i<L}(\Id-\mathcal P\mathsf S)^if$, $c=w\,\mathsf e\,C$ and
$e=(B^\tr)^\dagger(\cD c-\tfrac12\Theta_{\rm phys})$.  All operations are local, so supports are
preserved, and \eqref{eq:completion} bounds the strain error by the projected residual
$(\Id-\mathcal P\mathsf S)^Lf$.  The covector has size $w\varepsilon^{-\eta}$, the normal coefficient size
$\varepsilon^{-\eta}$, and a derivative of the carrier costs $w^{-1}$.
\end{proof}

\subsection{Choice of the centres and parameters}\label{ss:selection}
\begin{lemma}[Cubature with positive weights]\label{lem:cubature}
Let $\mathcal Y\subset\RR^{n-5}$ be a closed box and $P\ge0$.  There are
$N_{\rm nd}=\binom{P+n-5}{n-5}$ points $y_1,\dots,y_{N_{\rm nd}}$ in the interior of\/ $\mathcal Y$ and a
radius $r_{\rm nd}>0$ such that for all points $\tilde y_s$ with $|\tilde y_s-y_s|\le r_{\rm nd}$ there are
weights $\omega_s=\omega_s(\tilde y)\ge1/(2N_{\rm nd})$, smooth in $\tilde y$, with
\[
    \sum_s\omega_s\,f(\tilde y_s)=\frac1{N_{\rm nd}}\sum_sf(y_s)
    \qquad\text{for all polynomials $f$ of degree at most $P$.}
\]
\end{lemma}
\begin{proof}
A polynomial vanishing on an open set is zero, so the evaluations at interior points span the dual of the
space of polynomials of degree at most $P$, of dimension $N_{\rm nd}$.  Choose points $y_s$ whose
evaluations form a basis and let $\mathsf A(\tilde y)$ be the matrix whose columns are the evaluations at
$\tilde y_s$ in a fixed basis.  The weights are
$\omega(\tilde y)=\mathsf A(\tilde y)^{-1}\mathsf A(y)\mathbf 1/N_{\rm nd}$, which equal $1/N_{\rm nd}$ at
$\tilde y=y$ and exceed $1/(2N_{\rm nd})$ nearby.  They sum to one, by the case $f=1$.
\end{proof}

\noindent\emph{The packet families.}  The coordinates of a patch are $(\theta,r)\in\RR^{n-5}$.  For each
patch fix an interior point of its parameter box, and contract the nodes and balls of
Lemma~\ref{lem:cubature} about this point by the factor $c_0\varepsilon^{\vs}$, with $c_0$ small.  For
each width $d_i$, each chart, each point $z$ of the coordinate lattice of mesh $d_i\varepsilon^{\vs}$ lying
in the support of the partition function of the chart, each patch of the chart and each node $s$ we
introduce one packet, whose parameters are to be chosen in the contracted ball of the node.  The families
of coarse and fine packets obtained in this way are countable and locally finite.

\begin{lemma}[Supports and counting]\label{lem:counts}
The constant $A$ of Lemma~\ref{lem:resonant} and the neighbourhoods $\mathcal O$ of
Lemma~\ref{lem:nonres} can be fixed, before any parameter is chosen, so that for every term of weight at
most four built from packets by products and by the inversions of Lemmas~\ref{lem:resonant}
and~\ref{lem:nonres}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item at each point of its support, every active packet of width $d_i$ has its centre within distance
$CR_i$, and every factor, active or not, has its centre within distance $CR_1$;
\item every ball of radius $C'R_1$ contains the centres of at most
$\mathcal N=C_P\,\varepsilon^{-3n\vs}$ packets.
\end{enumerate}
\end{lemma}
\begin{proof}
The supports of the packets are the balls of Lemma~\ref{lem:unitpacket}.  A product is supported in the
intersection of the supports of its factors, and Lemma~\ref{lem:nonres} preserves supports.  A term with
one active packet of centre $z$ and width $d_i$ is supported in $B(z,A R_i)$ if $A$ is large, and its
resonant inverse is supported in $B(z,2AR_i)$; every point of the latter is within $3AR_1$ of the support
of the forcing.  A term of weight at most four has at most four factors and involves at most three
inversions, so (i) follows by induction with finitely many enlargements of the constants.

For (ii), if $\varepsilon$ is small every chart contributing a centre to $B(x,C'R_1)$ contains $x$ in its
enlarged domain, and there are boundedly many such charts.  The lattices have mesh at least
$d_2\varepsilon^{\vs}$, so each chart contributes at most $C(1+R_1/(d_2\varepsilon^{\vs}))^n$ centres;
since $d_2=d_1\varepsilon^{\vs}$ this is $C\varepsilon^{-3n\vs}$.  The number of patches and nodes per
centre is bounded.
\end{proof}

\begin{lemma}[Simultaneous non-resonance]\label{lem:selection}
Fix the orders $L,P$.  If\/ $\varepsilon$ is small enough, depending only on the allowed constants, the
parameters of all packets can be chosen in their contracted balls so that \eqref{eq:nonres-hyp} holds,
with $w$ the shortest active wavelength, on the neighbourhood $\mathcal O$ of the support of every term of
weight at most four with at least two active packets.  For this choice the weights of
Lemma~\ref{lem:cubature} exist at every centre and patch.
\end{lemma}

\begin{proof}
Choose every parameter coordinate independently and uniformly in its interval, of length comparable to
$\varepsilon^{\vs}$.  A \emph{test} is a set of at most four packets with nonzero multiplicities $m_\gamma$
occurring in a term as in the statement.

\emph{Step 1: one test.}  Let $j$ be an active packet of shortest wavelength $w=w_j$ in the test, $z$ its
centre, and $i$ another active packet.  Transport the unit covectors $u_\gamma$ of all packets to $z$ by
the differentials of the transition maps.  With $\varrho_\gamma$ the radial parameter of $\gamma$ and
$c_\gamma=m_\gamma w/w_\gamma$, the \emph{nominal frequency} is
\[
   \widehat\kappa=\mathsf k+c_i\varrho_iu_i+c_j\varrho_ju_j,\qquad |c_j|\ge1,\quad|c_i|\ge\varepsilon^{2\vs},
\]
where $\mathsf k$ is the contribution of the remaining packets.  Condition on all parameters except the
angles of $i$ and the radii $\varrho_i,\varrho_j$.

The polynomial $p_z$ vanishes to second order at $u_j$, and $\mathsf q=D^2p_z(u_j)$ has norm bounded
below: by condition (i) of Definition~\ref{def:chardata} there is a bounded $\dot\xi$ whose image under
the differential of the Schur complement is the identity matrix, and then
$\mathsf q(\dot\xi,\dot\xi)$ is twice the absolute value of the complementary minor, which is bounded below
by (H3a).  By (H3c) some partial derivative of order $\ell\le4$ in the angles of $i$ of
$\mathsf q(u_i,u_i)$ is bounded below at the centre of the contracted box.  By polarization a symmetric
tensor of derivatives of order $\ell$ is determined by its values on finitely many unit directions, so some
directional derivative of order $\ell$ is bounded below at the centre, hence throughout the contracted box
by the bound on the next derivative.  If $\ell=0$ the event below is empty.  If $\ell\ge1$, a function of
one variable whose $\ell$-th derivative is at least $c$ has sublevel sets $\{|f|<\lambda\}$ of length at
most $C\lambda^{1/\ell}$ in every interval, by comparing with divided differences at $\ell+1$ equally
spaced points.  Applying this on lines in the direction of that
derivative and integrating,
\[
    \Pr\bigl\{|\mathsf q(u_i,u_i)|<\varepsilon^{\eta/2}\bigr\}\le C\varepsilon^{\eta/8-\vs}.
\]
Now write $\varrho_i,\varrho_j$ as affine functions of $(y_1,y_2)\in[0,1]^2$ with slopes
$\ell_i,\ell_j\ge c\varepsilon^{\vs}$.  As a polynomial in $(y_1,y_2)$, $p_z(\widehat\kappa)$ has degree
$n$, and the coefficient of $y_1^2y_2^{n-2}$ in its homogeneous part of degree $n$ is
$\tfrac12(c_i\ell_i)^2(c_j\ell_j)^{n-2}\mathsf q(u_i,u_i)$.  Outside the event above this has modulus at
least $c\,\varepsilon^{\eta/2+(n+4)\vs}$, so the leading binary form takes a value of at least this size, up
to a constant, at some unit vector.  On every line parallel to that vector, $p_z(\widehat\kappa)$ is a
polynomial of degree $n$ with this leading coefficient, and the set where its modulus is less than
$2\varepsilon^\eta$ lies within $C\varepsilon^{\eta/(2n)-(1+4/n)\vs}$ of the real parts of its roots.
Integrating over the square, the probability that $|p_z(\widehat\kappa)|<2\varepsilon^\eta$ is at most
\[
    \mathsf p:=C\bigl(\varepsilon^{\eta/8-\vs}+\varepsilon^{\eta/(2n)-2\vs}\bigr).
\]

\emph{Step 2: all tests.}  A test involves at most four packets, with centres within $CR_1$ of each other
by Lemma~\ref{lem:counts}, so it shares a packet with at most $\mathsf D=C\mathcal N^3\le C\varepsilon^{-9n\vs}$
other tests, and it is independent of the family of all tests with which it shares no packet.  Since
$\vs=\eta/(100n^3)$, we have $4\mathsf p(\mathsf D+1)<1$ for small $\varepsilon$, and the Lov\'asz local
lemma gives a positive probability that no test fails in any finite family: by induction on the size of
the family, the probability of one failure conditional on the absence of any set of other failures is at
most $2\mathsf p$.  For the countable family take finite exhaustions and a diagonal subsequence in the
compact parameter boxes; the inequalities $|p_z(\widehat\kappa)|\ge2\varepsilon^\eta$ are closed conditions.

\emph{Step 3: from the nominal to the true frequency.}  The true frequency is
$\kappa(x)=\sum_\gamma m_\gamma(w/w_\gamma)\,d\Phi_\gamma(x)$, where $\Phi_\gamma$ is the real phase of
$\gamma$ in the chart of $z$, including its quadratic part.  The sum of the $|c_\gamma|$ is at most four,
the phases have bounded second derivatives, and the quadratic parts have zero gradient at their centres,
so $|\kappa(x)-\widehat\kappa|\le CR_1$ on $\mathcal O$.  By (H5a) the determinant changes by
$O(R_1)=O(\varepsilon^{\alpha/2-\vs})$, which is $o(\varepsilon^\eta)$ because $\eta+\vs<\alpha/2$.  This
gives \eqref{eq:nonres-hyp}.
\end{proof}

\subsection{Fitting a prescribed mean}\label{ss:mean}
The quadratic term of a real field $\Real(\mathsf e\,\mathsf U)$ built from one packet is
\begin{equation}\label{eq:hermitian}
    \tfrac12\Real\bigl(\overline{\mathsf U}\odot\mathsf U\bigr)+\tfrac12\Real\bigl(\mathsf e^2\,\mathsf U\odot\mathsf U\bigr);
\end{equation}
the first term has zero character and is called the \emph{Hermitian part}, the second has harmonic two.
Given nonnegative functions $t_{\mathfrak p}$, one for each patch, with smooth square roots, the
\emph{packet field} of width $d$ with \emph{intensities} $t=(t_{\mathfrak p})$ is
\begin{equation}\label{eq:packetfield}
   X=\sum_\nu\Real\Bigl(\varepsilon^{n\vs/2}\sqrt{t_{\mathfrak p(\nu)}(z_\nu)\,\omega_\nu}\;\mathcal W_\nu\Bigr),
\end{equation}
the sum being over all packets $\nu$ of width $d$, with $\mathcal W_\nu$ from Lemma~\ref{lem:unitpacket}
and $\omega_\nu$ the cubature weight of its node.  The factor $\varepsilon^{n\vs}$ is the volume of a
lattice cell in the variable $Y$.  We denote by $\mathsf H^{\rm emp}_d(t)$ the sum of the Hermitian parts
of the velocities of the packets in \eqref{eq:packetfield}.

\begin{lemma}[Fitting the mean]\label{lem:mean}
Let $d\in\{d_1,d_2\}$, and put $\ell=b$ if $d=d_1$ and $\ell=d_1$ if $d=d_2$.  Let
$k,\mathsf Q,P,N_g,k_N\ge0$ be integers, $J_\Theta=\mathsf Q+1+\max\{k+1,N_g,k_N+1\}$, and $C_D>0$.  For
every choice of parameters as in Lemma~\ref{lem:selection}, if\/ $\varepsilon$ is small, then for every
symmetric tensor\/ $\Theta\in\Cb$ with $|\Theta|_{\ell,J_\Theta}\le C_D$ there are intensities $t$ with
$t_{\mathfrak p}\ge0$ and $\sqrt{t_{\mathfrak p}}$ smooth, and a normal displacement $N_\Theta=L\,e$,
such that
\begin{equation}\label{eq:meanfit}
   \bigl|\mathsf H^{\rm emp}_d(t)+\cL N_\Theta-\Theta\bigr|_{d,k}
     \le C\bigl((d/\ell)^{\mathsf Q+1}+\varepsilon^{(P+1)\vs}+\varepsilon^{N_g\vs}\bigr),
   \qquad |N_\Theta|_{\ell,k_N+1}+|t|_{\ell,N_g}\le C.
\end{equation}
The constants depend on $C_D$ but not on\/ $\Theta$ or on the choice of parameters.
\end{lemma}

\begin{proof}
\emph{Step 1: the continuous mean and its diagonal part.}  Let $\mathsf K=\tfrac12\Real(\overline{\mathsf U}\odot\mathsf U)$
be the Hermitian part of a unit packet, regarded as a function of the evaluation point $x$, the centre
$z$ and the parameters.  For intensities $t$ define $\mathsf H_dt$ by averaging $t_{\mathfrak p}(z)\mathsf K$
over the nodes of each patch with the reference weights $1/N_{\rm nd}$ and integrating against
$d^{-n}dz$; in other charts the density carries the Jacobian of the transition and the tensor is
transformed accordingly.  Let $\mathsf H_0$ be the same expression with all coefficients evaluated at $x$
and $\mathsf K$ replaced by the square $\mathsf K_0$ of the leading term of \eqref{eq:leadingU}:
\[
   \mathsf H_0t=\sum_{\mathfrak p}t_{\mathfrak p}\,\mathsf P_{\mathfrak p},\qquad
   \mathsf P_{\mathfrak p}=\frac1{N_{\rm nd}}\sum_{s}\frac{\pi^{n/2}\,|L\,e_\upsilon|^2}{2\sqrt{\det\Imag\sZ}}\;\xi\otimes\xi ,
\]
the sum over the reference nodes of $\mathfrak p$.  By Lemma~\ref{lem:unitpacket}(iii),
$|\partial_z^{r'}\partial_{\theta}^{\,p}\partial_Y^{\,j}(\mathsf K-\mathsf K_0)|\le Cb^{-r'}\delta(1+|Y|)^{-A'}$
for every $A'$.  Substituting $z=x-dY$ and replacing $t(x-dY)\mathsf K_0(x-dY,Y)$ by
$t(x)\mathsf K_0(x,Y)$ costs, by the fundamental theorem of calculus,
$C(d/\ell)\,|t|_{\ell,l+1}(1+|Y|)^{-n-1}$ in $\ell$-scaled norms of order $l$.  Since $\ell\le b$,
integration gives
\begin{equation}\label{eq:H0Hd}
    |(\mathsf H_d-\mathsf H_0)t|_{\ell,l}\le C_l\,\frac d\ell\,|t|_{\ell,l+1}.
\end{equation}

\emph{Step 2: balanced positive intensities.}  On a chart $V_i$ let $\mathsf c_{\mathfrak p}=\Pi\mathsf P_{\mathfrak p}\in K^*$.
By (H4) and the lower bounds in (H3a), $\max_{\mathfrak p}\langle\mathsf v,\mathsf c_{\mathfrak p}\rangle\ge c|\mathsf v|$
for every $\mathsf v\in K$.  Hence the matrix $\mathsf C_i$ with columns $\mathsf c_{\mathfrak p}$ is onto
with $\|\mathsf C_i^\dagger\|\le c^{-1}$.  Choose a smooth nonincreasing $\psi\colon\RR\to[0,1]$ equal to
one on $(-\infty,-1]$ and to zero on $[1,\infty)$ with $\psi'(0)<0$, and put
\[
   \mathsf b_{\mathfrak p}=-\int_{K}\psi'\bigl(\langle\mathsf v,\mathsf c_{\mathfrak p}\rangle\bigr)
         \prod_{\mathfrak p'\ne\mathfrak p}\psi\bigl(\langle\mathsf v,\mathsf c_{\mathfrak p'}\rangle\bigr)\,d\mathsf v .
\]
The integrand vanishes for $|\mathsf v|\ge1/c$, so
$\sum_{\mathfrak p}\mathsf b_{\mathfrak p}\mathsf c_{\mathfrak p}=-\int\nabla_{\mathsf v}\prod_{\mathfrak p}\psi(\langle\mathsf v,\mathsf c_{\mathfrak p}\rangle)\,d\mathsf v=0$.
Each $\mathsf b_{\mathfrak p}$ is bounded below, because its integrand is nonnegative and bounded below on
a ball about the origin.  Let $\mathsf a_i^0$ be the multiple of $(\mathsf b_{\mathfrak p})$ whose entries
are all at least one, and for a tensor $S$ put
\[
    t_i(S)=\chi_i^2\bigl(\mathsf R\,\mathsf a_i^0+\mathsf C_i^\dagger(\Pi S)\bigr),\qquad t(S)=t(0)+\mathsf T S ,
\]
where the constant $\mathsf R$ is so large that all entries of the bracket are at least one whenever
$\|S\|_\infty\le C_D+1$.  These intensities are nonnegative with smooth square roots, the map
$\mathsf T$ is linear with $|\mathsf TS|_{\ell,j}\le C_j|S|_{\ell,j}$, and since $\sum\chi_i^2=1$ and
$\mathsf C_i\mathsf a_i^0=0$,
\[
    \Pi\,\mathsf H_0\,t(S)=\Pi S .
\]

\emph{Step 3: correction of the diagonal approximation.}  Let $\Delta=\mathsf H_0-\mathsf H_d$ and
\[
   S=\Theta+\sum_{j=0}^{\mathsf Q-1}(\Delta\mathsf T)^j\Delta\,t(\Theta),\qquad t=t(S),\qquad
   N_\Theta=\cN\bigl(\mathsf H_0t-S\bigr).
\]
The normal completion is defined because $\Pi(\mathsf H_0t-S)=0$, and it gives $\mathsf H_0t+\cL N_\Theta=S$.
Therefore
\[
    \Theta-\mathsf H_dt-\cL N_\Theta=\Theta-S+\Delta\,t(S)=(\Delta\mathsf T)^{\mathsf Q}\Delta\,t(\Theta),
\]
which by \eqref{eq:H0Hd} is bounded by $C(d/\ell)^{\mathsf Q+1}$ in $|\cdot|_{\ell,k}$; each application of\/
$\Delta$ uses one derivative, which is the reason for the order $J_\Theta$.  Also
$|S-\Theta|_{\ell,J_\Theta-\mathsf Q}\le Cd/\ell$, so $\|S\|_\infty\le C_D+1$ for small $\varepsilon$; the
intensities are then positive, and the bounds on $N_\Theta$ and $t$ follow.

\emph{Step 4: discretization.}  It remains to compare $\mathsf H_dt$ with $\mathsf H^{\rm emp}_d(t)$, in
which the integral over $z$ is replaced by the sum over the lattice with the weight $\varepsilon^{n\vs}$
and the reference nodes by the selected parameters with their weights $\omega_\nu$.  For the parameters,
expand $\mathsf K$ in a Taylor polynomial of degree $P$ about the centre of the contracted box; the
weights reproduce the mean of the polynomial exactly, and the remainder is
$O(\varepsilon^{(P+1)\vs}(1+|Y|)^{-n-1})$, whose sum over the lattice is bounded by comparison with an
integral.  For the centres, write $z=x-dY$; in the variable $Y$ the lattice has mesh
$\varsigma_0=\varepsilon^{\vs}$.  The difference between the counting measure of a one-dimensional lattice
of mesh $\varsigma_0$, weighted by $\varsigma_0$, and Lebesgue measure has an $N_g$-th primitive bounded by
$C\varsigma_0^{N_g}$: at unit mesh take successive periodic primitives of mean zero of the sawtooth
function, then rescale.  Replacing sums by integrals one axis at a time and integrating by parts $N_g$
times on that axis bounds the difference by $C\varepsilon^{N_g\vs}$, since the $N_g$-th derivative of the
integrand in $Y$ is $O((1+|Y|)^{-n-1})$ in the relevant norms; here $d/\ell\le1$ is used.  All estimates
are uniform in the selected parameters and in the target, so the lemma also applies to a target that is
itself computed from the selected parameters.
\end{proof}

\section{The two-wavelength expansion}\label{sec:twoscale}

We now assemble the displacement of Theorem~\ref{thm:onestep}.  Put $t=\sqrt\varepsilon$.  The orders
$L$, $P$, $\mathsf Q$, $N_g$ of the previous two sections are fixed in Proposition~\ref{prop:orders} below
and the parameters of the packets are chosen by Lemma~\ref{lem:selection}; until then they are arbitrary.

\subsection{The fields}
For an expression $\Theta'$ all of whose terms have nonzero character and weight at most four, let
$\cS\Theta'$ be the sum of the displacements given by Lemma~\ref{lem:resonant} for the terms with one
active packet and by Lemma~\ref{lem:nonres} for the others.  Both inversions are complex linear for a fixed
scalar phase and are applied to a term and to its complex conjugate in conjugate fashion, so
$\cS\Theta'$ is real when $\Theta'$ is, and
\begin{equation}\label{eq:LS}
     \cL\,\cS\Theta'=\Theta'+(\text{the inversion errors of the two lemmas}).
\end{equation}
All sums are locally finite by Lemma~\ref{lem:counts}.

\emph{Coarse fields.}  Apply Lemma~\ref{lem:mean} at width $d_1$ to the target $D$.  It gives a coarse
packet field $X^{\mathrm c}$ and a normal displacement $N^{\mathrm c}$ with
$\av{\gam(X^{\mathrm c},X^{\mathrm c})}+\cL N^{\mathrm c}\approx D$; indeed the zero-character part of
$\gam(X^{\mathrm c},X^{\mathrm c})$ is the sum of the Hermitian parts of its packets.  Put
\begin{equation}\label{eq:YZ}
   Y^{\mathrm c}=N^{\mathrm c}-\cS\,\gam(X^{\mathrm c},X^{\mathrm c})',\qquad
   Z^{\mathrm c}=-2\,\cS\,\gam(X^{\mathrm c},Y^{\mathrm c}).
\end{equation}
Every term of $\gam(X^{\mathrm c},Y^{\mathrm c})$ contains one or three coarse packets and therefore has
nonzero character.  The zero-character part of the terms of weight four formed from
$tX^{\mathrm c}+t^2Y^{\mathrm c}+t^3Z^{\mathrm c}$ is
\begin{equation}\label{eq:E40}
    E_{40}=\av{\gam(Y^{\mathrm c},Y^{\mathrm c})+2\,\gam(X^{\mathrm c},Z^{\mathrm c})}.
\end{equation}

\emph{Fine fields.}  By \eqref{eq:E40bound} below, $w_1^4E_{40}$ is bounded in the norms required by
Lemma~\ref{lem:mean} at width $d_2$, where $\ell=d_1$.  Apply that lemma to the target $-w_1^4E_{40}$ and
multiply the resulting packet field by $w_1^{-2}$ and the resulting normal displacement by $w_1^{-4}$;
call the results $X^{\mathrm f}$ and $N^{\mathrm f}$.  Thus
$\av{\gam(X^{\mathrm f},X^{\mathrm f})}+\cL N^{\mathrm f}\approx-E_{40}$.

\emph{The displacement.}  Define
\begin{equation}\label{eq:V1234}
\begin{aligned}
   V_1&=X^{\mathrm c}, & V_2&=Y^{\mathrm c}+X^{\mathrm f},\\
   V_3&=-2\,\cS\,\gam(X^{\mathrm c},V_2), &
   V_4&=N^{\mathrm f}-\cS\bigl(\gam(V_2,V_2)+2\,\gam(X^{\mathrm c},V_3)\bigr)' ,
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:Vsum}
     V=tV_1+t^2V_2+t^3V_3+t^4V_4 .
\end{equation}
Note that $V_3=Z^{\mathrm c}-2\,\cS\gam(X^{\mathrm c},X^{\mathrm f})$, and that every term of
$\gam(X^{\mathrm c},X^{\mathrm f})$ contains a fine packet.

\begin{proposition}[Expansion of the defect]\label{prop:expansion}
Let $B_j=\sum_{r+s=j}\gam(V_r,V_s)$ for $2\le j\le8$, with $1\le r,s\le4$.  Then
\begin{equation}\label{eq:exact}
\begin{aligned}
   \cL V+\gam(V)-\varepsilon D={}&t\,\cL X^{\mathrm c}+t^2\bigl(\cL X^{\mathrm f}+e^{\mathrm c}\bigr)+t^4e^{\mathrm f}\\
     &+\sum_{j=2}^4t^j\,(\Id-\cL\cS)B_j'+\sum_{j=5}^8t^jB_j ,
\end{aligned}
\end{equation}
where
\[
   e^{\mathrm c}=\cL N^{\mathrm c}+\av{\gam(X^{\mathrm c},X^{\mathrm c})}-D,\qquad
   e^{\mathrm f}=\cL N^{\mathrm f}+\av{\gam(X^{\mathrm f},X^{\mathrm f})}+E_{40}.
\]
\end{proposition}
\begin{proof}
Since $\gam$ is bilinear, $\gam(V)=\sum_{j=2}^8t^jB_j$, and the identity is obtained by comparing the
coefficients of the powers of $t$, regarded as an independent variable.  We have
$B_2=\gam(X^{\mathrm c},X^{\mathrm c})$ and $B_3=2\gam(X^{\mathrm c},V_2)$, and $\av{B_3}=0$ because each of
its terms contains an odd number of coarse packets or exactly one fine packet.  In
$B_4=\gam(V_2,V_2)+2\gam(X^{\mathrm c},V_3)$ the terms with exactly one fine packet have nonzero
character, because the phase of a fine packet cannot be cancelled by coarse packets, so that
$\av{B_4}=E_{40}+\av{\gam(X^{\mathrm f},X^{\mathrm f})}$.  Inserting the definitions \eqref{eq:YZ} and
\eqref{eq:V1234} of $Y^{\mathrm c}$, $V_3$, $V_4$ into $\cL V$ gives the coefficients of $t^2,t^3,t^4$ in
\eqref{eq:exact}.
\end{proof}

The first line of \eqref{eq:exact} consists of the linear strains of the packet fields, which are small by
Lemma~\ref{lem:unitpacket}(ii), and of the two mean-fitting errors.  The second line consists of the
inversion errors \eqref{eq:LS} and of the products of weight at least five.

\subsection{Bounds}
\begin{lemma}[Size of the fields]\label{lem:sizes}
For every order $l$,
\begin{equation}\label{eq:E40bound}
     |E_{40}|_{d_1,l}\le C_l\,w_1^{-4}.
\end{equation}
The fields $V_r$, their weighted differentials, their coefficients $(c,e)$ in the representation
\eqref{eq:Vce}, and all the products $\gam(V_r,V_s)$ and intermediate right-hand sides are bounded by
$C\,w_2^{-50}$ in the norms $|\cdot|_{w_2,k'}$ for every fixed $k'$.
\end{lemma}
\begin{proof}
Write the velocity of a term as its scalar phase times an envelope.  The envelope of a unit packet of
width $d_i$ has bounded $d_i$-scaled derivatives with any polynomial weight in $(x-z)/d_i$.  In a product
we differentiate at the smaller of the two scales and take the polynomial weight at each active centre
from a factor containing that packet.  By Lemma~\ref{lem:nonres} a non-resonant inversion at wavelength
$w$ multiplies velocities by at most $Cw^{-1}\varepsilon^{-\eta}\le Cw^{-3/2}$, and by
Lemma~\ref{lem:resonant} a resonant inversion at width $d=\sqrt w$ multiplies them by at most
$Cd^{-3}=Cw^{-3/2}$ and restores all weights at its centre; the same factors bound positions.  A term of
weight at most four in which all fine packets have cancelled contains no fine packet at all, since two
fine factors and one coarse factor already have weight five; hence every right-hand side has the
envelope scale required by the inversion applied to it.

A position of weight $j\le4$ involves at most $j$ packets and $j-1$ inversions, and a product of two
positions at most eight packets and six inversions.  By Lemma~\ref{lem:counts} the sum over all packets
occurring in a term, including those whose phases cancel, costs at most
$C\mathcal N^8\le C\varepsilon^{-24n\vs}\le Cw_1^{-1}$.  Before this summation the velocities of
$X^{\mathrm c},Y^{\mathrm c},Z^{\mathrm c}$ are bounded by $1$, $w_1^{-3/2}$, $w_1^{-3}$; the normal
displacement $N^{\mathrm c}$ contributes only $b^{-1}\le w_1^{-1/2}$.  In \eqref{eq:E40} the scalar phases
cancel, so $d_1$-scaled derivatives fall on envelopes, and both products are bounded by $w_1^{-3}$ before
summation.  This proves \eqref{eq:E40bound}.

The fine packet field is bounded by $Cw_1^{-2}$ and the velocity of $N^{\mathrm f}$ by
$Cw_1^{-4}d_1^{-1}$.  Thus every factor is bounded by $Cw_2^{-5}$ and every inversion costs at most
$Cw_2^{-3/2}$; eight factors, six inversions and one summation give $Cw_2^{-50}$.  The coefficients
$(c,e)$ of a unit packet are bounded by $w^2$ and $w$, those of a resonant inverse of a unit right-hand
side by $d$ and $d^{-1}$, those of a non-resonant inverse by $w\varepsilon^{-\eta}$ and
$\varepsilon^{-\eta}$, and a normal completion has only the coefficient $e$, bounded by (H2).  These are
dominated by the velocity bounds, and the local coefficients add up in the two bundles $T^*M$ and $\cE$.
\end{proof}

\begin{proposition}[Choice of the orders]\label{prop:orders}
Let $0<\alpha\le2^{-15}$ and $k\ge0$.  With
\[
     L=\lceil2/\gamma_0\rceil,\qquad P=N_g=\lceil2/\vs\rceil ,
\]
with $\mathsf Q=L$ in the coarse fit and $\mathsf Q=P$ in the fine fit, all the inversion errors in
\eqref{eq:LS}, the linear strains of the unit packets and the errors in \eqref{eq:meanfit} are
$O(\varepsilon^2)$ times the corresponding bounds of Lemma~\ref{lem:sizes}, in $|\cdot|_{w_2,k}$.  The
number $J_\ast$ of derivatives of the data and of $D$ needed for this depends only on $n$, $\alpha$ and
$k$.
\end{proposition}
\begin{proof}
Since $L\gamma_0\ge2$, $P\vs\ge2$ and $d_2/d_1=\varepsilon^{\vs}$, the errors
$\delta^L+\varepsilon^{P\vs}$ of Lemmas~\ref{lem:resonant}, \ref{lem:nonres} and~\ref{lem:unitpacket}
and the three errors in \eqref{eq:meanfit} are $O(\varepsilon^2)$.

The order $J_\ast$ is found by propagating requirements backwards through the construction.  We need
$k+2$ derivatives of every velocity.  For a product, Leibniz's rule bounds $\fp_j^\infty$ by the same order
of the two factors.  A resonant inverse of order $j$ needs
$j_{\rm in}=j+s_n'+P+6L+2$ orders of its right-hand side in $\fp$, hence $j_{\rm in}+s_n'$ in
$\fp^\infty$; a non-resonant inverse needs one derivative for each of its $L$ iterations and two for the
completion.  Starting from $V_4$ and passing to its factors, then from $V_3$ to
$X^{\mathrm c},X^{\mathrm f}$, we obtain the orders $k_{\mathrm f},k_N$ required of the fine packet field
and of $N^{\mathrm f}$ in Lemma~\ref{lem:mean}, hence the order
$J_{\mathrm f}=P+1+\max\{k_{\mathrm f}+1,P,k_N+1\}$ required of $E_{40}$; then the orders required of
$Z^{\mathrm c}$, $Y^{\mathrm c}$, $X^{\mathrm c}$ and of the coarse fit, and finally of the unit packets,
whose dependence on the data is given by Lemma~\ref{lem:unitpacket} and Section~\ref{ss:parameters}.  Each
of these finitely many steps increases the order by an amount depending only on $n,\alpha,k$.  The orders
affect constants only; in particular they impose no further condition on $\vs$.

Finally, \eqref{eq:E40bound} at order $J_{\mathrm f}$ gives a bound for $w_1^4E_{40}$ which is uniform over
all admissible choices of the coarse fields and of the parameters; this is the constant $C_D$ used in the
fine fit.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:onestep}}
Fix the orders as in Proposition~\ref{prop:orders}.  This fixes the nodes of
Lemma~\ref{lem:cubature}, the constant $A$ and the neighbourhoods of Lemma~\ref{lem:counts}, and the
number $J_\ast$.  Take $\varepsilon_\ast$ so small that Lemma~\ref{lem:selection} applies, that both fits
of Lemma~\ref{lem:mean} have positive intensities, and that the supports are contained in the enlarged
charts.  For $\varepsilon\le\varepsilon_\ast$ choose the parameters of all coarse and fine packets by
Lemma~\ref{lem:selection}; this is done before any intensity is chosen.  Then construct
$X^{\mathrm c},N^{\mathrm c}$, the fields \eqref{eq:YZ}, the tensor $E_{40}$, the fine fields and $V$ by
\eqref{eq:V1234}--\eqref{eq:Vsum}.  Lemma~\ref{lem:mean} is uniform over the targets in a bounded class
and over the admissible parameter choices, so it applies to the fine target although the latter depends
on the coarse fields.

The field $V$ is real and of the form $\mu Jc+Le$, and the identity \eqref{eq:exact} holds for it as an
identity between global tensors.  By Lemma~\ref{lem:sizes} and $50(\alpha+2\vs)<1/10$, every field,
velocity, coefficient and product is bounded by $Cw_2^{-50}\le C\varepsilon^{-1/10}$.  Hence
\[
   \|V\|_\infty+|\Db V|_{w_2,k+2}+|c|_{w_2,k}+|e|_{w_2,k}\le C\,t\,\varepsilon^{-1/10}=C\varepsilon^{2/5},
\]
which is \eqref{eq:onestep-size} and \eqref{eq:onestep-coeff}.  In \eqref{eq:exact} the products of weight
$j\ge5$ are bounded by $Ct^5\varepsilon^{-1/10}=C\varepsilon^{12/5}$.  By Proposition~\ref{prop:orders}
each remaining term is $O(\varepsilon^2)$ times a quantity bounded by $C\varepsilon^{-1/10}$ and carries
at least one factor $t$; for the two mean errors the prefactors are $\varepsilon$ and
$\varepsilon^2w_1^{-4}$.  All of them are therefore $O(\varepsilon^{12/5})$, which proves
\eqref{eq:onestep-defect}.

At each point the number of packets contributing is bounded independently of the number of charts
(Lemma~\ref{lem:counts}), and once the finite orders are fixed every local construction has bounds at
every derivative order.  Hence $V\in\Cb$.  All estimates were expressed through $B$, which is normalized
by the slope, and through $\beta$, $J$, $L$; no lower bound for $\mu$ or for the conformal weight was
used.\qed

\section{Iteration and the embedding criterion}\label{sec:iteration}

\subsection{A fixed representation of displacements}\label{ss:fixedrep}
Let $P_0$ be a weighted position, the \emph{reference}, with $T_0=\Db P_0$ injective, and let
$\mathsf N_0=(\im T_0)^\perp\subset\RR^N$ be its normal bundle.  We are given a field $A_\ast$ of
self-adjoint endomorphisms of\/ $\RR^N$ which vanish on $\im T_0$, are positive definite on $\mathsf N_0$
and have norm at most one.  Put
\[
    J_0=T_0(T_0^\tr T_0)^{-1},\qquad B_0=\frac1\mu\,A_\ast\Hess_\beta P_0 .
\]
Thus $(P_0,J_0,A_\ast|_{\mathsf N_0})$ are data in the sense of Section~\ref{sec:linearization} with
$\cE=\mathsf N_0$.  At a nearby position $P=P_0+\mu U$, with $T=T_0+\mu\,\Db U$, we use the frames
\begin{equation}\label{eq:frames}
    J_P=T_0\,(T^\tr T_0)^{-1},\qquad L_P=(\Id-J_PT^\tr)A_\ast=A_\ast-\mu\,J_P(\Db U)^\tr A_\ast .
\end{equation}
Then $T^\tr J_P=\Id$ and $T^\tr L_P=0$; the orthogonal projections of $J_P$ and $L_P$ to $\mathsf N_0$
are $0$ and $A_\ast$; and $L_P\colon\mathsf N_0\to\ker T^\tr$ is an isomorphism as long as $T^\tr T_0$ is
invertible.  The normalized second fundamental form at $P$ in these frames is
\begin{equation}\label{eq:Bvariation}
    B_P=B_0+A_\ast\Hess_\beta U-A_\ast(\Db U)\,J_P^\tr\,\Hess_\beta P .
\end{equation}

\begin{definition}[Reference class]\label{def:class}
Let $\Lambda$ be a sequence of constants, $\mathfrak R$ a finite set of positive quadratic irrationals and
$\mathsf j\ge3$ an integer.  A reference $(P_0,A_\ast)$ with a family of characteristic patches belongs to
the class $\mathfrak C(\Lambda,\mathfrak R,\mathsf j)$ if $(P_0,J_0,A_\ast|_{\mathsf N_0})$ is admissible at
scale $b=1$ with constants $\Lambda$ through order $\mathsf j$ (Definition~\ref{def:hyp}), and if all
derivatives of higher order of $h$, $\beta$, $T_0$, $A_\ast$ and of the patch maps are bounded.
\end{definition}
The bounds on the higher derivatives may depend on the individual reference.

\begin{lemma}[Persistence]\label{lem:persist}
For every class $\mathfrak C(\Lambda,\mathfrak R,\mathsf j)$ there are $\rho_\ast>0$ and $C$, depending
only on $\Lambda_0,\dots,\Lambda_3$, such that for every reference in the class and every $U$ with
$\|U\|_{C_b^3}\le\rho_\ast$ the following holds at $P=P_0+\mu U$.  The frames \eqref{eq:frames} are defined
and
\[
    \|J_P-J_0\|_{C_b^1}+\|L_P-A_\ast\|_{C_b^1}+\|B_P-B_0\|_{C_b^1}\le C\,\|U\|_{C_b^3}.
\]
Every patch of the reference has a continuation to a patch for $(P,J_P,L_P)$ with the same number
$\rho_{\mathfrak p}$, and conditions \textup{(H2)}--\textup{(H4)} hold with $\Lambda_0$ replaced by
$2\Lambda_0$.  The continued patch maps are smooth functions of $(x,\theta)$ and of the values of
$B_P$ and $\nabla B_P$ at $x$.
\end{lemma}
\begin{proof}
For small $\|U\|_{C_b^1}$ the matrix $T^\tr T_0$ is uniformly invertible, which gives the frames and their
estimates; the estimate for $B_P$ follows from \eqref{eq:Bvariation}, in which $U$ enters with at most two
derivatives.  The projection $\Id-B_P^\tr(B_PB_P^\tr)^{-1}B_P$ onto the stress bundle is close to that of
the reference, and nearby stress spaces are identified by the polar factor of the orthogonal projection of
one onto the other.

A characteristic datum is determined by the values of $B$ and $\nabla B$ at a point: the symbol and its
kernels depend on $B$, the transport covectors \eqref{eq:Xf} on $B$ and $\nabla B$.  By condition~(i) of
Definition~\ref{def:chardata} with the margin of (H3a), the covectors of corank two near a point of a
patch form a manifold which depends smoothly on $B$, and the kernels and the Gram matrix \eqref{eq:gram}
continue smoothly.  By (H3b) the equation $R=\rho_{\mathfrak p}$ can be solved for one coordinate by the
implicit function theorem, uniformly on the patch, and $\sZ$ is continued by Lemma~\ref{lem:patch}.  The
margins in (H3a)--(H3c) and (H4) are strict inequalities on compact sets of parameters, and the normal
speed is measured with $L_P$, which is close to $A_\ast$; all of them persist with half the margin.
\end{proof}

\begin{lemma}[Smoothing]\label{lem:smoothing}
There are linear operators $\Mol_b$, $0<b\le1$, acting on tensor fields and on sections of the bundles
above, such that for $0\le j\le p$
\begin{equation}\label{eq:smoothing}
   \|\Mol_bf-f\|_{C_b^j}\le C_p\,b^{p-j}\|f\|_{C_b^p},\qquad
   \|\Mol_bf\|_{C_b^p}\le C_p\,b^{j-p}\|f\|_{C_b^j}.
\end{equation}
Consequently $|f|_{b,p}\le C_p\bigl(\|f\|_\infty+b^p\|f\|_{C_b^p}\bigr)$.
\end{lemma}
\begin{proof}
In each chart extend the components by a cutoff equal to one near the core, convolve with
$b^{-n}\phi(\cdot/b)$, where $\phi$ is the inverse Fourier transform of an even real cutoff equal to one
near the origin, and add the results with a partition of unity.  The kernel has integral one and vanishing
moments of all positive orders, so Taylor's formula gives the first estimate and differentiation of the
kernel the second.  For the last assertion write $f=(f-\Mol_bf)+\Mol_bf$ and, for $0<j<p$, apply the first estimate to the
first summand and the second estimate, with $(j,0)$ in place of $(p,j)$, to the second.
\end{proof}

\subsection{Convergence}
For a pair $\bz=(c,e)$ of a covector field and a section of $\mathsf N_0$ put
\begin{equation}\label{eq:WR}
    W(\bz)=\mu J_0c+A_\ast e,\qquad
    \cR(\bz)=\frac{1}{\mu^2}\Bigl(h-\gam\bigl(P_0+\mu W(\bz)\bigr)\Bigr).
\end{equation}
The tensor $\cR(\bz)$ is the \emph{normalized defect}.

\begin{proposition}[Convergence from a small defect]\label{prop:iteration}
There is an integer $\mathsf j_0$ depending only on $n$ with the following property.  For every class
$\mathfrak C(\Lambda,\mathfrak R,\mathsf j_0)$ and every $\rho_0>0$ there is $h_0\in(0,1]$, depending only
on $n$, $\mathfrak R$, $\rho_0$ and $\Lambda_0,\dots,\Lambda_{\mathsf j_0}$, such that for every reference
in the class with
\begin{equation}\label{eq:initialdefect}
     |\cR(0)|_{1,\mathsf j_0}\le h_0
\end{equation}
there is $W_\infty\in\Cb$ with
\[
     \|W_\infty\|_{C_b^3}\le\rho_0,\qquad \gam(P_0+\mu W_\infty)=h .
\]
\end{proposition}

The parameters of the iteration are as follows.  The defect sizes are $x_0=h_0$, $x_{j+1}=x_j^{7/3}$.
At \emph{derivative level} $r=0,1,2,\dots$ and defect size $x$ we put
\begin{equation}\label{eq:levels}
\begin{gathered}
   K_r=2048+r,\qquad \alpha_r=\frac1{16K_r},\qquad M_r=512\,K_r,\\
   \lambda=x^{1/M_r},\qquad u=\lambda^{14},\qquad b=\lambda^{15},
\end{gathered}
\end{equation}
and we apply Theorem~\ref{thm:onestep} with $\alpha=\alpha_r$ and $\varepsilon=x$.  Then
$d_1=x^{\alpha_r/2}=\lambda^{16}$, so that $d_1/b=\lambda=x^{\gamma_0}$ as the theorem requires, and
\begin{equation}\label{eq:bu}
      (b/u)^{M_r}=x .
\end{equation}
The scale $u$ controls the derivatives of the incoming displacement, $b$ is the smoothing scale, and
$w_2=x^{\alpha_r+2\vs}$ is the scale of the outgoing correction.  The choice $K_r=2048+r$ makes the loss
$w_2^{-K_r}$ in $K_r$ derivatives smaller than $x^{-1/15}$, and $\alpha_0=2^{-15}$ is the largest value of
$\alpha$ allowed in Theorem~\ref{thm:onestep}.

\begin{proof}
\emph{Step 1: set-up.}  By Lemma~\ref{lem:normal} at the reference,
\begin{equation}\label{eq:Rpoly}
    \cR(\bz)=\cR(0)-2\,\cD_{P_0}c+2\,B_0^\tr e-\gam\bigl(W(\bz)\bigr),
\end{equation}
a polynomial of degree two in $(\bz,d\bz)$ whose coefficients are bounded with their derivatives.  Choose
$\rho_{\rm cf}>0$ such that $\|\bz\|_{C_b^3}\le\rho_{\rm cf}$ implies that $W(\bz)$ and $W(\Mol_b\bz)$ have
$C_b^3$ norm at most $\min\{\rho_0,\rho_\ast\}$, with $\rho_\ast$ from Lemma~\ref{lem:persist}.

We construct $\bz_0=0,\bz_1,\bz_2,\dots$ and assign to each step a level $r$.  At a step of level $r$ with
defect size $x$ the current $\bz$ is required to satisfy the \emph{entry conditions}
\begin{equation}\label{eq:entry}
    \|\cR(\bz)\|_\infty\le x,\qquad u^i\,\|\partial^{3+i}\bz\|_\infty\le1\quad(1\le i\le M_r),\qquad
    \|\bz\|_{C_b^3}\le\rho_{\rm cf}.
\end{equation}
For $\bz_0=0$ these hold by \eqref{eq:initialdefect}.

\emph{Step 2: smoothing.}  Let $\bz'=\Mol_b\bz$.  By \eqref{eq:smoothing} with $p=M_r+3$ and
\eqref{eq:entry}, \eqref{eq:bu},
$\|\bz'-\bz\|_{C_b^1}\le C_r\,b^{M_r+2}u^{-M_r}\le C_rx$, hence $\|\cR(\bz')\|_\infty\le C_rx$ by
\eqref{eq:Rpoly}.  For $j\ge0$ and $s=\min(j,M_r)$, smoothing from order $1+s$ gives
\[
    b^j\,\|\partial^j(\bz',d\bz')\|_\infty\le C_j\,b^s\,\|\bz\|_{C_b^{1+s}}\le C_j\,(b/u)^s .
\]
The coefficients of \eqref{eq:Rpoly} satisfy the same bound trivially, and in a product the orders $j_i$
of differentiation add up to $j$ with $\sum_i\min(j_i,M_r)\ge\min(j,M_r)$.  Hence
$b^j\|\partial^j\cR(\bz')\|_\infty\le C_j(b/u)^{\min(j,M_r)}$; for $j\ge M_r$ this is $C_jx$, and for
$j\le M_r$ the last assertion of Lemma~\ref{lem:smoothing}, applied with the bounds
$\|\cR(\bz')\|_\infty\le C_rx$ and $\|\cR(\bz')\|_{C_b^{M_r}}\le C_ru^{-M_r}$, gives the same.  Therefore
the tensor
\[
     D:=\cR(\bz')/x\qquad\text{satisfies}\qquad |D|_{b,k'}\le C_{r,k'}\quad\text{for every }k' .
\]

\emph{Step 3: admissibility of the smoothed position.}  Let $P'=P_0+\mu W(\bz')$ with the frames
\eqref{eq:frames}.  By Lemma~\ref{lem:persist} conditions (H2)--(H4) hold at $P'$ with constants
$2\Lambda_0$, and (H1) does not involve the position.  For (H5), the formula \eqref{eq:Bvariation}
contains at most two derivatives of $W(\bz')$; since $\|\bz'\|_{C_b^3}$ is bounded and each further
derivative of $\bz'$ costs $b^{-1}$, derivatives of order $i\ge1$ of $B_{P'}$, and hence of $\Pi$ and
$\sM$, are bounded by $C_ib^{1-i}$, while those of $\nabla B_{P'}$, $J_{P'}$, $L_{P'}$, of the zeroth
order coefficient of $\cD$ and of the continued patch maps are bounded by $C_ib^{-i}$.  Thus the data at
$P'$ are admissible at scale $b$ with constants depending, at level $r$, on the bounds of the reference
through a finite order.

\emph{Step 4: correction.}  Apply Theorem~\ref{thm:onestep} at $P'$ with $\alpha=\alpha_r$,
$\varepsilon=x$, the target $D$ and the output order $k=m+3$, where $m=M_{r+1}$.  It gives
$V=\mu J_{P'}c'+L_{P'}e'$.  Since $T_0^\tr V=\mu\,(c'-(\Db W(\bz'))^\tr V)$ and the component of $V$ in
$\mathsf N_0$ is $A_\ast e'$, the pair
\[
     \bz_+=\bz'+\bigl(c'-(\Db W(\bz'))^\tr V,\ e'\bigr)\qquad\text{satisfies}\qquad W(\bz_+)=W(\bz')+V
\]
exactly.  Because $w_2<b$, the $w_2$-scaled derivatives of $\Db W(\bz')$ are bounded, and
\eqref{eq:onestep-size}--\eqref{eq:onestep-coeff} give
\begin{equation}\label{eq:stepbounds}
     |\bz_+-\bz'|_{w_2,m+3}\le C_r\,x^{2/5},\qquad |\cR(\bz_+)|_{w_2,m}\le C_r\,x^{12/5},
\end{equation}
since $\cR(\bz_+)=xD-\cL V-\gam(V)$.

\emph{Step 5: the next entry conditions.}  Let $x_+=x^{7/3}$ and let $r'\in\{r,r+1\}$ be the level of the
next step, with scale $u_+=x_+^{14/M_{r'}}$.  We claim $u_+\le w_2$.  Indeed the exponents of $x$ in
$u_+$ and in $w_2$ are $\tfrac73\cdot\tfrac{14}{M_{r'}}$ and
$\tfrac{32}{M_r}\bigl(1+\tfrac1{200n^3}\bigr)$, and
$\tfrac73\cdot\tfrac{14}{32}\cdot\tfrac{2048}{2049}>1+\tfrac1{200n^3}$.  Hence for $1\le i\le m$
\[
    u_+^i\,\|\partial^{3+i}\bz_+\|_\infty\le C_r\bigl((w_2/b)^i+x^{2/5}w_2^{-3}\bigr),
\]
where the first term comes from $\bz'$ and the second from \eqref{eq:stepbounds}; both tend to zero with
$x$.  Moreover $(\alpha_r+2\vs)K_r<1/15$, so \eqref{eq:smoothing} and \eqref{eq:stepbounds} give
\[
    \|\bz_+-\bz\|_{C_b^{K_r}}\le C_r\bigl(x\,b^{3-K_r}+x^{2/5}w_2^{-K_r}\bigr)\le C_r\,x^{1/3}.
\]
Choose $t_r>0$, not larger than the threshold $\varepsilon_\ast$ of Theorem~\ref{thm:onestep} at level
$r$, such that for $x\le t_r$: the derivative conditions in \eqref{eq:entry} hold for $\bz_+$ at $x_+$ for
both possible levels; $C_rx^{12/5}\le x^{7/3}$, which is possible because of the margin $1/15$; and
$\|\bz_+-\bz\|_{C_b^{K_r}}\le x^{1/4}$.

\emph{Step 6: the thresholds.}  The constants of level $0$ depend on the reference only through the
constants of the class: tracing the requirements of Proposition~\ref{prop:orders} for the output order
$M_1+3$ back to the coefficients and to the target, and adding the orders $\max(M_0,k')$ of $\cR(0)$ and
$B_0$ and one more order of $T_0,J_0,A_\ast$ used in Steps~2 and~3, gives the integer $\mathsf j_0$.  We
take $h_0=x_0=t_0$ so small that in addition
\begin{equation}\label{eq:summable}
    \frac{x_0^{1/4}}{1-x_0^{1/3}}<\rho_{\rm cf}.
\end{equation}
The thresholds $t_r$ for $r\ge1$ may depend on the bounds of the higher derivatives of the particular
reference.  Choose indices $0=j_0<j_1<\cdots$ with $x_{j_r}\le t_r$ and use level $r$ for the steps
$j_r\le j<j_{r+1}$.

\emph{Step 7: convergence.}  Since $x_j^{1/4}\le x_0^{1/4}x_0^{j/3}$, the movements are summable with sum
less than $\rho_{\rm cf}$ by \eqref{eq:summable}; thus $\|\bz_j\|_{C_b^3}\le\rho_{\rm cf}$ for all $j$ and
the entry conditions hold inductively.  For every fixed $k'$ the levels eventually satisfy $K_r\ge k'$, so
$(\bz_j)$ converges in $C_b^{k'}$ to a limit $\bz_\infty\in\Cb$.  The defects $\cR(\bz_j)$ tend to zero
uniformly.  Hence $W_\infty=W(\bz_\infty)$ satisfies $\gam(P_0+\mu W_\infty)=h$ and
$\|W_\infty\|_{C_b^3}\le\rho_0$.
\end{proof}

\subsection{The embedding criterion}\label{ss:embedding}
The following proposition turns the limit of the iteration into an embedding.  Its hypotheses are verified
in Part~II.  We write $\RR^N=\RR^{2n-1}\times\RR^{q+1}$ and call the two factors \emph{horizontal} and
\emph{vertical}.

\begin{proposition}[Embedding criterion]\label{prop:embedding}
Suppose we are given:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item a smooth function $0<a_0<1$ on $M$ with compact superlevel sets $\{a_0\ge c\}$, $c>0$, and smooth
maps $F_0\colon M\to\RR^{2n-1}$, $\iota\colon M\to\RR^{q+1}$ with $|F_0|,|\iota|\le2a_0$, one coordinate
of\/ $\iota$ being $a_0/2$;
\item a smooth function $0<\eta_\iota<a_0/4$ and a constant $\delta_\iota>0$ such that $\iota+\mathsf v$
is injective for every smooth $\mathsf v\colon M\to\RR^{q+1}$ with $|\mathsf v|<\eta_\iota$ and
$\|d\mathsf v\|_g<\delta_\iota$;
\item a weight $0<a<\min\{a_0,\eta_\iota\}$, with $h=a^{-2}g$, $\beta=d\log a$, and a horizontal map
$u$ with $u-a^{-1}F_0\in\Cb$;
\item a weighted position $P_\ast=(u,a^{-1}\iota)+R_\ast$ with
$|R_\ast|+|\Db R_\ast|_h\le K_\ast\varpi$ for constants $K_\ast$ and $0<\varpi<1$;
\item constants $0<s\le1$ and $0<\mu\le\varpi$ such that, for the rescaled quantities
$(sa,\,s^{-2}h,\,P_\ast/s)$ in place of $(a,h,P_0)$, there is $W_\infty\in\Cb$ with
$\gam(P_\ast/s+\mu W_\infty)=s^{-2}h$, $|W_\infty|\le\rho_0$ and
$|\Db W_\infty|_{s^{-2}h}\le K_{\rm it}\rho_0$.
\end{enumerate}
If\/ $\varpi(K_\ast+\rho_0)<1$ and\/ $\varpi(K_\ast+K_{\rm it}\rho_0)<\delta_\iota$, then
\[
     F=sa\,\bigl(P_\ast/s+\mu W_\infty\bigr)
\]
is an isometric embedding of $(M,g)$ into $\RR^N$ with bounded image, and it is proper as a map into
$\RR^N\setminus\{0\}$.
\end{proposition}
\begin{proof}
The weight $sa$ has the same logarithmic differential $\beta$ as $a$, and
$F^*\delta=(sa)^2\gam(P_\ast/s+\mu W_\infty)=a^2h=g$.  In particular $F$ is an immersion.  Writing
$\mathsf w=u-a^{-1}F_0$,
\[
     F=(F_0,\iota)+a\bigl((\mathsf w,0)+R_\ast+s\mu W_\infty\bigr).
\]
The vertical component of $F$ is $\iota+\mathsf v$ with $\mathsf v=a\,(R_\ast)_{\rm v}+sa\mu\,(W_\infty)_{\rm v}$.
Since $s\le1$ and $\mu\le\varpi$,
\[
   |\mathsf v|\le a\,\varpi(K_\ast+\rho_0)<a<\eta_\iota,\qquad
   \|d\mathsf v\|_g\le|\Db R_\ast|_h+\mu\,|\Db W_\infty|_{s^{-2}h}\le\varpi(K_\ast+K_{\rm it}\rho_0)<\delta_\iota,
\]
where we used $d(aR)=a\,\Db R$ and $h=a^{-2}g$.  By (b) the vertical component is injective, hence so is
$F$.

The coordinate of\/ $\iota$ equal to $a_0/2$ is changed by less than $\eta_\iota<a_0/4$, so $F$ does not
vanish.  The bracket above is bounded and $a<a_0$, so $0<|F|\le Ca_0$.  The preimage of a compact subset
of\/ $\RR^N\setminus\{0\}$ at distance $r$ from the origin is a closed subset of the compact set
$\{a_0\ge r/C\}$.  Thus $F$ is a proper injective immersion into $\RR^N\setminus\{0\}$, hence an
embedding, and its image is bounded.
\end{proof}

\part{Construction of the reference immersion}\label{part:II}

\section{The short embedding, the atlas and the base map}\label{sec:base}

From now on $(M,g)$ is an arbitrary smooth Riemannian manifold of dimension $n\ge2^{256}$ without
boundary, $N=s_n$, and
\[
     q=s_{n-2}-1,\qquad \RR^N=\RR^{2n-1}\times\RR^{q+1}.
\]
This section fixes the objects that do not depend on the fine structure of the proof: a short embedding
into the vertical factor, a conformal weight, an atlas, and the map from which the corrugations start.

\subsection{Adding a positive tensor}
The following lemma is a version of Nash's spiral construction.  It is used twice, with crude tolerances.

\begin{lemma}[Adding a positive tensor]\label{lem:nashstep}
Let $\bar g$ be a Riemannian metric on $M$, $\beta$ a smooth one-form and $P\colon M\to\RR^m$ a smooth map
with $T=\Db P$ injective, where $m\ge n+2$.  For every smooth positive semidefinite symmetric tensor $D$
and every positive continuous function $\epsilon$ there is a smooth $V\colon M\to\RR^m$ with
\[
    |V|<\epsilon,\qquad \bigl|\gam(P+V)-\gam(P)-D\bigr|_{\bar g}<\epsilon ,
\]
the norm of a tensor being its operator norm with respect to $\bar g$.  If $(M,\bar g)$ carries an atlas
of bounded geometry in which $\beta,T,D\in\Cb$ and $T^\tr T\ge c\,\bar g$ with $c>0$, and if\/ $\epsilon$ is
constant, then $V$ can be chosen in $\Cb$.
\end{lemma}
\begin{proof}
Take a locally finite cover by coordinate balls and functions $\chi_\alpha$ with compact supports in the
balls and $\sum_\alpha\chi_\alpha^2=1$.  If the balls are small, $D$ differs on each of them by less than
$\epsilon/2$ from a tensor $D_\alpha$ with constant coefficients, and
$D_\alpha=\sum_{j=1}^n(d\phi_j)^2$ for linear functions $\phi_j$, the rows of $D_\alpha^{1/2}$.  Thus
$\sum_\alpha\chi_\alpha^2D_\alpha$ approximates $D$ within $\epsilon/2$.

The terms are added one ball at a time, and on each ball in groups of at most $\lfloor(m-n)/2\rfloor$
functions $\phi_j$.  For one group choose mutually orthogonal unit vector fields $e_j,f_j$ normal to the
current map and add
\[
    \frac{\chi_\alpha}{\lambda}\sum_j\bigl(e_j\cos(\lambda\phi_j)+f_j\sin(\lambda\phi_j)\bigr).
\]
Its derivative is normal to leading order, and the vectors $-e_j\sin+f_j\cos$ for different $j$ are
orthonormal, so the metric changes by $\chi_\alpha^2\sum_j(d\phi_j)^2+O(1/\lambda)$.  At the $l$-th step
choose $\lambda$ so large that the displacement and the error are smaller than
$2^{-l-2}\min\{\epsilon,\lambda_{\min}(T^\tr T)\}$ on the support.  The principal increments are positive
semidefinite, so the weighted differential stays injective, and the sum is locally finite.

Under the uniform hypotheses the balls can be taken of one fixed radius.  The balls of one class are
disjoint and are treated simultaneously, so finitely many steps suffice, each with a single frequency
$\lambda$ and a tolerance equal to a fixed fraction of $\min\{c,\epsilon\}$.  Orthonormal normal frames
with uniformly bounded derivatives are obtained on each ball by transporting a frame at the centre along
radii with the normal projection; their bounds follow from the lower bound on $T^\tr T$ and the bounds on
the derivatives of the current map.  All increments then have bounded derivatives of every order.
\end{proof}

\subsection{The short embedding}
\begin{lemma}[Short embedding]\label{lem:short}
There are a smooth function $0<a_0<1$ on $M$ with compact superlevel sets, a smooth map
$F_0\colon M\to\RR^{2n-1}$ and a smooth embedding $\iota\colon M\to\RR^{4n+1}$ such that
\begin{equation}\label{eq:shortbounds}
    \tfrac1{32}\,g\le F_0^*\delta\le\tfrac14\,g,\qquad
    \lambda_\iota^2\,g\le\iota^*\delta\le\tfrac18\,g,\qquad |F_0|,|\iota|\le2a_0 ,
\end{equation}
with $\lambda_\iota=1/(8\sqrt2)$; the first $2n-1$ coordinates of\/ $\iota$ are $F_0/2$ and one coordinate
of\/ $\iota$ is $a_0/2$.  Moreover there are a smooth function $0<\eta_\iota<a_0/4$ and a constant
$\delta_\iota>0$ such that for every smooth $\mathsf v$ with $|\mathsf v|<\eta_\iota$ and
$\|d\mathsf v\|_g<\delta_\iota$ the map $\iota+\mathsf v$ is an embedding.
\end{lemma}
\begin{proof}
Let $I\colon M\to\RR^{2n-1}$ be an immersion and $H\colon M\to\RR^{2n+1}$ an embedding
\cite{aguilar,whitney}; after composing with diffeomorphisms onto the unit balls, $|I|,|H|<1$.  Let
$\psi_j$, $j\ge1$, be a locally finite partition of unity with compact supports and put
$a_0=\sum_jc_j\psi_j$ with
$0<c_j<2^{-j}/\bigl(100(1+\sup(\|dI\|_g+\|dH\|_g+|d\psi_j|_g))\bigr)$, the supremum over
$\supp\psi_j$.  Then $0<a_0<1$, the superlevel sets of $a_0$ are compact because $a_0\le2^{-j}/100$
outside the first $j$ supports, and
\[
     |da_0|_g<\tfrac1{100},\qquad a_0\bigl(\|dI\|_g+\|dH\|_g\bigr)<\tfrac1{100}.
\]

Apply Lemma~\ref{lem:nashstep} with $\bar g=a_0^{-2}g$, $P=I$, $\beta=0$, $D=\bar g/16-I^*\delta$ and
$\epsilon=1/64$.  The result $f$ satisfies $|f|<2$ and $\tfrac3{64}\bar g<f^*\delta<\tfrac5{64}\bar g$.  Put
$F_0=a_0f$.  The singular values of $a_0\,df$ with respect to $g$ lie between $\sqrt3/8$ and $\sqrt5/8$
and $\|f\,da_0\|_g<1/50$, which gives the first inequality in \eqref{eq:shortbounds}.  The map
$\mathsf J=a_0\,(H,1)\colon M\to\RR^{2n+2}$ is an embedding, since $H$ is recovered as the quotient of its
first coordinates by the last, and $\|d\mathsf J\|_g<1/2$.  Then $\iota=(F_0,\mathsf J)/2$ has the stated
properties.

For the neighbourhood, cover $M$ by convex coordinate balls $U$, with coordinates $g$-orthonormal at the
centre, on which $g\le2\,\Id$ and $\|\mathsf L\,d\iota-\Id\|<1/4$, where $\mathsf L$ is a left inverse of
$d\iota$ at the centre of norm at most $\lambda_\iota^{-1}$.  Let $\delta_\iota=\lambda_\iota/(8\sqrt2)$.
If $\|d\mathsf v\|_g<\delta_\iota$ then $\|\mathsf L\,d(\iota+\mathsf v)-\Id\|<1/2$ on $U$, and integrating
along segments shows that $\iota+\mathsf v$ is an injective immersion on $U$.  For $x\in M$ let
$\omega(x)$ be the infimum of $|\iota(x)-\iota(y)|$ over the points $y$ such that no ball $U$ contains both
$x$ and $y$.  Since $\iota$ is an embedding, $\omega$ is locally bounded below by a positive constant, and
we choose a smooth $\eta_\iota$ with $0<\eta_\iota<\min\{a_0/4,\omega/4\}$.  For such a pair $x,y$ the
values of $\mathsf v$ at the two points change the distance by less than half of it, so
$\iota+\mathsf v$ is injective.  It has a positive coordinate and norm at most $3a_0$, so it is proper
into $\RR^{4n+1}\setminus\{0\}$ by the compactness of the superlevel sets of $a_0$, and a proper injective
immersion is an embedding.
\end{proof}

Since $q+1-(4n+1)=n(n-11)/2\ge0$, we may regard $\iota$ as a map into the vertical factor $\RR^{q+1}$
by adding zero coordinates; the tolerances $\eta_\iota,\delta_\iota$ remain valid.

\subsection{Conformal normalization}
\begin{proposition}[Weight and atlas]\label{prop:atlas}
There is a smooth function $0<a<\min\{a_0,\eta_\iota\}$ with compact superlevel sets such that
$h=a^{-2}g$ is complete and $(M,h)$ has an atlas of bounded geometry in which
\[
     \beta=d\log a\qquad\text{and}\qquad a^{-1}d\iota
\]
belong to $\Cb$.  Atlases of this kind exist with charts of arbitrarily small $h$-diameter.
\end{proposition}
\begin{proof}
Choose precompact coordinate domains $U_i\Subset V_i$, the $U_i$ covering $M$ and the $V_i$ locally
finite, with $\tfrac12\Id<g<2\,\Id$ in the coordinates of $V_i$.  For each $i\ge1$ choose
$0<r_i<1$ such that the coordinate $4r_i$-neighbourhood of $U_i$ lies in $V_i$ and
\[
     r_i^{\,j}\,\sup_{V_i}\bigl(|\partial^jg|+|\partial^j(d\iota)|\bigr)\le1\qquad(1\le j\le i).
\]
Let $\psi_l$ be a locally finite partition of unity with compact supports and $a=\sum_lc_l\psi_l$, where
$0<c_l<2^{-l}$ is smaller than $a_0$, $\eta_\iota$ and all $r_i$ on $\supp\psi_l$, and
$c_l\sup|\partial^j\psi_l|<2^{-l}/100$ for $1\le j\le l$ in the finitely many charts meeting
$\supp\psi_l$.  Then $a<r_i$ on $V_i$, $|\partial a|<1/100$, every derivative of $a$ of a fixed order is
bounded uniformly in the charts, and the superlevel sets of $a$ are compact.

At $x\in U_i$ use the coordinates $y$ centred at $x$ and divided by $a(x)$, on the ball $|y|<4$.  With
$\mathsf c(y)=a(x+a(x)y)/a(x)$ we have $|\mathsf c-1|<1/20$ and
$\partial_y^j\mathsf c=a(x)^{j-1}\partial^ja$ for $j\ge1$, and the components of $h$, $a^{-1}d\iota$ and
$\beta$ are $\mathsf c^{-2}g$, $\mathsf c^{-1}d\iota$ and $d\log\mathsf c$, with $g$ and $d\iota$ evaluated
at $x+a(x)y$.  By the choice of $r_i$ every derivative of a fixed order $j$ is bounded, the finitely many
indices $i<j$ being harmless.  The metrics are uniformly elliptic in these coordinates, so the
differentials of the transition maps are bounded, and their higher derivatives are bounded because the
transformation rule for the Christoffel symbols expresses second derivatives of a transition map through
its first derivatives and the two connections.

Since $|d\log a|_h=|da|_g$ is bounded, a Cauchy sequence for $h$ stays in a superlevel set of $a$, which
is compact; hence $h$ is complete.  For small $r$ the coordinate balls of radius $r$ in these charts lie
between $h$-balls of radii $cr$ and $Cr$, so their $h$-volumes are comparable to $r^n$.  Take a maximal
$r$-separated set of centres; the balls of radius $r$ about them cover, and a volume comparison bounds
the number of balls of radius $4r$ meeting a given one.  A greedy colouring gives finitely many classes
with disjoint closures in each class, and radial cutoffs normalized by their sum, or by the square root of
the sum of their squares, give the partitions of unity.
\end{proof}

\subsection{The base map}\label{ss:basemap}
With $a$, $h$ and $\beta$ as in Proposition~\ref{prop:atlas} we set
\begin{equation}\label{eq:basedefs}
\begin{gathered}
    Z_\iota=a^{-1}\iota,\qquad h_\iota=h-\gam(Z_\iota),\qquad U_{\rm bg}=a^{-1}F_0,\qquad
    T_{\rm bg}=\Db U_{\rm bg}=a^{-1}dF_0,\\
    E_0=(\im T_{\rm bg})^\perp\subset\underline{\RR}^{2n-1},\qquad E=\underline{\RR}\oplus E_0 .
\end{gathered}
\end{equation}
Thus $E_0$ has rank $n-1$ and $E$ rank $n$; by \eqref{eq:shortbounds},
\[
     \tfrac78\,h\le h_\iota\le h,\qquad \tfrac1{32}\,h\le\gam(U_{\rm bg})\le\tfrac14\,h ,
\]
and $T_{\rm bg}$ and the orthogonal projection onto $E$ belong to $\Cb$.  The maps $Z_\iota$ and
$U_{\rm bg}$ themselves may be unbounded.

The reference immersion will be $(u,Z_\iota)$ plus oscillating terms, where the horizontal map $u$ is
chosen so that the metric of $(u,Z_\iota)$ falls short of $h$ by a prescribed tensor $h_{\rm osc}$, the
mean contribution of the oscillations.

\begin{proposition}[Base map]\label{prop:basefill}
Let $h_{\rm osc}\in\Cb$ be a symmetric tensor with $|h_{\rm osc}|_h\le1/8$.  For every $\eta>0$ there is
a horizontal map $u\in U_{\rm bg}+\Cb$ with
\[
     \bigl\|h_\iota-h_{\rm osc}-\gam(u)\bigr\|_{h}<\eta ,
\]
and there is a bundle isometry
\[
    \cN_0\colon\ \underline{\RR}^q\oplus E\ \longrightarrow\ \bigl(\im\Db(u,Z_\iota)\bigr)^\perp
\]
onto the normal bundle of $(u,Z_\iota)$.  Both $\Db u$ and $\cN_0$ belong to $\Cb$.
\end{proposition}
\begin{proof}
The tensor $D=h_\iota-h_{\rm osc}-\gam(U_{\rm bg})$ satisfies $\tfrac12h\le D\le2h$, and
Lemma~\ref{lem:nashstep} applied to $P=U_{\rm bg}$ in $\RR^{2n-1}$ with tolerance $\eta/2$ gives $u$.

For the normal frame, recall that the vertical component $Z_\iota$ contains $U_{\rm bg}/2$ in its first
$2n-1$ coordinates.  Order the coordinates of\/ $\RR^N$ so that these come first.  Then
$\Db(u,Z_\iota)=(T_{\rm bg}/2,\,\mathsf C)$, where $\mathsf C$ collects $\Db u$ and the remaining
components of $a^{-1}d\iota$ and takes values in $\RR^{q+1}$.  The image of $\Db(u,Z_\iota)$ is the graph
over $\im T_{\rm bg}$ of
\[
     \mathcal T=2\,\mathsf C\,(T_{\rm bg}^\tr T_{\rm bg})^{-1}T_{\rm bg}^\tr\colon\RR^{2n-1}\to\RR^{q+1},
\]
which vanishes on $E_0$.  Identify $\RR^q\oplus E=\RR^{q+1}\oplus E_0$ and put, with
$\mathsf R=(\Id+\mathcal T\mathcal T^\tr)^{-1/2}$,
\[
     \cN_0(\mathsf z,\zeta)=\bigl(\zeta-\mathcal T^\tr\mathsf R\,\mathsf z,\ \mathsf R\,\mathsf z\bigr),
     \qquad(\mathsf z,\zeta)\in\RR^{q+1}\oplus E_0 .
\]
This vector is orthogonal to the graph, and
$|\cN_0(\mathsf z,\zeta)|^2=|\zeta|^2+\langle\mathsf R\mathsf z,(\Id+\mathcal T\mathcal T^\tr)\mathsf R\mathsf z\rangle=|\zeta|^2+|\mathsf z|^2$.
By counting dimensions $\cN_0$ is onto the normal bundle.  The lower bound on
$T_{\rm bg}^\tr T_{\rm bg}$ and $\Id+\mathcal T\mathcal T^\tr\ge\Id$ give the bounds on its derivatives.
\end{proof}

\section{The design of the second fundamental form, I: rank-one rows}\label{sec:rows}

\subsection{What is designed}\label{ss:design}
The reference immersion of Section~\ref{sec:realization} is obtained from the base map by adding
oscillations in the normal directions $\cN_0(\RR^q\oplus E)$.  The normalized second fundamental form of
the result is, up to small errors, a map
\begin{equation}\label{eq:design}
    \cB=(\Gamma_0,R_{\cA})\colon\ \Sym^2T_xM\longrightarrow\RR^q\oplus E_x ,
\end{equation}
which depends on $x\in M$ and on an angle $\theta\in\TT^p=\RR^p/(2\pi\ZZ)^p$, where
\[
     p=\lfloor n/20\rfloor,\qquad \ell=\lfloor p/5\rfloor .
\]
In the immersion the angle is $\theta=\Psi(x)/s$ for a fixed map $\Psi\colon M\to\RR^p$ and a very small
scale $s$, so that for the purposes of this section and the next $(x,\theta)$ ranges over
\[
     Z=M\times\TT^p
\]
as an independent variable.  The two components of \eqref{eq:design} have different origins.
\begin{itemize}[leftmargin=2em]
\item A corrugation of phase $\phi_i$ in the $i$-th coordinate direction of\/ $\RR^q$ contributes to the
second fundamental form the rank-one row $(d\phi_i)^2$ in that direction
(Lemma~\ref{lem:stages}).  The $q$ functions $\phi_i$ are the \emph{corrugation potentials}.  On a small
set where the rows $(d\phi_i)^2$ fail to be independent, they are corrected by the Hessians of an
additional oscillation along $\TT^p$.  The resulting $q$ rows form $\Gamma_0$.
\item A final oscillation along $\TT^p$ with values in $E$ contributes $R_{\cA}$, a sum of the rank-one
forms $\beta_j^2$, $\beta_j=d(b_j\cdot\Psi)$, with coefficients in $E$ depending on $\theta$.
\end{itemize}
We write $W=\ker\Gamma_0$, a bundle of rank $N-q=2n$ over $Z$; the stress bundle is the kernel of
$R_{\cA}|_W$.  This section constructs $\Gamma_0$; the next one constructs $R_{\cA}$ and studies the
reduced symbol.

The potentials cannot all be chosen generically, because the oscillations also change the metric, and
the oscillating part of this change has to be cancelled exactly by further normal displacements
(Lemma~\ref{lem:cancellation}).  This forces three special families of rows, described in
Section~\ref{ss:inventory}.  The price is that the special rows do become linearly dependent on a
nonempty subset of $M$, which is the reason for the correction terms in $\Gamma_0$.

Throughout Sections~\ref{sec:rows}--\ref{sec:numerics} we use the constants
\begin{equation}\label{eq:constants}
   \sqn=\lceil\sqrt n\,\rceil,\quad b_{\rm o}=\lceil2\sqrt n\,\rceil,\quad \Delta=4\sqn,\quad
   d_{\rm row}=10,\quad \mathsf m=14,\quad k_0=\lceil\tfrac{123n}{40}\rceil,\quad k_1=\lceil\tfrac{31n}{10}\rceil .
\end{equation}

\subsection{The corrugation potentials}\label{ss:inventory}
Fix a map $\Psi=(\Psi^0,\Psi^1,\Psi^2)\colon M\to\RR^{p-2\ell}\times\RR^\ell\times\RR^\ell$ in $\Cb$, to be
chosen.  A \emph{character} is a vector $b\in\ZZ^p$, acting on $\TT^p$ by $\theta\mapsto b\cdot\theta$; its
\emph{covector} is $d(b\cdot\Psi)$.  The components $\Psi^1,\Psi^2$ are the two \emph{auxiliary blocks}.
The index set $\{1,\dots,q\}$ of the potentials is divided into four families.

\smallskip\noindent\textbf{(a) Primary characters and pairing rows.}
Fix $4n$ characters $b_1,\dots,b_{4n}$, the \emph{primary characters}, with potentials
$\mathsf L_j=b_j\cdot\Psi$ and covectors $\beta_j=d\mathsf L_j$.  They are not themselves corrugation
potentials; they are the frequencies of the final $E$-valued oscillation.  Divide them into
$b_{\rm o}$ groups whose sizes differ by at most one; each group has at most $b_{\rm o}$ elements.  For
every unordered pair $\{g,h\}$ of groups, $g=h$ allowed, introduce a \emph{pivot potential}
$\pi_{gh}$ with differential $e_{gh}$, and the rows
\begin{equation}\label{eq:pairing}
     e_{gh}^2\quad\text{(pivot rows)},\qquad \bigl(\beta_j-c_{j,gh}\,e_{gh}\bigr)^2\quad
     \text{for $j$ in group $g$ and every $h$ (shifted rows)},
\end{equation}
with potentials $\pi_{gh}$ and $\mathsf L_j-c_{j,gh}\pi_{gh}$ and nonzero numerical \emph{shifts}
$c_{j,gh}$.  Any two primary characters, in groups $g$ and $h$, have shifted rows with the common pivot
$e_{gh}$.  There are at most $b_{\rm o}(b_{\rm o}+1)/2$ pivot rows and $4n\,b_{\rm o}$ shifted rows, and
each character or pivot occurs in at most $\Delta$ shifted rows.

\smallskip\noindent\textbf{(b) Repair characters.}
In each auxiliary block $a\in\{1,2\}$ choose $26$ disjoint pairs of coordinates of $\Psi^a$.  The pair
number $l$ defines characters $u_l,v_l$, and the three \emph{repair characters} $u_l$, $v_l$, $u_l+v_l$
form the $l$-th \emph{repair group} of block $a$; each block has $78$ repair characters.  Let
\begin{equation}\label{eq:Sal}
    \mathsf f_l=\cos u_l+\cos v_l+\cos(u_l+v_l),\qquad S_{al}(x,\theta)=\text{the Hessian of\/ $\mathsf f_l$ in $\theta$, pulled back by $d\Psi_x$,}
\end{equation}
a symmetric tensor at $x$ supported on the span of the covectors of $u_l$ and $v_l$.  As a $2\times2$
matrix in the variables $(u_l,v_l)$ the Hessian of\/ $\mathsf f_l$ never vanishes: if its off-diagonal
entry $-\cos(u_l+v_l)$ is zero then the diagonal entries are $-\cos u_l$ and $-\cos v_l$, which cannot
both vanish when $\cos(u_l+v_l)=0$.

\smallskip\noindent\textbf{(c) Stencil rows and cells.}
For each block $a$, each \emph{duplicate} $\jmath\in\{1,2\}$, each \emph{class} $\nu\in\{1,\dots,\mathsf m\}$
and each repair character $\gamma$ of block $a$, choose two further coordinates $\mathsf B,\mathsf D$ of
$\Psi^a$, used nowhere else, and introduce the five \emph{stencil rows}
\begin{equation}\label{eq:stencil}
    \bigl(d\mathsf B+\tau\,d\mathsf D+\tau^3\,d\gamma\bigr)^2,\qquad \tau=0,1,2,3,4 ,
\end{equation}
with potentials $\mathsf B+\tau\mathsf D+\tau^3\gamma$ (here $\gamma$ also denotes the function
$\gamma\cdot\Psi$).  For each block $a$, each duplicate and each unordered pair $\{\gamma,\gamma'\}$ of
distinct repair characters of block $a$, choose one further coordinate $\mathsf e$ of\/ $\Psi^a$ and
introduce the three rows of a \emph{cell}
\begin{equation}\label{eq:cell}
     (d\mathsf e)^2,\qquad(d\gamma-c\,d\mathsf e)^2,\qquad(d\gamma'-c'\,d\mathsf e)^2 ,
\end{equation}
with nonzero shifts $c,c'$.  We refer to a set of five stencil rows or three cell rows, in one duplicate,
as a \emph{template}; its coordinates $\mathsf B,\mathsf D$, or $\mathsf e$, are its \emph{private}
coordinates.  The two templates which differ only in the duplicate form a \emph{template pair} $G$, and
they are called duplicate $1$ and duplicate $2$ of $G$.  In one block this uses
$2\cdot26+2\,(2\cdot\mathsf m\cdot78+\binom{78}2)=10426<\ell$ coordinates of\/ $\Psi^a$, and the number of
rows in both blocks is
\begin{equation}\label{eq:57876}
     4\,\bigl(5\cdot\mathsf m\cdot78+3\tbinom{78}{2}\bigr)=57876 .
\end{equation}
We denote by $F_a$ the set of indices of the rows \eqref{eq:stencil} and \eqref{eq:cell} of block $a$.

\smallskip\noindent\textbf{(d) Free rows.}
The families (a) and (c) use $O(n^{3/2})$ indices.  Each remaining index $i$ carries a \emph{free
potential} $\psi_i\in\Cb$, subject to no relation.

\smallskip
The rows of (a) and (c) are called \emph{special}.  Each row index $i$ is assigned a block $a(i)$, whose
repair characters will be used to correct that row: $a(i)=2$ for $i\in F_1$ and $a(i)=1$ otherwise.  The
purpose of the special rows is explained by the following three identities, which are used in
Lemma~\ref{lem:cancellation}; a tensor of the form $k\odot c$ is harmless there if $k$ is the covector of
the oscillation concerned.
\begin{itemize}[leftmargin=2em]
\item \emph{Pairs of characters.}  If $k=m_1\beta+m_2\beta'$ with $m_1m_2\ne0$, then modulo tensors
$k\odot c$ the three rows $e^2$, $(\beta-ce)^2$, $(\beta'-c'e)^2$ span $e^2$, $\beta\odot e$ and $\beta^2$,
provided $m_1c+m_2c'\ne0$: in this basis their determinant is $-2m_1(m_1c+m_2c')/m_2^2$.  In particular
$\beta\odot\beta'$ is a combination of the three rows modulo $k\odot c$.  This is the purpose of the
pairing rows and of the cells.
\item \emph{A single row.}  With $\mathsf c_\tau=(-1)^\tau\binom4\tau/24$ one has
$\sum_\tau\mathsf c_\tau\tau^j=0$ for $j\le3$ and $=1$ for $j=4$.  Hence, if the potential
$\mathsf B+\tau\mathsf D+\tau^3\gamma$ is modified by adding $\ecp\,\tau^2\phi$, the squares of the five
differentials satisfy
\begin{equation}\label{eq:fourthdiff}
   \sum_{\tau=0}^4\mathsf c_\tau\bigl(d\mathsf B+\tau\,d\mathsf D+\ecp\tau^2d\phi+\tau^3d\gamma\bigr)^2
     =\ecp^2\,(d\phi)^2+d\gamma\odot(\,\cdots) .
\end{equation}
Thus an arbitrary row $(d\phi)^2$ is a combination of five stencil rows modulo $d\gamma\odot c$.  This is
the purpose of the stencil rows; the modification by $\ecp\tau^2\phi$ is the \emph{coupling} of
Section~\ref{ss:coupling}.
\item \emph{Two duplicates} are needed because a row cannot serve at the same place both as the row being
corrected and as one of the rows used for a cancellation.
\end{itemize}

\subsection{Formal arrays}\label{ss:formal}
The special potentials are linear combinations, with fixed numerical coefficients, of
\emph{elementary potentials}: the $\mathsf L_j$, the pivots $\pi_{gh}$, and the coordinates of\/
$\Psi^1,\Psi^2$ named in (b) and (c); for a free row the potential itself is elementary.  Let
$\mathsf P=\mathsf P(x)$ be the matrix whose columns are the differentials at $x$ of the elementary
potentials.  A \emph{formal array} is a symmetric matrix $\mathsf T$ indexed by the elementary potentials,
and it \emph{evaluates} to the tensor $\mathsf P\mathsf T\mathsf P^\tr\in\Sym^2T_x^*M$.  Each special or
free row is the evaluation of a formal array of rank one, supported on the diagonal and on certain
permitted off-diagonal positions; by the counts above there are at most $\Delta$ permitted off-diagonal
positions in each row of the array.  The formal arrays of the rows, together with the diagonal arrays of
the primary characters, are linearly independent (Lemma~\ref{lem:formalindep}).  Hence a linear relation
between rows at a point $x$ is the same thing as a nonzero formal array $\mathsf T$ in their span with
$\mathsf P\mathsf T\mathsf P^\tr=0$, and we may speak of the \emph{formal rank} and of the \emph{support} of
a relation.

\subsection{Three technical lemmas}
The first lemma converts pointwise genericity into uniform bounds on a noncompact manifold.  It is applied
many times.

\begin{lemma}[Uniform genericity]\label{lem:generic}
Fix an atlas of bounded geometry, a jet order $r$, a compact parameter space\/ $\Xi$ and a finite set of
fields $\mathsf u\in\Cb$.  Suppose:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item \emph{failure is closed}: it is defined by a closed condition
$\mathfrak F(j^r\mathsf u(x),\xi)$ on the $r$-jet of\/ $\mathsf u$ at $x$, in the coordinates of a chart,
and $\xi\in\Xi$;
\item \emph{failure is negligible}: for every field $\mathsf u_\infty$ which is a $C^r$ limit of
restrictions of\/ $\mathsf u$ to enlarged charts, and for every sufficiently small ball in a fixed finite
dimensional space of perturbations supported at a fixed positive distance from the boundary of the
chart, the perturbations for which failure occurs somewhere on the core, for some $\xi$, form a set of
measure zero.
\end{enumerate}
Then there is a perturbation of\/ $\mathsf u$, arbitrarily small in $C_b^r$ and belonging to $\Cb$, after
which the pair $(j^r\mathsf u(x),\xi)$ stays at a uniform positive distance from failure for all $x$ and
$\xi$.  Finitely many strict inequalities of the same kind which held uniformly before the perturbation
still hold.
\end{lemma}
\begin{proof}
By the bounds on the derivatives of order $r+1$ and the Arzel\`a--Ascoli theorem, the restrictions of\/
$\mathsf u$ to the closed enlarged charts form a precompact set $\mathfrak K$ in $C^r$.  For one element of
its closure choose, by (ii), a perturbation parameter for which no failure occurs on the core; by
compactness of the core and of\/ $\Xi$ and by (i) there is a positive margin, and the same parameter works
with half the margin for all elements of a neighbourhood in $\mathfrak K$.  A finite subcover gives a
finite list of parameters and a common margin.  Apply the corresponding perturbations simultaneously on
all charts of one class, which have disjoint enlarged domains; then form the new set $\mathfrak K$ and
treat the next class, with perturbations so small that the margins already obtained, and the given strict
inequalities, are preserved.  There are finitely many classes.
\end{proof}

In the applications the perturbations are multiples of a bump function equal to one near the core times
the monomials of degree at most $r$ in each scalar field, which realize all $r$-jets.  Condition (ii) is
verified by a dimension count: if the failing jets are contained in countably many smooth images of
manifolds whose codimension in the jet space exceeds $n$ plus the dimension of the parameters that are not
eliminated, then Sard's theorem shows that the failing perturbations have measure zero
\cite[Ch.~3]{hirsch-transversality}.  It suffices that the failing set be \emph{contained} in such images;
it need not be a manifold.  When a field enters through a cutoff which vanishes to infinite order on a
closed set, the count is made separately where the cutoff is positive, where its jet map can be inverted,
and where it vanishes, where the formula without the cutoff applies.

\begin{lemma}[Covering by index sets]\label{lem:indexcover}
Let $\mathfrak L$ be a compact subset of a compact metric space and let
$\lambda_1,\dots,\lambda_q\ge0$ be continuous functions with $\sum_i\lambda_i=1$ near $\mathfrak L$, at
most $d_{\rm row}<q$ of which are positive at each point of\/ $\mathfrak L$.  Then $\mathfrak L$ is covered
by the interiors, relative to $\mathfrak L$, of finitely many closed sets $\mathcal K_A$ indexed by sets
$A\subset\{1,\dots,q\}$ with $1\le|A|\le d_{\rm row}$, such that $\lambda_i\ge1/(2d_{\rm row}|A|)$ on
$\mathcal K_A$ for $i\in A$, and such that $\mathcal K_A\cap\mathcal K_{A'}=\varnothing$ when
$A\ne A'$ and $|A|=|A'|$.
\end{lemma}
\begin{proof}
For $|A|=k$ let $\mathsf t_A=k\,(\min_{i\in A}\lambda_i-\max_{i\notin A}\lambda_i)_+$.  At a point of\/
$\mathfrak L$, order the $\lambda_i$ decreasingly; the gaps between the $k$-th and the $(k+1)$-st value,
multiplied by $k$ and summed over $1\le k\le d_{\rm row}$, give $\sum_i\lambda_i=1$.  Hence some
$\mathsf t_A$ is at least $1/d_{\rm row}$, and the sets
$\mathcal K_A=\mathfrak L\cap\{\mathsf t_A\ge1/(2d_{\rm row})\}$ have the covering property.  On
$\mathcal K_A$ each $\lambda_i$, $i\in A$, is at least $1/(2d_{\rm row}k)$, and two different sets of the
same cardinality cannot both consist of the $k$ largest indices with a strict gap.
\end{proof}

\begin{lemma}[Selectors and duplicate weights]\label{lem:selectors}
Let finitely many compact sets $\mathcal K_A$, the \emph{cores}, in a compact metric space be given, each
with a \emph{class} $\operatorname{cl}(A)\in\{1,\dots,\mathsf m\}$ and a \emph{selected row} $i_A$, cores
of the same class being disjoint.  For each template pair $G$ of a block $a$ let some of the cores be marked as
\emph{cancellation cores} of $G$, and for $\jmath=1,2$ let the cores with $i_A$ in duplicate $\jmath$ of
$G$ be its \emph{wave cores}.  Suppose that no point lies in a cancellation core of $G$ and in wave cores
of both duplicates of $G$, that the cancellation cores of $G$ do not meet a given closed set
$\mathcal C_a$, and that each core lies in a given open set $\mathcal U_A$.  Then there are continuous
functions $0\le\zeta_A\le\chi_A\le1$, smooth when the space is a manifold, supported in $\mathcal U_A$,
with $\zeta_A=1$ near $\mathcal K_A$ and
\begin{equation}\label{eq:plateau}
    \supp\zeta_A\subset\operatorname{int}\{\chi_A=1\},\qquad
    \supp\chi_A\cap\supp\chi_{A'}=\varnothing\quad\text{if }A\ne A',\ \operatorname{cl}(A)=\operatorname{cl}(A').
\end{equation}
Moreover, if $D_G$ and $F_{G,\jmath}$ denote the unions of the supports of the $\zeta_A$ over the
cancellation cores and over the wave cores of duplicate $\jmath$ of $G$, there are functions
$\varkappa_{G,1},\varkappa_{G,2}\ge0$ with $\varkappa_{G,1}+\varkappa_{G,2}=1$ near $D_G$ and
$\supp\varkappa_{G,\jmath}\cap(F_{G,\jmath}\cup\mathcal C_a)=\varnothing$.
\end{lemma}
\begin{proof}
There are finitely many cores, marks and disjointness conditions, so by compactness all of them persist
for sufficiently small closed neighbourhoods of the cores inside the sets $\mathcal U_A$.  Choose open
sets $\mathcal K_A\subset O_A\Subset O_A'$ within these neighbourhoods, $\zeta_A$ equal to one near
$\mathcal K_A$ and supported in $O_A$, and $\chi_A$ equal to one near $\overline{O_A}$ and supported in
$O_A'$.  For a template pair $G$, the complements of $F_{G,1}\cup\mathcal C_a$ and of $F_{G,2}\cup\mathcal C_a$
are two open sets covering $D_G$; a partition of unity subordinate to them, cut off near $D_G$, gives the
weights.
\end{proof}

\subsection{The rank-one rows and their kernel}
For $Q\in\Sym^2T_xM\otimes\CC$ and $u\in T_x^*M\otimes\CC$ we write $Qu$ for the contraction, and for a
subspace $W$ of\/ $\Sym^2T_xM$
\[
     W_u=\{Q\in W\otimes\CC:\ Qu=0\}.
\]

\begin{proposition}[Rank-one rows]\label{prop:rows}
On the atlas of Proposition~\ref{prop:atlas} one can choose: the map $\Psi\in\Cb$; integral primary
characters $b_j$ and nonzero shifts; pivot and free potentials in $\Cb$; cutoff functions
$0\le\omega_j\le1$ $(1\le j\le4n)$ and $0\le\zeta_i\le d_{\rm row}$ $(1\le i\le q)$ in $\Cb$; a number $\delta_0>0$
and real coefficients $\mathsf a_{il}$ $(1\le i\le q,\ 1\le l\le26)$; such that the rows
\begin{equation}\label{eq:rows}
    \Gamma_i(x,\theta)=(d\phi_i)^2+\delta_0\,\zeta_i(x)\sum_{l=1}^{26}\mathsf a_{il}\,S_{a(i)\,l}(x,\theta),
    \qquad 1\le i\le q,
\end{equation}
where $\phi_i$ are the potentials of Section~\ref{ss:inventory}, modified as in Step~2 below, have the
following properties, uniformly on $Z=M\times\TT^p$.
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3em]
\item $\Gamma_0=(\Gamma_i)_{i\le q}\colon\Sym^2T_xM\to\RR^q$ is onto, with singular values bounded below.
Let $W=\ker\Gamma_0$, of rank $2n$.
\item Every unit $Q\in W$ has at least $\lfloor n/8\rfloor$ eigenvalues of each sign, of absolute value
bounded below, and every nonzero $Q\in W\otimes\CC$ has rank at least $\lfloor n/8\rfloor$.
\item For every set $\mathcal I$ of $k_1$ primary characters the functionals
$\omega_j\beta_j^2|_W$, $j\in\mathcal I$, span $W^*$, with Gram matrix bounded below.  At each point at
most $13\sqn$ of the $\omega_j$ differ from one.
\item For all linearly independent $u,v\in T_x^*M\otimes\CC$,
\begin{equation}\label{eq:Wu}
    \dim W_u\le n-1+\Jker,\qquad\dim(W_u\cap W_v)\le\Jker,\qquad\Jker:=\mathsf m+1+6(\Delta+1)+2\sqn\le27\sqn .
\end{equation}
\item $d\Psi_x$ has rank at least $p-1$ and each of its blocks has rank at least its width minus one,
with the corresponding singular values bounded below; the covectors of any $p$ primary characters span the
image of $d\Psi_x^\tr$; and for every prime $\pi$ every nonzero vector of\/ $\FF_\pi^p$ has nonzero
product with at least $\lfloor7n/5\rfloor$ of the $b_j$.
\end{enumerate}
The functions $\zeta_i$ are sums $\zeta_i=\sum_{A:\,i_A=i}\zeta_A$ of selectors as in
Lemma~\ref{lem:selectors}, at most $d_{\rm row}$ of them are nonzero at any point, and the cutoffs have
the support properties \eqref{eq:plateau} and \textup{(S1)--(S3)} stated in Step~4 below.
\end{proposition}

The lower bounds in (R1)--(R5) are expressed by closed conditions on compact sets of unit vectors or of
points of Grassmannians and are therefore stable: they persist, with half the margin, under all
sufficiently small later perturbations of the rows.

\begin{proof}
The proof uses algebraic statements proved in Appendix~\ref{app:rank}.  We indicate at each step which
ones.

\smallskip\emph{Step 1: numerical data.}  The primary characters and the shifts are chosen by
Lemma~\ref{lem:integral} in the open set of numerical parameters provided by Lemma~\ref{lem:special}; this
gives the arithmetic statement in (R5).  The shifts are moreover chosen off the finitely many hyperplanes
$m_1c+m_2c'=0$, $m_1,m_2\in\{\pm1,\pm2\}$, for every pair of shifted rows with a common pivot and for the
cells.  We also fix a real $26\times\mathsf m$ matrix $\mathsf C_{\rm mix}$ all of whose
$\mathsf m\times\mathsf m$ minors are nonzero, the vectors
\[
    \mathbf v_i=\Bigl(1,\tfrac{i}{q+1},\dots,\bigl(\tfrac{i}{q+1}\bigr)^{\mathsf m-1}\Bigr)^\tr\in\RR^{\mathsf m},
    \qquad \mathsf a_{il}=(\mathsf C_{\rm mix}\mathbf v_i)_l ,
\]
and the number
\begin{equation}\label{eq:sigmaV}
    \sigma_{\rm V}=\min\bigl\{\sigma_{\min}[\mathbf v_i]_{i\in\mathcal I}:\ \mathcal I\subset\{1,\dots,q\},\ 1\le|\mathcal I|\le d_{\rm row}\bigr\}>0 ;
\end{equation}
it is positive because any $d_{\rm row}<\mathsf m$ of the $\mathbf v_i$ contain a Vandermonde minor.

\smallskip\emph{Step 2: generic position of the potentials, and replacements.}
First choose the free potentials by Lemma~\ref{lem:inertia}; that lemma temporarily ties some of them by
linear relations, and it provides a $C^1$-open set of free potentials, without relations, in which its
conclusion holds.  All later choices are made in this open set.

\emph{Two kinds of conditions.}  Lemma~\ref{lem:generic} produces uniform margins for \emph{closed}
conditions.  Several statements below are not closed; for instance, that a relation has few nonzero
coefficients.  We say that a property of the first derivatives of the scalar fields holds
\emph{generically} if its failure is contained in countably many smooth images of codimension greater
than $n$, so that for the given fields and all their limits it holds at every point of the chart cores
after almost every small perturbation; see the remarks after Lemma~\ref{lem:generic}.  A closed
condition which is impossible whenever certain generic properties hold satisfies hypothesis~(ii) of
Lemma~\ref{lem:generic}, and can therefore be excluded with a uniform margin.  This is how generic
properties are used.

\emph{Lists.}  For a group $g$ of primary characters let $\mathcal U_g$ be the list of the labels
$j\in g$ and of the pivots $e_{gh}$, all $h$.  By Lemma~\ref{lem:generic} we may assume that the matrix of
the covectors of each of the following lists has kernel of dimension at most one, with its second
smallest singular value bounded below:
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=3em]
\item every set of at most $L_{\rm list}$ elementary coordinates;
\item $\mathcal U_g\cup\mathcal U_h$ for two groups $g,h$;
\item the coordinates of each of\/ $\Psi^0,\Psi^1,\Psi^2$, of\/ $(\Psi^1,\Psi^2)$, and of\/ $\Psi$;
\item the coordinates of\/ $\Psi^a$, $a\in\{1,2\}$, together with $\mathcal U_g$, or together with any set
of at most $2(\Delta+1)$ elementary coordinates which are not coordinates of\/ $\Psi^a$.
\end{enumerate}
Indeed each list has length $\mathsf j<n/2$ by \eqref{eq:lists}, and the covectors of a list can be
varied independently of each other: those of coordinates of\/ $\Psi$, of pivots and of free potentials
through these functions, and those of the labels through $d\Psi^0$, because the components in the block
$\Psi^0$ of the vectors $b_j$ of any $L_{\rm list}$ labels are linearly independent (Step~1) and no list
contains a label together with a coordinate of\/ $\Psi^0$.  For a freely variable $n\times\mathsf j$
matrix a kernel of dimension two has codimension $2(n-\mathsf j+2)>n$, and it is a closed condition.
Condition (L3) gives the statement about $d\Psi$ in (R5).  Moreover the properties (G2) and (G3) of
Section~\ref{ss:relations} hold generically for every row system, by Lemmas~\ref{lem:long}
and~\ref{lem:special}.

\emph{Consequences.}  (C1) Two lists $\mathcal U_g,\mathcal U_h$, $g\ne h$, have only the coordinate
$e_{gh}$ in common, and no coordinate belongs to three lists.  If both are linearly dependent at a point,
their kernel vectors are proportional by (L2), hence supported at $e_{gh}$; thus $e_{gh}=0$ there, and no
third list is dependent at that point.  So at most two of the lists $\mathcal U_g$ are dependent at any
point.  In the same way (L3) and (L4) show that the two auxiliary blocks are not both dependent at one
point, and that no list $\mathcal U_g$ is dependent where an auxiliary block is.

(C2) Generically, at a point where the coordinates of\/ $\Psi^a$ are dependent there is no relation
between the squares of the rows outside $F_a$.  Indeed, by (G2), (G3) and Lemma~\ref{lem:sparse}, applied
to the row system formed by these rows, such a relation is an array of rank at most two whose nonzero
columns belong to a set $\mathsf S$ of at most $2(\Delta+1)$ elementary coordinates, none of them a
coordinate of\/ $\Psi^a$, and the covectors of\/ $\mathsf S$ are dependent.  But by (L4) the kernel of the
joint list is spanned by the kernel vector of\/ $\Psi^a$, which vanishes on $\mathsf S$.  The simultaneous
dependence of the coordinates of\/ $\Psi^a$ and of the squares of the rows outside $F_a$ is a closed
condition, which we exclude by Lemma~\ref{lem:generic}.

Let $\mathsf g^{\rm grp}_g$ and $\mathsf g^{\rm blk}_a$ denote the Gram determinants of the covectors of\/ $\mathcal U_g$ and
of the coordinates of\/ $\Psi^a$.  By (C1), (C2) and compactness there are $\tau_\ast>0$ and
$c_{\rm out}>0$ such that at every point: at most two of the $\mathsf g^{\rm grp}_g$ are smaller than
$\tau_\ast$; at most one of\/ $\mathsf g^{\rm blk}_1,\mathsf g^{\rm blk}_2$ is; no $\mathsf g^{\rm grp}_g$ is smaller than $\tau_\ast$
if some $\mathsf g^{\rm blk}_a$ is; and if\/ $\mathsf g^{\rm blk}_a<\tau_\ast$, the squares of the rows outside $F_a$ have
smallest singular value at least $2c_{\rm out}$.

\emph{Cutoffs and replacements.}  Denote the fields chosen so far by $\mathsf A^0$; from now on
$\mathsf g^{\rm grp}_g$ and $\mathsf g^{\rm blk}_a$ are the Gram determinants \emph{for the fields $\mathsf A^0$}.  Let $\chi$
be a smooth function equal to one on $(-\infty,1]$, positive on $(1,2)$ and zero on $[2,\infty)$, let
$\tau_{\rm o}=\tau_\ast/4$, $\tau_{\rm R}=\tau_\ast/8$, and put
\[
    \rho^{\rm grp}_g=\chi\bigl(\mathsf g^{\rm grp}_g/\tau_{\rm o}\bigr),\qquad
    \rho^{\rm blk}_a=\chi\bigl(\mathsf g^{\rm blk}_a/\tau_{\rm R}\bigr),\qquad
    \vartheta_a=1-\chi\bigl(\mathsf g^{\rm blk}_a/(3\tau_{\rm R})\bigr).
\]
The function $\vartheta_a$ is the \emph{availability} of block $a$.  By the choice of\/ $\tau_\ast$:
no three of the supports of the $\rho^{\rm grp}_g$ meet; on the open set
$\mathcal V_a=\{\mathsf g^{\rm blk}_a<\tau_\ast\}$ all $\rho^{\rm grp}_g$ vanish, and so do $\rho^{\rm blk}_{a'}$ and
$1-\vartheta_{a'}$ for the other block $a'$; outside $\mathcal V_1\cup\mathcal V_2$ we have
$\vartheta_1=\vartheta_2=1$; and $\vartheta_a$ vanishes on a neighbourhood of\/ $\supp\rho^{\rm blk}_a$.

Now \emph{replace} the potentials: add $\rho^{\rm grp}_g\,\mathsf E_i$ to the potential of every shifted
row $i$ of group $g$ and $\rho^{\rm blk}_a\mathsf G_i$ to the potential of every row $i\in F_a$, with new
independent \emph{supplementary potentials} $\mathsf E_i,\mathsf G_i\in\Cb$.  The cutoffs are functions of
the first derivatives of\/ $\mathsf A^0$ and are kept fixed from now on, while the fields will only be
changed by small perturbations.  Where a cutoff $\rho$ is positive, the differential of the modified
potential can be varied freely through the supplementary potential, so the row is a free row in the
sense of Section~\ref{ss:relations}; where $\rho$ vanishes, it vanishes to infinite order and the
original formula applies.  We impose (L1) again for the modified potentials, for all row systems; and
(G2), (G3) again hold generically.  Property (G4) of Section~\ref{ss:relations} now holds at every
point, with a margin: where $\rho^{\rm grp}_g=0$ we have $\mathsf g^{\rm grp}_g\ge2\tau_{\rm o}$, so the covectors
of\/ $\mathcal U_g$ are independent for $\mathsf A^0$ and for all nearby fields, and similarly for the
auxiliary blocks.  On $\mathcal V_a$ no row outside $F_a$ is replaced, so the squares of these rows keep
a smallest singular value at least $c_{\rm out}$.

\smallskip\emph{Step 3: relations among the squares.}  Let $\alpha_i=d\phi_i$ be the differentials of the
potentials after replacement, and $\mathsf B_{\rm sq}(x)$ the matrix whose rows are the tensors
$\alpha_i^2$, the \emph{unrepaired matrix}.  The kernel of\/ $\mathsf B_{\rm sq}^\tr$, or of the Gram
matrix $\mathsf B_{\rm sq}\mathsf B_{\rm sq}^\tr$, consists of the coefficient vectors of the relations
at $x$.  By Step~2 the assumptions (G1) and (G4) of Section~\ref{ss:relations} hold at every point, and
(G2), (G3) hold generically.  Hence Proposition~\ref{prop:relations} shows that, generically,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the relations at a point form a space of dimension at most one;
\item a relation involves at most $d_{\rm row}=10$ rows;
\item a relation involves rows of at most one template of each auxiliary block;
\item a relation which involves only pivot rows involves at most two of them.
\end{enumerate}
That $\ker\mathsf B_{\rm sq}^\tr$ has dimension at least two is a closed condition, which is
generically impossible by (i).  By Lemma~\ref{lem:generic} we may therefore assume that the second smallest
eigenvalue of\/ $\mathsf B_{\rm sq}\mathsf B_{\rm sq}^\tr$ is at least $2\lambda_\ast>0$ everywhere.  On
the set $\{\lambda_{\min}<\lambda_\ast\}$, where $\lambda_{\min}$ is the smallest eigenvalue, the spectral
projection $\mathsf p=\mathsf w\mathsf w^\tr$ onto the lowest eigenvector is a smooth function of the first
derivatives of the fields, and on the \emph{degeneracy set} $\{\lambda_{\min}=0\}$ the unit vector
$\mathsf w$, determined up to sign, spans the relations.  The degeneracy set is not empty in general;
see the examples after Proposition~\ref{prop:relations}.

\smallskip\emph{Step 4: selectors and cutoffs.}  All functions in this step are functions of the first
derivatives of the scalar fields and of\/ $\mathsf A^0$.  They are constructed on the compact closure
$\mathfrak J$ of the set of values of these derivatives in the charts, and pulled back to $M$; this makes
their bounds uniform.  Let $\mathfrak L\subset\mathfrak J$ be the compact set where $\lambda_{\min}=0$.

\emph{Weights.}  Let $\kappa$ be a smooth nondecreasing function equal to zero on $[0,c_0]$ and to one on
$[c_1,1]$, where $\tfrac13<c_0<c_1<\tfrac12$.  For a row $i$ put
\[
    \gamma_i=\vartheta_{a(i)}\,\mathsf p_{ii}\quad\text{if $i$ is not a pivot row},\qquad
    \gamma_i=\vartheta_{a(i)}\,\mathsf p_{ii}\,\kappa(\mathsf p_{ii})\quad\text{if $i$ is a pivot row}.
\]
Since $\sum_i\mathsf p_{ii}=1$, at most two pivot rows have $\gamma_i>0$ at any point.  We claim that,
generically, $\sum_i\gamma_i>0$ at every point of the degeneracy set.  Let $\mathsf w$ be the relation at
such a point.

If the point lies in $\mathcal V_a$ for some $a$, then $\vartheta_{a'}=1$ for the other block $a'$.  Split
$\mathsf w$ into its parts on $F_a$ and outside $F_a$.  The relation says that the corresponding
combinations of squares are opposite.  The squares outside $F_a$ have smallest singular value at least
$c_{\rm out}$, and the operator norm of\/ $\mathsf B_{\rm sq}^\tr$ is at most some $C_{\rm row}$; so
$c_{\rm out}|\mathsf w_{\rm out}|\le C_{\rm row}|\mathsf w_{F_a}|$ and therefore
$|\mathsf w_{F_a}|^2\ge(1+C_{\rm row}^2/c_{\rm out}^2)^{-1}$.  The rows of $F_a$ are not pivot rows and
have $a(i)=a'$, so $\sum_i\gamma_i\ge|\mathsf w_{F_a}|^2$.  This case needs no genericity.

If the point lies in neither $\mathcal V_1$ nor $\mathcal V_2$, then $\vartheta_1=\vartheta_2=1$.  If\/
$\mathsf w$ has a nonzero coefficient at a row which is not a pivot row, this row has
$\gamma_i=\mathsf w_i^2>0$.  Otherwise the relation involves only pivot rows, hence at most two by (iv);
one of them has $\mathsf p_{ii}\ge\tfrac12>c_1$ and $\gamma_i\ge\tfrac12$.

This proves the claim.  The condition $\lambda_{\min}=0$, $\sum_i\gamma_i=0$ is closed, so by
Lemma~\ref{lem:generic} we may assume that there is $\mathsf c>0$ with $\sum_i\gamma_i\ge\mathsf c$ on
$\mathfrak L$, hence $\sum_i\gamma_i\ge\mathsf c/2$ on a neighbourhood of\/ $\mathfrak L$.

\emph{Cores.}  Let $b_{\rm cut}=\mathsf c/(64q)$.  Two further closed conditions are generically impossible, by
(ii) and (iii): that $\lambda_{\min}=0$ and $\mathsf p_{ii}\ge b_{\rm cut}$ for more than $d_{\rm row}$ indices
$i$; and that $\lambda_{\min}=0$ and $\mathsf p_{ii}\ge b_{\rm cut}$, $\mathsf p_{i'i'}\ge b_{\rm cut}$ for
two rows $i,i'$ of different templates of the same auxiliary block.  By Lemma~\ref{lem:generic}, whose
last sentence preserves the bounds already obtained, we may assume that neither occurs on $\mathfrak L$.

Let $\hat\gamma_i=\gamma_i\,\psi(\gamma_i)$ for a cutoff $\psi$ vanishing on $[0,4b_{\rm cut}]$ and equal
to one on $[8b_{\rm cut},\infty)$; then
$\sum_i\hat\gamma_i\ge\mathsf c/2-8q\,b_{\rm cut}=3\mathsf c/8$ near $\mathfrak L$.  Let
$\lambda_i=\hat\gamma_i/\sum_k\hat\gamma_k$.  If $\lambda_i>0$ then $\gamma_i>4b_{\rm cut}$, hence
\begin{equation}\label{eq:coremass}
    \mathsf p_{ii}>4b_{\rm cut},\qquad\vartheta_{a(i)}>4b_{\rm cut},\qquad
    \mathsf p_{ii}>c_0\ \text{ if $i$ is a pivot row}.
\end{equation}
In particular at most $d_{\rm row}$ of the $\lambda_i$ are positive at each point of\/ $\mathfrak L$.
Lemma~\ref{lem:indexcover} gives cores $\mathcal K_A\subset\mathfrak L$ whose relative interiors cover
$\mathfrak L$; put $\operatorname{cl}(A)=|A|$ and select some $i_A\in A$.  On $\mathcal K_A$ we have
$\lambda_{i_A}>0$, hence \eqref{eq:coremass} for $i=i_A$.  Let $\mathcal U_A$ be the open subset of\/
$\{\lambda_{\min}<\lambda_\ast\}$ where $\vartheta_{a(i_A)}>2b_{\rm cut}$ and
$\mathsf p_{i_Ai_A}>2b_{\rm cut}$, and $\mathsf p_{i_Ai_A}>\tfrac13$ if $i_A$ is a pivot row; it contains
$\mathcal K_A$.  Only the classes $\nu\le d_{\rm row}$ occur; the number $\mathsf m=d_{\rm row}+4$ is
needed in Steps~5 and~6.

\emph{Template pairs.}  For a template pair $G$ of block $a$, its cancellation cores are: if $G$ consists
of stencils of class $\nu$, the cores of class $\nu$ with $a(i_A)=a$; if $G$ consists of cells, all cores
with $a(i_A)=a$.  Its wave cores of duplicate $\jmath$ are the cores whose selected row belongs to
duplicate $\jmath$ of $G$.  The hypotheses of Lemma~\ref{lem:selectors} hold, with
$\mathcal C_a=\supp\rho^{\rm blk}_a$: cores of the same class are disjoint by
Lemma~\ref{lem:indexcover}; at a common point of a wave core of duplicate $1$ and of a wave core of
duplicate $2$ of $G$ we would have $\lambda_{\min}=0$ and $\mathsf p_{ii}>4b_{\rm cut}$ for a row of each
of the two duplicates, which are different templates of block $a$, and this was excluded; and on a
cancellation core of $G$ the function $\vartheta_a$ is positive, while it vanishes near $\mathcal C_a$.
We obtain the selectors $\zeta_A$, $\chi_A$, supported in $\mathcal U_A$, the sets $D_G$, $F_{G,\jmath}$
and the weights $\varkappa_{G,\jmath}$.  Put
\[
     \zeta_i=\sum_{A:\ i_A=i}\zeta_A .
\]
By \eqref{eq:plateau} at most one selector of each class is nonzero at a point.  Hence
$\zeta_i\le d_{\rm row}$, at most $d_{\rm row}$ of the $\zeta_i$ are nonzero at a point, and at most two
of these belong to pivot rows, because $\mathsf p_{ii}>\tfrac13$ on the support of the selector of a pivot
row.  A point of\/ $\mathfrak L$ lies in some core $\mathcal K_A$, where $\zeta_{i_A}\ge1$ and
$\mathsf w_{i_A}^2>4b_{\rm cut}$.  Hence there is a neighbourhood of\/ $\mathfrak L$ on which
\begin{equation}\label{eq:etaw}
     \max_i\ \zeta_i\,|\mathsf w_i|\ \ge\ (3b_{\rm cut})^{1/2} .
\end{equation}
Note also that $\zeta_i\ne0$ implies $\vartheta_{a(i)}>0$; hence $\zeta_i$ vanishes on
$\supp\rho^{\rm blk}_{a(i)}$.

The role of the two duplicates is the following.  The rows of a template of block $a$ are needed, with
large amplitude, to cancel the oscillating terms produced by the correction of a selected row $i$ with
$a(i)=a$ (Lemma~\ref{lem:cancellation}).  The row $i$ is never one of them, because $a(i)=a$ means
$i\notin F_a$.  But at the same point another selected row, of another class, may be a row of this
template; it then carries a correction itself and has amplitude one, so that it cannot be used.  By
(iii) this does not happen in both duplicates.

The remaining cutoffs are defined as follows.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em]
\item \emph{Amplitudes.}  For a row $i$ of duplicate $\jmath$ of a template pair $G$ let $0\le\tau_i\le1$
be smooth, equal to one near $\supp\zeta_i$ and to zero near $\supp\varkappa_{G,\jmath}$; these sets are
disjoint because $\supp\zeta_i\subset F_{G,\jmath}$.  For the other rows let $\tau_i=1$ near
$\supp\zeta_i$, with support in a small neighbourhood of it.  For a large constant $\Ups$, fixed in
Section~\ref{sec:realization}, the \emph{amplitude} of row $i$ is
\[
     \sigma_i=\bigl(\tau_i+(1-\tau_i)/\Ups\bigr)^{-1}\in[1,\Ups].
\]
Thus $\sigma_i=1$ near the support of\/ $\zeta_i$, where row $i$ is corrected; $\sigma_i=\Ups$ outside
$\supp\tau_i$; and for a row of a template, $\sigma_i=\Ups$ on the support of the weight of its duplicate.
\item \emph{Primary cutoffs.}  For a primary character $j$ of group $g$ consider the closed sets
$\supp\tau_i$ for all pivot and shifted rows $i$ involving $j$, that is, the shifted rows of $j$ and the
pivot rows $e_{gh}^2$, all $h$; and the set $\supp\rho^{\rm grp}_g$.  Let $\omega_j$ be the product of
smooth functions with values in $[0,1]$ vanishing near each of these sets and equal to one outside a
slightly larger neighbourhood.  Wherever $\omega_j\ne0$, all the rows involving $j$ have their original
potentials and the amplitude $\Ups$ on a neighbourhood.
\item \emph{Counting.}  At a point, at most two selected rows are pivot rows, and each pivot occurs in the
shifted rows of at most $\Delta$ characters; each of the at most $d_{\rm row}$ other selected rows
involves at most one character; and the at most two groups with $\rho^{\rm grp}_g\ne0$ contain at most
$2b_{\rm o}\le4\sqn$ characters.  These bounds express that finitely many closed subsets of the compact
space $\mathfrak J$ have empty intersections; they remain true for sufficiently small neighbourhoods of
these sets, and the neighbourhoods in (S1) and (S2) are chosen accordingly.  Hence at most
$2\Delta+d_{\rm row}+4\sqn\le13\sqn$ of the $\omega_j$ differ from one at any point, and every set of
$k_1$ primary characters contains at least $k_1-13\sqn\ge k_0$ with $\omega_j=1$, by
\eqref{eq:spanning-count}.
\end{enumerate}

\smallskip\emph{Step 5: the corrected rows are independent.}  From now on the cutoffs of Steps~2 and~4
are fixed functions on $M$, and $\delta_0>0$ is an arbitrary fixed number.  That $\Gamma_0(x,\theta)$
fails to be onto for some $\theta$ is a closed condition on the first derivatives of the scalar fields at
$x$, with compact witnesses $\theta\in\TT^p$ and unit vectors $\mathsf t$ with
$\sum_i\mathsf t_i\Gamma_i(x,\theta)=0$.  We verify hypothesis~(ii) of Lemma~\ref{lem:generic} for it; the
lemma then gives the lower bound for the singular values in (R1).

Consider the given fields or a limit of them, and a perturbation of the scalar fields which is so small
that the bounds of Steps~2--4 persist, with the constants halved.  For almost every such perturbation the
following holds at every point of the chart core: no relation between the rows $\Gamma_i(x,\theta)$ has
more than $3n$ nonzero coefficients on free rows, for any $\theta$ (Lemma~\ref{lem:long}); and every
formal array as in Lemma~\ref{lem:sampling} which evaluates to zero has rank at most two
(Lemma~\ref{lem:special}).  We show that for such a perturbation $\Gamma_0$ is onto at every point.

Suppose that $\sum_i\mathsf t_i\Gamma_i=0$ at some $(x,\theta)$ with $\mathsf t\ne0$, and put
\[
    \mathsf y_a=\delta_0\sum_{i:\ a(i)=a}\mathsf t_i\,\zeta_i(x)\,\mathbf v_i\in\RR^{\mathsf m},\qquad a=1,2 .
\]
Let $\mathsf H^a_l(\theta)$ be the Hessian of\/ $\mathsf f_l$ at the angles of block $a$, regarded as a
formal array on the pair $(u_l,v_l)$ of block $a$; it is nonzero for every $\theta$
(Section~\ref{ss:inventory}).  Since
$\sum_{i:\,a(i)=a}\mathsf t_i\delta_0\zeta_i\mathsf a_{il}=(\mathsf C_{\rm mix}\mathsf y_a)_l$, the relation
says that the formal array
\[
    \mathsf T=\sum_i\mathsf t_i\,(\text{array of }\alpha_i^2)
        +\sum_{a=1,2}\sum_{l=1}^{26}(\mathsf C_{\rm mix}\mathsf y_a)_l\,\mathsf H^a_l(\theta)
\]
evaluates to zero.  It has at most $3n$ nonzero free diagonal entries and is otherwise supported on the
special positions and on the $2\times2$ blocks of the repair coordinates; so its rank is at most two.
Here it is essential that Lemma~\ref{lem:special} allows arbitrary blocks at the repair coordinates: this
covers all angles at once.  Moreover $\mathsf y_a=0$ if block $a$ is replaced at $x$, by the remark
after \eqref{eq:etaw}.  Hence Lemma~\ref{lem:hessianblocks} applies: at most eight entries of\/
$\mathsf C_{\rm mix}\mathsf y_a$ are nonzero.  On the other hand, if\/ $\mathsf y_a\ne0$ then at most
$\mathsf m-1=13$ of the $26$ entries of\/ $\mathsf C_{\rm mix}\mathsf y_a$ vanish, because any $\mathsf m$
rows of\/ $\mathsf C_{\rm mix}$ are linearly independent; so at least $13$ are nonzero.  Therefore
$\mathsf y_1=\mathsf y_2=0$.

It follows that $\sum_i\mathsf t_i\alpha_i^2=0$.  Thus $x$ lies in the degeneracy set of the perturbed
fields, $\mathsf t$ is a nonzero multiple of the corresponding vector $\mathsf w$ by the bound on the
second eigenvalue, and
\[
     \sum_{i:\ a(i)=a}\mathsf w_i\,\zeta_i\,\mathbf v_i=0\qquad(a=1,2).
\]
Each sum has at most $d_{\rm row}$ nonzero terms, and any $d_{\rm row}$ of the vectors $\mathbf v_i$ are
linearly independent by \eqref{eq:sigmaV}; so $\mathsf w_i\zeta_i=0$ for all $i$.  But if the
perturbation is small, $\lambda_{\min}$ is small at $x$ for the unperturbed fields, so that their first
derivatives at $x$ lie in the neighbourhood of\/ $\mathfrak L$ where \eqref{eq:etaw} holds, and the lowest
eigenvector of the perturbed fields is close to that of the unperturbed ones, up to sign, by the bound on
the second eigenvalue.  Hence $\max_i\zeta_i|\mathsf w_i|\ge(2b_{\rm cut})^{1/2}$ for the perturbed
fields, a contradiction.  This proves (R1).

\smallskip\emph{Step 6: properties of the kernel.}  Lemmas~\ref{lem:inertia}, \ref{lem:complexrank},
\ref{lem:planes} and~\ref{lem:deletion-rows} establish the following for the unrepaired rows after the
omission of any $\mathsf m$ of them: every real unit form annihilating the remaining free squares has
$\lfloor n/8\rfloor$ eigenvalues of each sign; every nonzero complex form annihilating them has rank at
least $\lfloor n/8\rfloor$; on every complex subspace of codimension $\mathsf t\in\{1,2\}$ of the
cotangent space the remaining squares have rank at least $q+1-\Jker$; and the remaining squares together
with any $k_0$ of the tensors $\beta_j^2$ annihilate no nonzero real form.  These are closed conditions
and may be imposed, with margins, before the choices of Steps~4 and~5.

The rows $\Gamma_i$ differ from the unrepaired rows only for the indices with $\zeta_i\ne0$, of which
there are at most $d_{\rm row}<\mathsf m$ at each point.  A form $Q\in W$ annihilates all unrepaired
squares except these, so the first two statements give (R2).  A set of $k_1$ primary characters contains
$k_0$ with $\omega_j=1$ by (S3); by the last statement their $\beta_j^2$ separate the points of $W$, and
the remaining terms of the Gram matrix are positive semidefinite, which gives (R3).  Finally, forms in
$W_u$ are forms on the hyperplane annihilated by $u$, and forms in $W_u\cap W_v$ are forms on a subspace
of codimension two, which annihilate the restrictions of the rows; hence
\[
    \dim W_u\le s_{n-1}-(q+1-\Jker)=n-1+\Jker,\qquad\dim(W_u\cap W_v)\le s_{n-2}-(q+1-\Jker)=\Jker .
\]
The statements in (R5) about $d\Psi$ were arranged in Step~2 and those about the characters in Step~1.
\end{proof}

\section{The design, II: $E$-valued rows and characteristic covectors}\label{sec:pencil}

We keep the rows $\Gamma_0$ and the bundle $W=\ker\Gamma_0$ over $Z=M\times\TT^p$ of
Proposition~\ref{prop:rows}.  The bundle $E$ of \eqref{eq:basedefs} is pulled back from $M$.

\subsection{The $E$-valued rows}\label{ss:Erows}
The final oscillation is built from the periodic vector functions
\begin{equation}\label{eq:profile-v}
\begin{aligned}
    \mathsf v(t)&=\sqrt2\,\bigl(\cos t,\ \sin t,\ \tfrac12\cos2t,\ \tfrac12\sin2t\bigr)^\tr,\\
    \mathsf r(t)&=\mathsf v''(t)=-\sqrt2\,\bigl(\cos t,\ \sin t,\ 2\cos2t,\ 2\sin2t\bigr)^\tr ,
\end{aligned}
\end{equation}
which satisfy
\begin{equation}\label{eq:profile-id}
   \frac1{2\pi}\int_0^{2\pi}\mathsf v'\mathsf v'^{\,\tr}\,dt=\Id_4,\qquad
   |\mathsf r|^2=10,\quad|\mathsf r'|^2=34,\quad\langle\mathsf r,\mathsf r'\rangle=0 .
\end{equation}
For coefficient fields $\cA_j\colon M\to\Hom(\RR^4,E)$, $1\le j\le4n$, put
\begin{equation}\label{eq:RA}
    \mathsf G_j(t)=\cA_j\,\mathsf r(t),\qquad
    R_{\cA}=\sum_{j=1}^{4n}\omega_j\,\mathsf G_j(b_j\cdot\theta)\otimes\beta_j^2\ \colon\ \Sym^2T_xM\to E_x,
    \qquad C_{\cA}=R_{\cA}\big|_W .
\end{equation}
By \eqref{eq:profile-id}, for any $\mathsf z,\mathsf z'\in E$ and any $t$ the variation
\begin{equation}\label{eq:freejets}
    \delta\cA_j=\tfrac1{10}\,\mathsf z\,\mathsf r(t)^\tr+\tfrac1{34}\,\mathsf z'\,\mathsf r'(t)^\tr
\end{equation}
changes $\mathsf G_j(t)$ by $\mathsf z$ and $\mathsf G_j'(t)$ by $\mathsf z'$: the value and the angular
derivative of each coefficient can be prescribed independently at any given angle.

The coefficient fields depend on $x$ only, but $C_{\cA}$ must be onto for every $\theta$.  At a fixed $x$
let $G_0(x)$ be the set of admissible tuples $(\cA_j(x))$.  It is the complement, in a vector space, of a
subset of codimension only $n+1-p$; it is nonempty, but its homology in degree $n-p$ does not vanish
(compare the proof of Lemma~\ref{lem:connectivity}), so that
the existence of a field $x\mapsto\cA(x)\in G_0(x)$ over the $n$-dimensional manifold $M$ does not follow
from obstruction theory applied to $G_0$.  We proceed in three steps.  First, we enlarge the family
\eqref{eq:RA} by adding an arbitrary trigonometric polynomial $\mathsf u$ to $R_{\cA}$; let
$G_1(x)\supset G_0(x)$ be the set of admissible pairs $(\cA,\mathsf u)$.  In the larger family there is an
\emph{explicit} admissible field $\mathsf e(x)=(0,\mathsf u^{\rm e}(x))\in G_1(x)$.  Secondly, the
inclusion $G_0\subset G_1$ is highly connected (Appendix~\ref{app:topology}): its homotopy fibre over any
point, that is, the space of paths in $G_1$ which begin in $G_0$ and end at the given point, is
$n$-connected.  Thirdly, obstruction theory, in the uniform version of the next lemma, therefore gives a
field of such paths ending at $\mathsf e(x)$; their initial points are the desired coefficients.

\begin{lemma}[Uniform sections]\label{lem:section}
Let $Y$ be a Riemannian manifold of dimension $\mathsf d$ which has atlases with the properties of
Proposition~\ref{prop:atlas} whose charts have arbitrarily small diameter, let $\mathfrak K$ be a compact
metric space and $\mathfrak b\colon Y\to\mathfrak K$ a uniformly continuous map.  Let $\mathbb H$ be a
Banach space and $\mathcal O\subset\mathfrak K\times\mathbb H$ an open set all of whose fibres
$\mathcal O_k=\{\mathsf h:(k,\mathsf h)\in\mathcal O\}$ are nonempty and $(\mathsf d-1)$-connected.  Then
there is a uniformly continuous map $\mathsf s\colon Y\to\mathbb H$ such that the closure of\/
$\{(\mathfrak b(y),\mathsf s(y)):y\in Y\}$ is a compact subset of\/ $\mathcal O$.
\end{lemma}
\begin{proof}
Give $\mathfrak K\times\mathbb H$ the maximum of the two distances.  For a continuous map $\mathsf f$ from
a compact space into $\mathbb H$ and $k\in\mathfrak K$ let the \emph{margin} $\mathsf m(k,\mathsf f)$ be
the distance from $\{k\}\times\im\mathsf f$ to the complement of\/ $\mathcal O$, truncated at one.  It is
$1$-Lipschitz in $k$, and it is positive if and only if\/ $\mathsf f$ maps into $\mathcal O_k$.

\emph{Step 1: finite lists of simplices.}  Let $\Delta^j$ be the standard simplex with ordered vertices;
each of its faces of dimension $j-1$ is identified with $\Delta^{j-1}$ by the affine map which preserves
the order of the vertices.  We construct finite sets $\mathfrak L_j$ of continuous maps
$\Delta^j\to\mathbb H$, $0\le j\le\mathsf d$, and numbers
$1\ge\delta_0\ge\delta_1\ge\dots\ge\delta_{\mathsf d}>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item For every $k$ some point of\/ $\mathfrak L_0$ has margin at least $\delta_0$ at $k$.
\item Let $1\le j\le\mathsf d$, and let $\mathsf g\colon\partial\Delta^j\to\mathbb H$ be a map whose
restriction to every face belongs to $\mathfrak L_{j-1}$.  If\/ $\mathsf g$ has margin at least
$\delta_{j-1}/2$ at $k$, then some $\mathsf f\in\mathfrak L_j$ extends $\mathsf g$ and has margin at least
$\delta_j$ at $k$.
\end{enumerate}
For (a), choose for each $k$ a point of\/ $\mathcal O_k$; by the Lipschitz property its margin is at least
half its margin at $k$ on a ball around $k$, and finitely many of these balls cover $\mathfrak K$.  For
(b), assume that $\mathfrak L_{j-1}$ and $\delta_{j-1}$ have been found.  There are finitely many maps
$\mathsf g$ as in (b), and for each of them the set of $k$ with $\mathsf m(k,\mathsf g)\ge\delta_{j-1}/2$
is compact.  For such $k$, $\mathsf g$ is a map of a sphere of dimension $j-1\le\mathsf d-1$ into
$\mathcal O_k$, so it extends to a map $\Delta^j\to\mathcal O_k$, whose margin is at least half its margin
at $k$ on a ball around $k$.  Finitely many balls cover the compact set; the corresponding extensions,
for all $\mathsf g$, form $\mathfrak L_j$, and $\delta_j$ is the smallest of the halved margins and of
$\delta_{j-1}$.

\emph{Step 2: a partition of unity with few nonzero terms.}  Take an atlas as in
Proposition~\ref{prop:atlas} whose enlarged charts $U_i$ are so small that the oscillation of\/
$\mathfrak b$ on each of them is less than $\delta_{\mathsf d}/2$, and a partition of unity $(\chi_i)$
with $\supp\chi_i\subset U_i$ and uniformly bounded derivatives.  The charts are divided into finitely
many classes $c=1,\dots,\mathsf C$, the charts of one class being disjoint; let
$T_c=\sum_{i\in c}\chi_i$, so that $\sum_cT_c=1$.  If\/ $\mathsf C\le\mathsf d+1$ put $\tilde\chi_i=\chi_i$.
Otherwise choose smooth functions $m_c$ with values in $(\tfrac12,2)$ and bounded derivatives, put
$S_c=m_cT_c$, and let $S_{(1)}\ge S_{(2)}\ge\cdots$ be the values $S_c(y)$ in decreasing order.  We claim
that the $m_c$ can be chosen such that
\begin{equation}\label{eq:gapS}
     S_{(1)}-S_{(\mathsf d+2)}\ \ge\ \delta\qquad\text{on }Y
\end{equation}
for some $\delta>0$.  Indeed $S_{(1)}=S_{(\mathsf d+2)}$ is a closed condition on the values of the
functions at a point.  Where it holds, $\mathsf d+2$ of the $S_c$ are equal to
$S_{(1)}\ge1/(2\mathsf C)$, the corresponding $T_c$ are at least $1/(4\mathsf C)$, and so the equality of
these $S_c=m_cT_c$ imposes $\mathsf d+1$ independent conditions on the values of the $m_c$.  Since
$\mathsf d+1>\dim Y$, Lemma~\ref{lem:generic}, whose proof applies to any manifold with such atlases,
gives the functions $m_c$.  Now put
\[
     \tilde\chi_i=\bigl(m_c\chi_i-S_{(\mathsf d+2)}\bigr)_+\quad(i\in c),\qquad
     \mathsf w_i=\tilde\chi_i\Big/\sum_k\tilde\chi_k .
\]
At each point at most one $\chi_i$ of each class is nonzero, and then $m_c\chi_i=S_c$; hence
$\tilde\chi_i\ne0$ for at most $\mathsf d+1$ indices, and $\sum_k\tilde\chi_k\ge\delta$ by
\eqref{eq:gapS}.  The order statistics of Lipschitz functions are Lipschitz.  Consequently
$\mathsf w=(\mathsf w_i)$ is a partition of unity with $\supp\mathsf w_i\subset U_i$ and with at most
$\mathsf d+1$ nonzero terms at each point, and $y\mapsto\mathsf w(y)$ is uniformly Lipschitz for the
$\ell^1$ norm.

\emph{Step 3: the section.}  Let $\mathcal N$ be the nerve of the cover: its vertices are the indices
$i$, in a fixed order, and a finite set $\sigma$ of indices is a simplex if the charts $U_i$,
$i\in\sigma$, have a common point.  For every $y$ the set $\sigma(y)=\{i:\mathsf w_i(y)>0\}$ is a simplex
of dimension at most $\mathsf d$, and the numbers $\mathsf w_i(y)$ are the barycentric coordinates of a
point of it.  For every simplex $\sigma$ of dimension $j\le\mathsf d$ choose a point $y_\sigma$ in the
intersection of its charts, put $k_\sigma=\mathfrak b(y_\sigma)$, and choose, by induction on $j$, a map
$\mathsf f_\sigma\in\mathfrak L_j$ such that
\[
    \mathsf f_\sigma\big|_{\sigma'}=\mathsf f_{\sigma'}\ \text{ for every face }\sigma'\text{ of }\sigma,
    \qquad\mathsf m(k_\sigma,\mathsf f_\sigma)\ge\delta_j .
\]
For $j=0$ this is (a).  For $j\ge1$ the maps of the faces of dimension $j-1$ agree on common faces and
form a map $\mathsf g$ of the boundary.  For such a face $\sigma'$ the points $y_\sigma$ and $y_{\sigma'}$
lie in a common chart, so $k_\sigma$ and $k_{\sigma'}$ are closer than $\delta_{\mathsf d}/2$ and
\[
   \mathsf m(k_\sigma,\mathsf f_{\sigma'})\ \ge\ \delta_{j-1}-\delta_{\mathsf d}/2\ \ge\ \delta_{j-1}/2 .
\]
Hence (b) provides $\mathsf f_\sigma$.  Define
\[
      \mathsf s(y)=\mathsf f_{\sigma(y)}\bigl(\mathsf w(y)\bigr).
\]
Since $y$ and $y_{\sigma(y)}$ lie in a common chart, the margin of\/ $\mathsf f_{\sigma(y)}$ at
$\mathfrak b(y)$ is at least $\delta_{\mathsf d}/2$.  The values of\/ $\mathsf s$ lie in the union
$\mathsf C_0$ of the images of the finitely many maps in the lists, which is compact.  Therefore the
closure of the graph of\/ $(\mathfrak b,\mathsf s)$ is contained in the set of points of\/
$\mathfrak K\times\mathsf C_0$ at distance at least $\delta_{\mathsf d}/2$ from the complement of\/
$\mathcal O$, a compact subset of\/ $\mathcal O$.

It remains to prove the uniform continuity.  Let $y,y'$ be two points,
$\epsilon=\|\mathsf w(y)-\mathsf w(y')\|_1<2$, and let $\bar{\mathsf u}$ be the vector with entries
$\min(\mathsf w_i(y),\mathsf w_i(y'))$ divided by their sum $1-\epsilon/2$.  It is a point of the simplex
$\sigma(y)\cap\sigma(y')$, a common face of\/ $\sigma(y)$ and $\sigma(y')$, and its $\ell^1$ distance from
$\mathsf w(y)$ and from $\mathsf w(y')$ is at most $\epsilon$.  By the compatibility of the maps
$\mathsf f_\sigma$ with faces, $\mathsf f_{\sigma(y)}(\bar{\mathsf u})=\mathsf f_{\sigma(y')}(\bar{\mathsf u})$.
Hence $|\mathsf s(y)-\mathsf s(y')|\le2\varpi(\epsilon)$, where $\varpi$ is a common modulus of
continuity of the finitely many maps in the lists with respect to the $\ell^1$ distance of barycentric
coordinates; and $\epsilon$ is at most a constant times the distance of $y$ and $y'$.
\end{proof}

\begin{proposition}[Surjective $E$-valued rows]\label{prop:Erows}
There are fields $\cA_j\in\Cb(M;\Hom(\RR^4,E))$, $1\le j\le4n$, such that $C_{\cA}\colon W\to E$ is onto
at every point of $Z$, with a uniformly bounded right inverse.
\end{proposition}
\begin{proof}
\emph{Step 1: fixed ambient spaces.}  The bundle $E$ is a subbundle of the trivial bundle with fibre
$\RR^{2n}=\RR\oplus\RR^{2n-1}$, and the orthogonal projection $\Pi_E$ onto it belongs to $\Cb$.  The
polar factor of\/ $T_{\rm bg}$ identifies $T_xM$ isometrically with $V_x=\im T_{\rm bg}\subset\RR^{2n-1}$,
hence $\Sym^2T_xM$ with the space $\Sym^2V_x$ of symmetric matrices supported on $V_x$, a subspace of the
space $\mathbb S$ of all symmetric matrices of size $2n-1$; let $\mathsf P_V$ be the orthogonal projection
of\/ $\mathbb S$ onto $\Sym^2V_x$.  Thus $W_{x,\theta}\subset\mathbb S$, and we write
$\mathsf P_W(x,\theta)$ for the orthogonal projection of\/ $\mathbb S$ onto it and
\[
     \mathsf t_j(x,\theta)=\omega_j(x)\,\beta_j^2\circ\mathsf P_W(x,\theta)\ \in\mathbb S^* .
\]
Let $\mathbb P=\bigoplus_{j=1}^{4n}\Hom(\RR^4,\RR^{2n})$, and for an integer $\mathsf D$, fixed in Step~2,
let $\mathbb U$ be the space of trigonometric polynomials of degree at most $\mathsf D$ on $\TT^p$ with
values in $\Hom(\mathbb S,\RR^{2n})$.  For $\mathsf a\in\mathbb P$ and $\mathsf u\in\mathbb U$ put
\[
    \mathsf C_x(\mathsf a,\mathsf u)(\theta)=\Pi_E\Bigl(\,\sum_{j=1}^{4n}\mathsf a_j\,\mathsf r(b_j\cdot\theta)\otimes\mathsf t_j(x,\theta)
       +\mathsf u(\theta)\,\mathsf P_W(x,\theta)\Bigr)\ \in\Hom(\mathbb S,E_x) .
\]
For $\cA_j=\Pi_E\mathsf a_j$ the restriction of\/ $\mathsf C_x(\mathsf a,0)(\theta)$ to $W_{x,\theta}$ is
$C_{\cA}$.  Let $G_1(x)$ be the set of pairs $(\mathsf a,\mathsf u)\in\Pi_E\mathbb P\oplus\Pi_E\mathbb U$
for which $\mathsf C_x(\mathsf a,\mathsf u)(\theta)$ maps $W_{x,\theta}$ onto $E_x$ for every $\theta$, and
$G_0(x)$ the set of\/ $\mathsf a\in\Pi_E\mathbb P$ with $(\mathsf a,0)\in G_1(x)$.

\emph{Step 2: an explicit point of $G_1$.}  Let $\mathsf F_1(x,\theta)=(\Gamma_0\mathsf P_V)^\tr\colon\RR^q\to\Sym^2V_x$,
which is injective with a lower bound by (R1) and whose image is the orthogonal complement of\/
$W_{x,\theta}$ in $\Sym^2V_x$; let $\mathsf F_0(x)=\mathsf F_1(x,0)$ and, for a field
$\mathsf A\in\Cb$ of linear maps $\RR^q\to\Sym^2V_x$ with $|\mathsf A|\le1$,
\[
     \mathsf F_\tau=(1-\tau)\mathsf F_0+\tau\,\mathsf F_1+\tau(1-\tau)\,\mathsf A(x),\qquad0\le\tau\le1 .
\]
There is $\tau_0>0$ such that $\mathsf F_\tau$ is injective, with half the lower bound of (R1), for
$\tau\le\tau_0$ and for $\tau\ge1-\tau_0$, whatever $\mathsf A$ is.  For $\tau_0\le\tau\le1-\tau_0$ the
values of\/ $\mathsf A$ move $\mathsf F_\tau$ in all directions, and a loss of rank of a linear map from
$\RR^q$ to a space of dimension $q+2n$ has codimension $2n+1>n+p+1$; so Lemma~\ref{lem:generic}, with
$(\theta,\tau)$ as compact parameters, gives a field $\mathsf A$ for which all $\mathsf F_\tau$ are
injective with a uniform lower bound.  Let $\mathsf G_\tau=\mathsf F_\tau^\tr\mathsf F_\tau$ and
\[
    \mathsf P_\tau=\mathsf P_V-\mathsf F_\tau\mathsf G_\tau^{-1}\mathsf F_\tau^\tr ,
\]
the orthogonal projection of\/ $\mathbb S$ onto the orthogonal complement of\/ $\im\mathsf F_\tau$ in
$\Sym^2V_x$, a space of dimension $2n$.  Thus $\mathsf P_1=\mathsf P_W(x,\theta)$, and
$\mathsf P_0=\mathsf P_W(x,0)$ is the projection onto $W_{00}(x)=W_{x,0}$, which does not depend on
$\theta$.  Choose an integer $\mathsf N$ with $\sup\|\partial_\tau\mathsf P_\tau\|<\mathsf N/2$.  Then
$\|\mathsf P_{(j+1)/\mathsf N}-\mathsf P_{j/\mathsf N}\|<\tfrac12$, so $\mathsf P_{j/\mathsf N}$ maps
$\im\mathsf P_{(j+1)/\mathsf N}$ isomorphically onto $\im\mathsf P_{j/\mathsf N}$, decreasing norms at most
by the factor $\tfrac12$.  The rows of\/ $\Gamma_0$ are trigonometric polynomials in $\theta$, hence so are
$\mathsf F_\tau$, $\mathsf G_\tau$, $\det\mathsf G_\tau$ and
\[
    \mathsf R_j=(\det\mathsf G_{j/\mathsf N})\,\mathsf P_{j/\mathsf N}
       =(\det\mathsf G_{j/\mathsf N})\,\mathsf P_V-\mathsf F_{j/\mathsf N}\operatorname{adj}(\mathsf G_{j/\mathsf N})\,\mathsf F_{j/\mathsf N}^\tr ,
\]
with coefficients in $\Cb$ and of a degree which does not depend on $x$.  The product
$\mathsf R_0\mathsf R_1\cdots\mathsf R_{\mathsf N-1}$ maps $W_{x,\theta}$ isomorphically onto $W_{00}(x)$,
with a uniform lower bound.  Finally a generic field $\mathsf L\in\Cb$ of linear maps
$W_{00}(x)\to E_x$ is onto with a lower bound, because a loss of rank of a map from a space of dimension
$2n$ to one of dimension $n$ has codimension $n+1>n$ (Lemma~\ref{lem:generic}).  Put
\[
     \mathsf u^{\rm e}(x,\theta)=\mathsf L(x)\,\mathsf P_0\,\mathsf R_0\mathsf R_1\cdots\mathsf R_{\mathsf N-1},
\]
and let $\mathsf D$ be its degree.  Then $\mathsf u^{\rm e}(x,\cdot)\in\Pi_E\mathbb U$, its coefficients
belong to $\Cb$, and $\mathsf u^{\rm e}(x,\theta)$ maps $W_{x,\theta}$ onto $E_x$ with a uniform lower
bound: $\mathsf e(x)=(0,\mathsf u^{\rm e}(x,\cdot))\in G_1(x)$.

\emph{Step 3: the data and their limits.}  Everything that enters the definition of $G_0(x)$, $G_1(x)$
and $\mathsf e(x)$ is contained in
\[
    \mathfrak b(x)=\bigl(\Pi_{E_x},\ \mathsf P_W(x,\cdot),\ (\mathsf t_j(x,\cdot))_{j\le4n},\ \mathsf u^{\rm e}(x,\cdot)\bigr),
\]
a point of the Banach space of tuples of a matrix, of\/ $C^1$ functions on $\TT^p$ with values in
$\operatorname{End}\mathbb S$ and in $\mathbb S^*$, and of an element of\/ $\mathbb U$.  The derivatives
of these functions with respect to $x$ and $\theta$ are bounded.  Hence $\mathfrak b$ is uniformly
continuous on $M$, and by the Arzel\`a--Ascoli theorem the closure $\mathfrak K$ of\/ $\mathfrak b(M)$ is
compact.  For $k=(\Pi,\mathsf P,(\mathsf t_j),\mathsf u^{\rm e})\in\mathfrak K$ we define
$\mathsf C_k(\mathsf a,\mathsf u)$, $G_0(k)$, $G_1(k)$ and $\mathsf e(k)$ by the formulas above, with
$E_k=\im\Pi$ and $W_k(\theta)=\im\mathsf P(\theta)$ in place of $E_x$ and $W_{x,\theta}$.  A point $k$ of\/
$\mathfrak K$ which is not in $\mathfrak b(M)$ does not come from a point of $M$, but it is a limit of
such data and inherits every property which is expressed by a bound: $\mathsf P$ and the $\mathsf t_j$
are smooth in $\theta$, since all their derivatives with respect to $\theta$ are bounded on $M$; $\Pi$ and
$\mathsf P(\theta)$ are orthogonal projections of ranks $n$ and $2n$; any $k_1$ of the forms $\mathsf t_j(\theta)$ span
$W_k(\theta)^*$, by the Gram bound in (R3); and $\mathsf e(k)\in G_1(k)$.  These are the hypotheses
of Appendix~\ref{app:topology}, so by Lemma~\ref{lem:connectivity} the homotopy fibre of the inclusion
$G_0(k)\to G_1(k)$ over $\mathsf e(k)$ is nonempty and $n$-connected, for every $k\in\mathfrak K$.

\emph{Step 4: the space of paths.}  Let $\mathbb H$ be the Banach space of continuous paths
\[
     \mathsf h=(\mathsf h_P,\mathsf h_U)\colon[0,1]\to\mathbb P\oplus\mathbb U,\qquad
     \mathsf h_P(1)=0,\quad\mathsf h_U(0)=\mathsf h_U(1)=0 ,
\]
with the supremum norm, and let $\mathcal O\subset\mathfrak K\times\mathbb H$ be the set of pairs
$(k,\mathsf h)$ such that
\begin{equation}\label{eq:pathcond}
    \mathsf C_k\bigl(\mathsf h_P(\tau),\ \tau\,\mathsf u^{\rm e}+\mathsf h_U(\tau)\bigr)(\theta)\ \text{ maps }
    W_k(\theta)\text{ onto }E_k\quad\text{for all }(\tau,\theta)\in[0,1]\times\TT^p .
\end{equation}
The map in \eqref{eq:pathcond}, composed with $\mathsf P(\theta)$, depends continuously on
$(k,\mathsf h,\tau,\theta)$; that its rank is $n$ is an open condition; and $[0,1]\times\TT^p$ is compact.
Hence $\mathcal O$ is open.  To describe the fibre $\mathcal O_k$, note that \eqref{eq:pathcond} depends
only on $\Pi\mathsf h=(\Pi\mathsf h_P,\Pi\mathsf h_U)$, and that it says that
\[
     \gamma(\tau)=\bigl(\Pi\mathsf h_P(\tau),\ \tau\,\mathsf u^{\rm e}+\Pi\mathsf h_U(\tau)\bigr),\qquad0\le\tau\le1,
\]
is a path in $G_1(k)$.  By the conditions at the end points, $\gamma(1)=\mathsf e(k)$ and
$\gamma(0)=(\Pi\mathsf h_P(0),0)$, which belongs to $G_0(k)$ when it belongs to $G_1(k)$.  Conversely
every path in $G_1(k)$ from a point of $G_0(k)$ to $\mathsf e(k)$ is of this form, for a unique
$\Pi\mathsf h$.  The space of these paths is, by definition, the homotopy fibre of $G_0(k)\to G_1(k)$ over
$\mathsf e(k)$.  Therefore
\[
    \mathcal O_k\ \cong\ \bigl(\text{homotopy fibre of }G_0(k)\to G_1(k)\text{ over }\mathsf e(k)\bigr)\times(1-\Pi)\mathbb H ,
\]
and since the second factor is a Banach space, $\mathcal O_k$ is nonempty and $n$-connected by Step~3.

\emph{Step 5: the section.}  Apply Lemma~\ref{lem:section} with $Y=M$, $\mathsf d=n$ and the map
$\mathfrak b$.  It gives a uniformly continuous map $\mathsf s\colon M\to\mathbb H$ such that the closure
of the graph of\/ $(\mathfrak b,\mathsf s)$ is a compact subset of\/ $\mathcal O$.  Let
$\mathsf a(x)=\mathsf s(x)_P(0)\in\mathbb P$, the initial point of the first component of the path
$\mathsf s(x)$.  At $\tau=0$ the condition \eqref{eq:pathcond} says that
$\mathsf C_x(\mathsf a(x),0)(\theta)$ maps $W_{x,\theta}$ onto $E_x$ for every $\theta$.  The smallest
singular value of the map in \eqref{eq:pathcond} at $\tau=0$ is a positive continuous function on
$\mathcal O\times\TT^p$, hence bounded below on the product of the closure of the graph with $\TT^p$; this
gives a positive lower bound on $M\times\TT^p$.  The field $\mathsf a$ is bounded and uniformly continuous.
Smoothing it at a small fixed scale in the charts gives a field $\tilde{\mathsf a}\in\Cb$ with
$\sup|\tilde{\mathsf a}-\mathsf a|$ as small as we wish; since $\mathsf C_x(\mathsf a,0)$ is linear in
$\mathsf a$ with bounded coefficients, the lower bound persists.  The fields
$\cA_j=\Pi_E\tilde{\mathsf a}_j\in\Cb$ have the required property.
\end{proof}

Let $\mathsf t_j=\omega_j\beta_j^2|_W\in W^*$.  By (R3) the Gram operator
$\sum_j\mathsf t_j^*\mathsf t_j$ on $W$ is invertible, so by \eqref{eq:freejets} every linear map
$W\to E$ is the variation of $C_{\cA}$ under a suitable variation of the $\cA_j$; this does not require
dividing by a cutoff.  The complete design
\[
     \cB=(\Gamma_0,R_{\cA})\colon\Sym^2T_xM\to\RR^q\oplus E_x
\]
is onto with a bounded right inverse: lift the first component by $\Gamma_0^\dagger$ and the rest by
$C_{\cA}^\dagger$ into $W$.  Its kernel
\[
     K=\ker\cB=\ker C_{\cA}\subset W
\]
is a bundle of rank $n$ over $Z$, the stress bundle of the design.  The number
\[
     \mathsf q_j(x)=\|\cA_j(x)\|^2_{\rm HS}
\]
is the mean square velocity of the $j$-th component of the final oscillation; it enters the metric
through $h_{\rm osc}$.

\subsection{Characteristic data of the design}\label{ss:designdata}
In the immersion the angle is $\theta=\Psi(x)/s$, and in coordinates rescaled by $s$ the derivative of a
function $\mathsf F(x,\theta)$ is, to leading order, its derivative along the torus,
\begin{equation}\label{eq:fastderiv}
     \cD^{\rm t}_v\mathsf F=\sum_{\alpha=1}^p d\Psi_\alpha(v)\,\partial_{\theta_\alpha}\mathsf F .
\end{equation}
Accordingly, \emph{characteristic data of the design} at a point $(x,\theta)\in Z$ are defined as in
Section~\ref{sec:linearization} with $\cB$ in place of $B$ and $\cD^{\rm t}$ in place of\/ $\nabla$: the
reduced symbol is $\sM(\xi)\upsilon=(Q\mapsto Q(\xi,\upsilon))$ on $K$, and for a covector $\xi$ of corank
two, a basis $Q_1,Q_2$ of the left kernel and $\upsilon$ in the complexified right kernel,
\begin{equation}\label{eq:designXf}
    X_i=Q_i\upsilon,\qquad \cB^\tr e_\upsilon=\xi\odot\upsilon,\qquad
    f_i(v)=\bigl\langle e_\upsilon,(\cD^{\rm t}_v\cB)\,Q_i\bigr\rangle .
\end{equation}
The derivative $\cD^{\rm t}\cB$ involves the Hessian terms of the rows $\Gamma_i$ and the functions
$\mathsf G_j$.  The \emph{normal speed} of the datum is $|A_\infty e_\upsilon|$, where
\begin{equation}\label{eq:Ainf}
     A_\infty=\operatorname{diag}(\tau_1,\dots,\tau_q)\oplus\Id_E
\end{equation}
is the limit, as $\Ups\to\infty$, of the map from normal coefficients to normal vectors of the reference
immersion (Section~\ref{ss:threshold}).  In this part the coordinates of a patch, called $\theta$ in
Definition~\ref{def:hyp}, are denoted by $\mathsf y$.

Many genericity statements below concern the position of $K$ in the Grassmannian of $n$-planes of $W$,
while the other data, the \emph{background}, vary with the point of $Z$.  The following lemma is the tool
for passing from a count at a fixed background to a choice valid at all points.

\begin{lemma}[Selection over a varying background]\label{lem:paramsel}
Let\/ $\mathfrak D$ be a finite dimensional real semialgebraic family of backgrounds, each with a
Grassmannian $\Gr_{\mathfrak d}$ of real dimension $\mathsf D$, and let a semialgebraic family of \emph{bad}
subsets of the complexified Grassmannians be given, of complex codimension at least $c_\ast$ for every
$\mathfrak d\in\mathfrak D$.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the real bad points in $\Gr_{\mathfrak d}$ form a set of real dimension at most $\mathsf D-c_\ast$;
\item if\/ $\mathsf Y$ is a compact manifold with boundary of dimension less than $c_\ast$,
$\mathfrak d\colon\mathsf Y\to\mathfrak D$ is smooth, and $K_{\mathsf h}(y)\in\Gr_{\mathfrak d(y)}$ is a
smooth family depending on a parameter $\mathsf h$ in a ball of a Euclidean space, such that
$\mathsf h\mapsto K_{\mathsf h}(y)$ is a submersion for every $y$, then the parameters $\mathsf h$ for
which $K_{\mathsf h}(y)$ is bad for some $y\in\mathsf Y$ form a set of measure zero.
\end{enumerate}
\end{lemma}
\begin{proof}
Stratify the semialgebraic set of bad pairs $(\mathfrak d,K)$ and its projection to $\mathfrak D$ so that
the projection has constant rank on each stratum.  The bound (i) holds on the nonsingular real points of
each complex component, by complexifying tangent spaces, and then in general by induction on the
dimension, applied to singular loci and to intersections of conjugate components.  Each stratum has
locally a smooth parametrization $(\mathfrak d,\psi(\mathfrak d,\mathsf v))$ with at most
$\mathsf D-c_\ast$ fibre variables $\mathsf v$; extend it to a neighbourhood of the stratum of the base
by a local retraction.  Substituting $\mathfrak d=\mathfrak d(y)$ gives, on an open set of\/ $\mathsf Y$,
a smooth family which contains the bad points, even where the preimage of the stratum is singular.
Since $\mathsf h\mapsto K_{\mathsf h}(y)$ is a submersion, the bad parameters are contained in countably
many smooth images of manifolds of dimension at most
$\dim\mathsf h+\dim\mathsf Y-c_\ast<\dim\mathsf h$, hence have measure zero.

In the applications one of the background variables is the matrix $d\Psi_x$, whose rank is $p$ or $p-1$
by (R5).  Its image is described in the charts of the Grassmannian given by the nonvanishing minors, and
clearing denominators gives semialgebraic conditions on the entries of the matrix itself; thus no smooth
choice of a frame is needed where the rank changes.  The bundle $W$ has a smooth projection by (R1).
\end{proof}

\subsection{Characteristic patches of both signs}
\begin{proposition}[Signed characteristic patches]\label{prop:signed}
After a perturbation of the fields $\cA_j$ of Proposition~\ref{prop:Erows} which is small in $\Cb$ and
leaves $\Gamma_0$, $W$ and $E$ unchanged, the following holds.  There are a finite set $\mathfrak R$ of
positive quadratic irrationals, a constant $\Lambda_0$, an integer $\mathsf N_{\rm p}$ and a radius
$\delta_{\rm p}>0$ such that every ball of radius $\delta_{\rm p}$ in $Z$, in the coordinates of the
atlas, carries at most $\mathsf N_{\rm p}$ \emph{model patches}: each consists of a number
$\rho\in\mathfrak R$, a box $\Theta\subset\RR^{n-6}$ and smooth maps $u,Q_1,Q_2,\upsilon,\sZ$ on the product
of the ball with $\Theta$, such that for $r\in[1,2]$ the tuples $(ru;Q_1,Q_2;\upsilon;r\sZ)$ are
characteristic data of the design with ladder ratio $\rho$ and
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the margins of\/ \textup{(H3a)}, with the normal speed $|A_\infty e_\upsilon|$, and conditions
\textup{(H3b)} and \textup{(H3c)} hold with the constant $\Lambda_0$;
\item for every point $(x,\theta)$ of the ball and every unit stress $Q\in K_{x,\theta}$ one of the patches
satisfies $Q(u,u)\ge\Lambda_0^{-1}$ on its box.
\end{enumerate}
The maps have bounded derivatives of every order.  The patches depend smoothly on the values of\/ $\cB$
and $\cD^{\rm t}\cB$, and \textup{(i)}, \textup{(ii)} persist with $2\Lambda_0$ when these are changed by
less than a fixed positive amount in the supremum norm.
\end{proposition}
\begin{proof}
The construction at one point of $Z$ and one unit stress is carried out in
Appendix~\ref{app:char}; we describe how its steps combine.

\emph{One chart.}  Let $\mathsf Y=D\times\TT^p$ for a closed core $D$ of a chart of $M$, and consider the
perturbations $\cA_j+\zeta\,\Pi_E\mathsf H_j$ with constant matrices $\mathsf H_j$ and a cutoff $\zeta$
equal to one near $D$.  By Lemma~\ref{lem:jets} they move $K$ submersively in the Grassmannian of\/ $W$
at every point of\/ $\mathsf Y$.  Proposition~\ref{prop:exceptional}, which rests on
Lemma~\ref{lem:paramsel}, shows that for almost every such perturbation the pencil
$\xi\mapsto\sM(\xi)$ is free of a list of degeneracies at all points of\/ $\mathsf Y$, outside a set of
complex directions of small dimension.  Lemma~\ref{lem:highcorank} then provides, for every unit stress
$Q$, real covectors of corank at least $96$ in a subspace on which $Q$ is positive definite;
Lemma~\ref{lem:signedtuples} refines them to $\Ngrp=\lfloor n/1632\rfloor$ covectors of corank exactly
$96$ with independent normal data; and Lemma~\ref{lem:continued} shows that for almost every perturbation,
at every point of\/ $\mathsf Y$ and for every unit stress, at least one of these covectors satisfies a
nondegeneracy condition on the transport covectors.  Proposition~\ref{prop:localpatch} finally perturbs
such a covector to a family of covectors of corank two forming a model patch with $Q(u,u)>0$; the normal
speed is bounded below because $A_\infty$ is the identity on $E$ and the $E$-components of the normal data
are independent.

\emph{Finiteness and uniformity.}  All conditions defining a model patch and the inequality $Q(u,u)>0$ are
strict inequalities on compact sets.  A patch constructed at one point and one stress therefore serves
for all nearby points and stresses, nearby stress spaces being identified by the polar factor of the
orthogonal projection, and for all nearby values of the fields.  The unit stress bundle over
$\mathsf Y$ is compact, so finitely many patches suffice on $\mathsf Y$, with common margins, and with a
quadratic irrational fixed in each.  To pass from one chart to all of $M$ we use the scheme of
Lemma~\ref{lem:generic}: the restrictions of the fields to the charts, including their full dependence on
$\theta$, form a precompact family, on whose closure the bounds of Propositions~\ref{prop:rows}
and~\ref{prop:Erows} persist; for each limit the construction above gives a perturbation and finitely
many patches, which work on a neighbourhood of the limit; a finite subcover bounds the number of patches
and the set $\mathfrak R$ and gives common margins; and the classes of charts are treated one after the
other, each time with perturbations small enough to preserve the patches already constructed.  The
exceptional sets of directions of Proposition~\ref{prop:exceptional} are needed only during the
construction on a chart and play no role afterwards.  A Lebesgue number of the resulting cover of $Z$
gives $\delta_{\rm p}$.
\end{proof}

\begin{remark}\label{rem:graph}
In Section~\ref{sec:realization} the patches are used along the graph $x\mapsto(x,\Psi(x)/s)$ in charts of
$M$ rescaled by $s$.  In these coordinates the angle has differential $d\Psi$, which is bounded, so the
graph over a rescaled chart of diameter less than $\delta_{\rm p}/(2+2\|d\Psi\|_\infty)$ lies in one ball
of radius $\delta_{\rm p}$.  Restricting the model patches of that ball to the graph gives at most
$\mathsf N_{\rm p}$ families on the chart, as required in \textup{(H1)}.
\end{remark}

\section{Realization of the design and proof of the main theorem}\label{sec:realization}

The design $\cB$ of Sections~\ref{sec:rows}--\ref{sec:pencil} is now realized as the normalized second
fundamental form of an immersion whose metric is close to $h$.  The immersion is obtained from the base
map $(u,Z_\iota)$ of Proposition~\ref{prop:basefill} by $m_\ast-1$ generations of corrugations, which
install the rows $(d\phi_i)^2$, and one final oscillation along $\TT^p$, which installs the Hessian terms
of\/ $\Gamma_0$ and the rows $R_{\cA}$.

\subsection{Coupling of the stencil potentials}\label{ss:coupling}
Let $\Phi^0=(\phi_i^0)_{i\le q}$ be the corrugation potentials of Proposition~\ref{prop:rows}.  For a
class $\nu$ and a vector $\Phi$ of functions put
\[
    \mathcal C_\nu(\Phi)=\sum_{A:\ \operatorname{cl}(A)=\nu}\chi_A\,\Phi_{i_A},
\]
and let $\mathsf L_{\rm cp}\Phi$ be the vector whose entry at the stencil row \eqref{eq:stencil} of class
$\nu$ with parameter $\tau$ is $\tau^2\mathcal C_\nu(\Phi)$, for every block, duplicate and repair
character, and whose other entries vanish.  For a small \emph{coupling constant} $\ecp>0$ the
\emph{coupled potentials} are
\begin{equation}\label{eq:coupled}
     \Phi=(\Id-\ecp\mathsf L_{\rm cp})^{-1}\Phi^0,\qquad\text{that is,}\qquad \Phi=\Phi^0+\ecp\,\mathsf L_{\rm cp}\Phi .
\end{equation}
The system is linear, also when a selected row $i_A$ is itself a stencil row.  For
$\ecp\|\mathsf L_{\rm cp}\|<\tfrac12$ it has a unique solution with $\Phi-\Phi^0=O(\ecp)$ in every
$C_b^j$.  The primary characters and the repair characters are not affected.  We fix $\ecp$ so small that
the rows built from the coupled potentials still satisfy (R1)--(R5) and carry the patches of
Proposition~\ref{prop:signed}; this is possible by the stability statements in those propositions, since
finitely many derivatives are involved.  From now on $\phi_i$ denotes the coupled potentials.  By
\eqref{eq:plateau}, on a neighbourhood of\/ $\supp\zeta_A$ we have $\chi_A=1$ and all other selectors of the
same class vanish, so there
\begin{equation}\label{eq:localcoupling}
     \mathcal C_{\operatorname{cl}(A)}(\Phi)=\phi_{i_A},\qquad d\,\mathcal C_{\operatorname{cl}(A)}(\Phi)=d\phi_{i_A}.
\end{equation}

\subsection{The stages, the final oscillation and the mean metric increment}\label{ss:stages}
\emph{Stages.}  Let $m_\ast=\lceil\log_2(q+1)\rceil+1$.  The normal bundle of the base map is framed by
$\cN_0$ with $q+1$ ordered \emph{axes}, the $q$ coordinate axes of\/ $\RR^q$ followed by the line
$\underline\RR\subset E$, together with $E_0$.  At stage $j$, $1\le j\le m_\ast-1$, the axes which are
still unused are divided into a first and a second half, the middle one being left out if their number is
odd, and the $k$-th axis of the first half is paired with the $k$-th of the second.  Let $I_j$ be the set
of first members and write $\nu(i)=j$ for $i\in I_j$.  In each pair a corrugation is added, after which
its first axis carries a row and its second axis is unused again.  The number of unused axes is thus
halved at each stage; after stage $m_\ast-1$ exactly one is left, and all $q$ rows have been installed.
The last axis together with $E_0$ spans a copy of $E$ on which the final oscillation takes place.

For ratios $0<\kappa_j<1$, $1\le j\le m_\ast$, and a first radius $r_0>0$, put
\begin{equation}\label{eq:scales}
    \mu_j=\prod_{l\le j}\kappa_l,\qquad r_j=r_0\,\mu_j,\qquad s=r_{m_\ast},\qquad\mu=\mu_{m_\ast}.
\end{equation}
The corrugations of stage $j$ have wavelength $r_j$ and slope $\mu_j$, so that the second fundamental
form created at every stage has the same size $\mu_j/r_j=1/r_0$; accordingly the second fundamental form
is always normalized by multiplication with $r_0$.

\emph{The final oscillation.}  Let $\omega_{ilb}$, $b=1,2,3$, denote the repair characters
$u_l,v_l,u_l+v_l$ of block $a(i)$ and $\beta_{ilb}$ their covectors.  In the frame $\RR^q\oplus E$
transported through the stages, define for $(x,\theta)\in Z$
\begin{equation}\label{eq:U}
   U_i=\delta_0\,\zeta_i\sum_{l=1}^{26}\mathsf a_{il}\sum_{b=1}^3\cos\omega_{ilb}(\theta)\quad(1\le i\le q),
   \qquad U_E=\sum_{j=1}^{4n}\omega_j\,\cA_j(x)\,\mathsf v(b_j\cdot\theta),
\end{equation}
and $U=(U_1,\dots,U_q,U_E)$.  With $\cD^{\rm t}$ as in \eqref{eq:fastderiv}, the second derivative
$(\cD^{\rm t})^2U_i$ is the Hessian term of the row \eqref{eq:rows}, and
$(\cD^{\rm t})^2U_E=R_{\cA}$ by \eqref{eq:profile-v} and \eqref{eq:RA}.  Let
\[
     (B_{\rm old})_i=\sigma_i\,(d\phi_i)^2\quad(1\le i\le q),\qquad(B_{\rm old})_E=0,
\]
be the model of the second fundamental form before the final stage, and let
$A_\Ups=\operatorname{diag}(\sigma_1^{-1},\dots,\sigma_q^{-1})\oplus\Id_E$.  Since $\sigma_i=1$ on the
support of $U_i$,
\begin{equation}\label{eq:designrealized}
     A_\Ups\bigl(B_{\rm old}+(\cD^{\rm t})^2U\bigr)=\cB .
\end{equation}

\emph{The mean metric increment.}  Define
\begin{equation}\label{eq:hosc}
   h_{\rm osc}=\sum_{i=1}^q\mu_{\nu(i)}^2\,\sigma_i^2\,(d\phi_i)^2
      +\mu^2\sum_{j=1}^{4n}\omega_j^2\,\mathsf q_j\,\beta_j^2
      +\tfrac12\,\mu^2\delta_0^2\sum_{i=1}^q\zeta_i^2\sum_{l=1}^{26}\mathsf a_{il}^2\sum_{b=1}^3\beta_{ilb}^2 .
\end{equation}
The three sums are the mean contributions to the metric of the corrugations, of $U_E$ and of the $U_i$.
All coefficients are fixed functions in $\Cb$; they do not depend on $u$ or on $r_0$.

\begin{lemma}[Cancellation of the oscillating terms]\label{lem:cancellation}
Let $[\,\cdot\,]_0$ denote the mean over $\TT^p$ and write $\langle B_{\rm old},f\rangle=\sum_i(B_{\rm old})_if_i$.
There are trigonometric polynomials $d_N$, with values in $\RR^q$, and $\mathsf c$, with values in
covectors, whose coefficients are in $\Cb$ and are bounded independently of\/ $\Ups$, such that
\begin{equation}\label{eq:return}
\begin{aligned}
   &-2\bigl\langle B_{\rm old},\,U+d_N/\Ups\bigr\rangle+2\,\sym\cD^{\rm t}\mathsf c
     +\cD^{\rm t}(U+d_N/\Ups)\odot\cD^{\rm t}(U+d_N/\Ups)\\
   &\qquad=\ \mu^{-2}\,h_{\rm osc}^{\rm fin}+\Ups^{-2}\,\cD^{\rm t}d_N\odot\cD^{\rm t}d_N ,
\end{aligned}
\end{equation}
where $h_{\rm osc}^{\rm fin}$ is the sum of the last two terms of \eqref{eq:hosc}.  The $i$-th component
of $d_N$ is supported where $\sigma_i=\Ups$.
\end{lemma}
\begin{proof}
\emph{The mean.}  Since $[\mathsf v'\mathsf v'^{\,\tr}]_0=\Id_4$, the mean of
$|\cA_j\mathsf v'(b_j\cdot\theta)|^2$ is $\mathsf q_j$.  Products of the terms of two different primary
characters have zero mean, because any two of the $b_j$ are linearly independent, so that
$m\,b_j\pm m'b_{j'}\ne0$ for $m,m'\in\{1,2\}$; different repair characters on one axis differ, up to sign,
in their coordinate supports; and different axes are orthogonal.  Hence
$[\cD^{\rm t}U\odot\cD^{\rm t}U]_0=\mu^{-2}h_{\rm osc}^{\rm fin}$.  Also
$[\langle B_{\rm old},U\rangle]_0=0$, because $B_{\rm old}$ does not depend on $\theta$ and $U$ has mean
zero.

\emph{The oscillating part.}  Expand
\[
   \cD^{\rm t}U\odot\cD^{\rm t}U-2\langle B_{\rm old},U\rangle-\mu^{-2}h_{\rm osc}^{\rm fin}
     =\sum_{\kappa\ne0}\Theta_\kappa\,e^{i\kappa\cdot\theta},\qquad\kappa\in\ZZ^p .
\]
We claim that each coefficient can be written as
\begin{equation}\label{eq:Tkappa}
    \Theta_\kappa=\sum_{a=1}^q\mathsf D_{a,\kappa}\,(d\phi_a)^2+k_\kappa\odot\ell_\kappa,\qquad k_\kappa=d(\kappa\cdot\Psi),
\end{equation}
with coefficients in $\Cb$ independent of\/ $\Ups$, each $\mathsf D_{a,\kappa}$ being supported where
$\sigma_a=\Ups$.  The decomposition is made for the formal characters, before their covectors are
substituted, so that it involves no division by $k_\kappa$ and remains valid where $k_\kappa$ vanishes.
A product of two terms with the same character, or with proportional covectors, has a coefficient which
is a multiple of $k_\kappa\odot c$ and needs no rows.  There remain three kinds of terms.

(1) A product of the terms of two different primary characters $j,j'$, in groups $g,h$, has a coefficient
proportional to $\omega_j\omega_{j'}\,\beta_j\odot\beta_{j'}$ and a frequency
$\kappa=m_1b_j+m_2b_{j'}$ with $m_1m_2\ne0$.  By the first identity of Section~\ref{ss:inventory}, with the
pivot $e_{gh}$, it is a combination of the three pairing rows modulo $k_\kappa\odot c$; the shifts avoid
the hyperplanes $m_1c+m_2c'=0$.  By (S2), where $\omega_j\omega_{j'}\ne0$ the three rows have their
original potentials and the amplitude $\Ups$.

(2) A product of two different repair characters in $U_i^2$ has a coefficient supported in
$\supp\zeta_i\subset D_G$, where $G$ is the pair of cells of these two characters in block $a(i)$.  Split the coefficient by
the weights $\varkappa_{G,1},\varkappa_{G,2}$ and use on the support of $\varkappa_{G,\jmath}$ the three
rows of duplicate $\jmath$; there they have amplitude $\Ups$ by (S1), their potentials are not replaced,
because $\supp\varkappa_{G,\jmath}$ avoids $\supp\rho^{\rm blk}_{a(i)}$, and the coupling does not affect
cells.

(3) The term $-2\sigma_i(d\phi_i)^2U_i$, in which $\sigma_i=1$, consists of multiples of\/
$(d\phi_i)^2\cos\gamma$ for the repair characters $\gamma$ of block $a(i)$.  Split its coefficient by
$\zeta_i=\sum_{i_A=i}\zeta_A$ and, for each $A$, by the weights of the pair $G$ of stencils of block
$a(i)$, class $\operatorname{cl}(A)$ and character $\gamma$.  On the support of\/ $\zeta_A\varkappa_{G,\jmath}$ the five
rows of duplicate $\jmath$ of $G$ are not replaced and have amplitude $\Ups$, and by
\eqref{eq:localcoupling} their differentials are
\[
     d\mathsf B+\tau\,d\mathsf D+\ecp\,\tau^2\,d\phi_i+\tau^3\,d\gamma,\qquad\tau=0,\dots,4 .
\]
By \eqref{eq:fourthdiff}, $(d\phi_i)^2$ equals $\ecp^{-2}$ times a combination of their squares, modulo
$d\gamma\odot c$, and $d\gamma$ is the covector of the frequency concerned.

In each case the coefficients are obtained by dividing by determinants of the shifts or by $\ecp^2$, which
are fixed.  This proves \eqref{eq:Tkappa}.  Choose the coefficients for $\kappa$ and $-\kappa$ complex
conjugate, with $\ell_{-\kappa}=-\overline{\ell_\kappa}$, and put
\[
     (d_N)_a=\tfrac12\sum_{\kappa\ne0}\mathsf D_{a,\kappa}\,e^{i\kappa\cdot\theta},\qquad
     \mathsf c=-\frac1{2i}\sum_{\kappa\ne0}\ell_\kappa\,e^{i\kappa\cdot\theta}.
\]
Then $2\sym\cD^{\rm t}\mathsf c=-\sum_\kappa k_\kappa\odot\ell_\kappa e^{i\kappa\cdot\theta}$ and
$-2\langle B_{\rm old},d_N/\Ups\rangle=-\sum_{\kappa}\sum_a\mathsf D_{a,\kappa}(d\phi_a)^2e^{i\kappa\cdot\theta}$,
because $\sigma_a=\Ups$ on the support of\/ $\mathsf D_{a,\kappa}$.  Finally
$\cD^{\rm t}U\odot\cD^{\rm t}d_N=0$: on each axis $U_i$ and $(d_N)_i$ have disjoint supports in $x$,
different axes are orthogonal, and $d_N$ has no component in $E$.  Adding up gives \eqref{eq:return}.
\end{proof}

\subsection{The corrugation stages}\label{ss:corrug}
Let $P^{(0)}=(u,Z_\iota)$ with the normal frame $\mathsf E^{(0)}=\cN_0$.  At stage $j\le m_\ast-1$, with
$\mathsf e_i,\mathsf e_{\mathsf p(i)}$ the frame vectors of the pair of axes assigned to $i\in I_j$, put
\begin{equation}\label{eq:stagej}
   P^{(j)}=P^{(j-1)}+r_j\,\mu_j\,\mathsf E^{(j-1)}\mathsf f_j,\qquad
   \mathsf f_j=-\sum_{i\in I_j}\sigma_i\Bigl(\mathsf e_i\cos\frac{\phi_i}{r_j}+\mathsf e_{\mathsf p(i)}\sin\frac{\phi_i}{r_j}\Bigr).
\end{equation}
The new frame $\mathsf E^{(j)}$ is obtained by rotating each pair to
$\mathsf R_i=\mathsf e_i\cos(\phi_i/r_j)+\mathsf e_{\mathsf p(i)}\sin(\phi_i/r_j)$ and its derivative in
the angle, and then projecting to the new normal bundle and taking the polar factor; the first vector of
each pair is the axis carrying row $i$, the second is unused.  Let
\[
    \mathsf B^{(j)}=r_0\,(\mathsf E^{(j)})^\tr\Hess_\beta P^{(j)}
\]
be the normalized second fundamental form after stage $j$, let $\mathsf B^{(j)}_{\rm mod}$ be its model,
with entry $\sigma_i(d\phi_i)^2$ on the axis of each row $i$ with $\nu(i)\le j$ and zero elsewhere, and
\[
   \mathsf k_j=\mathsf j_0+3+6\,(m_\ast-j),\qquad
   \mathsf E^{\rm sh}_j=\bigl|\mathsf B^{(j)}-\mathsf B^{(j)}_{\rm mod}\bigr|_{r_j,\mathsf k_j}.
\]

\begin{lemma}[Corrugation stages]\label{lem:stages}
There is a constant $\mathsf K\ge1$, depending on $\Ups$ and on the bounds of the potentials but not on
the ratios or on $r_0\le1$, such that for $1\le j<m_\ast$
\begin{align*}
    \mathsf E^{\rm sh}_j&\le\mathsf K\,(\mathsf E^{\rm sh}_{j-1}+\kappa_j+\mu_j),\\
    \Bigl|\gam(P^{(j)})-\gam(P^{(j-1)})-\mu_j^2\sum_{i\in I_j}\sigma_i^2(d\phi_i)^2\Bigr|_{r_j,\mathsf k_j}
       &\le\mathsf K\,\mu_j^2\,(\mathsf E^{\rm sh}_{j-1}+\kappa_j+\mu_j),
\end{align*}
provided the derivatives of the base data at scale $r_0$ are at most one.
\end{lemma}
\begin{proof}
Use coordinates divided by $r_j$ and divide positions by $r_j$.  Then a derivative of a quantity built at
an earlier stage costs $r_j/r_{j-1}=\kappa_j$, and at the first stage a derivative of the base data costs
$r_1\le r_0$.  Apply Lemma~\ref{lem:normalpert} with slope $\mu_j$, incoming error
$\mathsf E^{\rm sh}_{j-1}$, the profile $\mathsf f=\mathsf f_j$ and no tangential term.  The model of the
incoming second fundamental form vanishes on the unused axes, so
$\langle\mathsf B_{\rm old},\mathsf f_j\rangle=0$, while with $\cD$ denoting differentiation of the
angles $\phi_i/r_j$
\[
    \cD\mathsf f_j\odot\cD\mathsf f_j=\sum_{i\in I_j}\sigma_i^2(d\phi_i)^2,\qquad
    \cD^2\mathsf f_j=\sum_{i\in I_j}\sigma_i\,\mathsf R_i\,(d\phi_i)^2 ,
\]
because the planes of different pairs are orthogonal.  The polar projection commutes with the rotations of
the pairs, so in the new frame the axis $\mathsf R_i$ carries $\sigma_i(d\phi_i)^2$ and the axis
$\partial\mathsf R_i$ carries nothing.  Returning to the original units multiplies the metric by
$\mu_j^2$ and leaves the normalized second fundamental form unchanged.  The lemma uses three derivatives
more than it gives, which is covered by the decrease of\/ $\mathsf k_j$ by six.
\end{proof}

\subsection{The reference and the first threshold}\label{ss:threshold}
The final stage adds
\begin{equation}\label{eq:finalstage}
    P_\ast=P^{(m_\ast-1)}+s\,\mu\,\mathsf E\,\bigl(U+d_N/\Ups\bigr)+s\,\mu^2\,\mathsf J\,\mathsf c ,
\end{equation}
with $\mathsf E=\mathsf E^{(m_\ast-1)}$, $\mathsf J$ the tangential lift of $P^{(m_\ast-1)}$, and
$U,d_N,\mathsf c$ evaluated at $\theta=\Psi(x)/s$.  The \emph{reference} is $P_\ast$ in rescaled
variables: on charts of radius $s$ with coordinates $y=(x-x_0)/s$ we use
\begin{equation}\label{eq:rescaled}
     a_{\rm nat}=s\,a,\qquad h_{\rm nat}=s^{-2}h,\qquad P_0=P_\ast/s,
\end{equation}
for which $\beta$ is unchanged as a one-form, $a_{\rm nat}P_0=aP_\ast$ and $\Db P_0$ in the coordinates
$y$ equals $\Db P_\ast$ in the coordinates $x$.  Let $\mathsf p_0$ be the orthogonal projection onto the
normal bundle of $P_0$ and $\mathsf e_i$ the final frame vectors of the row axes.  The endomorphism of
Section~\ref{ss:fixedrep} is
\begin{equation}\label{eq:Astar}
     A_\ast=\mathsf p_0+\sum_{i=1}^q(\sigma_i^{-1}-1)\,\mathsf e_i\mathsf e_i^\tr ,\qquad\|A_\ast\|\le1 ;
\end{equation}
it acts as $A_\Ups$ in the final frame, and it tends to $A_\infty$ of \eqref{eq:Ainf} as $\Ups\to\infty$.

\begin{proposition}[The reference meets the threshold]\label{prop:threshold}
Let $\mathsf j_0$ be the integer of Proposition~\ref{prop:iteration}.  There are constants $\Lambda$ and a
finite set $\mathfrak R$, depending only on the choices made in
Sections~\ref{sec:base}--\ref{sec:pencil} and on $\ecp$, with the following property.  For every
$\rho_0>0$ and every $h_0>0$ one can choose $\Ups$, the ratios $\kappa_j$, the base map $u$ and the radius
$r_0$ such that, in the rescaled variables \eqref{eq:rescaled}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the reference $(P_0,A_\ast)$, with the patches of Proposition~\ref{prop:signed} restricted to the
graph of\/ $\Psi/s$, belongs to the class $\mathfrak C(\Lambda,\mathfrak R,\mathsf j_0)$;
\item $\bigl|\mu^{-2}\bigl(h_{\rm nat}-\gam(P_0)\bigr)\bigr|_{1,\mathsf j_0}\le h_0$;
\item $P_\ast=(u,Z_\iota)+R_\ast$ with $|R_\ast|+|\Db R_\ast|_h\le K_\ast\varpi$, where
$\varpi\in(0,1)$ is the parameter of the ratios, $\mu\le\varpi$, and
\[
   \varpi\,(K_\ast+K_{\rm it}\rho_0+\rho_0)<\tfrac12\min\{1,\delta_\iota\},
\]
$K_{\rm it}$ being the constant comparing $|\Db W|_{h_{\rm nat}}$ with $\|W\|_{C_b^3}$ in the rescaled
charts.
\end{enumerate}
\end{proposition}
\begin{proof}
The point is the order of the choices; we follow the table of Section~\ref{ss:ov-order}.

\emph{The class.}  In the rescaled charts the design $\cB$, its derivative $\cD^{\rm t}\cB$, the patches
and all their margins are those of Sections~\ref{sec:rows}--\ref{sec:pencil} with the coupling $\ecp$.
We define $\Lambda$ by doubling the corresponding bounds through order $\mathsf j_0$, and by the bounds
$\tfrac78h\le\gam\le\tfrac98h$ for the metric of the reference and $\|A_\ast\|\le1$.  It must be shown
that the actual reference satisfies these bounds once the later parameters are small.

\emph{Estimates for the final stage.}  By Proposition~\ref{prop:finalstage}, applied with
\eqref{eq:return} and \eqref{eq:designrealized}, the errors
\[
    \mu^{-2}\Bigl(\gam(P_\ast)-\gam(P^{(m_\ast-1)})-h_{\rm osc}^{\rm fin}\Bigr)\qquad\text{and}\qquad
    A_\ast\,\mu^{-1}\Hess_\beta P_0-\cB ,
\]
measured in the rescaled charts through order $\mathsf j_0$, and the first of them one order further, are
bounded by
\begin{equation}\label{eq:finalerror}
    \mathsf K_1\,(1+\mathsf a^4)\,\Ups^{-2}+\mathsf K_1'\,\Ups^{-1}
      +\mathsf K_\Ups\bigl(\mathsf E^{\rm sh}_{m_\ast-1}+\kappa_{m_\ast}+\mu\bigr),
\end{equation}
where $\mathsf a=1+\max_j\|\cA_j\|_{C_b^{\mathsf j_\ast}}$, $\mathsf j_\ast=\max_j\mathsf k_j$, the
constants $\mathsf K_1,\mathsf K_1'$ depend on $\ecp$ but not on $\Ups$, and $\mathsf K_\Ups$ depends on
$\Ups$.  The first term comes from $\Ups^{-2}\cD^{\rm t}d_N\odot\cD^{\rm t}d_N$ in \eqref{eq:return}
and from the acceleration of $d_N/\Ups$, which is multiplied by $\sigma_i^{-1}=\Ups^{-1}$ in
\eqref{eq:Astar}; the second from the difference between $A_\ast$ and $A_\infty$ in the normal speeds.
The connection terms arising when a row of the second fundamental form is differentiated in a moving
frame pair to zero with stresses and do not affect the transport covectors.

\emph{Derivatives of the frames.}  A position increment of stage $j$ has the form
$r_j\mu_j(\mathsf E\mathsf f+\mu_j\mathsf J\mathsf c)$, so its derivative of order $k\ge2$ in the
coordinates $y$ carries the factor
\[
    \frac{r_j\mu_j}{s}\Bigl(\frac{s}{r_j}\Bigr)^{k}=\mu\,\Bigl(\frac s{r_j}\Bigr)^{k-2}\le\mu .
\]
Derivatives of the rotations of stage $j$ carry $s/r_j$, those of the final polar projection are
$O_\Ups(\mu)$, and those of the base data $u$, $\cN_0$, of the cutoffs and of the amplitudes carry a
factor $s$.  Hence for $k\ge1$
\begin{equation}\label{eq:Astarbound}
    \|\partial_y^kA_\ast\|_\infty\le\mathsf K_{\Ups,k}\bigl(\max_j\kappa_j+\mu\bigr)+s\,\mathsf K_{\Ups,k,u},
\end{equation}
and the same bound holds for the derivatives of order $k\ge1$ of\/ $T_0=\Db P_0$ and of $J_0$.  The
profiles $\mathsf f_j$ contain the amplitudes $\sigma_i\le\Ups$, so these derivatives are of size
$\Ups\mu$; this is why the constants depend on $\Ups$, and why the ratios have to be chosen after
$\Ups$.  The constant $\mathsf K_{\Ups,k,u}$ involves
derivatives of $u$ and $\cN_0$, which are finite once $u$ is fixed, and it is multiplied by $s$, which is
chosen last.  Thus no bound on the derivatives of $u$ enters $\Lambda$ or $h_0$.  The zeroth order bounds
do not depend on $u$ either: $\cN_0$ is an isometry, and the metric of $(u,Z_\iota)$ is
$h-h_{\rm osc}$ up to $\eta$.

\emph{The choices.}  Let $\rho_0$ and $h_0$ be given; we may assume $h_0\le1$.  Let $\mathsf b$ be the
smallest of $h_0$ and of the margins by which $\Lambda$ exceeds the bounds of the design.
\begin{enumerate}[leftmargin=2.4em]
\item Choose $\Ups$ with $\mathsf K_1(1+\mathsf a^4)\Ups^{-2}+\mathsf K_1'\Ups^{-1}<\mathsf b/8$.  All
constants depending on $\Ups$ are now fixed.
\item For a parameter $0<\varpi<1$ put
\[
     \kappa_j=\varpi^{3^{m_\ast-j}},\qquad\text{so that}\qquad\kappa_j=\varpi\prod_{l>j}\kappa_l^2 .
\]
Since $\mu_l\le\kappa_l\le\kappa_j$ for $l\le j$, Lemma~\ref{lem:stages} gives
$\mathsf E^{\rm sh}_j\le\mathsf K^j(1+2j)\kappa_j$, provided $\mathsf E^{\rm sh}_0\le\kappa_1$, which is
arranged in step~4.  In the final units the metric error of stage $j$ is multiplied by
$(\mu_j/\mu)^2=\prod_{l>j}\kappa_l^{-2}$ and is therefore $O_\Ups(\varpi)$; so are the last term of
\eqref{eq:finalerror} and the first term of \eqref{eq:Astarbound}.  Moreover all slopes are at most
$\varpi$, so $\|h_{\rm osc}\|_h\le\mathsf L_\Ups\varpi^2$ by \eqref{eq:hosc}, and the increments of all
stages add up to $R_\ast$ with $|R_\ast|+|\Db R_\ast|_h\le K_\ast\varpi$, where $K_\ast$ does not depend
on $\varpi$, $u$ or $r_0\le1$.  Choose $\varpi$ so small that these errors are below $\mathsf b/8$,
including the first term of \eqref{eq:Astarbound} for $A_\ast$, $T_0$ and $J_0$ and all orders
$1\le k\le\mathsf j_0+1$, so that in particular $\Ups\varpi\le1$; that
$(\mathsf L_\Ups+1)\varpi^2\le\tfrac18$; and that the inequality in (iii) holds.
\item Apply Proposition~\ref{prop:basefill} to the tensor $h_{\rm osc}$, now completely determined, with
$\eta\le\mathsf c\,\mu^2h_0$ for a small constant $\mathsf c$, and fix $u$ and $\cN_0$.  Then
\[
     \gam(u,Z_\iota)=h-h_{\rm osc}-\mathsf R_u,\qquad\|\mathsf R_u\|_h<\eta,\qquad
     \bigl\|\gam(u,Z_\iota)-h\bigr\|_h\le(\mathsf L_\Ups+1)\varpi^2\le\tfrac18 .
\]
\item Choose $r_0$.  The second fundamental form of the base map, normalized by $r_0$, is
$r_0\,\cN_0^\tr\Hess_\beta(u,Z_\iota)$, whose derivative of order $k$ in coordinates of scale $r_0$ is
$O(r_0^{k+1})$; this is $\mathsf E^{\rm sh}_0$.  The derivatives of the base data at scale $r_0$, the
terms $s^k\|\partial^k\mathsf R_u\|/\mu^2$ for $1\le k\le\mathsf j_0$ and the last term of
\eqref{eq:Astarbound} tend to zero with $r_0$, the ratios being fixed.  Choose $r_0\le1$ so small that
$\mathsf E^{\rm sh}_0\le\kappa_1$ and that all these terms are below $\mathsf b/8$.
\end{enumerate}
With these choices the normalized defect is the sum of\/ $\mu^{-2}\mathsf R_u$, of the metric errors of the
stages and of \eqref{eq:finalerror}, which gives (ii), and the second fundamental form and the frames of
the reference differ from the design and from their models by less than the margins, which gives (i);
the atlas at scale $s$ is obtained from a net of mesh $s$ as in Proposition~\ref{prop:atlas}, and it has
bounded geometry with constants independent of $s\le1$.  Statement (iii) was arranged in step~2.  The
reference belongs to $a^{-1}(F_0,\iota)+\Cb$; it need not be bounded, but $\Db P_0$ and all its
derivatives are.
\end{proof}

\subsection{The hypotheses of Part~I}
\begin{proposition}[Admissibility of the reference]\label{prop:delivery}
The constants $\Lambda$ and the set $\mathfrak R$ of Proposition~\ref{prop:threshold} can be chosen so
that every reference constructed there satisfies conditions \textup{(H1)--(H5)} of
Definition~\ref{def:hyp} at scale $b=1$ through order $\mathsf j_0$, in the rescaled charts.
\end{proposition}
\begin{proof}
\emph{\textup{(H1)}.}  Proposition~\ref{prop:atlas} gives the atlas with its classes and partitions, and
Remark~\ref{rem:graph} gives, after a refinement of the rescaled charts by a fixed factor, at most
$\mathsf N_{\rm p}$ patches on each chart.

\emph{\textup{(H2)}.}  The metric of the reference lies between $\tfrac78h$ and $\tfrac98h$, which bounds
$T_0^\tr T_0$ and $J_0$, and $\|A_\ast\|\le1$.  The design $\cB$ is onto with a bounded right inverse
(Propositions~\ref{prop:rows} and~\ref{prop:Erows}), and $B_0=\mu^{-1}A_\ast\Hess_\beta P_0$ differs from
it by less than the margin.

\emph{\textup{(H3)}.}  Proposition~\ref{prop:signed} gives patches for the design, with respect to
$\cD^{\rm t}$, satisfying (H3a)--(H3c) with the normal speed measured by $A_\infty$.  The actual data
differ in three ways: $B_0$ differs from $\cB$; the derivative $\nabla B_0$ in the rescaled charts differs
from $\cD^{\rm t}\cB$ by terms carrying factors $s$ or $s/r_j$ and by the differentiated error; and
$A_\ast$ differs from $A_\infty$ by $O(\Ups^{-1})$.  All three are below the stability margin of
Proposition~\ref{prop:signed} by the choices in Proposition~\ref{prop:threshold}, so the patches continue
to patches of the reference with the constants doubled.

\emph{\textup{(H4)}.}  This is statement (ii) of Proposition~\ref{prop:signed}, which is stable in the
same sense.

\emph{\textup{(H5)}.}  At scale $b=1$ this asks for bounds on finitely many derivatives of the reference
data in the rescaled charts, which were established in the proof of Proposition~\ref{prop:threshold}.
All higher derivatives of the reference are bounded as well, with bounds depending on the reference, as
Definition~\ref{def:class} requires.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
Let $(M,g)$ be as in the theorem.  Choose $a_0$, $F_0$, $\iota$, $\eta_\iota$, $\delta_\iota$ by
Lemma~\ref{lem:short} and the weight $a$ and the atlas by Proposition~\ref{prop:atlas}.  Construct the
design by Propositions~\ref{prop:rows}, \ref{prop:Erows} and~\ref{prop:signed}, fix the coupling constant
as in Section~\ref{ss:coupling}, and let $\Lambda,\mathfrak R$ be as in
Propositions~\ref{prop:threshold} and~\ref{prop:delivery}.  Let $\rho_\ast$ be the radius of
Lemma~\ref{lem:persist} for the class $\mathfrak C(\Lambda,\mathfrak R,\mathsf j_0)$, put
$\rho_0=\min\{\rho_\ast,1\}$ and let $h_0$ be the threshold of Proposition~\ref{prop:iteration} for this
class and this $\rho_0$.  Proposition~\ref{prop:threshold} gives a reference in the class with normalized
defect at most $h_0$, so Proposition~\ref{prop:iteration} gives $W_\infty\in\Cb$ with
$\gam(P_0+\mu W_\infty)=h_{\rm nat}$ and $\|W_\infty\|_{C_b^3}\le\rho_0$.

We apply Proposition~\ref{prop:embedding}.  Its hypotheses (a)--(c) hold by Lemma~\ref{lem:short},
Proposition~\ref{prop:atlas} and Proposition~\ref{prop:basefill}; (d) and the two inequalities between
the constants are statement (iii) of Proposition~\ref{prop:threshold}; and (e) holds with
$|W_\infty|\le\rho_0$ and $|\Db W_\infty|_{h_{\rm nat}}\le K_{\rm it}\rho_0$.  Hence
\[
     F=a_{\rm nat}\,(P_0+\mu W_\infty)\colon M\longrightarrow\RR^{N}
\]
is a smooth isometric embedding of $(M,g)$, with bounded image, proper into $\RR^N\setminus\{0\}$.\qed

\section{The numerical inequalities}\label{sec:numerics}

The algebraic arguments of Part~II are dimension counts, and each requires an inequality between explicit
functions of $n$.  They are collected here and verified for all $n\ge2^{256}$.  This threshold is chosen
for convenience: it gives $\sqn/n\le2^{-127}$, which makes every term of order $n^{3/2}$ negligible
against $n^2$ with explicit constants, and $\log_2n\ge256$, which is needed in \eqref{eq:plane-count}.
No attempt has been made to find the smallest admissible $n$.  The script
\texttt{check-dimension-bounds.py} accompanying the paper verifies \eqref{eq:row-count}--\eqref{eq:group-count}
in exact rational arithmetic, uniformly for $n\ge2^{256}$.

\subsection{The constants}
Recall $N=s_n$, $q=s_{n-2}-1$, $p=\lfloor n/20\rfloor$, $\ell=\lfloor p/5\rfloor$ and the constants
\eqref{eq:constants}.  We also use
\[
\begin{gathered}
  T_\ast=40\,n\,\sqn,\qquad L_{\rm list}=10000\,(\Delta+1),\qquad a_{\rm sam}=p-2\ell-3,\qquad b_{\ker}=2\sqn,\\
  t_{\rm I}=\lfloor n/4\rfloor,\qquad r_{\rm I}=\lfloor n/8\rfloor,\qquad L_{\rm sep}=\lfloor7n/5\rfloor,\\
  \rhi=96,\qquad\kpl=\lfloor n/100\rfloor,\qquad d_{\rm exc}=n-\kpl,\qquad\Ngrp=\lfloor n/(17\rhi)\rfloor=\lfloor n/1632\rfloor .
\end{gathered}
\]
The following table explains the less obvious choices.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Choice & Reason\\\midrule
$d_{\rm row}=10$ & A relation between the squares involves at most ten rows, namely five rows of one
stencil in each auxiliary block (Proposition~\ref{prop:relations}).\\
$\mathsf m=d_{\rm row}+4=14$ & Number of classes and of rows that may be omitted in the rank tests of
Appendix~\ref{app:rank}.\\
$26=\mathsf m+12$ repair groups & A nonzero vector in $\RR^{\mathsf m}$ gives at least $13$ nonzero
Hessian blocks, whereas an array of rank two admits at most $4+2+2=8$ (Lemma~\ref{lem:hessianblocks}).\\
$k_0,k_1$ & $k_0$ tensors $\beta_j^2$ suffice to span; $k_1-k_0>13\sqn$ absorbs the characters whose
cutoff is not one.\\
$T_\ast$ & Bound for the number of entries of a formal array of the special rows, including $3n$ free
diagonal entries.\\
$\rhi=96$, $\Ngrp$ & A covector of corank $96$ leaves room for the conditions of
Lemma~\ref{lem:cubic}, whose failure has codimension at least
$\binom{\rhi-7}{2}=3916$ in each of\/ $\Ngrp$ independent groups; $3916\,\Ngrp$ must exceed the number
$2n+p-1$ of parameters.\\
$\kpl$ & Dimension of a subspace on which a stress is definite; it must exceed the bound of
\cite{yang-wang-matrix} for corank $96$.\\\bottomrule
\end{tabularx}
\end{center}

\subsection{Rows, samples and spanning}
\begin{lemma}\label{lem:num-rows}
For $n\ge2^{256}$ the following inequalities hold.
\begin{align}
  &T_\ast/n^2<10^{-31},\qquad L_{\rm list}<n/100<p-2\ell,\qquad a_{\rm sam}>n/40,\qquad\Delta+1<n/10^6;\label{eq:row-count}\\
  &\min\bigl\{\mathsf r\,(a_{\rm sam}/5-\Delta-1),\ a_{\rm sam}^2/5-T_\ast\bigr\}>3n\quad\text{for all }\mathsf r>10000;\label{eq:sampling-count}\\
  &k_0-3n-\mathsf m-2\Delta-1>0,\qquad k_1-k_0>13\sqn;\label{eq:spanning-count}\\
  &b_{\ker}^2-2(n-2)>n,\qquad2b_{\ker}-1<r_{\rm I},\qquad\Jker\le27\sqn<n/1000;\label{eq:plane2-count}\\
  &\text{every list length }j\le\max\{p,\ L_{\rm list},\ 8\sqn,\ 2\ell,\ \ell+4\sqn,\ \ell+2(\Delta+1)\}\text{ satisfies }2(n-j+2)>n;\label{eq:lists}\\
  &N-(q-1)=2n+1,\qquad2n+1-p>n .\label{eq:long-count}
\end{align}
For every integer $\mathsf u$ with $t_{\rm I}-2\mathsf m-1\le\mathsf u\le t_{\rm I}$, with
$c_{\rm I}=(\mathsf u-r_{\rm I}+1)(n-\mathsf u-r_{\rm I}+1)$,
\begin{equation}\label{eq:inertia-count}
    c_{\rm I}\ge n^2/18,\qquad q-T_\ast-s_{t_{\rm I}}-\mathsf m-\bigl(N-1-s_{\mathsf u}-c_{\rm I}\bigr)>n .
\end{equation}
With $\mathsf A(\mathsf s,\pi)=2^{\mathsf s}\pi^p/(\pi+1)^{\mathsf s-L_{\rm sep}}$,
\begin{align}
   &\mathsf A(4n,\pi)<1\ \text{ for all primes }\pi,\qquad\mathsf A(2n,\pi)<1\ \text{ for all primes }\pi>16;\label{eq:integral-count}\\
   &2n-p+1>L_{\rm sep},\qquad4n-p+1>k_1 .\label{eq:intlist-count}
\end{align}
\end{lemma}
\begin{proof}
Let $\delta=\sqn/n\le2/\sqrt n\le2^{-127}<10^{-38}$.

\emph{Counting entries.}  In one duplicate of one block there are $\mathsf m\cdot78$ stencils and
$\binom{78}2$ cells, hence $57876$ rows in all by \eqref{eq:57876}.  Each of these rows has at most $16$
entries on its at most four elementary coordinates and one diagonal entry for a possible replacement, and
the repair coordinates carry four further entries per repair group in each block, in total at most
$17\cdot57876+8\cdot26=984100<10^6$ entries.  In particular the rows of the auxiliary blocks have fewer
than $\Delta=4\sqn$ permitted off-diagonal positions.  The pairing rows have at most $8n\sqn$ shifted
entries, as many replacement diagonals, at most $3\sqn^2\le12n$ pivot diagonals and $4n$ diagonals of
primary characters.  Counting each off-diagonal entry twice and adding up to $3n$ free diagonals gives
fewer than $T_\ast=40n\sqn$ entries; this number also bounds the number of special rows.  Then
\eqref{eq:row-count} follows from the bound on $\delta$ and from $p-2\ell\ge3p/5$.

\emph{Samples, spanning, planes.}  For $\mathsf r>10000$ both quantities in \eqref{eq:sampling-count}
exceed $3n$ by \eqref{eq:row-count}.  Next, $k_0-3n-\mathsf m-2\Delta-1\ge0.075\,n-9\sqn>0$ and
$k_1-k_0\ge n/40-1>13\sqn$.  Since $b_{\ker}^2\ge4n$, we get $b_{\ker}^2-2(n-2)\ge2n+4$, and
$\Jker=\mathsf m+1+6(\Delta+1)+b_{\ker}=26\sqn+21\le27\sqn$.  The lists in \eqref{eq:lists} have length
less than $n/2$, and $N-q=2n$.

\emph{Inertia.}  For $\mathsf u$ in the stated range, $\mathsf u-r_{\rm I}+1\ge n/9$ and
$n-\mathsf u-r_{\rm I}+1\ge n/2$, so $c_{\rm I}\ge n^2/18$.  Moreover
$s_{t_{\rm I}}-s_{\mathsf u}\le(2\mathsf m+1)\,t_{\rm I}$ and
$T_\ast+(2\mathsf m+1)t_{\rm I}+\mathsf m+3n<n^2/100$, and $q=N-2n$; this gives \eqref{eq:inertia-count}.

\emph{Finite fields.}  For $\mathsf s=4n$ the quantity $\mathsf A(4n,\pi)$ is at most
$\bigl(16\,\pi^{1/20}/(\pi+1)^{13/5}\bigr)^n$; the base is decreasing in $\pi$ and at $\pi=2$ it equals
$16\cdot2^{1/20}/3^{13/5}<1$.  For $\mathsf s=2n$ and $\pi\ge17$ it is at most $(4/\pi^{11/20})^n<1$.
The inequalities \eqref{eq:intlist-count} are clear.
\end{proof}

\subsection{The pencil}
\begin{lemma}\label{lem:num-pencil}
For $n\ge2^{256}$ let $\mathsf c=n+1-p$, $r_{\rm sep}=2n-k_1+L_{\rm sep}$ and
$b_\ast=\min\{2\mathsf c,\ n+1+r_{\rm sep}-2p\}$.  Then
\begin{equation}\label{eq:fibre-count}
    b_\ast>n+3,\qquad b_\ast-\mathsf c>p+2,\qquad\mathsf c>2,\qquad 2n>n+p .
\end{equation}
Moreover
\begin{align}
   &\kpl>\rhi+\rhi^2\,(1+\log_2n);\label{eq:plane-count}\\
   &\max\bigl\{2\Jker+128\sqn+2,\ n-\lfloor n/8\rfloor+128\sqn-2,\ 2\sqn-2\bigr\}<d_{\rm exc};\label{eq:tuple-count}\\
   &\min\bigl\{4\sqn^2-(n-1),\ 64\,(p-1-\Jker-128\sqn-\kpl+1)\bigr\}>n+1+p,\notag\\
   &2n-4p-2\rhi^2-2\rhi-2\kpl+2>n+1+p;\label{eq:pencil-count}\\
   &\kpl-1-\rhi^2>2\Jker+2\Ngrp+2,\qquad3916\,\Ngrp>2n+p;\label{eq:group-count}\\
   &\rhi<2\sqn,\qquad p-1\ge\rhi^2,\qquad\kpl\le\lfloor n/8\rfloor,\qquad4n-(p-1)-13\sqn\ge k_1.\notag
\end{align}
\end{lemma}
\begin{proof}
Since $r_{\rm sep}\ge0.3\,n-3$ and $p\le n/20$, we have $b_\ast\ge1.2\,n-2>n+3$ and
$b_\ast-\mathsf c>p+2$.  For \eqref{eq:plane-count}, the function $2^{\mathsf v}/(1+\mathsf v)$ is
increasing, and at $\mathsf v=\log_2n\ge256$ it is at least $2^{256}/257>200\,\rhi^2$; hence
$\kpl\ge n/100-1>\rhi+\rhi^2(1+\log_2n)$.  By $\Jker\le27\sqn$ and the bound on $\sqn/n$, the first two
terms in \eqref{eq:tuple-count} are less than $0.001\,n$ and $0.876\,n$, while $d_{\rm exc}\ge0.99\,n$.
The three quantities in \eqref{eq:pencil-count} are at least $3n+1$, $2.5\,n$ and $1.7\,n$.  Finally
$\kpl-1-\rhi^2>0.009\,n$, $2\Jker+2\Ngrp+2<0.002\,n$, and
$3916\,\Ngrp-(2n+p)\ge\tfrac{713}{2040}\,n-3916>0$.
\end{proof}

\begin{remark}
Three further elementary facts are used: $2n-1\ge n+2$, for the horizontal block in
Lemma~\ref{lem:nashstep}; $q+1\ge4n+1$, for the vertical block; and $\rhi\ge9$, in
Lemma~\ref{lem:cubic}.  The exponents of Part~I involve $n$ only through $\vs=\eta/(100n^3)$ and impose no
condition on $n$.
\end{remark}

\appendix
\section{Rank conditions for the rank-one rows}\label{app:rank}

This appendix contains the algebra behind Proposition~\ref{prop:rows}.  We work at one point $x$, write
$X=T_x^*M$ and use the formal arrays of Section~\ref{ss:formal}: $\mathsf P$ is the matrix whose columns
are the elementary covectors, and a formal array $\mathsf T$ evaluates to
$\mathsf P\mathsf T\mathsf P^\tr\in\Sym^2X$.  For a complex subspace $\mathsf D\subset T_xM\otimes\CC$
we write $\mathsf P_{\mathsf D}$ for the matrix of the restrictions of the elementary covectors to
$\mathsf D$ and say that $\mathsf T$ \emph{vanishes on} $\mathsf D$ if
$\mathsf P_{\mathsf D}\mathsf T\mathsf P_{\mathsf D}^\tr=0$ in $\Sym^2\mathsf D^*$.

A \emph{row system} is one of the following: the special and free rows of Section~\ref{ss:inventory}; the
same with the shifted rows of at most two groups, or the rows of one auxiliary block, replaced by free
rows, as in Step~2 of Proposition~\ref{prop:rows}; or the rows of such a system outside $F_a$ for one
block $a$.  There are finitely many row systems.  An \emph{omission} deletes at most $\mathsf m=14$ rows.
The \emph{numerical parameters} are the real vectors $b_j\in\RR^p$, before they are made integral, and
the shifts; the \emph{scalar fields} are $\Psi$ and the pivot, free and supplementary potentials.
Codimensions refer to the space of first derivatives of the scalar fields at $x$ unless stated otherwise,
and ``generic'' means outside a set of the stated codimension; Lemma~\ref{lem:generic} then applies
whenever the codimension exceeds $n$ plus the number of compact parameters.

\subsection{Formal arrays}
\begin{lemma}[Formal independence]\label{lem:formalindep}
In every row system the formal arrays of the special rows and the diagonal arrays of the primary
characters are linearly independent.  More precisely, in the array space spanned by the diagonal
positions and the positions $(j,a)$ of a primary character $j$ and a pivot $a$ occurring in a common
shifted row, the pivot and shifted squares form a basis of the common kernel of the functionals
\[
    \mathsf I_j(\mathsf D)=\mathsf D_{jj}+\sum_a\mathsf D_{ja}/c_{ja},
\]
where $a$ runs over the pivots used by $j$, and together with the diagonals of the primary characters they
span the whole space.
\end{lemma}
\begin{proof}
The entry $\mathsf D_{ja}$ occurs only in the shifted square $(\beta_j-c_{ja}e_a)^2$, whose coefficient in
a combination must therefore be $-\mathsf D_{ja}/c_{ja}$.  After subtracting these squares the diagonal
entry at $j$ is $\mathsf I_j(\mathsf D)$, and every pivot diagonal has its own square.  This proves the
second statement and the independence of the pairing rows and primary diagonals.  A replaced row is given
an elementary coordinate of its own.

For a stencil, a combination $\sum_\tau\mathsf t_\tau(\mathsf B+\tau\mathsf D+\tau^3\gamma)^2$ has entries
$\sum\mathsf t_\tau\tau^k$, $k=0,1,2$, at the positions $(\mathsf B,\mathsf B)$, $(\mathsf B,\mathsf D)$,
$(\mathsf D,\mathsf D)$, and $\sum\mathsf t_\tau\tau^k$, $k=3,4$, at the positions between
$\mathsf B,\mathsf D$ and the coordinates of $\gamma$.  If it vanishes, five consecutive moments of\/
$\mathsf t$ at five distinct nodes vanish, so $\mathsf t=0$.  For a cell, the entries between
$\mathsf e$ and the coordinates of $\gamma,\gamma'$ determine the coefficients of the two shifted squares,
since the shifts are nonzero and the two repair characters are formally independent, and the entry at
$(\mathsf e,\mathsf e)$ then determines the third.  A repair character of the form $u_l+v_l$ is expanded
in its two coordinates; this does not affect the argument.  Different templates use different coordinates
$\mathsf B,\mathsf D,\mathsf e$, so the argument applies to all of them together.
\end{proof}

\begin{lemma}[Sparse symmetric arrays]\label{lem:sparse}
Fix a pattern of positions for symmetric arrays over $\RR$ or $\CC$ with at most $\Delta$ off-diagonal
positions in each row.  An array of rank $\mathsf r$ in this pattern has at most $\mathsf r(\Delta+1)$
nonzero columns, the arrays of rank $\mathsf r$ are covered by finitely many charts of dimension at most
$\mathsf r(\Delta+1)$, and a linear space of such arrays whose maximal rank is $\mathsf r$ has dimension
at most $\mathsf r(\Delta+1)$.
\end{lemma}
\begin{proof}
A symmetric matrix of rank $\mathsf r$ has an invertible principal minor of size $\mathsf r$: choose
coordinate vectors forming a basis modulo the radical of the form.  The Schur complement of this minor
vanishes, so the $\mathsf r$ rows through it determine the matrix; they contain at most
$\mathsf r(\Delta+1)$ free entries, and the matrix has no nonzero column outside their supports.  In a
linear space of maximal rank $\mathsf r$ the arrays of rank $\mathsf r$ form a nonempty open subset.
\end{proof}

\begin{lemma}[Isotropic samples]\label{lem:samplecost}
Let $\mathfrak b$ be a symmetric bilinear form of rank $\mathsf r$ on a complex vector space, and let
$\mathsf a$ vectors vary freely in the quotient by its radical.  If\/ $\mathsf h=\min(\mathsf a,\mathsf r)\ge5$,
the condition that all their mutual products $\mathfrak b(\cdot,\cdot)$ vanish has codimension at least
$\mathsf a\mathsf h/5$.
\end{lemma}
\begin{proof}
Let $\mathsf c=\lfloor\mathsf h/2\rfloor\ge2\mathsf h/5$.  The tuples spanning a space of dimension less
than $\mathsf c$ have codimension at least $(\mathsf a-\mathsf c)(\mathsf r-\mathsf c)\ge\mathsf a\mathsf r/4$.
Otherwise $\mathsf c$ of the vectors are independent, and each of the other $\mathsf a-\mathsf c$ must lie
in their common orthogonal space, which has codimension $\mathsf c$ because $\mathfrak b$ is nondegenerate
on the quotient; this costs $\mathsf c(\mathsf a-\mathsf c)\ge\mathsf a\mathsf h/5$.
\end{proof}

\subsection{Arrays vanishing on large subspaces}
\begin{lemma}[Arrays of large rank]\label{lem:sampling}
In a row system consider the formal arrays supported on the special positions, on at most $3n$ free
diagonal positions and on arbitrary $2\times2$ blocks at the repair coordinates.  In the complex space of
the numerical parameters and of the first derivatives of the scalar fields, the set where some such array
of rank $\mathsf r>10000$ vanishes on some subspace $\mathsf D$ of codimension at most two has
codimension greater than $n$.
\end{lemma}
\begin{proof}
Let $\mathsf j=p-2\ell$ be the width of\/ $\Psi^0$.  Outside a set of codimension
$2(n-\mathsf j+2)>n$ the matrix $d\Psi^0$ has rank at least $\mathsf j-1$, hence rank at least
$a_{\rm sam}=\mathsf j-3$ on $\mathsf D$.  Fix $d\Psi^0$, the subspace $\mathsf D$, the array $\mathsf T$
and the components of the numerical parameters in the auxiliary blocks, and choose a subspace
$\mathsf D'\subset\mathsf D$ of dimension $a_{\rm sam}$ on which the covectors of\/ $\Psi^0$ span the
dual.  The restrictions to $\mathsf D'$ of the other elementary covectors vary freely and independently:
those of the coordinates of\/ $\Psi^1,\Psi^2$ through these coordinates; that of each primary character
through the components of $b_j$ in the block $\Psi^0$; the pivots and the free potentials through
themselves; and a replaced row through its supplementary potential.  If\/ $\mathsf T$ vanishes on
$\mathsf D$ it vanishes on $\mathsf D'$, which says that the $a_{\rm sam}$ rows of\/
$\mathsf P_{\mathsf D'}$ are mutually orthogonal for the form $\mathsf T$.  By
Lemma~\ref{lem:samplecost} this has codimension at least
$a_{\rm sam}\min(a_{\rm sam},\mathsf r)/5$ for fixed $\mathsf D,\mathsf T$.  The choice of\/ $\mathsf D$
costs at most $2(n-2)$ parameters and that of\/ $\mathsf T$ at most
$\min(\mathsf r(\Delta+1),T_\ast)$, by Lemma~\ref{lem:sparse} and the count of entries in
Lemma~\ref{lem:num-rows}.  The two cases $\mathsf r\le a_{\rm sam}$ and $\mathsf r>a_{\rm sam}$ of
\eqref{eq:sampling-count} leave a codimension greater than $n$.
\end{proof}

\begin{lemma}[Dimension of fibres]\label{lem:fibres}
Let\/ $\mathsf I\subset\mathsf B\times\mathsf Z$ be a constructible subset of a product of complex
algebraic varieties, with fibres $\mathsf I_b$, and let\/ $\mathsf B_r=\{b:\dim\mathsf I_b=r\}$.  The sets
$\mathsf B_r$ are constructible, and for every constructible $\mathsf S\subset\mathsf B$
\[
    \dim\bigl(\mathsf I\cap(\mathsf S\times\mathsf Z)\bigr)=\max_{r\ge0}\bigl(\dim(\mathsf S\cap\mathsf B_r)+r\bigr).
\]
In particular, if\/ $\mathsf B$ is irreducible, then outside a proper closed subset of\/ $\mathsf B$ the
fibres have dimension at most $\dim\mathsf I-\dim\mathsf B$, and are empty if this number is negative.
\end{lemma}
\begin{proof}
Decompose $\mathsf I$ and $\mathsf B$ into finitely many irreducible locally closed pieces.  For a piece
dominating an irreducible base, the generic fibre has dimension equal to the difference of the dimensions
\cite[Tag~0A21]{stacks-dimension}, the fibre dimension is constant on a nonempty open set
\cite[Tag~05F7]{stacks-dimension}, and images are constructible by Chevalley's theorem
\cite[Tag~054K]{stacks-dimension}.  Removing the closures of the images of the non-dominating pieces and
repeating on the lower dimensional remainder gives a finite stratification of the base with constant
fibre dimensions, from which the formula follows.
\end{proof}

\begin{lemma}[Rank of vanishing arrays]\label{lem:special}
There is a nonempty open set of real numerical parameters with the following property, for every row
system, every omission and every choice of at most $3n$ free diagonal positions.  Outside a set of first
derivatives of the scalar fields of codimension greater than $n$, every formal array as in
Lemma~\ref{lem:sampling} which vanishes on a complex subspace of codimension $\mathsf t\in\{0,1,2\}$ has
rank at most $2(\mathsf t+1)$.
\end{lemma}
\begin{proof}
\emph{Small rank.}  The numerical parameters are taken in the dense open set where every list of at most
$L_{\rm list}$ primary characters has independent components in the block $\Psi^0$; recall
$L_{\rm list}<p-2\ell$.  Then for every list of $\mathsf j\le L_{\rm list}$ elementary potentials the
$n\times\mathsf j$ matrix of their covectors can be varied freely, as in the proof of
Lemma~\ref{lem:sampling}; for a replaced row this uses the supplementary potential where the cutoff is
positive, and the original formula where it vanishes.  A kernel of dimension at least two has codimension
$2(n-\mathsf j+2)>n$ by \eqref{eq:lists}, so generically all these matrices have kernel of dimension at
most one.  If\/ $\mathsf T$ has rank $\mathsf r\le10000$, its support $\mathsf S$ has at most
$\mathsf r(\Delta+1)\le L_{\rm list}$ elements by Lemma~\ref{lem:sparse}.  The restriction of the
covectors of\/ $\mathsf S$ to a subspace of codimension $\mathsf t$ has kernel of dimension at most
$\mathsf t+1$, so $\mathsf P_{\mathsf D}\mathsf T\mathsf P_{\mathsf D}^\tr$ has rank at least
$\mathsf r-2(\mathsf t+1)$; if it vanishes, $\mathsf r\le2(\mathsf t+1)$.

\emph{Large rank.}  Let $\mathsf B$ be the complex affine space of numerical parameters and
$\mathsf J$ the space of complexified first derivatives of the scalar fields.  By
Lemma~\ref{lem:sampling} the set of $(b,\mathsf j)\in\mathsf B\times\mathsf J$ admitting an array of rank
more than $10000$ vanishing on a subspace of codimension at most two is constructible of codimension
greater than $n$, and so is its Zariski closure.  By Lemma~\ref{lem:fibres}, outside a proper closed
subset of\/ $\mathsf B$ its fibres have codimension greater than $n$ in $\mathsf J$.  The sets involved
are defined over $\RR$; the real points of a complex algebraic set have real dimension at most its complex
dimension, and a nonzero polynomial does not vanish on a real open set.  Hence the finitely many row
systems have a common dense open set of real numerical parameters with the required property, which also
meets the conditions on the shifts.
\end{proof}

\subsection{Integral characters}
\begin{lemma}[Integral primary characters]\label{lem:integral}
The primary characters can be chosen in $\ZZ^p$, with shifts adapted to them, such that the conclusions of
Lemma~\ref{lem:special} hold, any $p$ of them are linearly independent over $\RR$, and for every prime
$\pi$ every nonzero $\mathsf v\in\FF_\pi^p$ satisfies $b_j\cdot\mathsf v\ne0$ for at least
$L_{\rm sep}=\lfloor7n/5\rfloor$ indices $j$.  Consequently any two distinct points of\/ $\TT^p$ have
different values under at least $L_{\rm sep}$ primary characters, and a nonzero tangent vector of\/ $\TT^p$
is annihilated by at most $p-1$ of them.
\end{lemma}
\begin{proof}
\emph{One prime.}  Let $\mathsf s\in\{2n,4n\}$ and let $\mathsf B_\pi\subset\FF_\pi^{\mathsf s}$ be the set
of vectors with fewer than $L_{\rm sep}$ nonzero coordinates.  Weighting a vector with $k$ nonzero
coordinates by $\mathsf t^{k-L_{\rm sep}}\ge1$, $\mathsf t=1/(\pi+1)$, gives
\[
    |\mathsf B_\pi|\le\mathsf t^{-L_{\rm sep}}\bigl(1+(\pi-1)\mathsf t\bigr)^{\mathsf s}
       =\pi^{\mathsf s}\,2^{\mathsf s}/(\pi+1)^{\mathsf s-L_{\rm sep}} .
\]
If $\pi^p|\mathsf B_\pi|<\pi^{\mathsf s}$, that is $\mathsf A(\mathsf s,\pi)<1$, one can adjoin vectors
one at a time, each outside $\mathsf V+\mathsf B_\pi$ for the span $\mathsf V$ of the previous ones, until
$\dim\mathsf V=p$; then $\mathsf V\cap\mathsf B_\pi=\{0\}$, since $\mathsf B_\pi$ is stable under nonzero
scalars.  The coordinates of an isomorphism $\FF_\pi^p\to\mathsf V$ are $\mathsf s$ linear forms with the
required property.

\emph{All primes.}  By \eqref{eq:integral-count} this applies with $\mathsf s=4n$ at every prime
$\pi\le16$.  Choose the first $2n$ characters as integral vectors in the open cones over small boxes in
the open set of Lemma~\ref{lem:special}, with the prescribed residues at the primes $\pi\le16$ and outside
the spans of fewer than $p$ of the vectors already chosen; such vectors exist because an open cone
contains, by the Chinese remainder theorem, a point of every residue class of a given modulus near every
large multiple of an interior vector.  Let $\mathsf d\ne0$ be the product of all $p\times p$ minors of
these $2n$ vectors.  At the finitely many primes $\pi>16$ dividing $\mathsf d$ apply the first step with
$\mathsf s=2n$ and choose the remaining $2n$ characters in the same way with all the congruences.  At a
prime $\pi>16$ not dividing $\mathsf d$, any $p$ of the first $2n$ characters are independent modulo
$\pi$, so a nonzero $\mathsf v$ has at least $2n-p+1>L_{\rm sep}$ nonzero products, by
\eqref{eq:intlist-count}.

\emph{Scaling.}  The integral vectors are positive multiples $b_j=\ell_j\tilde b_j$ of vectors in the
boxes.  Multiply the shifts of the rows containing $\beta_j$ by $\ell_j$.  In formal coordinates this is
a diagonal change of basis $\mathsf P\mapsto\mathsf P\mathsf S$, $\mathsf T\mapsto\mathsf S^{-1}\mathsf T\mathsf S^{-1}$,
which preserves ranks, supports and evaluations and multiplies each row by a nonzero number.  The
conclusions of Lemma~\ref{lem:special} are therefore unchanged, and the hyperplanes excluded for the
shifts remain proper hyperplanes.

\emph{Consequences on the torus.}  A nonzero element of finite order of\/ $\TT^p$ has a multiple of prime
order $\pi$, which corresponds to a nonzero vector of\/ $\FF_\pi^p$; a character detecting the multiple
detects the element.  An element of infinite order is not annihilated by $p$ independent integral
characters, since their adjugate matrix would give a nonzero integer multiple equal to zero.
\end{proof}

\subsection{Relations between the rows}\label{ss:relations}
In this subsection we fix a point $x$ and determine all linear relations between the squares
$\alpha_i^2$ at $x$.  The result, Proposition~\ref{prop:relations}, and Lemma~\ref{lem:hessianblocks} are
what Steps~3--5 of the proof of Proposition~\ref{prop:rows} use.

\smallskip\noindent\emph{Blocks and adjacency.}
A shifted row of a group $g$ is \emph{replaced} at $x$ if $\rho^{\rm grp}_g(x)>0$, and a row of $F_a$ is
replaced at $x$ if $\rho^{\rm blk}_a(x)>0$ (Step~2 of Proposition~\ref{prop:rows}).  A replaced row is
treated like a free row: its covector is one elementary coordinate, which belongs to no other row.  The
elementary coordinates are divided into \emph{blocks}:
\begin{itemize}[leftmargin=2em]
\item the \emph{pairing block} $\mathsf O$, consisting of the primary characters, called \emph{labels} here,
and the pivots;
\item for $a=1,2$, if the rows of $F_a$ are not replaced at $x$, the \emph{auxiliary block} $\mathsf A_a$,
consisting of the repair coordinates $u_l,v_l$ $(1\le l\le26)$ of block $a$ and of the \emph{private}
coordinates $\mathsf B,\mathsf D$ of its stencils and $\mathsf e$ of its cells;
\item one block for each \emph{isolated} coordinate, that is, for each free row and each replaced row.
\end{itemize}
Two different coordinates are \emph{adjacent} if the position between them is permitted: a label and a
pivot are adjacent if the pivot belongs to the group of the label and this group is not replaced; in an
auxiliary block, two coordinates are adjacent if they occur together in a row of a template, so that the
private coordinates of a template are adjacent to each other and to the coordinates of its characters,
and $u_l$ is adjacent to $v_l$; there are no other adjacencies.  In particular coordinates in different
blocks, two labels, two pivots, private coordinates of two different templates, and repair coordinates
with different indices $l$ are never adjacent.

Let $\mathfrak S$ be the span of the formal arrays of all rows.  Since each row involves coordinates of one
block only,
\[
     \mathfrak S=\bigoplus_{\text{blocks }\mathsf b}\mathfrak S_{\mathsf b},
\]
where $\mathfrak S_{\mathsf b}$ is the span of the rows of the block $\mathsf b$; for an isolated
coordinate it is the line of its diagonal position.  By Lemma~\ref{lem:formalindep},
$\mathfrak S_{\mathsf O}$ consists of the arrays $\mathsf D$ supported on the diagonal and on the
positions between adjacent coordinates of\/ $\mathsf O$ such that $\mathsf I_j(\mathsf D)=0$ for every
label $j$ of a group which is not replaced and $\mathsf D_{jj}=0$ for every label of a replaced group.  A
\emph{relation} at $x$ is a nonzero $\mathsf T\in\mathfrak S$ with $\mathsf P\mathsf T\mathsf P^\tr=0$;
it \emph{involves} the rows which have a nonzero coefficient when $\mathsf T$ is written as a combination
of rows, and this is well defined because the rows are formally independent.  For vectors
$\mathsf u,\mathsf v$ indexed by the elementary coordinates we write
$\mathsf u\odot\mathsf v=\tfrac12(\mathsf u\mathsf v^\tr+\mathsf v\mathsf u^\tr)$, and $\mathsf u_{\mathsf b}$
for the part of\/ $\mathsf u$ in a block $\mathsf b$; we say that $\mathsf u$ \emph{meets} $\mathsf b$ if
$\mathsf u_{\mathsf b}\ne0$.

\smallskip\noindent\emph{Standing assumptions.}
The following properties of the first derivatives of the scalar fields at $x$ are assumed.  The first
three fail only on sets of codimension greater than $n$, by the lemmas indicated; the fourth is arranged
by the replacements.  How they are combined with Lemma~\ref{lem:generic} is explained in Steps~2 and~3
of the proof of Proposition~\ref{prop:rows}.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3em]
\item For every set of at most $L_{\rm list}$ elementary coordinates, the matrix of their covectors has
kernel of dimension at most one (first part of the proof of Lemma~\ref{lem:special}).
\item No relation has more than $3n$ nonzero coefficients on free rows (Lemma~\ref{lem:long}).
\item Every formal array as in Lemma~\ref{lem:sampling} with $\mathsf P\mathsf T\mathsf P^\tr=0$ has rank
at most two (Lemma~\ref{lem:special} with $\mathsf t=0$).
\item For every group $g$ which is not replaced at $x$ the covectors of the list $\mathcal U_g$ are
linearly independent, and for every auxiliary block which is not replaced at $x$ the covectors of all
coordinates of\/ $\Psi^a$ are linearly independent (Step~2 of Proposition~\ref{prop:rows}).
\end{enumerate}

\begin{lemma}[Relations with many free coefficients]\label{lem:long}
For every row system and generic scalar fields, the squares $\alpha_i^2$ satisfy no relation with more
than $3n$ nonzero coefficients on free rows.  The same holds for the rows $\Gamma_i(x,\theta)$ of
\eqref{eq:rows}, simultaneously for all $\theta$, after an arbitrarily small further perturbation of the
free potentials with the cutoffs $\zeta_i$ and the coefficients $\mathsf a_{il}$ fixed.
\end{lemma}
\begin{proof}
First require that every set of $2n$ covectors of free rows spans $X$; there are finitely many sets and
each failure has codimension $n+1$.  Fix a set $\mathcal I$ of $2n$ free rows and consider the relations
whose coefficients $\mathsf t_i$ are nonzero for all $i\in\mathcal I$.  For fixed coefficients and a
fixed angle, a variation $\dot\alpha_i$ of the covectors of\/ $\mathcal I$ changes the left-hand side of the
relation by $2\sum_{i\in\mathcal I}\mathsf t_i\,\alpha_i\odot\dot\alpha_i$, which ranges over all of\/
$\Sym^2X$ because the vectors $\mathsf t_i\alpha_i$ span $X$; the Hessian terms of \eqref{eq:rows} do not
change.  Hence for fixed coefficients the relation defines a set of codimension $N$ in the space of
first derivatives.  The coefficients form a projective space of dimension at most $q-1$, so the first
derivatives admitting such a relation form a set of codimension at least $N-(q-1)=2n+1$, and at least
$2n+1-p>n$ when the angle is included as a parameter; see \eqref{eq:long-count}.  A relation with more
than $3n$ nonzero free coefficients is of this kind for some $\mathcal I$, and there are finitely many
sets $\mathcal I$.  Thus the failure of the statement is contained in finitely many sets of codimension
greater than $n$, and greater than $n$ plus the dimension of\/ $\TT^p$ in the second case.
\end{proof}

\begin{lemma}[The common null vector]\label{lem:shortnull}
Assume \textup{(G1)--(G3)}.  If there is a relation at $x$, there is a vector
$\mathsf u\in\ker\mathsf P$, unique up to a factor and supported on at most $2(\Delta+1)$ elementary
coordinates, such that every relation at $x$ is of the form $\mathsf u\odot\mathsf v$.
\end{lemma}
\begin{proof}
The relations and zero form a real vector space $\mathfrak R$.  By (G2) and (G3) each of its elements has
rank at most two.  Let $\mathsf S$ be the set of coordinates at which some element of\/ $\mathfrak R$ has a
nonzero column.  For each coordinate of\/ $\mathsf S$ the elements of\/ $\mathfrak R$ whose column there
vanishes form a proper subspace, and a real vector space is not a finite union of proper subspaces; so
some relation has nonzero columns exactly at $\mathsf S$, and $|\mathsf S|\le2(\Delta+1)$ by
Lemma~\ref{lem:sparse}.  By (G1) the matrix $\mathsf P_{\mathsf S}$ of the covectors of\/ $\mathsf S$ has
kernel of dimension at most one.  The kernel of
$\mathsf T\mapsto\mathsf P_{\mathsf S}\mathsf T\mathsf P_{\mathsf S}^\tr$ on symmetric arrays indexed by
$\mathsf S$ is $(\ker\mathsf P_{\mathsf S})\odot\RR^{\mathsf S}$: this is clear in a basis adapted to the
kernel.  Since a relation exists, the kernel is a line $\RR\mathsf u$, and
$\mathfrak R\subset\mathsf u\odot\RR^{\mathsf S}$.
\end{proof}

\begin{lemma}[Arrays without entries between blocks]\label{lem:blocks}
Let $\mathsf u,\mathsf v$ be vectors indexed by the elementary coordinates such that all entries of\/
$\mathsf u\odot\mathsf v$ at positions between different blocks vanish.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If\/ $\mathsf u$ meets at least three blocks, then $\mathsf v=0$.
\item If\/ $\mathsf u$ meets exactly two blocks $\mathsf b,\mathsf c$, then there is a number $\lambda$
with $\mathsf v=\lambda(\mathsf u_{\mathsf b}-\mathsf u_{\mathsf c})$, and
$\mathsf u\odot\mathsf v=\lambda\bigl(\mathsf u_{\mathsf b}\mathsf u_{\mathsf b}^\tr-\mathsf u_{\mathsf c}\mathsf u_{\mathsf c}^\tr\bigr)$.
\item If\/ $\mathsf u$ meets exactly one block, then $\mathsf v$ is supported in that block.
\end{enumerate}
\end{lemma}
\begin{proof}
For blocks $\mathsf b\ne\mathsf c$ the hypothesis says
$\mathsf u_{\mathsf b}\mathsf v_{\mathsf c}^\tr+\mathsf v_{\mathsf b}\mathsf u_{\mathsf c}^\tr=0$.  If\/
$\mathsf u_{\mathsf b}\ne0$ and $\mathsf u_{\mathsf c}=0$ this gives $\mathsf v_{\mathsf c}=0$, which
proves (c).  If both are nonzero, the two matrices of rank at most one are opposite, so either both
vanish or their column spaces coincide; in either case there is $\lambda_{\mathsf b\mathsf c}$ with
$\mathsf v_{\mathsf b}=\lambda_{\mathsf b\mathsf c}\mathsf u_{\mathsf b}$ and
$\mathsf v_{\mathsf c}=-\lambda_{\mathsf b\mathsf c}\mathsf u_{\mathsf c}$.  If\/ $\mathsf u$ meets three
blocks $\mathsf b,\mathsf c,\mathsf d$, comparing the three pairs gives
$\lambda_{\mathsf b\mathsf c}=\lambda_{\mathsf b\mathsf d}$,
$-\lambda_{\mathsf b\mathsf c}=\lambda_{\mathsf c\mathsf d}$ and
$-\lambda_{\mathsf b\mathsf d}=-\lambda_{\mathsf c\mathsf d}$, hence all three vanish and $\mathsf v$
vanishes on the three blocks; by the first case it vanishes on all other blocks as well.  This proves
(a).  In case (b), $\mathsf v$ vanishes outside $\mathsf b\cup\mathsf c$, and the formula follows, the
entries between $\mathsf b$ and $\mathsf c$ being
$\tfrac12(-\lambda+\lambda)\,\mathsf u_{\mathsf b}\mathsf u_{\mathsf c}^\tr=0$.
\end{proof}

\begin{lemma}[Arrays of rank one in the span of the rows]\label{lem:rankone}
Let $\mathsf w\ne0$ be a vector supported in one block with $\mathsf w\mathsf w^\tr\in\mathfrak S$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item If the block is $\mathsf O$, then $\mathsf w\mathsf w^\tr$ is a multiple of the array of one pivot
row or of one shifted row.
\item If the block is $\mathsf A_a$, then $\mathsf w\mathsf w^\tr$ is a combination of the rows of a single
template, hence of at most five rows; if the template is a cell, it is a multiple of one row.
\item If the block is an isolated coordinate, $\mathsf w\mathsf w^\tr$ is a multiple of its row.
\end{enumerate}
\end{lemma}
\begin{proof}
An entry of\/ $\mathsf w\mathsf w^\tr$ between two coordinates of the support of\/ $\mathsf w$ is nonzero,
so any two coordinates of the support are adjacent.  Statement (c) is trivial.

(a) The support contains at most one label $j$ and at most one pivot $a$.  If it is $\{a\}$, the array is
a multiple of the pivot square.  If it is $\{j\}$, the condition $\mathsf I_j=0$, or
$\mathsf D_{jj}=0$, gives $\mathsf w_j^2=0$, which is excluded.  If it is $\{j,a\}$, then $j$ and $a$ are
adjacent and $\mathsf I_j(\mathsf w\mathsf w^\tr)=\mathsf w_j^2+\mathsf w_j\mathsf w_a/c_{ja}=0$, so
$\mathsf w_a=-c_{ja}\mathsf w_j$ and $\mathsf w\mathsf w^\tr$ is $\mathsf w_j^2$ times the array of
$(\beta_j-c_{ja}e_a)^2$.

(b) Write $\mathsf w\mathsf w^\tr=\sum_G\mathsf T_G$ with $\mathsf T_G$ in the span of the rows of the
template $G$.  The entries at positions involving a private coordinate of $G$ come from $\mathsf T_G$
alone, and by the computation in the proof of Lemma~\ref{lem:formalindep} they determine $\mathsf T_G$:
if all of them vanish, then $\mathsf T_G=0$.  The support of\/ $\mathsf w$ contains private coordinates of
at most one template $G_0$, so $\mathsf T_G=0$ for $G\ne G_0$; and it does contain a private coordinate,
since otherwise all $\mathsf T_G$ would vanish.  Hence $\mathsf w\mathsf w^\tr=\mathsf T_{G_0}$.  If $G_0$
is a cell, its three rows are the squares of the formal vectors $\mathsf e$, $\gamma-c\mathsf e$,
$\gamma'-c'\mathsf e$, which are linearly independent because $\gamma,\gamma'$ are independent linear
forms in the repair coordinates; a combination of the squares of independent vectors has rank equal to
the number of its nonzero coefficients, so exactly one coefficient is nonzero.
\end{proof}

For a stencil the conclusion of (b) cannot be improved: the five vectors $(1,\tau,\tau^3)$ lie on a conic,
and the squares of all points of this conic are combinations of the five rows.

We call $\mathbf 1_a$ the \emph{formal vector} of the pivot row of a pivot $a$, and
$\mathbf 1_j-c_{ja}\mathbf 1_a$ that of the shifted row of a label $j$ with pivot $a$, where $\mathbf 1_y$
denotes the coordinate vector of an elementary coordinate $y$; the array of a row is the square of its
formal vector, and its covector is the image of the formal vector under $\mathsf P$.

\begin{lemma}[Relations inside the pairing block]\label{lem:flags}
Assume \textup{(G4)}, and let $\mathsf u\ne0$ be supported in $\mathsf O$ with $\mathsf P\mathsf u=0$.
The vectors $\mathsf v$ with $\mathsf u\odot\mathsf v\in\mathfrak S$ are supported in $\mathsf O$ and
form a space of dimension at most one.  If\/ $\mathsf T=\mathsf u\odot\mathsf v\ne0$ is such an array,
one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item The support of\/ $\mathsf u$ is one pivot, whose covector vanishes at $x$, and $\mathsf T$ is a
multiple of the array of its row.
\item $\mathsf u=\mathsf A+\mathsf B$, where $\mathsf A$ and $\mathsf B$ are nonzero multiples of the
formal vectors of two different rows of the pairing block, and $\mathsf T$ is a multiple of\/
$\mathsf A\mathsf A^\tr-\mathsf B\mathsf B^\tr$.  Thus the covectors of these two rows are proportional
at $x$.
\end{enumerate}
In particular $\mathsf T$ involves at most two rows.
\end{lemma}
\begin{proof}
That $\mathsf v$ is supported in $\mathsf O$ is Lemma~\ref{lem:blocks}(c).  Write
$\mathsf T_{yz}=\tfrac12(\mathsf u_y\mathsf v_z+\mathsf u_z\mathsf v_y)$.  We use repeatedly the following
remark.  Let $\mathcal I$ be a set of pairwise non-adjacent coordinates and
$\mathcal I_{\mathsf u}$ its intersection with the support of\/ $\mathsf u$.  Since $\mathsf T_{yz}=0$ for
distinct $y,z\in\mathcal I$: if\/ $\mathcal I_{\mathsf u}\ne\varnothing$ then $\mathsf v$ vanishes on
$\mathcal I\setminus\mathcal I_{\mathsf u}$; the ratios $\mathsf v_y/\mathsf u_y$ at two different points
of\/ $\mathcal I_{\mathsf u}$ are opposite; hence $\mathsf v$ vanishes on $\mathcal I$ if\/
$\mathcal I_{\mathsf u}$ has at least three elements.  This applies to the set of all labels and to the
set of all pivots.

\emph{Labels of replaced groups.}  If\/ $\mathsf u_j\ne0$ for a label $j$ of a replaced group, then
$\mathsf T_{jj}=\mathsf u_j\mathsf v_j=0$ gives $\mathsf v_j=0$, and since $j$ has no adjacent coordinate,
$\mathsf T_{jz}=\tfrac12\mathsf u_j\mathsf v_z=0$ for all $z\ne j$; thus $\mathsf v=0$.  We may therefore
assume that all labels in the support of\/ $\mathsf u$ belong to groups which are not replaced.

\emph{Step 1: a label in the support.}  Let $\mathsf u_j\ne0$ for a label $j$ of the group $g$.  We claim
that $\mathsf v_j=0$ implies $\mathsf v=0$.  Indeed, if\/ $\mathsf v_j=0$ then
$\mathsf T_{jz}=\tfrac12\mathsf u_j\mathsf v_z$ for all $z$, so $\mathsf v$ is supported on the
coordinates adjacent to $j$, the pivots of $g$.  By (G4) the vector $\mathsf u$ is not supported in
$\mathcal U_g$, so $\mathsf u_z\ne0$ for some $z$ which is neither a label of $g$ nor a pivot of $g$; in
particular $\mathsf v_z=0$.  If $z$ is a pivot, then $\mathsf T_{zy}=\tfrac12\mathsf u_z\mathsf v_y=0$ for
every pivot $y$ of $g$, so $\mathsf v=0$.  If $z$ is a label of a group $h\ne g$, the same equation holds
for every pivot $y$ of $g$ not adjacent to $z$, that is, for all pivots of $g$ except $e_{gh}$; then
\[
     \mathsf I_j(\mathsf T)=\mathsf T_{jj}+\sum_a\mathsf T_{ja}/c_{ja}=\mathsf u_j\mathsf v_{gh}/(2c_{j,gh})=0
\]
gives $\mathsf v=0$.  This proves the claim.  Consequently $\mathsf v\mapsto\mathsf v_j$ is injective on
the space in question, which therefore has dimension at most one.  Moreover, if\/ $\mathsf T\ne0$, then
$\mathsf v_j\ne0$ at every label of the support of\/ $\mathsf u$; so by the remark this support contains
at most two labels, at which the ratios $\mathsf v_j/\mathsf u_j$ are opposite, and $\mathsf v$ vanishes
at all other labels.

\emph{Step 2: no label in the support.}  If\/ $\mathsf v_j\ne0$ for some label $j$, then
$\mathsf T_{jy}=\tfrac12\mathsf u_y\mathsf v_j=0$ for every pivot $y$ not adjacent to $j$, so the support
of\/ $\mathsf u$ consists of pivots of the group of $j$; this contradicts (G4) if the group is not replaced,
and gives $\mathsf u=0$ if it is.  Hence $\mathsf v$ is supported on pivots, and by the remark on the
support of\/ $\mathsf u$, with opposite ratios.  If\/ $\mathsf T\ne0$ the support of\/ $\mathsf u$ has
one or two elements, and the space of\/ $\mathsf v$ has dimension one.  If it is one pivot,
$\mathsf P\mathsf u=0$ says that its covector vanishes, and we are in case~(a).  If it consists of two
pivots $a,a'$, then with $\mathsf A=\mathsf u_a\mathbf 1_a$ and $\mathsf B=\mathsf u_{a'}\mathbf 1_{a'}$ we
have $\mathsf u=\mathsf A+\mathsf B$ and $\mathsf v=\rho(\mathsf A-\mathsf B)$ for some $\rho$, hence
$\mathsf T=\rho\,(\mathsf A\mathsf A^\tr-\mathsf B\mathsf B^\tr)$, which is case~(b) for two pivot rows.

\emph{Step 3: one or two labels in the support, and $\mathsf T\ne0$.}  Let $j$ be a label of the support,
$g$ its group, and $\rho=\mathsf v_j/\mathsf u_j$, which is not zero by Step~1.  Put
\[
    \mathsf A=\tfrac12\bigl(\mathsf u+\rho^{-1}\mathsf v\bigr),\qquad
    \mathsf B=\tfrac12\bigl(\mathsf u-\rho^{-1}\mathsf v\bigr),
\]
so that $\mathsf u=\mathsf A+\mathsf B$, $\mathsf v=\rho(\mathsf A-\mathsf B)$ and
\[
     \mathsf T=\rho\,\bigl(\mathsf A\mathsf A^\tr-\mathsf B\mathsf B^\tr\bigr).
\]
By Step~1 the only label in the support of\/ $\mathsf A$ is $j$, with $\mathsf A_j=\mathsf u_j$, and the
only label in the support of\/ $\mathsf B$ is the second label $j'$ of the support of\/ $\mathsf u$, if
there is one, with $\mathsf B_{j'}=\mathsf u_{j'}$; let $h$ be its group.  We read off the entries of\/
$\mathsf T$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.4em]
\item For a pivot $y$ we have $\mathsf T_{jy}=\rho\,\mathsf u_j\mathsf A_y$, which vanishes unless $y$ is
adjacent to $j$.  Hence the pivots in the support of\/ $\mathsf A$ are pivots of $g$.  In the same way
$\mathsf T_{j'y}=-\rho\,\mathsf u_{j'}\mathsf B_y$, and the pivots in the support of\/ $\mathsf B$ are pivots
of $h$, if there is a second label.
\item For distinct pivots $y,z$ we have $\mathsf A_y\mathsf A_z=\mathsf B_y\mathsf B_z$.
\item The condition $\mathsf I_j(\mathsf T)=0$ reads $\mathsf u_j+\sum_y\mathsf A_y/c_{jy}=0$, the sum being
over the pivots of $g$; similarly $\mathsf u_{j'}+\sum_y\mathsf B_y/c_{j'y}=0$.
\end{enumerate}
\emph{Two labels.}  Then $g\ne h$: otherwise $\mathsf u=\mathsf A+\mathsf B$ would be supported in
$\mathcal U_g$ by (1), contrary to (G4).  If\/ $\mathsf A_y\mathsf A_z\ne0$ for two distinct pivots, then
by (2) and (1) both are pivots of $g$ and of $h$; but two different groups have only one common pivot.
Hence the support of\/ $\mathsf A$ contains at most one pivot, and by (3) exactly one, say $a$, with
$\mathsf A_a=-c_{ja}\mathsf u_j$.  Thus $\mathsf A=\mathsf u_j(\mathbf 1_j-c_{ja}\mathbf 1_a)$ is a multiple of
the formal vector of a shifted row of $j$, and in the same way $\mathsf B$ is a multiple of the formal
vector of a shifted row of $j'$.

\emph{One label.}  Then $\mathsf B$ is supported on pivots.  By (G4) the vector $\mathsf u$ is not
supported in $\mathcal U_g$, so $\mathsf u_z\ne0$ for some pivot $z$ which is not a pivot of $g$.  Then
$\mathsf A_z=0$ by (1), so $\mathsf B_z=\mathsf u_z\ne0$, and (2) gives
$\mathsf B_y\mathsf B_z=\mathsf A_y\mathsf A_z=0$ for all pivots $y\ne z$.  Thus
$\mathsf B=\mathsf u_z\mathbf 1_z$ is a multiple of the formal vector of a pivot row.  Now (2) says that
$\mathsf A_y\mathsf A_{y'}=0$ for distinct pivots, so the support of\/ $\mathsf A$ contains at most one
pivot, and by (3) exactly one; as before $\mathsf A$ is a multiple of the formal vector of a shifted row
of $j$.

In both cases we are in case~(b).  Finally $\mathsf P\mathsf A=-\mathsf P\mathsf B$ because
$\mathsf P\mathsf u=0$, which is the statement about the covectors.
\end{proof}

\begin{proposition}[Classification of the relations]\label{prop:relations}
Assume \textup{(G1)--(G4)} at $x$, and suppose that there is a relation at $x$.  Then the relations at
$x$ and zero form a vector space of dimension one, and one of the following holds.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.4em]
\item The covector of one pivot row, free row or replaced row vanishes at $x$, and the relations are the
multiples of this row.
\item There are nonzero vectors $\mathsf A,\mathsf B$ indexed by the elementary coordinates, with
$\mathsf P\mathsf A+\mathsf P\mathsf B=0$ and $\mathsf A\mathsf A^\tr,\mathsf B\mathsf B^\tr\in\mathfrak S$,
such that the relations are the multiples of\/ $\mathsf A\mathsf A^\tr-\mathsf B\mathsf B^\tr$.  Each of
the arrays $\mathsf A\mathsf A^\tr$, $\mathsf B\mathsf B^\tr$ is a multiple of one row or a combination of
the five rows of one stencil.  Either $\mathsf A$ and $\mathsf B$ are supported in two different blocks,
or both arrays are multiples of rows of the pairing block.
\end{enumerate}
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item the relations at $x$ and zero form a vector space of dimension at most one;
\item a relation involves at most $d_{\rm row}=10$ rows;
\item a relation involves rows of at most one template of each auxiliary block;
\item a relation which involves only pivot rows involves at most two of them.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:shortnull} every relation is $\mathsf u\odot\mathsf v$ with the same $\mathsf u$, and
since it lies in $\mathfrak S$ its entries between different blocks vanish.  By
Lemma~\ref{lem:blocks}(a), $\mathsf u$ meets at most two blocks.

If\/ $\mathsf u$ meets two blocks $\mathsf b,\mathsf c$, the relations are multiples of\/
$\mathsf u_{\mathsf b}\mathsf u_{\mathsf b}^\tr-\mathsf u_{\mathsf c}\mathsf u_{\mathsf c}^\tr$ by
Lemma~\ref{lem:blocks}(b).  Because $\mathfrak S$ is the direct sum of the spaces of its blocks, both
terms lie in $\mathfrak S$, and Lemma~\ref{lem:rankone} applies to each: a term in $\mathsf O$ or at an
isolated coordinate is a multiple of one row, and a term in an auxiliary block is a combination of the
rows of one template, a multiple of a single row if the template is a cell.  This is case~(B), with
$\mathsf A=\mathsf u_{\mathsf b}$ and $\mathsf B=\mathsf u_{\mathsf c}$.

If\/ $\mathsf u$ meets one block, $\mathsf v$ is supported in the same block by
Lemma~\ref{lem:blocks}(c).  The block cannot be an auxiliary block, because $\mathsf P\mathsf u=0$ and
the covectors of the coordinates of an auxiliary block which is not replaced are independent by (G4).  If
it is an isolated coordinate, the relations are the multiples of its diagonal position, and
$\mathsf P\mathsf u=0$ says that its covector vanishes: case~(A).  If it is $\mathsf O$,
Lemma~\ref{lem:flags} gives case~(A) for a pivot row or case~(B) for two rows of the pairing block.

In all cases the space of relations has dimension one.  In case~(B) each of the two terms involves one
row or at most five rows of one stencil, which gives (ii); the two terms belong to different blocks
unless both are rows of the pairing block, which gives (iii); and a relation consisting of pivot rows
involves one or two of them, which gives (iv).
\end{proof}

Relations cannot be avoided by a generic choice of the potentials.  The proposition says that they occur
exactly when one covector vanishes, or when two of the squares which the rows can produce, namely squares
of covectors of single rows and of the covectors on the conics of the stencils, coincide.  For example,
two free covectors are proportional along curves in $M$; a free potential has critical points; and a
covector on the conic of a stencil of block~$1$ may coincide with one on the conic of a stencil of
block~$2$, which gives a relation between up to ten rows.  This is why the rows have to be corrected.
The number $d_{\rm row}=10$ comes from this last case alone; all other relations involve at most six
rows.

\begin{lemma}[Arrays with additional blocks at the repair coordinates]\label{lem:hessianblocks}
Let
\[
     \mathsf T=\mathsf T_0+\sum_{a=1,2}\ \sum_{l=1}^{26}\mathsf z^a_l\,\mathsf H^a_l ,
\]
where $\mathsf T_0\in\mathfrak S$, the $\mathsf z^a_l$ are numbers, with $\mathsf z^a=0$ if the block $a$
is replaced at $x$, and $\mathsf H^a_l$ is a nonzero symmetric array supported on the three positions of
the pair $(u_l,v_l)$ of block $a$.  If\/ $\rank\mathsf T\le2$, then for each $a$ at most eight of the
numbers $\mathsf z^a_l$, $1\le l\le26$, are nonzero.
\end{lemma}
\begin{proof}
Fix $a$ and write $\mathsf T_0=\sum_G\mathsf T_G+(\text{terms in other blocks})$ with $\mathsf T_G$ in the
span of the rows of the template $G$ of block $a$.  We consider three submatrices of\/ $\mathsf T$, each of
rank at most two.

(1) \emph{Repair coordinates.}  The principal submatrix on the repair coordinates of block $a$ is block
diagonal with respect to the pairs $(u_l,v_l)$, because repair coordinates with different indices are not
adjacent.  Let $\mathsf T_l$ be its $l$-th block.  A block diagonal matrix has rank at least the number
of its nonzero blocks, so $\mathsf T_l\ne0$ for at most two indices $l$.

(2) \emph{Private against repair coordinates.}  Let $\mathsf M$ be the submatrix whose rows are indexed by
the private coordinates and whose columns by the repair coordinates of block $a$.  Its row space is
spanned by at most two of its rows.  The row of a private coordinate of a stencil has its nonzero entries
in the pair of the character of the stencil, and the row of the private coordinate of a cell in the at
most two pairs of its two characters.  Hence there is a set $\mathcal L_1$ of at most four indices such
that all columns of\/ $\mathsf M$ belonging to pairs $l\notin\mathcal L_1$ vanish.

(3) \emph{Private coordinates.}  The principal submatrix on the private coordinates is block diagonal
with respect to the templates.  Hence at most two templates have a nonzero block there.  Let
$\mathcal L_2$ be the set of the at most two indices $l$ such that one of these templates is a stencil
with character in the pair $l$.

Now let $l\notin\mathcal L_1\cup\mathcal L_2$.  We claim that $\mathsf T_l=\mathsf z^a_l\mathsf H^a_l$.
The entries of\/ $\mathsf T$ on the pair $l$ are those of\/ $\mathsf z^a_l\mathsf H^a_l$ and of the
$\mathsf T_G$ for the templates $G$ with a character in the pair $l$.  Let $G$ be a stencil with character
$\gamma$ in the pair $l$ and coefficients $\mathsf t_\tau$.  Its entries between
$\mathsf B,\mathsf D$ and the coordinates of $\gamma$ are entries of\/ $\mathsf M$ in the pair $l$, so they
vanish: $\sum\mathsf t_\tau\tau^3=\sum\mathsf t_\tau\tau^4=0$.  Its block on $\mathsf B,\mathsf D$
vanishes because $l\notin\mathcal L_2$: $\sum\mathsf t_\tau\tau^k=0$ for $k=0,1,2$.  Five moments vanish,
so $\mathsf t=0$ and $\mathsf T_G=0$.  Let $G$ be a cell with rows $\mathsf e^2$,
$(\gamma-c\mathsf e)^2$, $(\gamma'-c'\mathsf e)^2$ and coefficients $\mathsf t_1,\mathsf t_2,\mathsf t_3$.
The entries between $\mathsf e$ and the coordinates of the pair $l$ vanish.  If only $\gamma$ is in the
pair $l$, this gives $c\,\mathsf t_2=0$, and the row of $\gamma'$ does not contribute to the pair $l$; if
both characters are in the pair $l$, it gives $c\,\mathsf t_2\gamma+c'\mathsf t_3\gamma'=0$ as a linear
form in $(u_l,v_l)$, hence $\mathsf t_2=\mathsf t_3=0$ since $\gamma,\gamma'$ are independent.  In both
cases the cell contributes nothing to the pair $l$.  This proves the claim.

By (1), $\mathsf T_l\ne0$ for at most two indices.  Hence $\mathsf z^a_l\ne0$ for at most
$|\mathcal L_1|+|\mathcal L_2|+2\le8$ indices.
\end{proof}

\subsection{Inertia, rank and spanning}
\begin{lemma}[Inertia]\label{lem:inertia}
The free potentials can be chosen so that, after any omission, every real form $Q\in\Sym^2T_xM$ of unit
norm annihilating the squares of the remaining free rows has at least $r_{\rm I}=\lfloor n/8\rfloor$
eigenvalues of each sign, of absolute value bounded below.  This holds for all free potentials in a
uniform $C^1$ neighbourhood of the chosen ones.
\end{lemma}
\begin{proof}
Temporarily let $s_{t_{\rm I}}$ of the free potentials be $t_{\rm I}=\lfloor n/4\rfloor$ functions
$\mathsf g_a$ and their sums $\mathsf g_a+\mathsf g_b$, $a<b$, the others being independent.  Outside a
set of codimension $2(n-t_{\rm I}+2)>n$ the covectors $d\mathsf g_a$ span a space of dimension at least
$t_{\rm I}-1$.  After an omission, discard the generators involved in omitted rows; the remaining
$d\mathsf g_a$ span a space $\mathsf U$ of dimension $\mathsf u\ge t_{\rm I}-2\mathsf m-1$.  A form
annihilating the squares of $d\mathsf g_a$, $d\mathsf g_b$ and $d\mathsf g_a+d\mathsf g_b$ annihilates
$d\mathsf g_a\odot d\mathsf g_b$, so $Q$ vanishes on $\mathsf U\times\mathsf U$ and induces a pairing
$\mathsf U\times(X/\mathsf U)\to\RR$.  If this pairing has rank at least $r_{\rm I}$, then $Q$ contains a
block congruent to $\bigl(\begin{smallmatrix}0&\Id\\ \Id&0\end{smallmatrix}\bigr)$ of size $2r_{\rm I}$
and has $r_{\rm I}$ eigenvalues of each sign.

It remains to exclude pairings of rank less than $r_{\rm I}$.  For fixed generators, the forms vanishing
on $\mathsf U\times\mathsf U$ with such a pairing form a projective set of dimension at most
$N-1-s_{\mathsf u}-c_{\rm I}$.  For each of them, each of the at least
$q-T_\ast-s_{t_{\rm I}}-\mathsf m$ remaining independent free covectors must lie on the quadric
$Q(\alpha,\alpha)=0$.  By \eqref{eq:inertia-count} the codimension exceeds $n$, and
Lemma~\ref{lem:generic}, applied to the closed condition that a unit form has fewer than $r_{\rm I}$
eigenvalues of some sign, gives the conclusion with a uniform lower bound for the eigenvalues.  This
bound is stable under $C^1$-small changes of all free potentials, including changes that destroy the
relations $\mathsf g_a+\mathsf g_b$, which are not used again.
\end{proof}

\begin{lemma}[Complex rank]\label{lem:complexrank}
Under the conclusion of Lemma~\ref{lem:inertia}, after any omission every nonzero complex form
annihilating the remaining free squares has rank at least $r_{\rm I}$.
\end{lemma}
\begin{proof}
One of\/ $\Real Q,\Imag Q$ is a nonzero real form annihilating the same squares, hence of rank at least
$2r_{\rm I}$, and the rank of each is at most $\rank Q+\rank\overline Q=2\rank Q$.
\end{proof}

\begin{lemma}[Squares on subspaces of codimension one and two]\label{lem:planes}
For generic scalar fields the following holds in every row system and after every omission: on every
complex subspace $\mathsf D\subset T_xM\otimes\CC$ of codimension $\mathsf t\in\{1,2\}$ the restrictions
of the remaining squares span a space of dimension at least $q+1-\Jker$ in $\Sym^2\mathsf D^*$.
\end{lemma}
\begin{proof}
Fix the omission and $\mathsf D$.  Let $\mathsf U_0\subset\Sym^2\mathsf D^*$ be the span of the $q_0$
remaining special squares and let $\mathsf s$ be the number of remaining free squares, so that
$q-\mathsf m\le q_0+\mathsf s\le q$; a replaced row is counted as special.  By
Lemmas~\ref{lem:formalindep} and~\ref{lem:special} the relations between the special squares on
$\mathsf D$ have formal rank at most six, so by Lemma~\ref{lem:sparse}
$\dim\mathsf U_0\ge q_0-6(\Delta+1)$.

Let $b_{\ker}=2\sqn$.  If\/ $\mathsf s<b_{\ker}$ there is nothing to prove.  Otherwise we must exclude
that the free squares increase the dimension by at most $\mathsf s-b_{\ker}$.  In that case there is a
set $\mathcal I$ of\/ $\mathsf s-b_{\ker}$ free rows such that
$\mathsf U_{\mathcal I}=\mathsf U_0+\operatorname{span}\{\alpha_i^2|_{\mathsf D}:i\in\mathcal I\}$
contains all the remaining squares.  Its annihilator $\mathsf L\subset\Sym^2\mathsf D$ has dimension at
least $b_{\ker}$, and each of its nonzero elements, regarded as a form on $X\otimes\CC$, annihilates all
remaining free squares and therefore has rank at least $r_{\rm I}$ by Lemma~\ref{lem:complexrank}.

Fix $\mathsf D$, the special data and the covectors of $\mathcal I$, and choose independent
$Q_1,\dots,Q_{b_{\ker}}\in\mathsf L$.  Their common zero set in $\mathsf D^*$ has codimension at least
$b_{\ker}$: this is clear where their differentials are independent, and the other points lie in the
radicals of nonzero combinations of the $Q_k$, which have dimension at most
$\dim\mathsf D-(2b_{\ker}-1)$ since $2b_{\ker}-1<r_{\rm I}$, so that with the $b_{\ker}-1$ parameters of
the combination they fill a set of codimension at least $b_{\ker}$.  The $b_{\ker}$ free covectors not in
$\mathcal I$ vary independently and each must lie in this zero set, which costs $b_{\ker}^2$.  The
subspace $\mathsf D$ costs at most $2(n-2)$ parameters, and $b_{\ker}^2-2(n-2)>n$ by
\eqref{eq:plane2-count}.  The count is made on the constructible set where $\mathsf L$ has the stated
dimension and minimal rank, and passes to real first derivatives as in the proof of
Lemma~\ref{lem:special}.  Lemma~\ref{lem:generic} applies to the closed condition that the rank is too
small for some point of the Grassmannian.  The rank is then at least
$q_0-6(\Delta+1)+\mathsf s-b_{\ker}\ge q+1-\Jker$.
\end{proof}

\begin{lemma}[Spanning by primary squares]\label{lem:deletion-rows}
For generic scalar fields, in every row system and after every omission, the remaining squares together
with any $k_0$ of the tensors $\beta_j^2$ annihilate no nonzero real form $Q\in\Sym^2T_xM$.
\end{lemma}
\begin{proof}
Let the row system have $\mathsf j$ special rows, of which $\mathsf a$ are omitted, and let $\mathsf b$
free rows be omitted, $\mathsf a+\mathsf b\le\mathsf m$.  The $\mathsf j-\mathsf a+k_0$ special rows and
primary diagonals are formally independent by Lemma~\ref{lem:formalindep}, and their relations have rank
at most two by Lemma~\ref{lem:special}, so they span a space of dimension at least
$\mathsf j-\mathsf a+k_0-2(\Delta+1)$ by Lemma~\ref{lem:sparse}.  The forms annihilating them form a
projective space of dimension at most $N-1-\mathsf j+\mathsf a-k_0+2(\Delta+1)$, and for each of them the
$q-\mathsf j-\mathsf b$ free covectors must lie on a quadric.  The codimension is at least
\[
    q+k_0-N+1-\mathsf a-\mathsf b-2(\Delta+1)\ \ge\ k_0-2n-\mathsf m-2\Delta-1>n
\]
by \eqref{eq:spanning-count}, and Lemma~\ref{lem:generic} applies to the finitely many choices.
\end{proof}

\section{The space of surjective coefficient maps}\label{app:topology}

This appendix proves the connectivity statement used in Proposition~\ref{prop:Erows}.  That proof applies
it at the points of $M$ and also to limits of the data along sequences of points; we therefore begin by
listing what is used.

\smallskip\noindent\emph{Data.}  Let $\mathbb S$ be the space of real symmetric matrices of size $2n-1$.
We are given a subspace of dimension $n$ of\/ $\RR^{2n}$; subspaces of dimension $2n$ of\/ $\mathbb S$
depending smoothly on $\theta\in\TT^p$; and linear forms $\mathsf t_j(\theta)$ on these subspaces,
$1\le j\le4n$, also smooth in $\theta$, such that for every $\theta$ any $k_1$ of them span the dual
space.  At a point $x\in M$ these are $E_x$, $W_{x,\theta}$ and $\mathsf t_j=\omega_j\beta_j^2|_W$, with
the spanning property (R3); to keep the notation of Section~\ref{ss:Erows} we write $E_x$ and
$W_{x,\theta}$, or $W$, also in the general case.  The primary characters $b_j$ are those of
Lemma~\ref{lem:integral}.  No other property of the point $x$ enters.

Let $\mathbb P_x=\bigoplus_j\Hom(\RR^4,E_x)$, let $\mathbb U$ be a finite dimensional space of
trigonometric polynomials on $\TT^p$ with values in $\Hom(\mathbb S,E_x)$, and for $\cA\in\mathbb P_x$
let
\[
     C_{\cA}(\theta)=\sum_{j=1}^{4n}\cA_j\,\mathsf r(b_j\cdot\theta)\otimes\mathsf t_j(\theta)\colon\ W_{x,\theta}\to E_x .
\]
Let $G_1\subset\mathbb P_x\oplus\mathbb U$ be the set of pairs $(\cA,\mathsf u)$ for which
$C_{\cA}(\theta)+\mathsf u(\theta)|_{W_{x,\theta}}$ is onto for every $\theta$, and
$G_0=\{\cA:(\cA,0)\in G_1\}$; in the notation of the proof of Proposition~\ref{prop:Erows} these are the
sets $G_1(k)$ and $G_0(k)$, with $\mathbb P_x=\Pi\,\mathbb P$ and with $\Pi\,\mathbb U$ in place of\/
$\mathbb U$.  We put
\[
\begin{gathered}
    \mathsf H_0=\mathbb P_x,\qquad\mathsf H_1=\mathbb P_x\oplus\mathbb U,\qquad
    \mathsf B=\TT^p\times\PP(E_x^*),\\
    \dim\mathsf B=p+n-1,\qquad\mathsf c=2n-\dim\mathsf B=n+1-p .
\end{gathered}
\]
A point $\mathsf z=(\theta,[\lambda])\in\mathsf B$ and an element $(\cA,\mathsf u)\in\mathsf H_1$ define
the functional
\[
    \mathcal S(\cA,\mathsf u;\mathsf z)=\lambda\circ(C_{\cA}+\mathsf u)\big|_{W_{x,\theta}}\in W_{x,\theta}^*,
\]
defined up to the scaling of\/ $\lambda$; it is a section of the bundle
$\xi=\Hom(\mathcal L,W^*)$ over $\mathsf B$, where $\mathcal L$ is the tautological line bundle of\/
$\PP(E_x^*)$.  Let $\mathsf J_1=\{\mathcal S=0\}\subset\mathsf H_1\times\mathsf B$ and
$\mathsf J_0=\mathsf J_1\cap(\mathsf H_0\times\mathsf B)$.  The set $G_i\subset\mathsf H_i$ is the
complement of the projection of\/ $\mathsf J_i$: the map
$C_{\cA}+\mathsf u$ fails to be onto at $\theta$ exactly when some $\lambda\ne0$ annihilates its image.

\begin{lemma}[Structure of the incidence]\label{lem:incidence}
For $i=0,1$ the set $\mathsf J_i$ is a smooth manifold of dimension $\dim\mathsf H_i-\mathsf c$, and a
vector bundle over $\mathsf B$.  There is a closed set $\mathsf T_i\subset\mathsf H_i$, with
$\mathsf T_0=\mathsf T_1\cap\mathsf H_0$, such that for every point of\/ $\mathsf H_i\setminus\mathsf T_i$
the equation $\mathcal S=0$ has at most one solution $\mathsf z$, and at a solution the derivative
$d_{\mathsf z}\mathcal S$ is injective.  The sets $\mathsf T_i$ and
$\mathsf J_i\cap(\mathsf T_i\times\mathsf B)$ are contained in countable unions of smooth images of
manifolds whose dimensions are at most $\dim\mathsf H_i-b_\ast$ and $\dim\mathsf J_i-(b_\ast-\mathsf c)$,
respectively, with $b_\ast$ as in Lemma~\ref{lem:num-pencil}.
\end{lemma}
\begin{proof}
By \eqref{eq:freejets} the values $\mathsf G_j(b_j\cdot\theta)$ can be prescribed arbitrarily at a given
$\theta$ by varying $\cA$, and the forms $\mathsf t_j$ span $W^*$.  Hence for fixed $\mathsf z$ the
map $\cA\mapsto\mathcal S(\cA,\mathsf u;\mathsf z)$ is a linear surjection onto $\xi_{\mathsf z}$, of rank
$2n$.  This shows that $\mathsf J_i\to\mathsf B$ is a vector bundle and gives the dimension.

Let $\mathsf T_i$ be the set of points for which there are two distinct solutions, or a solution with a
nonzero vector in the kernel of $d_{\mathsf z}\mathcal S$.  Since $\mathsf B$ is compact, limits of such
points are of the same kind: if two solutions merge, their normalized difference converges to a kernel
vector.  Hence $\mathsf T_i$ is closed.  We count conditions in three cases.

(1) \emph{Two solutions with different lines $[\lambda]\ne[\lambda']$.}  The two functionals can be
prescribed independently by varying each $\mathsf G_j$, so the two equations have rank $4n$ in $\cA$, and
the two points cost $2\dim\mathsf B$ parameters.  The codimension is $2\mathsf c$.

(2) \emph{Two solutions with the same line and different angles $\theta\ne\theta'$.}  By
Lemma~\ref{lem:integral} at least $L_{\rm sep}$ primary characters take different values at $\theta$ and
$\theta'$, and for $\mathsf t\ne\mathsf t'$ modulo $2\pi$ the vectors
$\mathsf r(\mathsf t),\mathsf r(\mathsf t')$ are independent: their first harmonics are proportional only
if $\mathsf t'=\mathsf t+\pi$, with factor $-1$, and then their second harmonics are equal.  Keeping the
values at $\theta$ fixed, the coefficients of these characters at $\theta'$ are still free.  Any
$k_1$ of the $\mathsf t_j$ span $W^*$, and a set of $L_{\rm sep}$ distinguishing characters becomes a set
of $k_1$ characters after adding $k_1-L_{\rm sep}$ others; hence the forms of the distinguishing
characters span a space of dimension at least $r_{\rm sep}=2n-k_1+L_{\rm sep}$.  The joint
rank is at least $2n+r_{\rm sep}$ and the parameters number $2p+n-1$, so the codimension is at least
$n+1+r_{\rm sep}-2p$.

(3) \emph{A solution with a kernel vector.}  If the kernel vector is tangent to $\PP(E_x^*)$, a second
line annihilates the image at the same angle, and the count of case~(1) applies.  Otherwise its component
$\omega$ along $\TT^p$ is nonzero, and $b_j\cdot\omega\ne0$ for all but at most $p-1$ of the primary
characters, hence for at least $k_1$ of them, whose forms $\mathsf t_j$ span $W^*$.  By \eqref{eq:freejets} the angular
derivatives of the corresponding coefficients can be varied with the values fixed, which makes the
derivative equation independent of the value equation and of rank $2n$.  The point and the direction cost
$2\dim\mathsf B-1$ parameters, and the codimension is at least $2\mathsf c+1$.

Near each configuration the independent equations just counted define, by the implicit function theorem,
a submanifold containing the nearby configurations; countably many of them suffice.  Projecting to
$\mathsf H_i$ gives the bound $b_\ast=\min\{2\mathsf c,\,n+1+r_{\rm sep}-2p\}$ for $\mathsf T_i$, and
keeping the first solution gives the bound for the part of\/ $\mathsf J_i$ over $\mathsf T_i$.  The counts
are the same for $i=0$ and $i=1$, because the variations used are those of\/ $\cA$.
\end{proof}

\begin{lemma}[Removing sets of large codimension]\label{lem:removal}
Let\/ $\mathsf T$ be a closed subset of a manifold $\mathsf H$ contained in a countable union of smooth
images of manifolds of dimension at most $\dim\mathsf H-\mathsf b$.  Then the inclusion
$\mathsf H\setminus\mathsf T\to\mathsf H$ induces isomorphisms on homology with arbitrary local
coefficients in degrees $j<\mathsf b-1$, and on $\pi_0$ and $\pi_1$ if\/ $\mathsf b>2$.
\end{lemma}
\begin{proof}
A smooth singular simplex of dimension less than $\mathsf b$ can be moved off each of the countably many
images by an arbitrarily small perturbation, fixed near any part of its boundary already disjoint from
$\mathsf T$: finitely many vector fields spanning the tangent spaces near the simplex give a family of
perturbations, and by Sard's theorem applied to the difference map almost every member of the family
misses a given image \cite[Ch.~3]{hirsch-transversality}; a countable union of null sets is null.
Applying this to the simplices of a cycle and of a bounding chain, in order of dimension, gives the
statement about homology; the same argument for paths and discs gives the last one.
\end{proof}

\begin{lemma}[Connectivity]\label{lem:connectivity}
For all data as above and every $\mathbb U$, the homotopy fibre of the inclusion $G_0\to G_1$ over any
point of $G_1$ is nonempty and $n$-connected.
\end{lemma}
\begin{proof}
Let $\mathsf H_i'=\mathsf H_i\setminus\mathsf T_i$ and
$\mathsf J_i'=\mathsf J_i\cap(\mathsf H_i'\times\mathsf B)$.  By Lemma~\ref{lem:incidence} the projection
$\mathsf J_i'\to\mathsf H_i'$ is an injective immersion, and it is proper because $\mathsf B$ is compact.
Its image $\Delta_i$ is a closed submanifold of codimension $\mathsf c$ of\/ $\mathsf H_i'$, and
$G_i=\mathsf H_i'\setminus\Delta_i$.  At a point of\/ $\Delta_i$ with solution $\mathsf z$ the normal
space of\/ $\Delta_i$ is the cokernel in
\[
    0\longrightarrow T_{\mathsf z}\mathsf B\xrightarrow{\ d_{\mathsf z}\mathcal S\ }\xi_{\mathsf z}\longrightarrow\nu\Delta_i\longrightarrow0 ,
\]
a tangent vector of\/ $\mathsf H_i$ being mapped to the derivative of\/ $\mathcal S$ in its direction.
Since already the variations of\/ $\cA$ map onto $\xi_{\mathsf z}$, the subspace $\mathsf H_0$ is
transverse to $\Delta_1$, with $\Delta_0=\Delta_1\cap\mathsf H_0$ and the same normal bundle; in both cases
the orientation system of the normal bundle is pulled back from the local system
$\mathcal O=\operatorname{or}(\det\xi\otimes\det T^*\mathsf B)$ on $\mathsf B$.

By Lemma~\ref{lem:num-pencil}, $b_\ast>n+3$, $b_\ast-\mathsf c>p+2$ and $\mathsf c>2$.  The vector space
$\mathsf H_i$ is contractible, so by Lemma~\ref{lem:removal} the reduced homology of\/ $\mathsf H_i'$
vanishes through degree $n+2$.  For $1\le j\le n+1$, the long exact sequence of the pair, excision and the
Thom isomorphism give
\[
   H_j(G_i;\ZZ)\cong H_{j+1}(\mathsf H_i',G_i;\ZZ)\cong H_{j+1-\mathsf c}(\mathsf J_i';\mathcal O)
     \cong H_{j+1-\mathsf c}(\mathsf B;\mathcal O),
\]
where the last isomorphism uses Lemma~\ref{lem:removal} in $\mathsf J_i$, which is permitted since
$j+1-\mathsf c\le p+1<b_\ast-\mathsf c-1$, and the contraction of the vector bundle $\mathsf J_i$ to its
zero section.  These isomorphisms are compatible with the inclusion $\mathsf H_0\subset\mathsf H_1$, by
transversality and the identification of the normal bundles.  Hence $G_0\to G_1$ induces isomorphisms on
$H_j$ for $j\le n+1$.  Both spaces are nonempty and simply connected, by Lemma~\ref{lem:removal} applied
first to $\mathsf T_i$ and then to $\Delta_i$, whose codimensions exceed two.  The mapping cylinder pair
is therefore simply connected with vanishing relative homology through degree $n+1$, and the relative
Hurewicz theorem \cite[Theorem~4.32]{hatcher} shows that its relative homotopy groups vanish through
degree $n+1$.  By the long exact sequence these are the homotopy groups of the homotopy fibre shifted by
one, so the fibre is $n$-connected; it is nonempty and connected because both spaces are connected and
$G_1$ is simply connected.
\end{proof}

\section{Real characteristic covectors of prescribed sign}\label{app:char}

This appendix proves the statements used in Proposition~\ref{prop:signed}.  We work at a point
$y=(x,\theta)$ of\/ $\mathsf Y=D\times\TT^p$, where $D$ is the closed core of a chart of $M$, with the
notation
\[
\begin{gathered}
   X=T_x^*M,\qquad W=\ker\Gamma_0\subset\Sym^2T_xM,\qquad C=C_{\cA}\colon W\to E,\qquad K=\ker C,\\
   W_u=\{Q\in W\otimes\CC:Qu=0\},\qquad\mathsf R_u=\ker\sM(u)\subset X\otimes\CC,\qquad K_u=(K\otimes\CC)\cap W_u ,
\end{gathered}
\]
so that $\mathsf R_u$ and $K_u$ are the right and left kernels of the reduced symbol at $u$.  We write
$\mathsf H=(W\otimes\CC)^*$, $[u\upsilon]\in\mathsf H$ for the functional $Q\mapsto Q(u,\upsilon)$, and
$\mathsf P\subset X$ for the image of $d\Psi_x^\tr$, the span of the covectors of all characters.  A
\emph{direction} is a point of the complex projective space $\PP(X\otimes\CC)$; dimensions of sets of
directions are complex dimensions of constructible sets, the empty set having dimension $-\infty$.  The
constants $\rhi=96$, $\kpl$, $d_{\rm exc}$, $\Ngrp$, $\Jker$ are those of Section~\ref{sec:numerics}.  For
$\upsilon\in\mathsf R_u$ the functional $[u\upsilon]$ vanishes on $K$, so there is a unique
\begin{equation}\label{eq:lambda}
    \lambda_u(\upsilon)\in E^*\otimes\CC\qquad\text{with}\qquad\lambda_u(\upsilon)(CQ)=Q(u,\upsilon)\quad(Q\in W).
\end{equation}
It is the $E$-component of the normal coefficient $e_\upsilon$ of \eqref{eq:designXf}; since $A_\infty$ is
the identity on $E$, the normal speed is at least $|\lambda_u(\upsilon)|$.

\subsection{Variations of the coefficients}
\begin{lemma}\label{lem:jets}
Let\/ $\zeta$ be a cutoff equal to one near $D$, and consider the perturbations
$\cA_j+\zeta\,\Pi_E\mathsf h_j$ with constant matrices $\mathsf h_j\in\Hom(\RR^4,\RR^{2n})$, where
$\Pi_E$ is the projection onto $E$.  For small $\mathsf h=(\mathsf h_j)$ the map
$\mathsf h\mapsto K_{\mathsf h}(y)\in\Gr(n,W_y)$ is a submersion at every $y\in\mathsf Y$.  Moreover the
values and the angular derivatives of the coefficients $\mathsf G_j$ at a given $y$ can be varied
independently.
\end{lemma}
\begin{proof}
The second statement is \eqref{eq:freejets}.  At a point of\/ $\mathsf Y$ the parameters $\mathsf h_j$
give all variations of the $\cA_j$, and by (R3) and the remark after Proposition~\ref{prop:Erows} every
$\dot C\in\Hom(W,E)$ is obtained.  Differentiating $CQ=0$ gives the variation
$\dot K=-C^\dagger\dot C|_K\in\Hom(K,K^\perp)$, which is an arbitrary tangent vector of the Grassmannian.
The lower bound for $C$ gives a common radius.
\end{proof}

\subsection{Exceptional directions of a fixed pencil}
In this subsection the background, that is $W$, the covectors $\beta_j$ and $\mathsf P$, is fixed and
satisfies \textup{(R2)}--\textup{(R5)}, and $K$ varies in the Grassmannian $\Gr(n,W\otimes\CC)$.

\begin{lemma}\label{lem:onedirection}
For every linear subspace $\mathsf D_0\subset\mathsf H$, the directions $[u]$ for which
$[u\upsilon]\in\mathsf D_0$ for some $\upsilon\ne0$ form a set of dimension at most
$2\Jker+\dim\mathsf D_0+2$.  In particular the directions for which $Q\mapsto Q(u,\cdot)$ does not map
$W\otimes\CC$ onto $X^*\otimes\CC$ form a set of dimension at most $2\Jker+2$.
\end{lemma}
\begin{proof}
At linearly independent $u,\upsilon$ the differential of $(u,\upsilon)\mapsto[u\upsilon]$ has image
$[uX]+[\upsilon X]$, whose annihilator is $W_u\cap W_\upsilon$; by \eqref{eq:Wu} its rank is at least
$2n-\Jker$, so modulo $\mathsf D_0$ there are at least $2n-\Jker-\dim\mathsf D_0$ independent equations
and the pairs form a set of dimension at most $\Jker+\dim\mathsf D_0$.  For $\upsilon$ proportional to $u$
the condition is $[u^2]\in\mathsf D_0$, whose differential $2[uX]$ has rank at least $n+1-\Jker$, with the
same conclusion.  The last statement is the case $\mathsf D_0=0$, since the transpose of the evaluation
map is $\upsilon\mapsto[u\upsilon]$.
\end{proof}

\begin{lemma}\label{lem:initialpencil}
Outside a subset of\/ $\Gr(n,W\otimes\CC)$ of codimension greater than $n+1+p$, every direction with
$Q\mapsto Q(u,\cdot)$ onto has corank less than $2\sqn$, and among these directions those with
$Q(u,u)=0$ for all $Q\in K$ form a set of dimension less than $d_{\rm exc}$.
\end{lemma}
\begin{proof}
At such a direction the map sending a frame $(Q_1,\dots,Q_n)$ of $K$ to the matrix with rows
$Q_i(u,\cdot)$ is a submersion onto the square matrices.  Corank at least $2\sqn$ has codimension at
least $4\sqn^2$ there, the passage from frames to their spans preserves codimensions, and the direction
costs $n-1$ parameters; the result exceeds $n+1+p$ by \eqref{eq:pencil-count}.  The equations
$Q(u,u)=0$, $Q\in K$, have differential $2\sM(u)$, of rank at least $n-2\sqn+1$, whose kernel contains
$u$; so the projective solution set has dimension at most $2\sqn-2<d_{\rm exc}$.
\end{proof}

At a direction of positive corank $\mathsf j=\dim\mathsf R_u$ outside the sets just excluded, the locus
of covectors of corank at least $\mathsf j$ is defined near $u$ by the vanishing of a Schur complement
with values in $\Hom(\mathsf R_u,K_u^*)$, whose differential is
\begin{equation}\label{eq:schurdiff}
     \dot\xi\longmapsto\bigl((\upsilon,Q)\mapsto Q(\dot\xi,\upsilon)\bigr),\qquad\upsilon\in\mathsf R_u,\ Q\in K_u .
\end{equation}
We call it the \emph{Schur differential}; it is \emph{onto on a subspace} $\mathsf P'\subset X\otimes\CC$
if its restriction to $\mathsf P'$ is onto.

The next two lemmas bound the set of $K$ for which a condition fails at many directions.  The method is
to count conditions at $\mathsf L$ directions at once.  Throughout, a set which is defined on a manifold
by equations whose differentials have rank at least $\mathsf r$ at each of its points has codimension at
least $\mathsf r$, because near each of its points it is contained in a submanifold of that codimension.

\begin{lemma}[Variations which preserve the kernels]\label{lem:kernelfamily}
Let $u_1,\dots,u_{\mathsf L}$ be directions at which $Q\mapsto Q(u_i,\cdot)$ is onto and which have
coranks $\mathsf j_i>0$ for $K$, and suppose that the left kernels $K_{u_i}$ are in direct sum.  Let
$(Q^i_a)_{a\le\mathsf j_i}$ be bases of the $K_{u_i}$, completed by vectors $Q'_c$ to a basis of $K$, and
let
\[
    \mathsf X_i=\bigl\{\mathsf D\in W\otimes\CC:\ \mathsf D(u_i,\cdot)=0,\ \ \mathsf D(u_k,\upsilon)=0
       \text{ for all }k\text{ and all }\upsilon\in\mathsf R_{u_k}\bigr\}.
\]
For $\underline{\mathsf D}=(\mathsf D^i_a)$ with $\mathsf D^i_a\in\mathsf X_i$ let $K(\underline{\mathsf D})$
be the span of the vectors $Q^i_a+\mathsf D^i_a$ and $Q'_c$.  If\/ $\underline{\mathsf D}$ is small, then
$K(\underline{\mathsf D})$ has dimension $n$, and at every $u_i$ its right kernel is $\mathsf R_{u_i}$ and
its left kernel is spanned by the $Q^i_a+\mathsf D^i_a$, $a\le\mathsf j_i$; in particular the coranks are
the same as for $K$ and the left kernels are in direct sum.  Moreover, with
$\mathsf j_\ast=\sum_k\mathsf j_k$,
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
\item $\dim\mathsf X_i\ge n-\mathsf j_\ast+\mathsf j_i$;
\item if $u_i\notin\mathsf R_{u_i}$, then for every nonzero $\mathsf z\in\mathsf R_{u_i}$ and every subspace
$\mathsf P'\subset X\otimes\CC$ of dimension $\mathsf l'$ the linear map
$\mathsf X_i\to\mathsf P'^*$, $\mathsf D\mapsto\mathsf D(\mathsf z,\cdot)|_{\mathsf P'}$, has rank at least
$\mathsf l'-\Jker-\mathsf j_\ast+\mathsf j_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Every vector of the new basis vanishes on $(u_k,\upsilon)$ for $\upsilon\in\mathsf R_{u_k}$: the old ones
by the definition of\/ $\mathsf R_{u_k}$, and the $\mathsf D^i_a$ by the definition of\/ $\mathsf X_i$.
Hence the right kernel of $K(\underline{\mathsf D})$ at $u_k$ contains $\mathsf R_{u_k}$.  The corank is
upper semicontinuous, so for small $\underline{\mathsf D}$ it is at most $\mathsf j_k$; thus it equals
$\mathsf j_k$ and the right kernel is $\mathsf R_{u_k}$.  The vectors $Q^k_a+\mathsf D^k_a$,
$a\le\mathsf j_k$, are independent and satisfy $(Q^k_a+\mathsf D^k_a)(u_k,\cdot)=0$, because
$\mathsf D^k_a(u_k,\cdot)=0$; so they span the left kernel, which has dimension $\mathsf j_k$.  Being in
direct sum is an open condition.

(a) The space $\mathsf X_i$ is the annihilator in $W\otimes\CC$ of\/
$[u_iX]+\sum_k[u_k\mathsf R_{u_k}]$.  The term with $k=i$ is contained in $[u_iX]$, which has dimension at
most $n$, and the others have dimensions $\mathsf j_k$.  Hence
$\dim\mathsf X_i\ge2n-n-(\mathsf j_\ast-\mathsf j_i)$.

(b) An element $\mathsf D$ of the kernel of this map satisfies $\mathsf D(u_i,\cdot)=0$, and
$\mathsf D(\mathsf z,\cdot)$ is a linear form on $X\otimes\CC$ which vanishes on $\mathsf P'$.  Such forms
make up a space of dimension $n-\mathsf l'$, and if\/ $\mathsf D(\mathsf z,\cdot)=0$ then
$\mathsf D\in W_{u_i}\cap W_{\mathsf z}$, a space of dimension at most $\Jker$ by \eqref{eq:Wu}, since $u_i$
and $\mathsf z$ are linearly independent.  So the kernel has dimension at most $\Jker+n-\mathsf l'$, and
(a) gives the rank.
\end{proof}

\begin{lemma}[Tuples of directions]\label{lem:tuples}
Let $\mathsf L\ge1$ and $\mathsf t>n-\lfloor n/8\rfloor+2\mathsf L\sqn-2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Let a constructible set of directions of positive corank less than $2\sqn$ for $K$ have an
irreducible piece of dimension at least $\mathsf t$.  Then the ordered $\mathsf L$-tuples
$(u_1,\dots,u_{\mathsf L})$ of points of the piece whose left kernels $K_{u_i}$ are in direct sum form a
set of dimension at least $\mathsf L\mathsf t$.
\item Let $u_1,\dots,u_{\mathsf L}$ be directions at which $Q\mapsto Q(u_i,\cdot)$ is onto, and
$\mathsf j_i>0$.  The set $\mathcal C$ of all $K$ for which $u_i$ has corank exactly $\mathsf j_i$ for
every $i$ and the left kernels $K_{u_i}$ are in direct sum is a smooth locally closed subset of the
Grassmannian, of codimension $\sum_i\mathsf j_i^2$.
\item Let\/ $\mathsf P'\subset X\otimes\CC$ be a subspace of dimension $\mathsf l'$, and for a given $K$
let $\mathcal F(K)$ be the set of directions $u$ of positive corank less than $2\sqn$ at which
$Q\mapsto Q(u,\cdot)$ is onto, $u\notin\mathsf R_u$, and the Schur differential is not onto on
$\mathsf P'$.  The set of $K$ with $\dim\mathcal F(K)\ge\mathsf t$ has codimension at least
\[
     \mathsf L\,\bigl(\mathsf l'-\Jker-2\mathsf L\sqn-(n-1-\mathsf t)\bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Choose the points successively.  If\/ $u_1,\dots,u_m$ have been chosen, $m<\mathsf L$, the sum of
their left kernels has dimension less than $2\mathsf L\sqn$.  A direction $u$ whose left kernel meets
this sum lies in the radical of a nonzero form $Q$ of the sum.  By (R2) such a form has rank at least
$\lfloor n/8\rfloor$, so the directions in its radical form a projective space of dimension at most
$n-\lfloor n/8\rfloor-1$, and the union over the forms $Q$, up to factors, has dimension at most
$2\mathsf L\sqn-2+n-\lfloor n/8\rfloor-1<\mathsf t$, which is less than the dimension of the piece.  The next point is chosen in the piece outside this
set.  Thus the admissible tuples contain a dense subset of the $\mathsf L$-fold product of the piece.

(ii) Let $K\in\mathcal C$.  Near $K$ the condition that the corank at $u_i$ is at least $\mathsf j_i$ is
the vanishing of a Schur complement with values in $\Hom(\mathsf R_{u_i},K_{u_i}^*)$, which consists of
$\mathsf j_i^2$ equations.  Let $\mathsf T\colon K\to(W\otimes\CC)/K$ be a tangent vector of the
Grassmannian at $K$.  The derivative of the symbol at $u_i$ in the direction $\mathsf T$, restricted to
the kernels, is
\[
    (Q,\upsilon)\longmapsto[u_i\upsilon](\mathsf TQ),\qquad Q\in K_{u_i},\ \upsilon\in\mathsf R_{u_i},
\]
which is well defined because $[u_i\upsilon]$ vanishes on $K$.  Since $Q\mapsto Q(u_i,\cdot)$ is onto,
the map $\upsilon\mapsto[u_i\upsilon]$ is injective, so the functionals $[u_i\upsilon]$,
$\upsilon\in\mathsf R_{u_i}$, are $\mathsf j_i$ independent functionals on $(W\otimes\CC)/K$; hence the
vector $\mathsf TQ$ can be chosen with arbitrary values under them.  As the spaces $K_{u_i}$ are in direct
sum, this can be done independently for the vectors of bases of all of them.  Therefore the
$\sum_i\mathsf j_i^2$ equations have independent differentials at $K$.  The corank is then exactly
$\mathsf j_i$ near $K$ on their common zero set, and the direct sum condition is open.

(iii) Let $\mathcal B$ be the set of $K$ with $\dim\mathcal F(K)\ge\mathsf t$, and let $\mathcal I$ be the
set of all $(K;u_1,\dots,u_{\mathsf L})$ such that $u_i\in\mathcal F(K)$ for all $i$ and the left kernels
$K_{u_i}$ are in direct sum.  These sets are constructible.  For $K\in\mathcal B$ the fibre of\/
$\mathcal I$ over $K$ has dimension at least $\mathsf L\mathsf t$, by (i) applied to a piece of\/
$\mathcal F(K)$.  For a tuple $\underline u=(u_1,\dots,u_{\mathsf L})$ let $\mathcal I^{\underline u}$ be
the set of $K$ with $(K;\underline u)\in\mathcal I$.  Applying Lemma~\ref{lem:fibres} to the two
projections of\/ $\mathcal I$ we get
\[
    \dim\mathcal B+\mathsf L\mathsf t\ \le\ \dim\mathcal I\ \le\ \mathsf L\,(n-1)+\max_{\underline u}\dim\mathcal I^{\underline u}.
\]
Hence it suffices to prove that every $\mathcal I^{\underline u}$ has codimension at least
$\mathsf L(\mathsf l'-\Jker-2\mathsf L\sqn)$ in the Grassmannian.

Fix $\underline u$ and coranks $\mathsf j_i<2\sqn$, let $\mathsf j_\ast=\sum_i\mathsf j_i$, and let
$\mathcal C$ be as in (ii).  Over $\mathcal C$ the spaces $K_{u_i}$ and $\mathsf R_{u_i}$ have constant
dimensions and form vector bundles.  Let $\mathcal W\to\mathcal C$ be the bundle whose fibre over $K$ is
$\prod_i\PP(K_{u_i}\otimes\mathsf R_{u_i})$; its fibres have dimension $\sum_i(\mathsf j_i^2-1)$, so that by
(ii)
\begin{equation}\label{eq:dimwitness}
     \dim\mathcal W=\dim\Gr(n,W\otimes\CC)-\mathsf L .
\end{equation}
For $\mathsf w\in K_{u_i}\otimes\mathsf R_{u_i}$ let $\sigma_i(\mathsf w)\in\mathsf P'^*$ be defined by
$\sigma_i(Q\otimes\mathsf z)=Q(\mathsf z,\cdot)|_{\mathsf P'}$.  By \eqref{eq:schurdiff} the Schur
differential at $u_i$, restricted to $\mathsf P'$, is the transpose of\/ $\sigma_i$.  It fails to be onto
if and only if\/ $\sigma_i(\mathsf w)=0$ for some $\mathsf w\ne0$, which we call a \emph{witness}.
Consequently $\mathcal I^{\underline u}\cap\mathcal C$ is the image in $\mathcal C$ of the set
\[
    \mathcal W^{\rm bad}=\bigl\{(K;[\mathsf w_1],\dots,[\mathsf w_{\mathsf L}])\in\mathcal W:\
        \sigma_i(\mathsf w_i)=0\ \text{ for all }i\bigr\},
\]
and its dimension is at most $\dim\mathcal W^{\rm bad}$.

We bound the rank of the differential of the equations $\sigma_i(\mathsf w_i)=0$ at a point of\/
$\mathcal W^{\rm bad}$.  Write $\mathsf w_i=\sum_aQ^i_a\otimes\mathsf z^i_a$ with bases $(Q^i_a)$ of the
$K_{u_i}$ and $\mathsf z^i_a\in\mathsf R_{u_i}$, and for each $i$ choose an index $a_i$ with
$\mathsf z^i_{a_i}\ne0$.  For $\mathsf D_i\in\mathsf X_i$, $1\le i\le\mathsf L$, let
$K(\underline{\mathsf D})$ be the space of Lemma~\ref{lem:kernelfamily} in which only the vectors
$Q^i_{a_i}$ are changed, to $Q^i_{a_i}+\mathsf D_i$.  By that lemma $K(\underline{\mathsf D})\in\mathcal C$
for small $\underline{\mathsf D}$, the right kernels are unchanged, and
\[
    \mathsf w_i(\underline{\mathsf D})=\mathsf w_i+\mathsf D_i\otimes\mathsf z^i_{a_i}
\]
belongs to the tensor product of the new left kernel and the right kernel at $u_i$.  This is a smooth
family in $\mathcal W$ through the given point, and along it
\[
    \sigma_i\bigl(\mathsf w_i(\underline{\mathsf D})\bigr)=\mathsf D_i(\mathsf z^i_{a_i},\cdot)\big|_{\mathsf P'} ,
\]
which depends on $\mathsf D_i$ only.  By Lemma~\ref{lem:kernelfamily}(b), applicable because
$u_i\notin\mathsf R_{u_i}$, the $i$-th of these maps has rank at least
$\mathsf l'-\Jker-\mathsf j_\ast+\mathsf j_i$.  Hence the equations defining $\mathcal W^{\rm bad}$ have
differentials of rank at least $\sum_i(\mathsf l'-\Jker-\mathsf j_\ast+\mathsf j_i)$ at each of its points,
and with \eqref{eq:dimwitness}
\[
    \dim\mathcal W^{\rm bad}\ \le\ \dim\Gr(n,W\otimes\CC)-\sum_{i=1}^{\mathsf L}\bigl(\mathsf l'-\Jker-\mathsf j_\ast+\mathsf j_i+1\bigr).
\]
Since $\mathsf j_\ast\le\mathsf L(2\sqn-1)$, each term of the sum is at least
$\mathsf l'-\Jker-2\mathsf L\sqn$.  There are finitely many possibilities for the coranks, and the claim
follows.
\end{proof}

For a basis $Q_1,\dots,Q_{\rhi}$ of the left kernel at a direction of corank exactly $\rhi$ and a pair
$\upsilon_1,\upsilon_2\in\mathsf R_u$ consider the vectors
\begin{equation}\label{eq:cubic-columns}
    \bigl(Q_a(\beta_j,\beta_j)\bigr)_{a}\otimes\bigl(Q_c(\upsilon_\nu,\beta_j)\bigr)_{c,\nu}\in\CC^{\rhi}\otimes\CC^{2\rhi},
    \qquad j\text{ with }\omega_j\ne0 ,
\end{equation}
the \emph{cubic columns} of the pair.  They govern the dependence of the transport covectors on the
coefficients (Lemma~\ref{lem:cubic}).

\begin{proposition}[Exceptional directions]\label{prop:exceptional}
For almost every small perturbation $\mathsf h$ as in Lemma~\ref{lem:jets}, the following holds at every
point of\/ $\mathsf Y$.  There is an algebraic set $\mathsf A\subset\PP(X\otimes\CC)$ of dimension less
than $d_{\rm exc}$ such that at every direction outside $\mathsf A$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $Q\mapsto Q(u,\cdot)$ maps $W\otimes\CC$ onto $X^*\otimes\CC$, $u\notin\mathsf R_u$, and the corank
is less than $2\sqn$;
\item at positive corank the Schur differential is onto on $\mathsf P\otimes\CC$, hence on $X\otimes\CC$;
\item at corank exactly $\rhi$ there is a pair $\upsilon_1,\upsilon_2\in\mathsf R_u$ whose cubic columns
span $\CC^{\rhi}\otimes\CC^{2\rhi}$.
\end{enumerate}
\end{proposition}
\begin{proof}
We show that for a fixed background the set of $K$ violating the statement has codimension greater than
$n+1+p>\dim\mathsf Y$ in the Grassmannian; Lemma~\ref{lem:paramsel} and Lemma~\ref{lem:jets} then give the
proposition.

\emph{Statement \textup{(i)}} holds outside the set of $K$ excluded in Lemma~\ref{lem:initialpencil}, with
$\mathsf A$ containing the sets of directions of Lemmas~\ref{lem:onedirection}
and~\ref{lem:initialpencil}.

\emph{Statement \textup{(ii)}.}  Apply Lemma~\ref{lem:tuples}(iii) with $\mathsf L=64$,
$\mathsf t=d_{\rm exc}$ and $\mathsf P'=\mathsf P\otimes\CC$, of dimension at least $p-1$ by (R5); the
hypothesis on $\mathsf t$ is part of \eqref{eq:tuple-count}.  Since $n-1-d_{\rm exc}=\kpl-1$, the set of
$K$ for which the directions of failure have dimension at least $d_{\rm exc}$ has codimension at least
$64\,(p-1-\Jker-128\sqn-(\kpl-1))>n+1+p$, by \eqref{eq:pencil-count}.  For the other $K$ add the closure
of the directions of failure to $\mathsf A$.

\emph{Statement \textup{(iii)}.}  Let $u$ be a direction of corank exactly $\rhi$, $(Q_a)$ a basis of
$K_u$ and $\upsilon_1,\upsilon_2\in\mathsf R_u$.  The cubic columns of the pair fail to span if and only
if some nonzero linear form vanishes on all of them, that is, if there are numbers
$\Lambda_{ac\nu}$, not all zero, with
\begin{equation}\label{eq:cubicfail}
    \sum_{a,c\le\rhi}\ \sum_{\nu=1,2}\Lambda_{ac\nu}\,Q_a(\beta_j,\beta_j)\,Q_c(\upsilon_\nu,\beta_j)=0
    \qquad\text{for all $j$ with }\omega_j\ne0 .
\end{equation}
For a given $K$ let $\mathcal F'(K)$ be the set of directions $u$ of corank exactly $\rhi$ at which
$Q\mapsto Q(u,\cdot)$ is onto, $u\notin\mathsf R_u$, the Schur differential is onto on
$\mathsf P\otimes\CC$, and \emph{every} pair in $\mathsf R_u$ fails.  This set is constructible.  We show
that the set $\mathcal B'$ of $K$ with $\dim\mathcal F'(K)\ge d_{\rm exc}$ has codimension greater than
$n+1+p$; for the other $K$ we add the closure of\/ $\mathcal F'(K)$ to $\mathsf A$.

We argue as in the proof of Lemma~\ref{lem:tuples}(iii), with $\mathsf L=2$ and $\mathsf t=d_{\rm exc}$.
By the first part of that proof, the codimension of\/ $\mathcal B'$ is at least
$\mathsf c'-2(\kpl-1)$ if, for every pair of directions $u_1,u_2$, the set of $K$ with
$u_1,u_2\in\mathcal F'(K)$ and $K_{u_1}\cap K_{u_2}=0$ has codimension at least $\mathsf c'$.  Fix
$u_1,u_2$ and let $\mathcal C$ be as in Lemma~\ref{lem:tuples}(ii), with
$\mathsf j_1=\mathsf j_2=\rhi$; it has codimension $2\rhi^2$.  Let $\mathcal C^\circ\subset\mathcal C$ be
the open subset where the Schur differentials at $u_1$ and $u_2$ are onto on $\mathsf P\otimes\CC$ and
$u_i\notin\mathsf R_{u_i}$, and let $\mathcal W'\to\mathcal C^\circ$ be the bundle whose fibre over $K$
consists of the tuples
\[
     \bigl(\upsilon^i_1,\upsilon^i_2;[\Lambda^i]\bigr)_{i=1,2},
\]
where $\upsilon^i_1,\upsilon^i_2$ are linearly independent vectors of\/ $\mathsf R_{u_i}$ and
$[\Lambda^i]$ is a point of the projective space of the coefficients in \eqref{eq:cubicfail}, taken with
respect to bases of the bundles $K_{u_i}$.  Its fibres have dimension $2\,(2\rhi+2\rhi^2-1)$.  Let
$\mathcal W'^{\rm bad}$ be the subset where \eqref{eq:cubicfail} holds at $u_1$ and at $u_2$.  If
$u_1,u_2\in\mathcal F'(K)$, then for every choice of the two pairs there are $\Lambda^1,\Lambda^2$, so the
fibre of\/ $\mathcal W'^{\rm bad}$ over $K$ has dimension at least $4\rhi$.  Therefore the set of these
$K$ has dimension at most $\dim\mathcal W'^{\rm bad}-4\rhi$, and it suffices to show that the equations
\eqref{eq:cubicfail} at $u_1$ and $u_2$ have differentials of rank at least $2\,(n-\rhi-2p)$ at every point
of\/ $\mathcal W'^{\rm bad}$: then
\[
    \mathsf c'\ \ge\ 2\rhi^2-2\,(2\rhi^2-1)+2\,(n-\rhi-2p) .
\]

Fix a point of\/ $\mathcal W'^{\rm bad}$, with bases $(Q^i_a)$ of the $K_{u_i}$, and let
\[
    \mathsf V_i=\bigl\{\mathsf D\in\mathsf X_i:\ \mathsf D(\upsilon^i_\nu,\beta)=0\ \text{ for }\beta\in\mathsf P,\ \nu=1,2\bigr\},
    \qquad\dim\mathsf V_i\ge n-\rhi-2p ,
\]
by Lemma~\ref{lem:kernelfamily}(a).  For $\underline{\mathsf D}=(\mathsf D^i_a)$ with
$\mathsf D^i_a\in\mathsf V_i$, $a\le\rhi$, take the space $K(\underline{\mathsf D})$ of
Lemma~\ref{lem:kernelfamily}, the same vectors $\upsilon^i_\nu$, which remain in the right kernels, and
the same coefficients $\Lambda^i$ with respect to the bases $Q^i_a+\mathsf D^i_a$ of the new left kernels.
This is a smooth family in $\mathcal W'$ through the given point.  Since $\beta_j\in\mathsf P$, the
second factors in \eqref{eq:cubicfail} do not change along it, and the left-hand side for $u_i$ and the
index $j$ changes by
\[
     \sum_{a\le\rhi}\lambda^i_a(j)\,\mathsf D^i_a(\beta_j,\beta_j),\qquad
     \lambda^i_a(j)=\sum_{c,\nu}\Lambda^i_{ac\nu}\,Q^i_c(\upsilon^i_\nu,\beta_j).
\]
The vector $\lambda^i(j)=(\lambda^i_a(j))_a$ is the image of\/ $\beta_j$ under the composition of
$\beta\mapsto(Q^i_c(\upsilon^i_\nu,\beta))_{c,\nu}$, which maps $\mathsf P\otimes\CC$ onto $\CC^{2\rhi}$
because these are components of the Schur differential for the independent vectors
$\upsilon^i_1,\upsilon^i_2$, with the nonzero linear map $\CC^{2\rhi}\to\CC^{\rhi}$ given by $\Lambda^i$.
The kernel of the composition is a proper subspace of\/ $\mathsf P\otimes\CC$, so it contains at most
$p-1$ of the $\beta_j$, because any $p$ of them span $\mathsf P$ by (R5).  Since at most $13\sqn$ of the
cutoffs differ from one, there are at least $4n-(p-1)-13\sqn\ge k_1$ indices $j$ with $\omega_j=1$ and
$\lambda^i(j)\ne0$, and by (R3) the forms $\beta_j^2$ with these indices span $(W\otimes\CC)^*$, hence
their restrictions span $\mathsf V_i^*$.  Choose among them indices $j_1,\dots,j_{\mathsf d}$,
$\mathsf d=\dim\mathsf V_i$, such that the restrictions of the $\beta_{j_m}^2$ form a basis of\/
$\mathsf V_i^*$, let $(\mathsf D_{(m)})$ be the dual basis of\/ $\mathsf V_i$, and choose $a_m$ with
$\lambda^i_{a_m}(j_m)\ne0$.  The variation which puts $\mathsf D_{(m)}$ in the place of\/
$\mathsf D^i_{a_m}$ and zero elsewhere changes the equation with index $j_m$ by
$\lambda^i_{a_m}(j_m)\ne0$ and leaves the equations with the indices $j_{m'}$, $m'\ne m$, unchanged.
Hence these $\mathsf d$ equations have independent differentials.  The equations at $u_1$ and at $u_2$
involve different variations, so the total rank is at least $\dim\mathsf V_1+\dim\mathsf V_2$, as
required.

Altogether the codimension of\/ $\mathcal B'$ is at least
\[
   2\rhi^2-2\,(2\rhi^2-1)+2\,(n-\rhi-2p)-2\,(\kpl-1)\ \ge\ 2n-4p-2\rhi^2-2\rhi-2\kpl+2\ >\ n+1+p
\]
by \eqref{eq:pencil-count}.
\end{proof}

\subsection{Real covectors of high corank}
\begin{lemma}[High corank on a prescribed subspace]\label{lem:highcorank}
Every real subspace $\mathsf D\subset X$ of dimension $\kpl$ contains a nonzero $u$ at which $\sM(u)$
has corank at least $\rhi=96$.
\end{lemma}
\begin{proof}
In real bases of $X$ and $K$, $u\mapsto\sM(u)$ is a linear map from $X$ into the real $n\times n$
matrices.  Let $M(n,c)$ be the largest dimension of a linear space of real $n\times n$ matrices all of
whose nonzero elements have corank less than $c$.  For even $c$, Corollary~3.2(a) of \cite{yang-wang-matrix}
(from Theorem~3.1 there) gives
\[
     M(n,c)\le c+c^2\log_2(n+c-1).
\]
For $c=\rhi$ and $n\ge2^{256}$ we have $n+95<2n$, so $M(n,\rhi)<\rhi+\rhi^2(1+\log_2n)<\kpl$ by
\eqref{eq:plane-count}.  If the restriction of\/ $\sM$ to $\mathsf D$ is not injective, some nonzero
$u\in\mathsf D$ has $\sM(u)=0$.  Otherwise $\sM(\mathsf D)$ has dimension $\kpl>M(n,\rhi)$ and contains
a nonzero matrix of corank at least $\rhi$; this is Corollary~3.2(b) of \cite{yang-wang-matrix}.
\end{proof}

\begin{lemma}[Tuples of covectors of prescribed sign]\label{lem:signedtuples}
Assume the conclusions of Proposition~\ref{prop:exceptional} at $y$, and let $Q_0\in K$ be a unit
stress.  There are a real subspace $\mathsf D\subset X$ of dimension $\kpl$ on which $Q_0$ is positive
definite, and real covectors $u_1,\dots,u_{\Ngrp}\in\mathsf D$ of corank exactly $\rhi$, outside
$\mathsf A$, at each of which the Schur differential is onto on $\mathsf D$, together with real pairs
$\upsilon_{k,1},\upsilon_{k,2}\in\mathsf R_{u_k}$ whose cubic columns span, such that the $2\Ngrp$
covectors $\lambda_{u_k}(\upsilon_{k,\nu})\in E^*$ are linearly independent.
\end{lemma}
\begin{proof}
By (R2), $Q_0$ has at least $\lfloor n/8\rfloor\ge\kpl$ positive eigenvalues, so the real subspaces of
dimension $\kpl$ on which it is positive definite form a nonempty open subset of the Grassmannian.  The
real points of\/ $\mathsf A$ form a set of dimension less than $n-\kpl$, so almost every subspace misses
them.  Outside $\mathsf A$ the real covectors of each positive corank form a manifold, by
Proposition~\ref{prop:exceptional}(ii), and by Sard's theorem almost every subspace meets each of them
transversally; then the Schur differential is onto on the subspace.  Choose $\mathsf D$ accordingly.

By Lemma~\ref{lem:highcorank}, $\mathsf D$ contains a real covector of corank $\mathsf j\ge\rhi$.  In the
coordinates given by the Schur complement, the covectors of\/ $\mathsf D$ whose Schur complement has rank
$\mathsf j-\rhi$ have corank exactly $\rhi$; near the given one they form a real manifold $\mathsf S$ of
dimension $\kpl-1-\rhi^2$ of directions, outside $\mathsf A$, on which $Q_0>0$.

Choose the $u_k$ on $\mathsf S$ one after the other.  If the covectors $\lambda$ already chosen span
$\mathsf S_0\subset E^*$, let $\mathsf D_0=C^\tr(\mathsf S_0\otimes\CC)\subset\mathsf H$.  By
\eqref{eq:lambda}, $C^\tr\lambda_u(\upsilon)=[u\upsilon]$, so by Lemma~\ref{lem:onedirection} the
directions at which $\lambda_u(\upsilon)\in\mathsf S_0\otimes\CC$ for some $\upsilon\ne0$ form a set of
dimension at most $2\Jker+2\Ngrp+2<\kpl-1-\rhi^2$, by \eqref{eq:group-count}.  Choose the next $u_k$ on
$\mathsf S$ outside the closure of this set; then $\lambda_{u_k}$ is injective on $\mathsf R_{u_k}$ modulo
$\mathsf S_0$.  By Proposition~\ref{prop:exceptional}(iii) some minor of the matrix of cubic columns is a
nonzero polynomial in the pair, hence nonzero for some real pair, and the two new covectors are
independent modulo $\mathsf S_0$.
\end{proof}

\subsection{Transport covectors and the phase matrix}\label{ss:transportcov}
We first record the identities behind \eqref{eq:Xf} and \eqref{eq:f-symbol}; they hold for any
surjection $B\colon\Sym^2TM\to\cE$ with kernel $K$ and any derivation $\nabla$, in particular for
$(\cB,\cD^{\rm t})$.  Let $\upsilon$ be in the right kernel of\/ $\sM(\xi)$, $B^\tr e_\upsilon=\xi\odot\upsilon$,
and let $Q$ be a local section of $K$ with $Q\xi=0$ at the point considered.  Differentiating $BQ=0$,
\[
   \langle e_\upsilon,(\nabla_vB)Q\rangle=-\langle B^\tr e_\upsilon,\nabla_vQ\rangle=-(\nabla_vQ)(\xi,\upsilon).
\]
The right-hand side does not depend on the extension of $Q$, because the derivative of a section of $K$
vanishing at the point lies in $K$ and pairs to zero with $\xi\odot\upsilon$; and the left-hand side does
not change if $B$ is replaced by $\mathsf gB$ for an invertible $\mathsf g$, because $e_\upsilon$ is
replaced by $\mathsf g^{-\tr}e_\upsilon$ and the term containing $\nabla\mathsf g$ is a multiple of
$BQ=0$.  Under a change of coordinates $x=\varphi(y)$ with differential $\mathsf l$, the vectors
$X_a$ and the covectors $f_a$ become $\mathsf l^{-1}X_a$ and
$f_a\circ\mathsf l+\xi\bigl(D^2\varphi[\cdot,\mathsf l^{-1}X_a]\bigr)$, the other term produced by
differentiating the transformation rule containing $Q_a\xi=0$.  Hence a matrix $\sZ$ with $\sZ X_a=f_a$
transforms into $\mathsf l^\tr\sZ\,\mathsf l+\xi\,D^2\varphi$, which has the same property and a positive
definite imaginary part, the added term being real.

For the design, with $\upsilon\in\mathsf R_\xi$, $Q\in K_\xi$, and $e_\upsilon=(e_\Gamma,\lambda_\xi(\upsilon))$,
\begin{equation}\label{eq:fdesign}
    f_Q(v)=\bigl\langle e_\Gamma,(\cD^{\rm t}_v\Gamma_0)\,Q\bigr\rangle
      +\sum_j\omega_j\,\lambda_\xi(\upsilon)\bigl(\mathsf G_j'(b_j\cdot\theta)\bigr)\,Q(\beta_j,\beta_j)\,\beta_j(v).
\end{equation}

\begin{lemma}[Dependence on the coefficients]\label{lem:cubic}
At a point $y$ and for a unit stress, let $u_k$, $\upsilon_k=\upsilon_{k,1}+i\upsilon_{k,2}$,
$1\le k\le\Ngrp$, be as in Lemma~\ref{lem:signedtuples}, and for each $k$ let $(Q_a)_{a\le\rhi}$ be a real
basis of $K_{u_k}$, $X_a=Q_a\upsilon_k$ and $f_a=f_{Q_a}$.  Consider the matrices
\begin{equation}\label{eq:OmegaG}
    \Omega_{ac}=f_c(X_a)-f_a(X_c),\qquad
    \sG_{ac}=\frac{1}{2i}\Bigl(f_c(\overline{X_a})-\overline{f_a(\overline{X_c})}\Bigr),
\end{equation}
and write $\Omega=\Omega^{\rm R}+i\,\Omega^{\rm I}$ and $\sG=\mathsf S+i\,\mathsf J$ with real alternating
$\Omega^{\rm R},\Omega^{\rm I},\mathsf J$ and real symmetric $\mathsf S$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Under the variations of the $\cA_j$ which fix all values $\mathsf G_j(b_j\cdot\theta)$ at $y$, the
four matrices of every group $k$ can be varied arbitrarily, independently of each other and of the other
groups, while $K$, the kernels and the $\lambda$'s remain fixed.
\item The set of quadruples $(\Omega^{\rm R},\Omega^{\rm I},\mathsf J,\mathsf S)$ for which
$\rank\mathsf S\le8$, or for which the three covectors
$\Omega^{\rm R}(\mathsf a,\cdot),\Omega^{\rm I}(\mathsf a,\cdot),\mathsf J(\mathsf a,\cdot)$ are dependent
for every $\mathsf a\in\RR^{\rhi}$, has codimension at least $3916$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Such variations fix $\cB$ at $y$, hence $K$, the kernels and $e_\upsilon$, and by \eqref{eq:fdesign}
they change $f_Q(v)$ by
$\sum_j\omega_j\lambda(\upsilon)(\delta\mathsf G_j')\,Q(\beta_j,\beta_j)\,\beta_j(v)$.  The $2\Ngrp$
real covectors $\lambda_{u_k}(\upsilon_{k,\nu})$ are independent, so for each $j$ the numbers
$\lambda_{u_k}(\upsilon_{k,\nu})(\delta\mathsf G_j')$ can be prescribed independently by
\eqref{eq:freejets}.  For fixed $k$ and $\nu$, the resulting changes of the contractions
$f_a(Q_c\upsilon_{k,\nu'})$ are the cubic columns \eqref{eq:cubic-columns} multiplied by these numbers and
by $\omega_j$; since the cubic columns span, all contractions can be prescribed.  The entries of the four
matrices are obtained from the contractions with $Q_c\upsilon_k$ and $Q_c\overline{\upsilon_k}$ by an
invertible real linear map.

(ii) The symmetric matrices of rank at most $8$ have codimension $\binom{\rhi-7}{2}=3916$.  If the three
covectors are dependent for every $\mathsf a$, take $\mathsf a=\mathsf e_i$ for a basis; the values of
the three covectors on $\mathsf e_{i+1},\dots,\mathsf e_{\rhi}$ form a $3\times(\rhi-i)$ matrix of rank at
most two, which has codimension $\rhi-i-2$ for $i\le\rhi-3$, and these conditions involve disjoint sets of
independent entries.  Their sum is $\binom{\rhi-2}{2}=4371$.
\end{proof}

A group $k$ is called \emph{successful} if $\rank\mathsf S\ge9$ and the three covectors of
Lemma~\ref{lem:cubic}(ii) are independent for some $\mathsf a$.

\begin{lemma}[One perturbation for all points]\label{lem:continued}
For almost every small perturbation $\mathsf h$ as in Lemma~\ref{lem:jets}, the conclusions of
Proposition~\ref{prop:exceptional} hold on $\mathsf Y$, and for every $y\in\mathsf Y$ and every unit
stress $Q_0\in K_y$ there are tuples as in Lemma~\ref{lem:signedtuples} with at least one successful
group.
\end{lemma}
\begin{proof}
Consider the triples $(\mathsf h,y,Q_0)$ with $Q_0$ a unit vector of $K_{\mathsf h}(y)$; the variables
$(y,Q_0)$ have dimension $2n+p-1$.  At a triple satisfying Proposition~\ref{prop:exceptional} take the
tuple of Lemma~\ref{lem:signedtuples}.  With the subspace $\mathsf D$ fixed in a trivialization, the
covectors $u_k$ are determined near the triple by the implicit function theorem, by solving the
$\rhi^2$ equations of the Schur complement for some of the coordinates and keeping the others constant;
the kernel frames, the $\lambda$'s and the normalizations are continued in the same pivots.  The positivity
of $Q_0$ on $\mathsf D$, the spanning of the cubic columns and the independence of the $\lambda$'s
persist on a neighbourhood $\mathcal V$ of the triple.

On $\mathcal V$, by Lemma~\ref{lem:cubic}(i) the map from $\mathsf h$ to the $\Ngrp$ quadruples of
matrices is a submersion: at fixed $y$ the variations fixing all values at $y$ fix the continued tuple
and move the quadruples freely.  The triples at which no group is successful lie in a product of\/ $\Ngrp$
sets of codimension at least $3916$, so they form a set of codimension at least $3916\,\Ngrp$ in
$\mathcal V$; its projection to $\mathsf h$ has measure zero by Sard's theorem, because
$3916\,\Ngrp>2n+p$ by \eqref{eq:group-count}.  Countably many neighbourhoods $\mathcal V$ cover the triples
satisfying Proposition~\ref{prop:exceptional}.  Any $\mathsf h$ outside the countably many null sets and
outside the null set of that proposition has the required property.
\end{proof}

\subsection{From high corank to patches of corank two}
\begin{lemma}[A compatible pair of planes]\label{lem:rootpair}
In a successful group, with $u=u_k$, there are a real two-dimensional subspace $\mathsf V\subset\mathsf R_u$
with complex basis vector $\upsilon=\upsilon_1+i\upsilon_2$, an interval $\mathsf I\subset(0,\infty)$ and
a family of oriented real two-dimensional subspaces $\mathsf L(\mathsf t)\subset K_u$,
$\mathsf t\in\mathsf I$, with bases $Q_1,Q_2(\mathsf t)$, such that for all $\mathsf t\in\mathsf I$:
$\Omega_{12}=0$; the $2\times2$ matrix $\sG$ is positive definite; and
$2\,\Imag\sG_{12}/\sqrt{\det\sG}$ has a derivative in $\mathsf t$ bounded away from zero.
\end{lemma}
\begin{proof}
Replacing $\upsilon$ by $\overline\upsilon$ replaces $\Omega$ by $\overline\Omega$ and $\sG$ by
$-\overline\sG$, so we may assume that $\mathsf S$ is positive definite on a subspace of dimension at
least five.  Choose $\mathsf a$ in the open cone $\{\mathsf S(\mathsf a,\mathsf a)>0\}$ with the three
covectors independent.  In a maximal positive subspace containing $\mathsf a$ choose $\mathsf c_0\ne0$
annihilated by the four covectors
$\Omega^{\rm R}(\mathsf a,\cdot),\Omega^{\rm I}(\mathsf a,\cdot),\mathsf J(\mathsf a,\cdot),\mathsf S(\mathsf a,\cdot)$;
it is independent of\/ $\mathsf a$.  Choose $\mathsf c_1$ with
$\Omega^{\rm R}(\mathsf a,\mathsf c_1)=\Omega^{\rm I}(\mathsf a,\mathsf c_1)=0$ and
$\mathsf J(\mathsf a,\mathsf c_1)\ne0$.  Let $Q_1$ and $Q_2(\mathsf t)$ have coordinates $\mathsf a$ and
$\mathsf c_0+\mathsf t\mathsf c_1$.  Then $\Omega_{12}=0$ for all $\mathsf t$, $\sG$ is positive definite
for small $\mathsf t$, and $\Imag\sG_{12}=\mathsf t\,\mathsf J(\mathsf a,\mathsf c_1)$, so the quotient
vanishes at $\mathsf t=0$ with nonzero derivative.  Take $\mathsf I$ a short interval of small positive
$\mathsf t$.
\end{proof}

For $\mathsf z$ in the complexification of\/ $\mathsf V$, the transport covectors $f_i^{(\mathsf z)}$
formed with $\mathsf z$ in place of $\upsilon$ give the quadratic polynomial
$\mathsf p_{\mathsf t}(\mathsf z)=f_2^{(\mathsf z)}(Q_1\mathsf z)-f_1^{(\mathsf z)}(Q_2\mathsf z)$ with
real coefficients, and a symmetric matrix with $\sZ Q_i\mathsf z=f_i^{(\mathsf z)}$ can exist only if
$\mathsf p_{\mathsf t}(\mathsf z)=0$.  In the lemma, $\upsilon$ is a root of\/ $\mathsf p_{\mathsf t}$,
and $(d\mathsf p_{\mathsf t})_\upsilon(\overline\upsilon)=-4\,\Imag\sG_{12}\ne0$, so the root is simple
and nonreal: the polarization is determined by the two planes and depends smoothly on them.

\begin{lemma}[Patches]\label{lem:patch}
\textup{(a)} Let $(\xi;Q_1,Q_2;\upsilon)$ satisfy condition \textup{(i)} of Definition~\ref{def:chardata},
and suppose $f_1(X_2)=f_2(X_1)$ and that the matrix $\sG$ defined by the second expression in
\eqref{eq:gram} is positive definite.  Then there is a complex symmetric $\sZ$ with $\sZ X_i=f_i$ and
$\Imag\sZ>0$, which can be chosen to depend smoothly on the data.  Conversely these two conditions are
necessary.

\textup{(b)} In the situation of Lemma~\ref{lem:rootpair} there are a positive quadratic irrational
$\rho$ and a model patch in the sense of Proposition~\ref{prop:signed}, with ladder ratio $\rho$,
consisting of covectors of corank two arbitrarily close to $u$; in particular $Q_0(\xi,\xi)>0$ on the
patch.  The patch depends smoothly on $\cB$ and $\cD^{\rm t}\cB$ and persists under small changes of
them and of the stress $Q_0$.
\end{lemma}
\begin{proof}
(a) In $(T_xM\oplus T_x^*M)\otimes\CC$ with its symplectic form, the span of the vectors $(X_i,f_i)$ is
isotropic because $f_1(X_2)=f_2(X_1)$, and the Hermitian form
$\tfrac1{2i}\sigma(\overline{\,\cdot\,},\cdot)$ restricted to it is $\sG>0$.  Its sum with its complex
conjugate is the complexification of a real symplectic subspace of dimension four, since the two planes
are paired nondegenerately.  Choose a Darboux basis of the real symplectic complement, depending smoothly
on the data, and add to the span the lines generated by the vectors $\mathsf q_k+i\,\mathsf p_k$ of its
pairs.  The result is a Lagrangian subspace on which the Hermitian form is positive definite.  It contains
no nonzero vector of the form $(0,f)$, on which the Hermitian form vanishes, so it is the graph of a
symmetric matrix $\sZ$, and positivity of the Hermitian form on the graph is $\Imag\sZ>0$.  The necessity
of the two conditions is the computation \eqref{eq:gram}.

(b) \emph{Covectors of corank two near $u$.}  In an affine chart of directions write the pencil in block
form $\bigl(\begin{smallmatrix}\mathsf a&\mathsf b\\ \mathsf c&\mathsf d\end{smallmatrix}\bigr)$ with
$\mathsf a$ an invertible minor of size $n-\rhi$ at $u$.  The Schur complement
$\mathsf Z=\mathsf d-\mathsf c\mathsf a^{-1}\mathsf b$ has surjective differential, already on the
subspace $\mathsf D$ where $Q_0>0$, so it is part of a system of coordinates $\xi=\Xi(\mathsf Z,\mathsf y)$
with $u=\Xi(0,\mathsf y_0)$.  For matrices $\mathsf P\in\RR^{\rhi\times(\rhi-2)}$,
$\mathsf Q\in\RR^{(\rhi-2)\times\rhi}$ of full rank and $\delta>0$ the covector
\[
     \xi_\delta(\mathsf P,\mathsf Q,\mathsf y)=\Xi\bigl(\delta\,\mathsf P\mathsf Q,\ \mathsf y_0+\delta\mathsf y\bigr)
\]
has corank two.  Its right and left kernels are the lifts
$\mathsf v\mapsto(-\mathsf a^{-1}\mathsf b\mathsf v,\mathsf v)$ of\/ $\ker\mathsf Q$ and
$\mathsf l\mapsto(-\mathsf l\mathsf c\mathsf a^{-1},\mathsf l)$ of\/ $\ker\mathsf P^\tr$, which depend
smoothly on all variables down to $\delta=0$.  Choose $\mathsf P,\mathsf Q$ near matrices with
$\ker\mathsf Q=\mathsf V$ and $\ker\mathsf P^\tr=\mathsf L(\mathsf t)$.  At $\delta=0$ the data
$(X_i,f_i)$ are those of Lemma~\ref{lem:rootpair}; for small $\delta$ the simple root $\upsilon$ of the
compatibility polynomial continues by the implicit function theorem, condition (i) of
Definition~\ref{def:chardata} holds by the surjectivity of the Schur differential, and the positivity of\/
$\sG$ and of $Q_0(\xi,\xi)$ and the lower bound $|\lambda_\xi(\upsilon)|>0$ persist.  Part (a) gives
$\sZ$.

\emph{The ladder ratio.}  By \eqref{eq:ratio}, $\sqrt R-1/\sqrt R=2\,\Imag\sG_{12}/\sqrt{\det\sG}$, where
$R$ is the ladder ratio of the oriented data.  At $\delta=0$ it depends only on the two planes, and along
the family $\mathsf L(\mathsf t)$ it has nonzero derivative; choose a positive quadratic irrational
$\rho$ in the interior of its range.  Some entry of some column of\/ $\mathsf P$ then changes $R$ with
nonzero derivative, and the equation $R=\rho$ at $\delta=0$ can be solved for this entry on a compact box
of the other variables.

\emph{Detection of quadratic forms.}  Multiply the corresponding row of\/ $\mathsf Q$ by a number
$\mathsf e>0$; this does not change $\ker\mathsf Q$, so the solved entry does not depend on $\mathsf e$.
For fixed $\mathsf e$,
\[
    \delta^{-1}\bigl(\Xi(\delta\mathsf P\mathsf Q_{\mathsf e},\mathsf y_0+\delta\mathsf y)-u\bigr)
       \longrightarrow\mathsf l\,(\mathsf P\mathsf Q_{\mathsf e},\mathsf y),\qquad\mathsf l=D\Xi(0,\mathsf y_0),
\]
smoothly as $\delta\to0$, and $\mathsf l$ is invertible.  At $\mathsf e=0$ the solved column drops out of
the product $\mathsf P\mathsf Q_0$, which is then an unrestricted product of\/ $\rhi-3$ columns and rows;
since $\rhi-3\ge2$ these products contain all matrices of rank at most two, and together with
$\mathsf y$ their values contain all coordinate planes of dimension two, on which a nonzero polynomial of
degree at most two cannot vanish identically.  Hence for every nonzero polynomial $\mathsf q$ of degree at
most two the function $\mathsf q(\mathsf l(\mathsf P\mathsf Q_0,\mathsf y))$ is a nonzero polynomial of
degree at most four in the free entries, and at any interior point its derivatives of order at most four
do not all vanish.  By compactness of the unit sphere of polynomials this holds with a uniform lower
bound, which persists for small $\mathsf e>0$ and then for small $\delta>0$.  Passing from affine
polynomials near $u$ to quadratic forms on unit covectors changes the functions by an invertible linear
map and a positive smooth factor, and preserves the bound.

\emph{The patch.}  Fix such $\mathsf e$ and $\delta$.  At the resulting covectors, which have an
invertible minor of size $n-2$, the four entries of the Schur complement of size two have independent
differentials in the direction variables; solving them leaves $n-5$ free coordinates, on which the kernel
frames, the root $\upsilon$ and $\sZ$ continue smoothly.  The ladder ratio is a regular function of these
coordinates, because its pullback to the parameters $(\mathsf P,\mathsf Q,\mathsf y)$ has nonzero
differential; choose a coordinate $\mathsf s$ with $\partial_{\mathsf s}R\ne0$ and a box on which the
values of $R$ at the two ends of each segment in the direction of\/ $\mathsf s$ lie on both sides of
$\rho$, and solve $R=\rho$ for $\mathsf s$.  The remaining $n-6$ coordinates parametrize the level; this is
the box $\Theta$ and the map $u$ of the patch.  If all derivatives of order at most four of
$\mathsf q\circ u$ vanished at a point of the level, they would vanish after composition with the
parametrization by $(\mathsf P,\mathsf Q,\mathsf y)$, so the lower bound of the previous step holds on a
smaller box.  All constructions are by the implicit function theorem and depend smoothly on $\cB$ and
$\cD^{\rm t}\cB$; all margins are strict inequalities on compact sets.
\end{proof}

\begin{proposition}[Local patches]\label{prop:localpatch}
Assume the conclusion of Lemma~\ref{lem:continued}.  Then for every $y\in\mathsf Y$ and every unit stress
$Q_0\in K_y$ there is a model patch at $y$ with $Q_0(u,u)>0$ on its box, and it serves, with uniform
margins, for all points and unit stresses in a neighbourhood and for all sufficiently small changes of\/
$\cB$ and $\cD^{\rm t}\cB$, in particular for the coupling of Section~\ref{ss:coupling} with small
$\ecp$.
\end{proposition}
\begin{proof}
Apply Lemmas~\ref{lem:rootpair} and~\ref{lem:patch} to a successful group.  The dependence of the rows on
the point, the angle and the coupling constant is smooth, by \eqref{eq:coupled}, and nearby stress spaces
are identified by the polar factor of the orthogonal projection; the persistence statement of
Lemma~\ref{lem:patch}(b) gives the rest.
\end{proof}

\section{Metric and second fundamental form after an oscillation}\label{app:corrugation}

This appendix contains the computation behind the stages of Section~\ref{sec:realization}.  One stage adds
to a weighted position an oscillation in its normal bundle and a smaller tangential one.  The oscillating
functions depend on $x$ and on finitely many \emph{angles}, functions of the form $\phi/r$ with a potential
$\phi$ and a small radius $r$, or $\Psi/s$; we write $\cD$ for the derivative with respect to the angles
with the covectors $d\phi$ substituted, as in \eqref{eq:fastderiv}.

\begin{lemma}[Oscillation in a normal frame]\label{lem:normalpert}
In coordinates of the scale of the stage, let $P$ be a weighted position with $T=\Db P$, let
$\mathsf g=T^\tr T$ be uniformly elliptic, $\mathsf J=T\mathsf g^{-1}$, and let $\mathsf E$ be an
orthonormal frame of the normal bundle $\ker T^\tr$.  Suppose that the derivatives of positive order of
$T$, $\mathsf E$, $\mathsf J$, and the coefficients of\/ $\beta$ and of the Levi-Civita connection of $h$,
are $O(\tau)$ through the orders required, and that for a slope $0<\mu\le1$
\[
     \mu^{-1}\,\mathsf E^\tr\Hess_\beta P=\mathsf B_{\rm old}+O(\mathsf e).
\]
Let\/ $\mathsf f$ and $\mathsf c$ be bounded functions with values in the coefficient space of\/
$\mathsf E$ and in covectors, with
$d\mathsf f=\cD\mathsf f+O(\tau)$, $d^2\mathsf f=\cD^2\mathsf f+O(\tau)$, $d\mathsf c=\cD\mathsf c+O(\tau)$.
Put
\[
     P'=P+\mu\,\mathsf E\,\mathsf f+\mu^2\,\mathsf J\,\mathsf c ,
\]
and let $\mathsf E'$ be the polar factor of the orthogonal projection of\/ $\mathsf E$ to the normal bundle
of $P'$.  Then
\begin{align}
   \mu^{-2}\bigl(\gam(P')-\mathsf g\bigr)&=-2\,\langle\mathsf B_{\rm old},\mathsf f\rangle+2\,\sym\cD\mathsf c
        +\cD\mathsf f\odot\cD\mathsf f+O(\mathsf e+\tau+\mu),\label{eq:stage-metric}\\
   \mu^{-1}\,(\mathsf E')^\tr\Hess_\beta P'&=\mathsf B_{\rm old}+\cD^2\mathsf f+O(\mathsf e+\tau+\mu).\label{eq:stage-shape}
\end{align}
The error terms of order $k$ are bounded in terms of at most $k+2$ derivatives of\/ $\mathsf f$,
$\mathsf c$, the frames and $T$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:normal}, differentiating $T^\tr\mathsf E\mathsf f=0$ gives
$T\odot\Db(\mathsf E\mathsf f)=-\langle\Hess_\beta P,\mathsf E\mathsf f\rangle
=-\mu\langle\mathsf B_{\rm old},\mathsf f\rangle+O(\mu\mathsf e)$, and differentiating
$T^\tr\mathsf J\mathsf c=\mathsf c$ gives $T\odot\Db(\mathsf J\mathsf c)=\sym\cD\mathsf c+O(\tau)$.  The
quadratic term of\/ $\gam(P')-\mathsf g$ is $\mu^2$ times the square of
$\Db(\mathsf E\mathsf f)+\mu\,\Db(\mathsf J\mathsf c)=\mathsf E\,\cD\mathsf f+O(\tau+\mu)$.  This proves
\eqref{eq:stage-metric}.

The weighted differentials of $P$ and $P'$ differ by $O(\mu)$, hence
$\mathsf E'-\mathsf E=O(\mu)$, with its derivatives, by the smoothness of the projection and of the polar
factor.  Since $\Hess_\beta P=(\nabla^h+\beta)T=O(\tau)$, the contribution of\/ $\mathsf E'-\mathsf E$ to
$\mu^{-1}(\mathsf E')^\tr\Hess_\beta P$ is $O(\tau)$.  By the product rule
$\Hess_\beta(\mathsf E\mathsf f)=\mathsf E\,\cD^2\mathsf f+O(\tau)$ and
$\Hess_\beta(\mathsf J\mathsf c)=O(1)$.  Applying $(\mathsf E')^\tr$ to
$\mu^{-1}\Hess_\beta P'=\mu^{-1}\Hess_\beta P+\Hess_\beta(\mathsf E\mathsf f)+\mu\,\Hess_\beta(\mathsf J\mathsf c)$
gives \eqref{eq:stage-shape}.
\end{proof}

At stage $j$ of Section~\ref{ss:corrug} the lemma is used in coordinates divided by $r_j$, with
$\tau=\kappa_j=r_j/r_{j-1}$; the bounds on $\beta$ and on the connection hold because the fixed charts
are rescaled by $r_j$.

\begin{proposition}[The final stage]\label{prop:finalstage}
Apply Lemma~\ref{lem:normalpert} at the final stage, in coordinates divided by $s$, with slope $\mu$,
$\tau=\kappa_{m_\ast}$, $\mathsf f=U+d_N/\Ups$ and $\mathsf c$ as in Lemma~\ref{lem:cancellation}.  Then,
through any fixed order $\mathsf j$ and with constants $\mathsf K_{\mathsf j}$ independent of\/ $\Ups$ and
$\mathsf K_{\Ups,\mathsf j}$ depending on $\Ups$,
\begin{align*}
   \Bigl|\mu^{-2}\bigl(\gam(P_\ast)-\gam(P^{(m_\ast-1)})-h^{\rm fin}_{\rm osc}\bigr)\Bigr|
      &\le\mathsf K_{\mathsf j}\,\Ups^{-2}+\mathsf K_{\Ups,\mathsf j}\bigl(\mathsf E^{\rm sh}_{m_\ast-1}+\kappa_{m_\ast}+\mu\bigr),\\
   \Bigl|A_\Ups\,\mu^{-1}(\mathsf E')^\tr\Hess_\beta P_\ast-\cB\Bigr|
      &\le\mathsf K_{\mathsf j}\,\Ups^{-2}+\mathsf K_{\Ups,\mathsf j}\bigl(\mathsf E^{\rm sh}_{m_\ast-1}+\kappa_{m_\ast}+\mu\bigr).
\end{align*}
\end{proposition}
\begin{proof}
In the coordinates of the final stage every derivative of an angle $\phi_i/r_j$ of an earlier stage
carries a factor $s/r_j\le\kappa_{m_\ast}$ and every derivative of a function of $x$ alone carries a
factor $s$, so the hypotheses of Lemma~\ref{lem:normalpert} on $\mathsf f$ and $\mathsf c$ follow from
the chain rule at every fixed order.  By \eqref{eq:stage-metric} and \eqref{eq:return} the normalized
metric increment is $\mu^{-2}h^{\rm fin}_{\rm osc}$ plus
$\Ups^{-2}\cD^{\rm t}d_N\odot\cD^{\rm t}d_N$ plus the error of the lemma.  By \eqref{eq:stage-shape} and
\eqref{eq:designrealized}, $A_\Ups$ applied to the second fundamental form is $\cB$ plus
$A_\Ups(\cD^{\rm t})^2d_N/\Ups$ plus the error; on the support of each component of $d_N$ the
corresponding entry of $A_\Ups$ is $\Ups^{-1}$, which gives the factor $\Ups^{-2}$.  The coefficients of
$d_N$ and their derivatives are bounded independently of\/ $\Ups$ by Lemma~\ref{lem:cancellation}.
\end{proof}

\section{Index of notation}\label{app:notation}

\begingroup\small
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}p{.26\linewidth}p{.70\linewidth}@{}}
\toprule Symbol & Meaning and place of definition\\\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{2}{@{}l}{\textbf{General}}\\
$n,\ N=s_n,\ s_j$ & Dimension of $M$; target dimension; $s_j=j(j+1)/2$.\\
$q$ & $s_{n-2}-1$; $\RR^N=\RR^{2n-1}\times\RR^{q+1}$ (horizontal $\times$ vertical).\\
$a,\ h,\ \beta$ & Conformal weight, $h=a^{-2}g$, $\beta=d\log a$ (Section~\ref{sec:conventions}).\\
$\Db P,\ \gam(U,V),\ \Hess_\beta P$ & Weighted differential, weighted metric pairing, weighted Hessian.\\
$A\odot B,\ \xi^2$ & Symmetric product of vector-valued one-forms or of covectors.\\
$\Cb,\ |f|_{\sigma,k}$ & Fields bounded with all derivatives; scaled norms (Section~\ref{ss:norms}).\\
\addlinespace
\multicolumn{2}{@{}l}{\textbf{Part I}}\\
$\mu$ & Slope of the reference; normalizes the second fundamental form.\\
$T,\ J,\ L,\ \cE$ & $T=\Db P$; tangential lift; normal frame and its coefficient bundle.\\
$B,\ K,\ \Pi$ & Normalized second fundamental form \eqref{eq:B}; stress bundle $\ker B$; projection onto $K^*$.\\
$\cL,\ \cD,\ \cN$ & Linear strain \eqref{eq:strain}; tangential operator \eqref{eq:cD}; normal completion \eqref{eq:cN}.\\
$\sM_x(\xi),\ p_x$ & Reduced symbol \eqref{eq:symbol} and its determinant.\\
$Q_i,\ \upsilon,\ X_i,\ e_\upsilon,\ f_i$ & Left kernel basis, polarization, and the quantities \eqref{eq:Xf}.\\
$\sZ,\ \sG,\ \rho$ & Phase matrix, Gram matrix, ladder ratio (Definition~\ref{def:chardata}).\\
$\mathfrak p,\ \Theta_{\mathfrak p},\ u$ & A characteristic patch, its box, its map of unit covectors (Definition~\ref{def:hyp}).\\
$\Lambda,\ \mathfrak R,\ b$ & Constants of admissibility, set of ladder ratios, scale of the coefficients.\\
$\alpha,\ \eta,\ \vs,\ \gamma_0$ & Exponents \eqref{eq:exponents}.\\
$w_i,\ d_i,\ R_i,\ \delta$ & Wavelengths, widths, radii $d_i\varepsilon^{-\vs}$; $\delta=d/b$.\\
$\mathsf a,\ \mathsf e,\ Y$ & Carrier, scalar phase \eqref{eq:phase}, packet variable $(x-z)/d$.\\
$\mathcal P_d,\ \mathcal T,\ E_d$ & Reduced operator on a packet \eqref{eq:Pd}, transport operator, remainder.\\
$\fp_j,\ \fp_j^\infty$ & Schwartz seminorms in $L^2$ and $L^\infty$.\\
$\mathcal W,\ X,\ \mathsf H^{\rm emp}_d$ & Unit packet, packet field \eqref{eq:packetfield}, sum of Hermitian parts.\\
$\av{\cdot},\ \Theta'$ & Zero-character part and its complement \eqref{eq:mean}.\\
$\cS$ & Inversion of oscillating right-hand sides (Section~\ref{sec:twoscale}).\\
$X^{\rm c},Y^{\rm c},Z^{\rm c},X^{\rm f},N^{\rm c},N^{\rm f}$ & Coarse and fine fields; $E_{40}$ in \eqref{eq:E40}.\\
$L,\ P,\ \mathsf Q,\ N_g$ & Orders of the Neumann series, cubature, mean iteration, lattice quadrature.\\
$P_0,\ A_\ast,\ J_0,\ B_0$ & Reference and its frames (Section~\ref{ss:fixedrep}).\\
$\bz,\ W(\bz),\ \cR(\bz)$ & Coefficient pair, displacement, normalized defect \eqref{eq:WR}.\\
$\Mol_b$ & Smoothing operator (Lemma~\ref{lem:smoothing}).\\
$K_r,\alpha_r,M_r,\lambda,u,b$ & Parameters of level $r$ \eqref{eq:levels}; $x_j$ defect sizes; $t_r$ thresholds.\\
$\mathsf j_0,\ h_0,\ \rho_0$ & Order, threshold and tolerance of Proposition~\ref{prop:iteration}.\\
\addlinespace
\multicolumn{2}{@{}l}{\textbf{Part II}}\\
$a_0,\ F_0,\ \iota,\ \eta_\iota,\ \delta_\iota$ & Auxiliary weight, horizontal map, short embedding and its tolerances (Lemma~\ref{lem:short}).\\
$Z_\iota,\ h_\iota,\ U_{\rm bg},\ T_{\rm bg},\ E_0,\ E$ & See \eqref{eq:basedefs}.\\
$u,\ \cN_0,\ h_{\rm osc}$ & Base map, normal isometry (Proposition~\ref{prop:basefill}); mean metric increment \eqref{eq:hosc}.\\
$p,\ \ell,\ \Psi,\ \TT^p,\ Z$ & $\lfloor n/20\rfloor$, $\lfloor p/5\rfloor$; phase map; torus; $Z=M\times\TT^p$.\\
$b_j,\ \mathsf L_j,\ \beta_j,\ \omega_j$ & Primary characters, their potentials, covectors and cutoffs.\\
$\pi_{gh},\ e_{gh},\ c_{j,gh}$ & Pivot potentials, their differentials, shifts \eqref{eq:pairing}.\\
$u_l,v_l,\ \mathsf f_l,\ S_{al}$ & Repair characters and the Hessian \eqref{eq:Sal}.\\
$F_a,\ a(i)$ & Rows of auxiliary block $a$; block assigned to row $i$.\\
$\phi_i,\ \alpha_i,\ \Gamma_i,\ \Gamma_0,\ W$ & Potentials, their differentials, rows \eqref{eq:rows}, $W=\ker\Gamma_0$.\\
$\mathsf P,\ \mathsf T$ & Matrix of elementary covectors; formal array (Section~\ref{ss:formal}).\\
$\rho^{\rm grp}_g,\rho^{\rm blk}_a,\vartheta_a$ & Replacement cutoffs and availability (Step~2 of Proposition~\ref{prop:rows}).\\
$\mathcal K_A,\ i_A,\ \zeta_A,\ \chi_A,\ \zeta_i$ & Cores, selected rows, selectors (Lemma~\ref{lem:selectors}).\\
$\varkappa_{G,\jmath},\ \tau_i,\ \sigma_i,\ \Ups$ & Duplicate weights; amplitude cutoffs; amplitudes; amplification factor.\\
$\mathsf C_{\rm mix},\ \mathbf v_i,\ \mathsf a_{il},\ \delta_0$ & Mixing matrix, Vandermonde vectors, coefficients and size of the Hessian terms.\\
$\cA_j,\ \mathsf v,\ \mathsf r,\ \mathsf G_j,\ \mathsf q_j$ & Coefficients and profiles of the final oscillation \eqref{eq:profile-v}, \eqref{eq:RA}.\\
$R_{\cA},\ C_{\cA},\ \cB,\ K$ & $E$-valued rows, their restriction to $W$, the design, its stress bundle.\\
$\cD^{\rm t},\ A_\infty$ & Derivative along the torus \eqref{eq:fastderiv}; limiting normal map \eqref{eq:Ainf}.\\
$\ecp,\ \mathsf L_{\rm cp},\ \mathcal C_\nu$ & Coupling \eqref{eq:coupled}.\\
$m_\ast,\ \kappa_j,\ \mu_j,\ r_j,\ s,\ \varpi$ & Number of stages, ratios, slopes, radii \eqref{eq:scales}; parameter of the ratios.\\
$U,\ d_N,\ \mathsf c$ & Final oscillation \eqref{eq:U} and its corrections (Lemma~\ref{lem:cancellation}).\\
$\sqn,\ \Delta,\ d_{\rm row},\ \mathsf m,\ k_0,\ k_1$ & Constants \eqref{eq:constants}.\\
$T_\ast,\ L_{\rm list},\ a_{\rm sam},\ b_{\ker},\ \Jker$ & Counting constants (Section~\ref{sec:numerics}).\\
$\rhi,\ \kpl,\ d_{\rm exc},\ \Ngrp$ & $96$, $\lfloor n/100\rfloor$, $n-\kpl$, $\lfloor n/1632\rfloor$.\\
$W_u,\ \mathsf R_u,\ K_u,\ [u\upsilon],\ \lambda_u(\upsilon)$ & Notation of Appendix~\ref{app:char}.\\
\end{longtable}
\endgroup

\section*{Acknowledgements}
Generative AI tools were used in developing and checking the arguments and in preparing the manuscript.


\end{document}